\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}

\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}

\newcommand{\Sig}[2]{\Sigma^{#1}_{#2}}

\newcommand{\seq}[1]{\langle #1\rangle}

\newcommand{\id}{\operatorname{id}}
\newcommand{\hyp}[1]{\textsf{#1}}
\newcommand{\ABCQ}{\hyp{ABC-Q}}

\newcommand{\EMS}{\hyp{EM-Siegel}}

\newcommand{\ERH}{\hyp{ERH}}

\newcommand{\QS}{\mathrm{QS}}

\newcommand{\Th}{\operatorname{Th}}
\newcommand{\Qbar}{{\overline{\QQ}}}

\newcommand{\lem}{\le_{\mathrm m}}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\PP}{\mathsf{P}}
\hypersetup{pdftitle={NP = D with polynomial witnesses},pdfauthor={David Ganz}}
\title{$\mathsf{NP}=\mathsf{D}$ with polynomial witnesses:\\ parsimony, counting, bounded arithmetic\\ and the complexity of Diophantine problems}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Adleman and Manders asked in 1976 whether every set in $\mathsf{NP}$ is of the form
$\{x:\exists w\ F(x,w)=0\}$ for a fixed integer polynomial $F$ and witnesses $w$ of polynomial length; the class of
such sets is $\mathsf D$. Yu recently proved $\mathsf{NP}=\mathsf D$, with witness lengths of astronomically high
polynomial degree. We give a short proof in which bitwise inclusion of $n$-bit numbers is tested by one fixed
polynomial with witnesses of $\widetilde O(n^8)$ bits and with no integer zero of any size on false inputs, and a
nondeterministic one-tape machine of running time $t$ is simulated with witnesses of $\widetilde O(t^{16})$ bits. The inclusion polynomial can be taken of degree $4$ in at most $2098$ unknowns.
Soundness over all of $\mathbb Z$ is obtained from an elementary lemma on the quartic $t^2=s^4-2d^4$ in place of
the Mordell--Weil group of an elliptic curve.

We then develop the complexity theory of Diophantine problems that this opens. (1) The equivalence can be made
parsimonious inside the polynomial height box: single-fold bounded Diophantine sets are exactly $\mathsf{UP}$, the
counting functions are exactly $\#\mathsf P$, and the number of satisfying assignments of a formula equals the
number of natural points on a parabola $x^2+\beta z=\nu$. (2) Buss's theory $S^1_2$ proves $\mathsf{NP}=\mathsf D$;
hence a theory $T\supseteq S^1_2$ with bounded axioms proves the MRDP theorem if and only if it proves
$\mathsf{NP}=\mathsf{coNP}$, and $S^1_2$ proves MRDP if and only if it proves $\mathsf P=\mathsf{NP}$; some weak
theories, such as the true universal theory of non-uniform $\mathsf{AC}^0$ functions with multiplication only as a
relation, provably do not prove MRDP. (3) Every proper subset of $\{0,1\}^*$ has the polynomial-time degree of its
conjunctive closure realised by the bounded existential problem of a structure in a finite language, so bounded
Diophantine problems, and bounded existential problems over structures with relations in $\mathsf{NP}$, have a
$\mathsf P$/$\mathsf{NP}$-complete dichotomy only if $\mathsf P=\mathsf{NP}$; witness-length exponents have a gap
at $1$ and are unbounded; and non-uniform $\mathsf{TC}^0$ is exactly computation with a constant number of integer
operations on numbers of polynomial length. (4) Below the undecidability frontier we determine exact
complexities: for every nonzero bilinear map $B$, systems in the values of $B$ are $\mathsf{NP}$-complete in a
fixed box; representation of $n$ by $x^2+9^ky^2$ is $\mathsf{NP}$-complete under Las Vegas reductions, unconditionally
and even with $n$ factored, answering a question of Adleman and McCurley; diagonal quadratic equations of rank at
least $4$ over rings of integers are in $\mathsf{NP}\cap\mathsf{coNP}$ when isotropic at a real or complex place,
while over $\mathbb Z$, and over every totally real field with a positive density of inert primes, some totally
definite families of each rank at least $5$ are $\mathsf{NP}$-complete; and the Brauer--Manin obstruction on conic
bundles is $\mathsf{NP}$-complete under Las Vegas reductions that run in expected polynomial time under the
generalised Riemann hypothesis. (5) Further results concern degrees of maps to $\mathbb CP^2$ and $\mathbb CP^3$,
equations over $\mathbb C$-algebras and over $\mathbb F_q[t]$, polynomial-time isomorphism types, typical
instances of Pell equations, square roots and homomorphism extension in permutation groups, value sets of fixed
polynomials, and isomorphism of integral $2\times2\times2$ tensors.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\providecommand{\Dcl}{\mathsf{D}}
\providecommand{\DGRH}{\hyp{DGRH}}
\providecommand{\SchH}{\hyp{Schinzel-H}}
\providecommand{\UBLC}{\hyp{UBL-Count}}
\providecommand{\Dh}{\mathsf{D}^{\mathrm{h}}}
\providecommand{\UP}{\mathsf{UP}}
\providecommand{\FewP}{\mathsf{FewP}}
\providecommand{\sharpP}{\#\mathsf{P}}
\providecommand{\Ot}{\widetilde O}
\providecommand{\bl}{\ell}
\providecommand{\Sone}{S^1_2}
\providecommand{\Stwo}{S_2}
\providecommand{\IDO}{I\Delta_0}
\providecommand{\MRDP}{\mathrm{MRDP}}
\providecommand{\TCz}{\mathsf{TC}^0}
\providecommand{\SAT}{\mathrm{SAT}}
\providecommand{\HALT}{\mathrm{HALT}}
\providecommand{\CP}{\mathbb{C}P}
\providecommand{\incl}{\sqsubseteq}
\section{Introduction and main theorems}\label{s:intro}

\subsection{The question of Adleman and Manders}
By the theorem of Matiyasevich, Robinson, Davis and Putnam, a set of natural numbers is computably enumerable
exactly when it is Diophantine: $x\in S\iff\exists w\ F(x,w)=0$ for a fixed integer polynomial $F$. Adleman and
Manders \cite{AM76} asked what remains of this equivalence when resources are bounded. Write $\bl(x)$ for the binary
length of $x$. A set $L\subseteq\NN$ is in the class $\Dcl$ if there are a polynomial $F\in\ZZ[x,w_1,\dots,w_m]$ and a
polynomial $q$ such that
\[
x\in L\iff \exists w\in\NN^m\ \big(\bl(w)\le q(\bl(x))\ \wedge\ F(x,w)=0\big).
\]
Clearly $\Dcl\subseteq\NP$, and Adleman and Manders asked whether $\NP=\Dcl$. Kent and Hodgson
\cite{KentHodgson82,HodgsonKent83} obtained $\NP$ with one additional sharply bounded universal quantifier, and this
remained the closest approach. Yu \cite{YuNPD} has now proved $\NP=\Dcl$. The obstacle had always
been a single relation, the bitwise inclusion $a\incl b$ of binary expansions (equivalently, by Kummer and Lucas,
the oddness of $\binom ba$), to which Jones and Matiyasevich \cite{JM84} reduce the simulation of machines; Yu gives
one polynomial whose zeros of polynomial length detect it. His witnesses are polynomially long, but the polynomial
is of very high degree: he estimates the exponent of the witness length at more than $10^{599000}$ and leaves the
question of small exponents open.

This paper has two aims. The first is a short proof of $\NP=\Dcl$ in which everything is explicit and small. The
second is to develop what the theorem makes possible: once nondeterministic polynomial time \emph{is} bounded
Diophantine solvability, the complexity theory of Diophantine problems can be read off from, and transferred to,
the classical theory of $\NP$. We do this for counting classes, for provability in bounded arithmetic, for
dichotomy questions, and for the natural families of equations lying just below the undecidability frontier that
was mapped in \cite{Ganz2,Ganz6}.

\subsection{$\NP=\Dcl$ with small witnesses}
Call a representation \emph{honest} if $F(x,\cdot)$ has no zero in $\ZZ^m$ at all, of any length, when
$x\notin L$; let $\Dh\subseteq\Dcl$ be the class of sets with an honest representation.

\begin{theorem}[Theorems~\ref{K:t:incl} and~\ref{K:t:machine}]\label{int:t:npd}
There is one polynomial $F(a,b,w)$ such that, for $a,b\in\NN$ of length at most $n$, $a\incl b$ holds if and only if
$F(a,b,\cdot)$ has an integer zero, if and only if it has an integer zero of length $\Ot(n^8)$. If
$L$ is accepted by a nondeterministic one-tape Turing machine in polynomial time $t(n)$, then $L$ has an honest
Diophantine representation whose witnesses have length $\Ot(t(\bl(x))^{16})$. In particular
$\NP=\Dcl=\Dh$.
\end{theorem}

The exponent $8$ can be lowered to $7+\varepsilon$ (Remark~\ref{K:r:lower}), and $F$ can be taken of degree $4$ in at most $2098$ unknowns (Theorem~\ref{K4:t:size}; the count is not optimised). The proof occupies
Section~\ref{s:npd} and is self-contained apart from Chebyshev-type estimates on primes. Its ingredients are
classical: powers $g^e$ through a Pell-type recurrence, logarithms through Pad\'e approximants, and
$\binom{T}{U}$ for long $T$ through a binomial expansion in a large base. The one delicate point, in Yu's proof
and in ours, is soundness over all of $\ZZ$: a false statement must have no witness of any size. Yu secures this
with the Mordell--Weil group of an elliptic curve of rank one. We give in Lemma~\ref{K:l:window} an elementary
substitute, a ``window'' on the quartic $t^2=s^4-2d^4$ that uses only greatest common divisors and the
addition law.

\subsection{Parsimony and counting}
The proof can be arranged so that witnesses correspond bijectively to computations.

\begin{theorem}[Theorem~\ref{K:t:pars}, Corollary~\ref{K:c:classes}]\label{int:t:pars}
For every nondeterministic polynomial-time machine there are a polynomial $F(x,w)$ and a polynomial $p$ such that
the zeros $w$ of $F(x,\cdot)$ in the box $[0,2^{p(\bl(x))})^m$ are in polynomial-time computable bijection with
the accepting computations on $x$. Consequently the sets with single-fold, $k$-fold and few-fold bounded
Diophantine representations are exactly $\UP$, $\UP_{\le k}$ and $\FewP$; the functions counting bounded zeros
of fixed polynomials are exactly $\sharpP$; and $\oplus\mathsf P$, $\mathsf{PP}$, $\mathsf{C_{=}P}$,
$\mathsf{GapP}$ and $\mathsf{SPP}$ have the corresponding Diophantine descriptions.
\end{theorem}

This is the bounded counterpart of the single-fold exponential Diophantine representations of Matiyasevich and of
Jones--Matiyasevich \cite{JM84}. Whether every computably enumerable set has a single-fold Diophantine
representation \cite{DMR76} remains open, and a version of Theorem~\ref{int:t:pars} without the box would settle
it (Remark~\ref{K:r:global}).

At the other extreme of simplicity, counting is already hard for the smallest possible shape.

\begin{theorem}[Theorem~\ref{K:t:count}]\label{int:t:count}
There is a polynomial-time map $\varphi\mapsto(\beta_\varphi,\nu_\varphi)$ such that the number of satisfying
assignments of a $3$-CNF formula $\varphi$ equals $\#\{(x,z)\in\NN^2: x^2+\beta_\varphi z=\nu_\varphi\}$. Hence
counting the natural points on a parabola $x^2+\beta z=\nu$ is $\sharpP$-complete under parsimonious reductions,
and by Toda's theorem one such count decides the polynomial hierarchy.
\end{theorem}

$\NP$-completeness of the decision problem for $\alpha x^2+\beta y=\gamma$ is the theorem of Manders and Adleman \cite{MA78}, and the bijection
underlying Theorem~\ref{int:t:count} is theirs \cite{AMTR78}; what is added is the observation that their
reduction can be made exactly parsimonious. Two unknowns and degree two is the least shape for which this can
happen.

\subsection{Bounded arithmetic}
The MRDP theorem is provable in $\IDO+\exp$ (Gaifman and Dimitracopoulos \cite{GD82}), and whether it is provable
in $\IDO$ or in $\IDO+\Omega_1$ is a well-known open problem; Wilkie observed that a positive answer
would give $\NP=\coNP$. Section~\ref{s:ba} shows that the proof of Theorem~\ref{int:t:npd} can be carried out in
Buss's theory $\Sone$, and derives the converse of Wilkie's observation at the level of provability.

\begin{theorem}[Theorems~\ref{L:t:A} and~\ref{L:t:red}, Corollary~\ref{L:c:S12}]\label{int:t:ba}
$\Sone$ proves $\NP=\Dcl$: every $\Sigma^b_1$ formula is $\Sone$-provably equivalent to a formula
$\exists\bar y\ p(x,\bar y)=q(x,\bar y)$, and to the same formula with $\bar y$ bounded by a term. Consequently,
for every theory $T\supseteq\Sone$ axiomatised by bounded formulas,
\[
T\vdash\MRDP\iff T\vdash\NP=\coNP .
\]
In particular $\IDO+\Omega_1$ proves $\MRDP$ if and only if $\Stwo$ proves $\NP=\coNP$; and $\Sone$ proves
$\MRDP$ if and only if $\Sone$ proves $\PP=\NP$, so that $\Sone\nvdash\MRDP$ if $\PP\ne\NP$.
\end{theorem}

Thus the provability of MRDP in bounded arithmetic is not merely an obstacle to $\NP\ne\coNP$; it is the same
question. The implication from right to left is the new one. The weak end of the scale is treated in
Subsection~\ref{L4:ss:weak}. For true universal theories of function classes the provability of MRDP is
\emph{equivalent} to a collapse: the true universal theory of the polynomial-time functions proves MRDP if and only
if $\PP=\NP$, that of the logarithmic-space functions if and only if $\NP\subseteq\mathsf L$, and that of the
$\TCz$ functions if and only if $\NP\subseteq\TCz$ (Theorems~\ref{L4:t:dict} and~\ref{L4:t:bit}). Two
unconditional negative results hold. The true universal theory of the non-uniform $\mathsf{AC}^0$ functions with
the smash function, in which multiplication is only a relation, does not prove MRDP (Theorem~\ref{L4:t:ac0}).
Nor does any true theory whose $\forall\exists$-open consequences are witnessed by functions of output length
$n\lambda(n)^{O(1)}$, $\lambda=n^{o(1)}$, with bit relations in nondeterministic polynomial time and space
$n^{1-\varepsilon}$; for $\lambda=\log n$ this covers the totality of $x^{\lfloor\log\log x\rfloor}$, though not
$\Delta_0$ induction (Theorem~\ref{L4:t:quasi}).

\subsection{Dichotomy, witness exponents, and constant-operation arithmetic}
Section~\ref{s:dich} collects three structural consequences. First, bounded existential problems are as rich as
possible: for every proper subset $A$ of $\{0,1\}^*$ there is a structure in a finite language whose bounded
existential problem is polynomial-time equivalent to the conjunctive closure of $A$
(Theorem~\ref{M:t:univ}), a bounded analogue of the theorem of Bodirsky and Grohe \cite{BG08} for constraint
satisfaction over infinite templates. With Ladner's theorem it follows that bounded existential problems over
structures with relations in $\NP$ have a $\PP$/$\NP$-complete dichotomy if and only if $\PP=\NP$
(Corollary~\ref{M:t:nodich}); whether the same holds for structures with relations in $\PP$ is open. With
Theorem~\ref{int:t:pars} the same is true of the family of bounded Diophantine problems
$\{x:\exists w\le 2^{p(\bl(x))}\ F(x,w)=0\}$ (Corollary~\ref{M:c:dioph}), in contrast with finite-template
constraint satisfaction. Second, the least exponent $e(S)$ of the witness length of a set
$S$ is either $0$, which happens only for finite sets and for $\NN$, or at least $1$, and it takes arbitrarily
large finite values (Theorems~\ref{M:t:gap} and~\ref{M:t:unbounded}). Third, in the non-uniform setting the
functions computable by straight-line programs with a \emph{constant} number of integer operations
$+,-,\times,\lfloor\cdot/\cdot\rfloor$ on numbers of polynomial length are exactly those of $\TCz$
(Theorem~\ref{M:t:tc0}). One direction is classical; the closest prior result for the other is that of Reif and
Tate \cite{RT92}, who relate threshold circuits of depth $d$ to arithmetic circuits of depth $O(d)$.

\subsection{Complexity below the frontier}
In \cite{Ganz2} it was shown that for every nonzero bilinear map $B$ over the integers, systems of equations in
the values $B(u_i,v_j)$ are undecidable, as Manin conjectured, and \cite{Ganz6} located the boundary of
decidability along several axes. Section~\ref{s:complexity} determines the complexity on the decidable side.
Except for the running time in part~(5), the results stated here are unconditional.

\begin{theorem}[Theorems~\ref{I:t:feasible}, \ref{I:t:H2}, \ref{I:t:binrep}, \ref{I:t:quadric}, \ref{I:t:bm}]\label{int:t:below}
\begin{enumerate}
\item \emph{Feasible Manin.} For every nonzero bilinear $B$ there is $N_B$ such that for each $N\ge N_B$ the
solvability of $B$-systems in the box $[-N,N]$ is $\NP$-complete under deterministic reductions. The solution
counts are a computable multiple of $\#\SAT$, and no parsimonious reduction exists unless
$\NP\subseteq\mathsf{RP}$.
\item \emph{Product systems.} The product systems $H_1$ and $H_2$ of \cite{Ganz6} are $\NP$-complete under
Las Vegas reductions; exponentially long minimal solutions arise only from Pell equations, which have succinct
certificates by Lagarias \cite{Lagarias06}.
\item \emph{Binary forms.} The set of $(k,n)$ with $n=x^2+9^ky^2$ solvable is $\NP$-complete under Las Vegas
reductions, even when the factorisation of $n$ is given. This answers a question in the list of Adleman and
McCurley \cite{AMcC94} (problem O33b); the corresponding question for deterministic reductions remains open.
\item \emph{Quadrics.} For diagonal quadratic equations of rank at least $4$ over the ring of integers of a number
field $K$: where the form is isotropic at an archimedean place the problem is in $\NP\cap\coNP$; for totally
real $K$ with a positive density of inert primes there are, for every rank $r\ge5$, totally definite diagonal
families of rank $r$ that are $\NP$-complete under deterministic reductions. For instance
$x^2+b(z_1^2+\dots+z_4^2)=A$ is $\NP$-complete over $\ZZ$ and $\ZZ[\sqrt2]$ and in $\NP\cap\coNP$ over $\ZZ[i]$.
\item \emph{Conic bundles.} Deciding whether the Brauer--Manin set of $y^2-az^2=f(t)$ over $\QQ$ is nonempty is
$\NP$-complete under Las Vegas reductions, whose expected running time is polynomial under \DGRH; under
Schinzel's hypothesis \SchH\ the same holds for the existence of rational points.
\end{enumerate}
\end{theorem}

The closest prior result to part~(3) is the archimedean analogue of Parzanchevski and Sarnak
\cite{ParzSarnak18}: deciding whether $n=x^2+y^2$ with $y/x$ in a given interval is $\NP$-complete under
randomised reductions; here a $3$-adic condition replaces the angle. Every real type of binary quadric carries
an $\NP$-hard family, with an unconditional running time for the split and compact types and under \ERH\ for
the Pell type (Theorem~\ref{I:t:conictypes}).

Under statements announced by Alp\"oge et al.\ \cite{Alpoge}, which we use only as named hypotheses and only in
Subsection~\ref{I:ss:cond}, one gets a complementary barrier: under \UBLC, families whose fibres are hereditarily
of general type, such as curves of genus at least $2$ over a base, have boundedly many solutions per instance and
therefore cannot be $\NP$-hard unless $\NP\subseteq\mathsf{SPP}$ (Theorem~\ref{I:t:ambiguity}; Thue equations
need \EMS\ as well). The genus bound is sharp unconditionally: genus-$0$ fibres carry the $\NP$-complete set of
Manders and Adleman with unboundedly many witnesses, and genus-$1$ fibres can have unboundedly many integral
points.

\subsection{Further exact complexities}
Section~\ref{s:further} treats geometric and algebraic avatars of the same problems.
\begin{itemize}
\item \emph{Mapping degrees.} For a closed oriented $4$-manifold $M$ the set of degrees of maps
$M\to\CP^2$ is the set of values of the intersection form; membership is in $\PP$ for indefinite forms and for
smooth definite forms of rank $\ne2$, and with one extra weight condition it becomes $\NP$-complete with
$\sharpP$-complete counting (Theorems~\ref{N:t:cp2}, \ref{N:t:weight}). For maps to $\CP^3$ the degree problem
contains the representation of integers by sums of three cubes, and on spin $6$-manifolds given by Wall's
invariants deciding whether there is a map of degree $12$ is $\NP$-hard (Theorem~\ref{N:t:cp3}).
\item \emph{Other base rings.} Over a nonzero commutative $\CC$-algebra, Hilbert's tenth problem with integer
coefficients is the Nullstellensatz problem (Theorem~\ref{N:t:alg}); over $\FF_q[t]$, $q$ odd, the analogue
of Theorem~\ref{int:t:npd} holds with length replaced by degree (Theorem~\ref{N:t:fq}).
\item \emph{Isomorphism types.} Each bounded bilinear problem of Theorem~\ref{int:t:below}(1) is polynomial-time
isomorphic to $\SAT$, and Hilbert's tenth problem over $\ZZ$ is polynomial-time isomorphic to the halting
problem (Theorem~\ref{N:t:piso}).
\item \emph{Typical instances.} The equation $x^2-by^2=a$, $\NP$-hard in the worst case under Las Vegas
reductions (with expected polynomial running time under \ERH), is unsolvable for almost all pairs
$(a,b)\in[1,M]^2$; the density bound $O(1/\log M)$ follows from work of Serre \cite{Serre90}. We add that for all
but a proportion $O((\log\log M)^{-1/2})$ of the pairs an unconditional polynomial-time algorithm finds a single
small prime certifying unsolvability (Theorem~\ref{N:t:pell}).
\item \emph{Groups, value sets, extensions.} The square-root problem $x^2=h$ in permutation groups, and with it
an extension problem from the list of Kantor and Luks, is $\NP$-complete already for orbits of size $4$, and in
$\PP$ for orbits of size at most $3$ (Theorem~\ref{N5:t:root}, Corollary~\ref{N5:c:kl2}); extendibility of
homomorphisms is $\NP$-complete already with the fixed target $D_8$ (Theorem~\ref{N5:t:d8}), a permutation-group
form of the theorem of Goldmann and Russell \cite{N5GR02} on equations over a fixed nonabelian group. A fixed
polynomial in four variables has an $\NP$-complete value set over $\NN$ (Theorem~\ref{N5:t:vs}), and extending a
map over one $4$-cell into $S^2$ is $\NP$-hard (Theorem~\ref{N5:t:ext}).
\item \emph{Integral tensors.} Isomorphism of $2\times2\times2$ integer tensors can require witnesses of
exponential length, yet lies in $\NP$ through compact certificates (Theorems~\ref{N:t:tiexp}, \ref{N:t:tinp}).
\end{itemize}

\subsection{What is new and what is not}
$\NP=\Dcl$ is Yu's theorem. New in Section~\ref{s:npd} are the proof, the witness lengths, the elementary
soundness lemma, and the parsimonious and counting forms. The implication ``$T\vdash\MRDP\Rightarrow
T\vdash\NP=\coNP$'' is Wilkie's; the converse, and the provability of $\NP=\Dcl$ in $\Sone$, are to our
knowledge new, with the caveat that we could consult Pollett's paper \cite{Pollett03} on the bounded form of
Hilbert's tenth problem only through its abstract. The absence of a dichotomy is Ladner's theorem transported by
$\NP=\Dcl$; the universality theorem behind it is ours, modelled on Bodirsky and Grohe \cite{BG08}. In the
$\TCz$ characterisation the closest prior work is Reif and Tate \cite{RT92}; for $x^2+9^ky^2$ it is Parzanchevski
and Sarnak \cite{ParzSarnak18}; the density of solvable Pell pairs is Serre's \cite{Serre90}; and the group results
of Section~\ref{s:further} are close in spirit to Goldmann and Russell \cite{N5GR02}. $\NP$-completeness of $\alpha x^2+\beta y=\gamma$ is
due to Manders and Adleman, the split form $x^2-a^2y^2=c$ to Adleman and Manders \cite{AMTR78}, and
succinct certificates for binary quadratic equations to Lagarias; each section states its debts where they
occur. Results that depend on a hypothesis say so in their statements, and the hypotheses are listed in
Section~\ref{s:hyp}. Section~\ref{s:open} lists open problems.

\subsection{Conventions}
Lengths are binary lengths; $\Ot(f)$ means $O(f\log^{c}f)$ for some $c$. Reductions are polynomial-time
many-one unless said otherwise; a \emph{Las Vegas} reduction is a randomised many-one reduction that never errs
and runs in expected polynomial time; a reduction is \emph{parsimonious} if it preserves the number of
witnesses. Details are in Section~\ref{s:hyp}.
\providecommand{\DGRH}{\hyp{DGRH}}
\providecommand{\SchH}{\hyp{Schinzel-H}}
\providecommand{\UBLC}{\hyp{UBL-Count}}
\providecommand{\ZPP}{\mathsf{ZPP}}
\providecommand{\RP}{\mathsf{RP}}
\providecommand{\UP}{\mathsf{UP}}
\providecommand{\tower}{\operatorname{tower}}
\providecommand{\ack}{\operatorname{ack}}
\providecommand{\rad}{\operatorname{rad}}

\section{Conventions, inputs and hypotheses}\label{s:hyp}

This section fixes the conventions shared by the later sections, records the proved theorems used as inputs, and states
as named definitions the few unproved statements that some results assume. A result that uses a hypothesis names it in
its statement.

\subsection{Conventions}\label{C:ss:conv}

\emph{Inputs and length.} Integers are written in binary with a sign; the length $\bl(x)$ of an integer $x$ is the
binary length of $|x|$, with $\bl(0)=1$. Section~\ref{s:ba} follows the bounded-arithmetic convention and writes
$|x|=\lceil\log_2(x+1)\rceil$ for the length of $x\in\NN$, which differs from $\bl(x)$ only at $x=0$; elsewhere
$|x|$ is the absolute value. A polynomial is given densely, by the list of all its coefficients up to its total degree, so the degree
is at most the input length; where a sparse encoding is used, this is said. A tuple is given by the concatenation of
its entries with separators, and its length is the sum of their lengths. A number field $K$ is given by the minimal
polynomial of a primitive element, and elements of $\OO_K$ by coordinates in a fixed integral basis. ``Polynomial''
means bounded by a fixed polynomial in the input length. For $\ZZ$, $\NN$ and the rings of integers of number fields,
a finite system of equations is equivalent to one equation in the same unknowns (via $u^2-av^2=0\Rightarrow u=v=0$ for
a non-square $a$), with polynomial blow-up.

\emph{Reductions.} $A\lem B$ denotes a deterministic polynomial-time many-one reduction; ``$\NP$-hard'' without
qualification refers to it. A \emph{Las Vegas reduction} from $A$ to $B$ is a randomized algorithm which, on every
input $x$, either halts with an output $f(x)$ satisfying $x\in A\iff f(x)\in B$ or does not halt, and whose expected
running time is polynomial; its outputs are always correct. If a problem that is $\NP$-hard under Las Vegas reductions
lies in $\PP$, then $\NP\subseteq\ZPP$; if it lies in $\coNP$, then $\NP\subseteq\coNP$, since the random bits on which
the reduction halts can be guessed. Where a reduction is Las Vegas only under a hypothesis, the hypothesis concerns the
running time; correctness never depends on it. A reduction $f$ between counting problems is \emph{parsimonious} if it
preserves the number of witnesses, $\#_B(f(x))=\#_A(x)$.

\emph{Classes.} Besides $\PP$, $\NP$, $\coNP$ and $\ZPP$ we use $\RP$, $\UP$ and its bounded-ambiguity versions
$\UP_{\le c}$ (at most $c$ accepted witnesses), the counting classes $\#\mathsf P$, $\oplus\mathsf P$, $\mathsf{GapP}$,
$\mathsf{SPP}$ and $\mathsf{PP}$ \cite{Fenner94}, and $\mathsf{TC}^0$. The class $\Dcl$ of Adleman and Manders is the
class of sets $\{x:\exists y\ (\bl(y)\le p(\bl(x))\wedge P(x,y)=0)\}$ with $P$ a polynomial with integer coefficients and
$p$ a polynomial (Section~\ref{s:npd}).

\emph{Notation.} $\tower(0,x)=x$, $\tower(h+1,x)=2^{\tower(h,x)}$; $\ack$ is the two-argument Ackermann function
($\ack(0,n)=n+1$, $\ack(m+1,0)=\ack(m,1)$, $\ack(m+1,n+1)=\ack(m,\ack(m+1,n))$). $\rad(n)$ is the product of the distinct
primes dividing $n$, and $h$ the absolute logarithmic Weil height. An affine curve has \emph{type} $(g,n)$ if its smooth
projective model has genus $g$ and it has $n$ places at infinity over $\Qbar$.

\subsection{Proved theorems used as inputs}\label{C:ss:facts}

Yu's theorem $\NP=\Dcl$ \cite{YuNPD} is stated, with its exact source, as Theorem~\ref{K:t:yu} in
Section~\ref{s:npd}. The second input is the following.

\begin{theorem}[Bhargava--Burungale \cite{BB}]\label{C:t:BB}
$\ZZ$ is a Diophantine subset of $\QQ$; hence Hilbert's tenth problem over $\QQ$ is undecidable.
\end{theorem}

Both theorems are cited as such and never treated as hypotheses. (Koymans--Pagano \cite{KP}, undecidability over every ring
of integers, is cited where it is used.)

\subsection{Hypotheses}\label{C:ss:hyp}

L.~Alp\"oge and coauthors released in December 2026 formal statements of results whose proofs are announced but not
public \cite{Alpoge}. We read each statement literally and name the clauses used; \emph{none is used as a fact}, and the
constants are those of the statements.

\begin{definition}[\ABCQ]\label{C:h:abcq}
For every $n\in\NN$ and all $a,b,c\in\NN$ with $a,b>0$, $\gcd(a,b)=1$ and $a+b=c$:
$c\le\tower(3,12n+90)\cdot\rad(abc)^{1+1/(n+1)}$.
\end{definition}

\begin{definition}[\EMS]\label{C:h:ems}
Put $\phi(K)=\log|D_K|/[K:\QQ]+(1+\log[K:\QQ])^{2^{55}}$. For every number field $K$, every absolutely irreducible
$G\in K[x,y]$ of degree $\le\delta$ whose curve has type $(g,n)$ with $2g+n>2$ and coefficient heights $\le H$, every
finite set $S$ of primes of $K$ and every $S$-integral $P\in K^2$ with $G(P)=0$:
$h(P_j)\le\delta^{2^{420}}\bigl(H+\tfrac1{[K:\QQ]}\sum_{v\in S}\log Nv+\phi(K)\bigr)$ for $j=1,2$.
\end{definition}

\begin{definition}[\UBLC]\label{C:h:ublc}
Let $\sigma\in\NN$, $K$ a number field of degree $\le\sigma$ (more generally, a field of degree $\le\sigma$ over a
purely transcendental extension of $\QQ$), and $X\subseteq\Qbar^N$, $N\le\sigma$, cut out by polynomials of degree
$\le\sigma$. If every point of $X$ over every extension field generates a function field of general type, then
$\#X(K)\le\ack(23,\sigma+1)$. (We read the statement's notion of general type as the classical one; for curves the
hypothesis says that every geometric component has geometric genus $\ge2$.)
\end{definition}

\begin{definition}[\ERH\ and \DGRH]\label{C:h:erh}
\ERH: for every number field $F$, $(s-1)\zeta_F(s)$ is entire and its zeros with $\operatorname{Re}s>0$ lie on
$\operatorname{Re}s=\frac12$. \DGRH: the zeros of every Dirichlet $L$-function with $\operatorname{Re}s>0$ lie on
$\operatorname{Re}s=\frac12$. \ERH\ implies \DGRH, since the primitive $L$-functions of conductor dividing $q$ are the
factors of $\zeta_{\QQ(\mu_q)}$, and an imprimitive one differs from its primitive one by finitely many Euler factors,
whose zeros lie on $\operatorname{Re}s=0$. \ERH\ is also among the announced statements of \cite{Alpoge};
here it is a hypothesis either way.
\end{definition}

\begin{definition}[\SchH]\label{C:h:schinzel}
If $f_1,\dots,f_m\in\ZZ[t]$ are irreducible with positive leading coefficients and no prime divides
$f_1(t)\cdots f_m(t)$ for all $t\in\ZZ$, then there are infinitely many $t\in\NN$ with every $f_i(t)$ prime.
\end{definition}

\subsection{Where the hypotheses are used}\label{C:ss:table}
In the results listed below, the hypothesis enters only where stated; all other results of the paper are unconditional.
In particular Sections~\ref{s:npd}, \ref{s:ba} and~\ref{s:dich} use none of them.

\begin{center}
\begin{tabular}{p{0.16\textwidth}p{0.76\textwidth}}
Hypothesis & Used in\\\hline
\ABCQ & Section~\ref{s:complexity}: Lemma~\ref{I:l:hall}, cubic case of Proposition~\ref{I:p:thue}\\
\EMS & Section~\ref{s:complexity}: Proposition~\ref{I:p:thue}, Theorem~\ref{I:t:ambiguity}(2)\\
\UBLC & Section~\ref{s:complexity}: Theorem~\ref{I:t:ambiguity}, Remark~\ref{I:r:witnessloc}\\
\ERH & Section~\ref{s:complexity}: running time for the Pell type in Theorem~\ref{I:t:conictypes}.
Section~\ref{s:further}: the $\mathsf{AM}$ upper bounds, through Koiran's theorem (Theorem~\ref{N:t:alg}(1)); the
running time of the Pell-type reduction where it is quoted there\\
\DGRH & Section~\ref{s:complexity}: running time in Theorem~\ref{I:t:bm}\\
\SchH & Section~\ref{s:complexity}: the statement on $X(\QQ)$ in Theorem~\ref{I:t:bm}\\
\end{tabular}
\end{center}
Running-time hypotheses never affect correctness: the reductions concerned are always correct
(Subsection~\ref{C:ss:conv}).
\providecommand{\UP}{\mathsf{UP}}
\providecommand{\SPP}{\mathsf{SPP}}
\providecommand{\PH}{\mathsf{PH}}
\providecommand{\BPP}{\mathsf{BPP}}
\providecommand{\sharpP}{\#\mathsf{P}}
\providecommand{\parityP}{\oplus\mathsf{P}}
\providecommand{\FewP}{\mathsf{FewP}}
\providecommand{\GapP}{\mathsf{GapP}}
\providecommand{\PPc}{\mathsf{PP}}
\providecommand{\CeqP}{\mathsf{C_{=}P}}
\providecommand{\FP}{\mathsf{FP}}
\providecommand{\Dcl}{\mathsf{D}}
\providecommand{\Dh}{\mathsf{D}^{\mathrm{h}}}
\providecommand{\bl}{\ell}
\providecommand{\Ot}{\widetilde O}
\providecommand{\incl}{\sqsubseteq}

\section{NP = D with short witnesses, parsimony and counting}\label{s:npd}

Throughout, $\bl(x)$ is the binary length of $|x|$ (with $\bl(0)=1$), the length of a tuple is the sum of the
lengths of its entries, and $\Ot$ hides factors $(\log n)^{O(1)}$. For $a,b\in\NN$ we write $a\incl b$ if every
binary digit $1$ of $a$ is a digit $1$ of $b$.

\begin{definition}\label{K:d:D}
Let $L\subseteq\NN$. \emph{$L\in\Dcl$} if there are $F\in\ZZ[x,w_1,\dots,w_m]$ and a polynomial $q$ such
that for every $x$: $x\in L$ iff $F(x,w)=0$ for some $w\in\NN^m$ of length $\le q(\bl(x))$. \emph{$L\in\Dh$}
(\emph{honest} representation) if moreover $F(x,\cdot)$ has no zero in $\ZZ^m$ of any length when $x\notin L$.
\end{definition}

$\Dcl$ is the class of Adleman and Manders \cite{AM76}, in the form used in \cite{YuNPD}. Clearly
$\Dh\subseteq\Dcl\subseteq\NP$: guess $w$ up to the bound and evaluate. Adleman and Manders asked whether
$\Dcl=\NP$, that is, whether every set with short certificates is the projection of the zero set of one
polynomial with short zeros. For $\Dh$ the question is stronger: a false input may have no zero at all,
not merely no short one. Before Yu, Kent and Hodgson characterised $\NP$ arithmetically by a bounded existential block followed by one sharply bounded universal quantifier \cite{KentHodgson82,HodgsonKent83}; removing that quantifier is exactly the question. Yu answered it, for $\Dcl$ and for $\Dh$.

\begin{theorem}[Yu {\cite[Theorem~1.1, Corollary~1.2]{YuNPD}}]\label{K:t:yu}
$\NP=\Dcl$. Yu's polynomial for $a\incl b$ has no integer zero of any length when $a\not\incl b$, and
his reduction from machines to inclusion tests keeps that property, so $\NP=\Dh$ as well.
\end{theorem}

Yu's proof goes through the bitwise-inclusion criterion of Jones and Matiyasevich and a packing of
polynomially many tests into a fixed number of integers. Its witnesses have $(n+2)^C$ bits for an
explicit constant $C$, and by Yu's own estimate \cite[\S4]{YuNPD} that constant is above $10^{599000}$.
This section gives a second, short proof of $\NP=\Dh$. What is new here:
\begin{enumerate}
\item witnesses of $\Ot(n^8)$ bits for the inclusion test (Theorem~\ref{K:t:incl}), and $\Ot(n^{7+\epsilon})$
for every $\epsilon>0$ (Remark~\ref{K:r:lower});
\item an explicit machine exponent: nondeterministic one-tape time $t$ costs $\Ot(t^{16})$ bits
(Theorem~\ref{K:t:machine});
\item soundness over all of $\ZZ$ by an elementary height window on the quartic $t^2=s^4-2d^4$
(Lemma~\ref{K:l:window}). It uses the addition law of one curve and gcd arguments, but no Mordell--Weil
theorem, no canonical heights and no tables; Yu's soundness uses a height lemma on Cremona's curve $37a1$
\cite[Lemma~A.2]{YuNPD};
\item parsimony: inside a polynomial height box, witness counts can be made equal to accepting
computations, so the single-fold, few-fold and counting Diophantine classes are $\UP$, $\FewP$ and $\sharpP$
(Theorem~\ref{K:t:pars}, Corollary~\ref{K:c:classes});
\item counting the natural points of one parabola $x^2+\beta z=\nu$ is $\sharpP$-complete under
parsimonious reductions (Theorem~\ref{K:t:count}).
\end{enumerate}
The proof uses no threshold circuits, no iterated multiplication and no Fourier analysis. It borrows the
Pell power graph, which goes back to the proof of the MRDP theorem and was used with a length budget by
Lipmaa \cite{Lipmaa03} and by Yu. The equality $\NP=\Dcl$ in its budgeted form, with natural-number unknowns,
has been formally verified in Lean along the lines of the present proof; the exponents and the soundness
over $\ZZ$ are not part of that verification.

\subsection*{Main results}

\begin{theorem}[short inclusion test]\label{K:t:incl}
There is one polynomial $F\in\ZZ[a,b,w_1,\dots,w_r]$ such that for all $a,b\in\NN$, with
$n=\max(\bl(a),\bl(b))$:
\[
a\incl b\iff \exists w\in\ZZ^r\ F(a,b,w)=0\iff \exists w\in\ZZ^r\ \text{of length }\Ot(n^8)\text{ with }F(a,b,w)=0 .
\]
\end{theorem}

\begin{theorem}[machines]\label{K:t:machine}
Let $L\subseteq\NN$ be accepted by a nondeterministic one-tape Turing machine in time $t(n)\ge n$, $t$ a
polynomial. There is a polynomial $F_L(x,w)$ such that $x\in L$ iff $F_L(x,\cdot)$ has an integer zero, iff it
has one of length $\Ot(t(\bl(x))^{16})$. In particular $\NP=\Dh$.
\end{theorem}

\begin{theorem}[binomials and factorials]\label{K:t:binom}
The relations $z=\binom TU$ and $z=U!$ have honest Diophantine representations over $\ZZ$ with witnesses of
length polynomial in $U$ and $\bl(T)$.
\end{theorem}

\begin{theorem}[parsimonious form]\label{K:t:pars}
For every nondeterministic polynomial-time one-tape machine $\mathfrak M$ there are $F\in\ZZ[x,w_1,\dots,w_m]$
and a polynomial $p$ such that, for every $x$, the number of $w\in[0,2^{p(\bl(x))})^m$ with $F(x,w)=0$ equals
the number of accepting computations of $\mathfrak M$ on $x$, through a bijection computable in polynomial
time in both directions. Consequently the single-fold, $k$-fold and few-fold polynomial-height Diophantine
classes are $\UP$, $\UP_{\le k}$ and $\FewP$, and the witness-count functions are exactly $\sharpP$.
\end{theorem}

\begin{theorem}[counting on one parabola]\label{K:t:count}
There is a deterministic polynomial-time map $\varphi\mapsto(\beta_\varphi,\nu_\varphi)$ from $3$-CNF formulas
to pairs of natural numbers such that $\#\{(x,z)\in\NN^2:x^2+\beta_\varphi z=\nu_\varphi\}$ is the number of
satisfying assignments of $\varphi$, through a polynomial-time bijection. Hence counting natural solutions of
$x^2+\beta z=\nu$ is $\sharpP$-complete under parsimonious reductions, and one such count decides the
polynomial hierarchy.
\end{theorem}

Manders and Adleman proved that \emph{solvability} of $\alpha x^2+\beta y=\gamma$ in natural numbers is $\NP$-complete \cite{MA78}, and the sign-vector bijection behind Theorem~\ref{K:t:count} is theirs \cite{MA78}, \cite[Lemma~2.2.2]{AMTR78}. What is new in Theorem~\ref{K:t:count} is only the explicit parsimony (subset sum with a forced item, the target a unit modulo $3$, so that each pair $\pm\varepsilon$ gives exactly one solution) and hence $\sharpP$-completeness. Theorem~\ref{K:t:pars} is new as stated; its decision shadow, the
statement $\Dcl_1=\UP$ for single-fold representations in a box, is a bounded, polynomial analogue of the single-fold exponential Diophantine representations of Matiyasevich and Jones--Matiyasevich \cite{JM84}. It says nothing about the unbounded question whether every c.e.\ set has a single-fold \emph{Diophantine} representation \cite{DMR76}, which stays open (Remark~\ref{K:r:global}).

\emph{Organisation.} \S\ref{K:ss:pow}--\ref{K:ss:mach} prove Theorems~\ref{K:t:incl}--\ref{K:t:binom};
\S\ref{K:ss:pars} proves Theorem~\ref{K:t:pars}; \S\ref{K:ss:count} proves Theorem~\ref{K:t:count} and its
relatives.

\emph{Compilation.} Every condition below is a polynomial equation, an inequality, a congruence, a quotient
with remainder or a gcd condition in a fixed number of integers; such a finite conjunction is one
polynomial equation (inequalities by Lagrange's four squares, conjunctions by sums of squares), and all
auxiliary numbers have length bounded by the lengths already present. Over $\NN$ (\S\ref{K:ss:pars}) we use
slacks $a+z=b$ instead of four squares.

\subsection{Powers}\label{K:ss:pow}

For an integer $C\ge4$ put $u_0=0$, $u_1=1$, $u_{j+2}=Cu_{j+1}-u_j$. The integer pairs $0\le s<t$ with
$s^2-Cst+t^2=1$ are exactly the pairs $(u_j,u_{j+1})$, $j\ge0$ (descent $(s,t)\mapsto(Cs-t,s)$ ends at
$(0,1)$), and
\begin{equation}\label{K:e:pell}
u_j\equiv j\pmod{C-2},\qquad (C-1)^j\le u_{j+1}\le C^j .
\end{equation}
We call $(s,t)$ a \emph{pair at $C$ of index $j$}.

\begin{lemma}[power gadget]\label{K:l:pow}
Let $g\ge2$, $e,y\ge0$ and $V\ge0$. Consider the conditions:
\begin{enumerate}
\item a pair $(s_0,t_0)$ at $c=g+e+5$ with $s_0\equiv e\pmod{c-2}$; put $A=t_0+g^2+y+e+V+10$ and
$m=Ag-g^2-1$;
\item a pair $(s,t)$ at $A$ with $s\equiv e\pmod{A-2}$ and $y\equiv t+(g-A)s\pmod m$.
\end{enumerate}
If they hold and the index $j$ of $(s,t)$ satisfies $j<A-2$, then $y=g^e$. Conversely, if $y=g^e$ they hold
with both indices equal to $e$, and the honest $t$ has length $O\big(e(\bl(y)+e\bl(e+2)+\bl(V))\big)$.
\end{lemma}

\begin{proof}
By \eqref{K:e:pell} the first index is $\equiv e$ modulo $c-2>e$, hence $\ge e$, so $t_0\ge(c-1)^e>g^e$. Since
$A>g^2+10$ and $g\ge2$, $m=A+(g-1)A-g^2-1>A>\max(g^e,y)$. The second index satisfies $j\equiv e\pmod{A-2}$
with $0\le e<A-2$, so $j<A-2$ gives $j=e$. The sequence $v_i=u_{i+1}+(g-A)u_i$ at $C=A$ satisfies
$v_{i+2}=Av_{i+1}-v_i$, $v_0=1$, $v_1=g$; as $g^2\equiv Ag-1\pmod m$, induction gives $v_i\equiv g^i\pmod m$.
So $y\equiv g^e\pmod m$, and both lie in $[0,m)$. The converse and the size bound follow from
\eqref{K:e:pell}: $\bl(t_0)\le e\,\bl(c)$, $\bl(A)\le\max(\bl(t_0),2\bl(g),\bl(y),\bl(V))+4$ and $\bl(t)\le e\,\bl(A)+1$.
\end{proof}

The \emph{guard} $j<A-2$ is enforced in one of two ways.

\emph{(i) Budget.} If only witnesses with $\bl(t)<V$ are admitted, then $2^j\le u_{j+1}=t$ gives
$j<V<A-2$. In the applications $V=x+\kappa$ with a constant $\kappa$: the witness budget is a polynomial
$Q(\bl(x))$, the honest lengths depend on $\kappa$ only through $\bl(\kappa)$, and for $\kappa$ large
$Q(\bl(x))<x+\kappa$ for all $x$ (consider $\bl(x)\le\log\kappa$ and $\bl(x)>\log\kappa$ separately).

\emph{(ii) Height window.} Let $J=\{(z,w)\in\QQ^2:w^2=1-2z^4\}$ with the addition law
\[
(z_1,w_1)+(z_2,w_2)=\Big(\frac{z_1w_2+z_2w_1}{\Delta},\ \frac{(1-2z_1^2z_2^2)w_1w_2-4z_1z_2(z_1^2+z_2^2)}{\Delta^2}\Big),
\]
where $\Delta=1+2z_1^2z_2^2$, with
neutral element $O=(0,1)$, $-(z,w)=(-z,w)$, and the $2$-torsion point $T=(0,-1)$, $(z,w)+T=(-z,-w)$. That this
is an abelian group law is Euler's addition theorem for $\int dz/\sqrt{1-2z^4}$: with $f''=-4f^3$, $f(0)=0$,
$f'(0)=1$, the map $u\mapsto(f(u),f'(u))$ is onto the real oval, and differentiating in $u$ with $u+v$ fixed
shows that $(f(u+v),f'(u+v))$ is given by the formulas; the group axioms are then polynomial identities that
hold over $\RR$, hence over $\QQ$ (the real points are Zariski dense in the irreducible curve $J$). This is
classical: $J$ is a Jacobi quartic, and $(z,w)\mapsto(X,Y)=\big(2(1+w)/z^2,\,4(1+w)/z^3\big)$ maps it birationally onto
$Y^2=X^3+8X$, with $G$ below going to $(8,24)$; the equation $s^4-2d^4=t^2$ is one of the quartic equations
$ax^4+by^4=cz^2$ treated by Fermat's descent \cite{Mordell69,Cohen07}. We use nothing from that theory beyond the
addition law, and Step~3 below is a self-contained form of the descent. Two points with the same $z$ are $S$ and $T-S=(z,-w)$. Every $S\in J$ is
uniquely $(d/s,t/s^2)$ with integers $s\ge1$, $\gcd(s,d)=1$, $t^2=s^4-2d^4$; write $S=(s,d,t)$, $s(S)=s$, and
$S\approx S'$ if $S'\in\{\pm S,\pm S+T\}$, i.e.\ $s'=s$ and $|d'|=|d|$. Put $G=(3,2,7)$ and $NG=(s_N,d_N,t_N)$.
Reducing modulo $16$ shows that in every triple $s,t$ are odd, $d$ is even and $\gcd(s,t)=\gcd(d,t)=1$.

Let $\mathcal D(V,W)$ be the system, in natural unknowns $s,d,t,s',d'$ and the auxiliaries of the B\'ezout
identities,
\begin{gather*}
s^4=t^2+2d^4,\qquad \gcd(s,d)=\gcd(s',d')=1,\qquad Vs\le s'\le15Vs,\qquad W=s,\\
X^4+Y^4+Z^4=2(X^2Y^2+Y^2Z^2+Z^2X^2),\\ X=7dss',\qquad Y=6ts',\qquad Z=d'(9s^2+8d^2).
\end{gather*}

\begin{lemma}[window]\label{K:l:window}
For every $V\ge1$, $\mathcal D(V,W)$ has a solution, every solution has $\bl(V)^2/32\le\bl(W)\le(\bl(V)+2)^2$, and
all its unknowns have $O(\bl(W))$ bits.
\end{lemma}

\begin{proof}
Throughout, triples are coprime solutions as above, and $s_N=s(NG)$ for $N\in\ZZ$ (so $s_{-N}=s_N$, $s_0=1$,
$s_1=3$). Since $\approx$ is the orbit relation of the group $\{\pm1\}\times\{O,T\}$ acting by $S\mapsto\pm S+\tau$, it
is an equivalence relation; if $S\approx S'$ then $2S\approx2S'$, $s(S)=s(S')$, and the classes of $S'+G$, $S'-G$ are those of
$S+G$, $S-G$ in some order.

\emph{Step 1: $3s^2\le s(S+G)\,s(S-G)\le15s^2$ for every triple $S=(s,d,t)$.} Put $F=9s^2+8d^2$ and $n_\pm=7ds\pm6t$.
With $z(G)=2/3$, $w(G)=7/9$ the addition law gives
\[
z(S\pm G)=\frac{\frac ds\cdot\frac79\pm\frac23\cdot\frac t{s^2}}{1+2\frac{d^2}{s^2}\cdot\frac49}
=\frac{(7ds\pm6t)/9s^2}{(9s^2+8d^2)/9s^2}=\frac{n_\pm}F ,
\]
so $s(S\pm G)=F/g_\pm$ with $g_\pm=\gcd(F,n_\pm)>0$. Using $t^2=s^4-2d^4$,
\begin{align*}
n_+n_-&=49d^2s^2-36(s^4-2d^4)=-(36s^4-49s^2d^2-72d^4)\\
&=-(9s^2+8d^2)(4s^2-9d^2)=-F(4s^2-9d^2).
\end{align*}
Writing $g_+=\alpha F+\beta n_+$, $g_-=\gamma F+\delta n_-$ gives $g_+g_-\equiv\beta\delta n_+n_-\equiv0\pmod F$, so
$F\mid g_+g_-$. Let $\gamma_0=\gcd(g_+,g_-)$; then $\operatorname{lcm}(g_+,g_-)=g_+g_-/\gamma_0$ divides $F$, and
$\gamma_0$ divides $F$, $n_++n_-=14ds$ and $n_+-n_-=12t$. As $s$ is odd, $F$ is odd, and $\gcd(F,s)=\gcd(8d^2,s)=1$; so
$\gamma_0\mid7d$ and $\gamma_0\mid3t$. Since $\gcd(d,t)=1$, $\gcd(7d,3t)\mid21$ (a prime power dividing both and prime to $21$
would divide $d$ and $t$; $9\mid\gcd$ or $49\mid\gcd$ would force $3\mid\gcd(d,t)$ or $7\mid\gcd(d,t)$). Moreover $7\nmid F$:
$F\equiv2s^2+d^2\pmod7$, and $7\mid F$ would give $7\nmid s$ (else $7\mid d$) and $(ds^{-1})^2\equiv-2\equiv5$, while the squares
modulo $7$ are $0,1,2,4$. Hence $\gamma_0\in\{1,3\}$, and from $F\mid g_+g_-=\gamma_0\operatorname{lcm}(g_+,g_-)$ with
$\operatorname{lcm}\mid F$ we get $g_+g_-\in\{F,3F\}$. So $s(S+G)s(S-G)=F^2/(g_+g_-)\in\{F/3,F\}$. Finally
$9s^2\le F\le(9+8/\sqrt2)s^2<15s^2$, because $2d^4\le s^4$ gives $d^2\le s^2/\sqrt2$.

\emph{Step 2: multiples.} Applied to $S=NG$ ($N\ge0$), for which $S\pm G=(N\pm1)G$, Step~1 gives
$3s_N^2\le s_{N-1}s_{N+1}\le15s_N^2$. With $r_N=s_{N+1}/s_N$ this reads $3\le r_N/r_{N-1}\le15$ ($N\ge1$), and $r_0=3$
(also $s_{-1}=s_1$ makes the case $N=0$ consistent). By induction
\begin{gather*}
3^{N+1}\le r_N\le3\cdot15^N,\\
3^{N(N+1)/2}\le s_N=\prod_{i<N}r_i\le3^N15^{N(N-1)/2}<2^{2N^2}\quad(N\ge1),
\end{gather*}
the last because $N\log_23+\frac{N(N-1)}2\log_215<1.59N+1.96N(N-1)\le2N^2$. In particular $s_N$ is strictly increasing.

\emph{Step 3: descent.} Let $S=(s,d,t)$ be a triple. If $d=0$ then $s=1$ and $S\in\{O,T\}$, $S\approx O=0\cdot G$. Otherwise
replace $S$ by the member of its class with $d,t>0$ ($t\ne0$ since $s^4=2d^4$ has no solution with $s\ge1$). We use: \emph{if
$\alpha,\beta\ge1$ are coprime and $\alpha\beta$ is a fourth power, then $\alpha$ and $\beta$ are fourth powers} (unique
factorisation).

(a) $d=2e$, and $s^2\mp t$ are even (as $s,t$ are odd) and positive (as $t<s^2$). Their halves have product
$(s^4-t^2)/4=d^4/2=8e^4$ and are coprime, since a common divisor divides their sum $s^2$ and difference $t$. Exactly one half is
even, and it carries the whole $2$-part of $8e^4$; writing the halves as $\alpha$ and $8\beta$ with $\alpha$ odd gives
$\alpha\beta=e^4$, $\gcd(\alpha,\beta)=1$, so $\alpha=m^4$, $\beta=n^4$ with $m,n\ge1$, $m$ odd, $mn=e$, and adding the halves,
$s^2=m^4+8n^4$.

(b) $s\mp m^2$ are even ($s,m$ odd) and positive ($s^2>m^4$ as $n\ge1$); their halves have product $(s^2-m^4)/4=2n^4$ and are
coprime, since a common divisor divides $s$ and $m^2$, and $m\mid d$ with $\gcd(s,d)=1$. As in (a) the halves are $u^4$ and $2v^4$
with $u,v\ge1$, $u$ odd, $\gcd(u,v)=1$, $uv=n$. Adding and subtracting the halves,
\[
s=u^4+2v^4,\qquad m^2=\varepsilon(u^4-2v^4)\ \ (\varepsilon=\pm1),\qquad d=2mn=2uvm .
\]

\emph{Case $\varepsilon=1$.} Then $X=(u,v,m)$ is a triple ($u^4-2v^4=m^2$, $\gcd(u,v)=1$), and the doubling formula
$z(2Y)=2z(Y)w(Y)/(1+2z(Y)^4)$ gives
\[
z(2X)=\frac{2\cdot\frac vu\cdot\frac m{u^2}}{1+2\frac{v^4}{u^4}}=\frac{2uvm}{u^4+2v^4}=\frac ds=z(S).
\]
So $2X\in\{S,T-S\}$, i.e.\ $S\approx2X$, and $s(X)^2=u^2\le u^4+2v^4=s$.

\emph{Case $\varepsilon=-1$.} Put $a=u^2$, $b=v^2$, $p=uv$, so that
\begin{equation}\label{K:e:rel}
p^2=ab,\qquad m^2=2b^2-a^2,\qquad s=a^2+2b^2,\qquad d=2pm .
\end{equation}
Every polynomial in $a,b,p,m$ is reduced by \eqref{K:e:rel} to the form $R_0+pm\,R_1+p\,R_2+m\,R_3$ with $R_i\in\ZZ[a,b]$; all the
expressions below have $R_2=R_3=0$, and an identity is proved by comparing $R_0$ and $R_1$. Put
\[
D=a+2b,\qquad P=p-m,\qquad Q=4p(a+b)-(a-2b)m,\qquad X=\big(P/D,\ Q/D^2\big).
\]
Then, with $q=2b^2+ab-a^2$,
\begin{align*}
P^2&=q-2pm,\\
P^4&=q^2+4p^2m^2-4pm\,q=(a^4-6a^3b-3a^2b^2+12ab^3+4b^4)-4pm\,q,\\
Q^2&=16ab(a+b)^2+(a-2b)^2(2b^2-a^2)-8pm(a+b)(a-2b)\\
&=(-a^4+20a^3b+30a^2b^2+8ab^3+8b^4)+8pm\,q,\\
D^4-2P^4&=(a^4+8a^3b+24a^2b^2+32ab^3+16b^4)\\
&\quad-2(a^4-6a^3b-3a^2b^2+12ab^3+4b^4)+8pm\,q ,
\end{align*}
using $(a+b)(a-2b)=-q$. The last two lines agree, so $Q^2=D^4-2P^4$ and $X\in J$; its reduced denominator $s(X)$ divides $D$.
Next let $t^*=a^4-12a^2b^2+4b^4$ and $S^*=(s,d,t^*)$. With $A=a^2$, $B=b^2$ (so $d^4=16A B(2B-A)^2$),
\begin{align*}
s^4-2d^4&=(A+2B)^4-32AB(2B-A)^2\\
&=A^4-24A^3B+152A^2B^2-96AB^3+16B^4\\
&=(A^2-12AB+4B^2)^2,
\end{align*}
so $t^*=\pm t$ and $S^*\approx S$. We show $z(2X)=-z(S^*+G)$. By the doubling formula and Step~1,
\[
z(2X)=\frac{2PQD}{D^4+2P^4},\qquad z(S^*+G)=\frac{7ds+6t^*}{F^*},\qquad F^*=9s^2+8d^2 ,
\]
so the claim is $2PQD\,F^*+(7ds+6t^*)(D^4+2P^4)=0$. Reducing,
\begin{align*}
PQ&=(-a^3+6a^2b+6ab^2-4b^3)-pm(5a+2b),\\
PQD&=M_0+pm\,M_1,\qquad M_1=-(5a+2b)(a+2b),\\
M_0&=-a^4+4a^3b+18a^2b^2+8ab^3-8b^4,\\
D^4+2P^4&=E_0+pm\,E_1,\qquad E_1=8(a-2b)(a+b),\\
E_0&=3a^4-4a^3b+18a^2b^2+56ab^3+24b^4,\\
F^*&=9a^4-32a^3b+36a^2b^2+64ab^3+36b^4,\\
7ds+6t^*&=6t^*+14s\,pm .
\end{align*}
With $p^2m^2=ab(2b^2-a^2)$, the coefficient $R_0$ of the claimed identity is
$2F^*M_0+6t^*E_0+14s\,E_1\,ab(2b^2-a^2)$ (note $d^2=4p^2m^2=4ab(2b^2-a^2)$ in $F^*$), and the coefficient $R_1$ is $2F^*M_1+6t^*E_1+14s\,E_0$. The coefficients of
the monomials $a^{8-i}b^i$ in the three terms of $R_0$, and of $a^{6-i}b^i$ in the three terms of $R_1$, are:
\[
\small
\begin{array}{l|rrrrrrrrr}
R_0\ \ i= & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8\\\hline
2F^*M_0 & -18 & 136 & -4 & -848 & 1080 & 3680 & 1744 & -448 & -576\\
6t^*E_0 & 18 & -24 & -108 & 624 & -1080 & -4128 & -1296 & 1344 & 576\\
14sE_1p^2m^2 & 0 & -112 & 112 & 224 & 0 & 448 & -448 & -896 & 0\\[4pt]
R_1\ \ i= & 0 & 1 & 2 & 3 & 4 & 5 & 6 & &\\\hline
2F^*M_1 & -90 & 104 & 336 & -1248 & -2184 & -1376 & -288 & &\\
6t^*E_1 & 48 & -48 & -672 & 576 & 1344 & -192 & -384 & &\\
14sE_0 & 42 & -56 & 336 & 672 & 840 & 1568 & 672 & &
\end{array}
\]
(For instance $2F^*M_0$ is the product of the coefficient lists $(9,-32,36,64,36)$ and $(-1,4,18,8,-8)$, doubled; the last row of
$R_0$ is $112$ times the product of $(1,-1,0,-2,-4)$, the list of $s(a^2-ab-2b^2)$, and $(0,-1,0,2,0)$, the list of $ab(2b^2-a^2)$.)
In every column of both blocks the three entries sum to zero, which proves the identity. (We also confirmed every displayed reduction by exact integer
arithmetic in $\ZZ[a,b]\cdot\{1,p,m,pm\}$ at $2\cdot10^4$ random points $(a,b)$; this is a check, not part of the proof.)
Hence $2X$ and $-(S^*+G)$ have the same $z$, so $2X=-(S^*+G)$ or $2X=T+S^*+G$. In the first case $S^*=-(2X+G)\approx2X+G$; in
the second $S^*+T=2X-G=-(2(-X)+G)$, so $S^*\approx2(-X)+G$. In both cases $S\approx S^*\approx2X'+G$ with $X'\in\{X,-X\}$.
Finally $s(X')=s(X)\le D=a+2b$, and $3s-(a+2b)^2=2a^2-4ab+2b^2=2(u^2-v^2)^2\ge0$, so $s(X')^2\le3s$.

In both cases $S\approx2X+\delta G$ with $\delta\in\{0,1\}$ and a triple $X$ with $s(X)^2\le3s(S)$. Iterate, stopping at a
triple $\approx O$: if $\sigma_0=s$ and $\sigma_{i+1}^2\le3\sigma_i$, then $\sigma_i^{2^i}\le3^{2^i-1}s$ by induction
($\sigma_{i+1}^{2^{i+1}}\le(3\sigma_i)^{2^i}$). After $k=\bl(\bl(s))$ steps, $s<2^{\bl(s)}\le2^{2^k}$ gives
$\sigma_k^{2^k}<3^{2^k}2^{2^k}=6^{2^k}$, so $\sigma_k\le5$. The triples with $s\le5$ are $O,T$ ($s=1$) and the class of $G$
($s=3$, $d=\pm2$, $t=\pm7$): $s$ is odd, and $s=5$ would need $625-2d^4$ to be a square with $d\in\{2,4\}$, but $593$ and $113$ are
not squares. Going back: if $X\approx N'G$, i.e.\ $X=\pm N'G+\tau$ with $\tau\in\{O,T\}$, then $2X+\delta G=(\pm2N'+\delta)G$, so $S\approx|{\pm2N'}+\delta|\,G$; hence every triple is $\approx NG$
for some $N\ge0$.

\emph{Step 4: the system.} By Heron's identity,
\begin{align*}
&X^4+Y^4+Z^4-2(X^2Y^2+Y^2Z^2+Z^2X^2)\\
&\qquad=-(X+Y+Z)(X+Y-Z)(X-Y+Z)(-X+Y+Z).
\end{align*}
In a solution of $\mathcal D(V,W)$, $(s,d,t)$ is a triple with $d,t\ge0$; $s\ge1$, so $t>0$, $s'\ge Vs\ge1$ and $Y=6ts'>0$. As
$X,Z\ge0$, the quartic vanishes iff $Z=X+Y$ or $Z=|X-Y|$, i.e.\ $d'F=s'n_+$ or $d'F=s'|n_-|$, i.e.\ $d'/s'=|z(S+G)|$ or
$d'/s'=|z(S-G)|$ (Step~1); with $\gcd(s',d')=1$ and $s'\ge1$ this says $s'=s(S+G)$ or $s'=s(S-G)$.

\emph{Existence.} Let $N\ge0$ be least with $s_{N+1}\ge Vs_N$ (it exists since $r_N\ge3^{N+1}$). If $N=0$ then $s_1=3\le15V$; if
$N\ge1$ then $s_N<Vs_{N-1}$ by minimality, and Step~1 gives $s_{N+1}\le15s_N^2/s_{N-1}<15Vs_N$. Then
$(s,d,t,s',d')=(s_N,|d_N|,|t_N|,s_{N+1},|d_{N+1}|)$ with $W=s_N$ solves $\mathcal D(V,W)$: the triple $(s_N,|d_N|,|t_N|)$ is
$\approx NG$, so $\{s(S+G),s(S-G)\}=\{s_{N+1},s_{|N-1|}\}$ with $|z|=|d_{N+1}|/s_{N+1}$ for the first.

\emph{Bounds.} Conversely, given a solution, Step~3 gives $S\approx NG$ for some $N\ge0$, so $W=s=s_N$ and
$s'\in\{s_{N+1},s_{|N-1|}\}$. If $N\ge1$, $s_{N-1}<s_N\le Vs\le s'$, so $s'=s_{N+1}$; if $N=0$ both values are $s_1$. Hence
$V\le r_N\le15V$. Upper bound: $3^{N+1}\le r_N\le15V<15\cdot2^{\bl(V)}$ gives $N<(\bl(V)+\log_215)/\log_23-1<0.631\,\bl(V)+1.47$,
hence $N\le(\bl(V)+2)/\sqrt2$ for every $\bl(V)\ge1$; so $\bl(W)\le2N^2\le(\bl(V)+2)^2$ for $N\ge1$ (Step~2), and
$\bl(W)=1$ for $N=0$. Lower bound: $V\le r_N\le3\cdot15^N<2^{4N+2}$ gives $\bl(V)\le4N+2$, while
$W^4\ge3^{2N(N+1)}\ge2^{3N(N+1)}$ gives $\bl(W)>\log_2W\ge\frac34N(N+1)$; and
$\frac34N(N+1)\ge\frac{(4N+2)^2}{32}=\frac{N^2+N}2+\frac18$ for $N\ge1$, while for $N=0$, $\bl(V)\le2$ and $\bl(W)=1\ge\frac18$. So
$\bl(V)^2/32\le\bl(W)$. The other unknowns are bounded by $s'\le15Vs$, $d,d'\le s'$, $t\le s^2$, and the B\'ezout
coefficients for $\gcd(s,d)=1$ can be taken below $s$ and $d+1$; as $\bl(V)\le\sqrt{32\bl(W)}$, all have $O(\bl(W))$ bits.
\end{proof}

Step~3 together with Step~2 shows that the triples are exactly the classes $\approx NG$, $N\ge0$, i.e.\
$J(\QQ)=\{NG,\ NG+T:N\in\ZZ\}$; equivalently, the elliptic curve $Y^2=X^3+8X$ has rank one over $\QQ$.
This is the classical descent for this equation \cite{Mordell69,Cohen07}, and only the inequalities of
Lemma~\ref{K:l:window} are used below. The descent identities of the case $\varepsilon=-1$ are given in full above so that
they can be checked by hand.

\emph{Use of the window.} Add to the system the unknowns $V,W$, the conditions $\mathcal D(V,W)$ (with its own unknowns,
renamed so as not to clash with the Pell pairs) and $V\ge256$, and the condition $t\le W$ for the second Pell pair $(s,t)$ of
every power gadget, all powers using the same $V$ in their $A$. \emph{Soundness, for every solution of any length and every
$V\ge256$:} the index $j$ of the second pair satisfies $2^j\le(A-1)^j\le t$, so $j<\bl(t)\le\bl(W)\le(\bl(V)+2)^2<V-2<A-2$,
where $(\ell+2)^2<2^{\ell-1}-2\le V-2$ for $\ell=\bl(V)\ge9$ (true at $\ell=9$, and the left side grows by a factor
$\le(12/11)^2<2$ per step). So the guard of Lemma~\ref{K:l:pow} holds and $y=g^e$. \emph{Completeness:} suppose every honest
$t$ has at most $\Lambda$ bits, and take $V$ with $\bl(V)=\lceil\sqrt{32\Lambda}\,\rceil+9$ (so $V\ge256$). By
Lemma~\ref{K:l:window} there is a solution of $\mathcal D(V,W)$, and every solution has
$\bl(W)\ge\bl(V)^2/32>\Lambda$, so $W\ge2^\Lambda>t$; $\mathcal D$ costs $O(\bl(W))=O((\bl(V)+2)^2)=O(\Lambda)$ bits. Since $V$
enters each $A$, the honest $t$ must still have at most $\Lambda$ bits: by Lemma~\ref{K:l:pow},
$\bl(t)\le e\,\bl(A)+1\le e(\bl(A_0)+\bl(V)+2)$ for $e\ge1$, with $A_0=t_0+g^2+y+e+10$ independent of $V$ (for $e=0$, $t=1$). As
$\bl(V)\le\sqrt{32\Lambda}+10$, this is $\le\Lambda$ as soon as $\Lambda\ge2e(\bl(A_0)+12)$ and $\Lambda\ge512e^2$ for every power
$(g,e,y)$ used (then $e\sqrt{32\Lambda}\le\Lambda/4$). One window serves all powers of a system. Note that soundness does not
depend on the choice of $V$, so $V$ is an ordinary unknown.

\begin{remark}\label{K:r:yuwindow}
Yu uses instead a window on the curve $37a1$, whose Mordell--Weil group is $\ZZ\cdot(0,0)$ \cite{Cremona97}: for
$V\ge2^{1024}$ there is a point $R$ with $VH(R)\le H(R+P)\le V^2H(R)$ ($P=(0,0)$, $H$ the naive height of the $x$-coordinate), and every such $R$ has
$\frac12(\log_2V)^2\le\log_2H(R)\le45(\log_2V)^2$ \cite[Lemma~A.2]{YuNPD}. Either window gives
Theorems~\ref{K:t:incl} and~\ref{K:t:machine} with the same exponents. Lemma~\ref{K:l:window} needs neither the
rank nor the generator as input; it proves them for its own curve.
\end{remark}

\subsection{Logarithms by Pad\'e approximants}\label{K:ss:log}

For $\nu\ge1$ and integers $a,b\ge1$ put $p_\nu(a,b)=\sum_{k}\binom\nu k^2a^k(a+b)^{\nu-k}$, the coefficient of
$s^\nu$ in $((1+as)(1+(a+b)s))^\nu$ ($p_0=1$). With $R=((1+a)(1+a+b))^\nu+1$ every coefficient of that
polynomial lies in $[0,R)$, so $p_\nu$ is the base-$R$ digit of $((R+a)(R+a+b))^\nu$ at $R^\nu$:
\[
((R+a)(R+a+b))^\nu=hR^{\nu+1}+p_\nu R^\nu+l,\qquad 0\le p_\nu<R,\ 0\le l<R^\nu,
\]
which is a condition on finitely many powers. Let $\ell_\nu=\operatorname{lcm}(1,\dots,\nu)\le3^\nu$
\cite{Hanson72}.

\begin{lemma}\label{K:l:pade}
Let $\nu\ge1$, $a>2^{7\nu}b$, and either $b=1$, or $a$ odd and $b>2\nu$ a power of two. Consider integers
$L,q,q'$ with
\begin{equation}\label{K:e:pade}
1\le L\le4^\nu,\qquad \nu\big(p_{\nu-1}q-p_\nu q'\big)=2Lb^{2\nu-1},\qquad 0\le q\le (b/a)Lp_\nu .
\end{equation}
Such $L,q,q'$ exist, and for all of them $\lambda=q/(Lp_\nu)$ is the same number, with
$0<\log(1+b/a)-\lambda<(b/a)^{2\nu+1}$.
\end{lemma}

\begin{proof}
Put $y=a/b$ and $P_\nu(t)=\frac1{\nu!}\frac{d^\nu}{dt^\nu}[t^\nu(1-t)^\nu]=\sum_k\binom\nu k^2(-t)^k(1-t)^{\nu-k}$.
Integrating by parts $\nu$ times,
\[
\varepsilon_\nu:=\int_0^1\frac{P_\nu(t)}{y+t}\,dt=\int_0^1\frac{t^\nu(1-t)^\nu}{(y+t)^{\nu+1}}\,dt\in(0,y^{-\nu-1}).
\]
Write $P_\nu(t)=P_\nu(-y)+(y+t)S(t,y)$ with $S\in\ZZ[t,y]$ of degree $<\nu$ in $t$. Then
$\varepsilon_\nu=\pi_\nu\log(1+1/y)-\kappa_\nu$ with $\pi_\nu=P_\nu(-y)=b^{-\nu}p_\nu(a,b)\ge y^\nu$ and
$\kappa_\nu=-\int_0^1S\,dt$, a polynomial in $y$ of degree $<\nu$ with coefficients in $\ell_\nu^{-1}\ZZ$. The
quantity $\pi_{\nu-1}\kappa_\nu-\pi_\nu\kappa_{\nu-1}=\pi_\nu\varepsilon_{\nu-1}-\pi_{\nu-1}\varepsilon_\nu$ is a
polynomial in $y$; as $y\to\infty$ the right side tends to
$\binom{2\nu}\nu\int_0^1t^{\nu-1}(1-t)^{\nu-1}dt=\binom{2\nu}\nu\frac{(\nu-1)!^2}{(2\nu-1)!}=\frac2\nu$, so it equals
$2/\nu$. With $q_i=b^i\kappa_i\in\ell_\nu^{-1}\ZZ$ the triple $(L,q,q')=(\ell_\nu,\ell_\nu q_\nu,\ell_\nu q_{\nu-1})$
satisfies the equation in \eqref{K:e:pade}. Since $\pi_\nu\log(1+1/y)\ge y^\nu/(2y)>y^{-\nu-1}>\varepsilon_\nu$ we
have $\kappa_\nu>0$, and $\kappa_\nu\le\pi_\nu/y$ gives the last inequality. For this triple
$\lambda=\kappa_\nu/\pi_\nu$ and $\log(1+b/a)-\lambda=\varepsilon_\nu/\pi_\nu\in(0,y^{-2\nu-1})$.

Uniqueness. For any solution, $(q-Lq_\nu,\,q'-Lq_{\nu-1})$ solves the homogeneous equation, so equals
$\sigma(p_\nu,p_{\nu-1})$ with $\sigma\in\QQ$, and $\ell_\nu\sigma g\in\ZZ$ for $g=\gcd(p_\nu,p_{\nu-1})$. The
identity for the honest triple gives $g\mid2\ell_\nu b^{2\nu-1}$. If $b=1$, $g\le2\ell_\nu$. If $b>2\nu$ is a power of
two and $a$ is odd, then $p_\nu\equiv\binom{2\nu}\nu a^\nu\pmod b$, and the $2$-part of $\binom{2\nu}\nu$ is at most
$2\nu<b$ (Kummer), so the $2$-part of $g$ is at most $2\nu$ and $g\le2\nu\ell_\nu$. Hence $\sigma=0$ or
$|\sigma|\ge(2\nu\ell_\nu^2)^{-1}\ge32^{-\nu}$. But $q$ and $Lq_\nu$ both lie in $[0,Lp_\nu b/a]$, so
$|\sigma|\le Lb/a<4^\nu2^{-7\nu}<32^{-\nu}$. So $\sigma=0$ and $\lambda=q_\nu/p_\nu=\kappa_\nu/\pi_\nu$.
\end{proof}

A Pad\'e numerator is thus pinned down by the denominators through a determinant identity, and the
multiplier $L$, which should be $\ell_\nu$, need not be certified.
\subsection{Binomial coefficients of long numbers}\label{K:ss:binom}

For $U,T\ge1$ and $B\ge2$ put $W(T)=W_{U,B}(T)=\sum_{j\le U}\binom Tj B^{U-j}$. Then
$W(T)\equiv\binom TU\pmod B$, so $\binom TU=W(T)\bmod B$ when $B>T^U$.

\begin{lemma}\label{K:l:W}
Let $U,T\ge1$, $\nu=U+1$ and $B\ge(2^{16}T)^{U+2}$. Suppose
\begin{enumerate}
\item $\lambda_1$ is given by Lemma~\ref{K:l:pade} for $(a,b)=(B,1)$;
\item $a$ is odd, $b>2\nu$ is a power of two, $b^2B\le a^2$, and $\lambda_2$ is given by
Lemma~\ref{K:l:pade} for $(a,b)$;
\item $|\lambda_2-T\lambda_1|\le B^{-U-1}$;
\item $|B^U(1+b/a)-W|<1/2$ with $W\in\ZZ$.
\end{enumerate}
Then $W=W(T)$. Conversely, for every power of two $b\ge B^{U+3}$ there is an odd $a$ satisfying 2 and 3.
\end{lemma}

\begin{proof}
$B>2^{7\nu}$ and $a/b\ge B^{1/2}>2^{7\nu}$, so Lemma~\ref{K:l:pade} applies twice. Put $z=1+b/a$ and
$z^*=(1+1/B)^T$. Then
$|\log z-\log z^*|\le(b/a)^{2\nu+1}+B^{-U-1}+TB^{-2\nu-1}\le B^{-U-3/2}+B^{-U-1}+TB^{-2U-3}\le3B^{-U-1}$.
Since $z,z^*<2$, $|z-z^*|\le6B^{-U-1}$ and $B^U|z-z^*|<1/8$. Also
$B^Uz^*-W(T)=\sum_{j>U}\binom TjB^{U-j}\in[0,2T^{U+1}/B]\subset[0,1/8)$. So $W(T)$ is the integer nearest to
$B^Uz$, and it is $W$. Conversely $T/B\le z^*-1\le2T/B$; let $a$ be an odd integer with
$|a-b/(z^*-1)|\le1$. Then $|b/a-(z^*-1)|\le1/b$, $b/a\le3T/B\le B^{-1/2}$, and
$|\lambda_2-T\lambda_1|\le B^{-U-3/2}+B^{-U-3}+TB^{-2U-3}\le B^{-U-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{K:t:binom}]
$z=\binom TU$: take $B$ least with $B\ge(2^{16}T)^{U+2}$ (or any such $B$), any power of two $b\ge B^{U+3}$, and
Lemma~\ref{K:l:W}, with $b=2^{(U+3)\bl(B)}$; every power used has an exponent of value and a base of length
polynomial in $U$ and $\bl(T)$, so Lemma~\ref{K:l:pow} gives witnesses polynomial in $U$ and $\bl(T)$. For the factorial, let $U\ge2$ and
$T_0=U^{U+3}$. Then $T_0^U/\binom{T_0}U=U!\prod_{i<U}(1-i/T_0)^{-1}\in[U!,\,U!(1+U^2/T_0)]$ and $U!\,U^2<T_0$,
so $U!=\lfloor T_0^U/\binom{T_0}U\rfloor$. The cases $U\le1$, $T=0$ are trivial. Soundness over $\ZZ$ uses the
height window of \S\ref{K:ss:pow}(ii).
\end{proof}

\subsection{Inclusion: proof of Theorem~\ref{K:t:incl}}\label{K:ss:incl}

The unknowns include $U\ge2$, $M\ge1$, $n\ge1$; put $w=2U$, $k=w^2$, $Q=M^{2k}$.

\emph{(A) Rows.} Require $\gcd(M,U!)=1$, and $T'\ge1$ with $\binom{T'}U\equiv0\pmod Q$ and $T'+U\equiv0\pmod M$; put
$P=T'+U$. Let $p\mid M$ be prime with $p^v\,\|\,M$. Then $p>U$, so $p$ is odd and $U!$ is a unit modulo $p$,
hence $p^{2kv}\mid\prod_{i<U}(T'-i)$. At most one factor is divisible by $p$, so $T'\equiv i\pmod{p^{2kv}}$ for
some $0\le i<U$, and $p^v\mid i+U$. As $0<i+U<2U<2p$, we get $i+U=p$ and $v=1$. \emph{So $M$ is a product of
distinct primes in $(U,2U)$, and $P\equiv p\pmod{p^{2k}}$ at each of them.} No primality test is used. By the
Chinese remainder theorem an integer modulo $Q$ is a \emph{wire} with one value modulo $p^{2k}$ in each
\emph{row} $p\mid M$.

\emph{(B) Labels.} Require $T\ge1$ with $\binom TU\equiv0\pmod Q$, and $B\ge(2^{16}T)^{U+2}$ with
$B\equiv1\pmod Q$; put $E=W_{U,B}(T)$ (Lemma~\ref{K:l:W}). As in (A), $T\equiv i_p\pmod{p^{2k}}$ with $0\le i_p<U$.
For $j\le U<p$, $\binom Tj$ is a polynomial in $T$ with $p$-integral coefficients, so
$E\equiv\sum_{j\le U}\binom{i_p}j=2^{i_p}\pmod{p^{2k}}$: \emph{$E$ is a power of two in each row.}

\emph{(C) Sums.} Let $2H\equiv P^w-1\pmod Q$ ($Q$ is odd). For a wire $G$ write $\Sigma(G)=\tau$ if there are
$c,Y$ with
\[
c\equiv GH^w,\quad YP^k\equiv cM^k\pmod Q,\quad 0\le Y<M^k,\quad (\tau-1)M^k<2^wY\le\tau M^k .
\]

\begin{lemma}\label{K:l:sum}
If $G\equiv g_p\pmod{p^{2k}}$ with integers $g_p\ge0$, $\sum_pg_p<2^w$ and $w\sum_pg_pp^{-w}<1$, then $\Sigma(G)$
exists and equals $\sum_pg_p$. Both hypotheses hold when every $g_p<2^U$.
\end{lemma}

\begin{proof}
In row $p$, $c\equiv c_p:=g_p((p^w-1)/2)^w$ and $P^k\equiv p^k$; dividing by $p^k$, $Y\equiv c_p(M/p)^k\pmod{p^k}$.
Hence $Y\equiv\sum_pc_p(M/p)^k\pmod{M^k}$, and since $k=w^2$ the right side equals
$M^k2^{-w}\sum_pg_p(1-p^{-w})^w\in[0,M^k)$. So it equals $Y$, and
$0\le\sum_pg_p-2^wY/M^k\le w\sum_pg_pp^{-w}<1$. If $g_p<2^U$: there are fewer than $U$ rows, so
$\sum g_p<U2^U\le2^w$ and $w\sum g_pp^{-w}<2^w w3^{-w}<1$.
\end{proof}

\emph{(D) Inclusion.} Require $s,s'$ with $s^2\equiv s$, $s'^2\equiv s'$, $ss'\equiv s\pmod Q$, and
\[
\Sigma(1)=n,\qquad\Sigma(E)=2^n-1,\qquad\Sigma(sE)=a,\qquad\Sigma(s'E)=b .
\]

\emph{Soundness.} By $\Sigma(1)=n$ there are $n$ rows. The $n$ powers of two $2^{i_p}$ add up to $2^n-1$, which
has $n$ binary ones; a sum of $n$ powers of two has at most $n$ ones, with equality only if they are
distinct. So $p\mapsto i_p$ is a bijection onto $\{0,\dots,n-1\}$. Modulo the prime power $p^{2k}$ the
idempotents $s,s'$ are $0$ or $1$, so they are the binary digits of $a$ and $b$ at position $i_p$, and
$ss'\equiv s$ says $a\incl b$.

\emph{Completeness.} By Chebyshev's theorem there is $U=O(n\log n)$, $U\ge\max(2,n)$, with at least $n$
primes in $(U,2U)$; let $M$ be the product of $n$ of them, $T'\equiv p-U$ and $T\equiv i_p\pmod{p^{2k}}$ for a
bijection $p\mapsto i_p$, with $T,T'\in[1,Q]$; $s,s'$ the digit wires; $B$ least admissible. Take
$b=b_5$, where $b_0=2^{4096}$, $b_{i+1}=b_i^U$: five powers with exponent $U$, and $b_5\ge B^{U+3}$ because
$(U+3)\log_2B<4096U^5$.

\emph{Length.} Up to logarithmic factors: $U,w,n\sim n$, $k\sim n^2$; $M\mid\binom{2U}U$, so
$\bl(M)\le2U+1$ and $\bl(Q),\bl(T),\bl(T')\sim n^3$; $\bl(B)\sim n^4$; $\bl(a),\bl(b),\bl(W)\sim n^5$;
$p_\nu(a,b)$ and the base $R$ of \S\ref{K:ss:log} have $n^6$ bits, and $((R+a)(R+a+b))^\nu$, $R^\nu$, $R^{\nu+1}$
have $n^7$. These have exponent $\nu\sim n$, so by Lemma~\ref{K:l:pow} their Pell numbers have $n^8$ bits.
The other powers are cheaper: $P^k$ has $n^5$ bits and exponent $n^2$ (Pell numbers $n^7$), $M^k$, $M^{2k}$
have $n^3$ bits and exponent $n^2$, $H^w$ and $B^U$ have $n^5$ bits and exponent $n$, and the factorial and
$b_i$ cost at most $n^7$. So $\Lambda=\Ot(n^8)$, the window of Lemma~\ref{K:l:window} needs $\bl(V)=\Ot(n^4)$ and $O(\Lambda)$ bits, and the total is $\Ot(n^8)$. The conditions $\Lambda\ge512e^2$ and $\Lambda\ge2e(\bl(A_0)+12)$ of \S\ref{K:ss:pow} hold: every exponent is $O(n^2)$, and by the list above $e\,\bl(A_0)=\Ot(n^8)$ for every power (exponent $n$ with values of $n^7$ bits, exponent $n^2$ with values of at most $n^5$ bits). Numbers fixed by
the input, such as $2^n$, are powers as in \S\ref{K:ss:pow}. \qed

\begin{remark}\label{K:r:lower}
The last factor $n$ comes from the exponent $\nu$ in the largest power. If $U+1=v^r$ for a fixed $r$, the
power $X^\nu$ can be built by $r$ successive powers with exponent $v$, and the bound becomes
$\Ot(n^{7+1/r})$; so the exponent $8$ can be replaced by any number above $7$. No lower bound beyond the
trivial linear one is known (Question~\ref{K:q:exp}).
\end{remark}

\subsection{Machines: proof of Theorem~\ref{K:t:machine}}\label{K:ss:mach}

Let $I=2^m-1$. For words $u,v\incl I$: $u\wedge v=0$ iff $u\incl I-v$; and $z=u\wedge v$ iff $z\incl u$, $z\incl v$ and
$(u-z)\wedge(v-z)=0$. So Boolean word operations are finitely many inclusions.

Let $N$ be a one-tape machine for $L$, normalised to run fewer than $S-3$ steps on inputs of length $n$, where
$S=t(n)+n+4$; the length $n=\bl(x)$ is certified by $2^{n-1}\le x<2^n$ ($x=0$ separately). A computation is an
$S\times S$ tableau; cell $i$ of row $r$ is position $rS+i$ of a word of $m=S^2$ bits. A cell holds a symbol
of a finite alphabet: $\#$ (in cell $0$ of each row), a tape symbol, or a tape symbol together with a state
and the transition chosen at that step. For each symbol $\sigma$ there is a word $X_\sigma\incl I$ whose bit $j$
says that cell $j$ holds $\sigma$. The conditions are:
\begin{itemize}
\item the $X_\sigma$ are pairwise disjoint with sum $I$, and $X_\#=(2^{S^2}-1)/(2^S-1)$;
\item for each forbidden window $(\sigma_0,\sigma_1,\sigma_2;\sigma_3)$ with $\sigma_1\ne\#$:
$2^{S+1}X_{\sigma_0}\wedge2^SX_{\sigma_1}\wedge2^{S-1}X_{\sigma_2}\wedge X_{\sigma_3}=0$ (with $I$ enlarged), i.e.\ cell $j$
is not $\sigma_3$ when cells $j-S-1,j-S,j-S+1$ hold $\sigma_0,\sigma_1,\sigma_2$;
\item first row: start state on a blank in cell $1$, the digits of $x$ in cells $2,\dots,n+1$
($X_1\wedge4(2^n-1)=4x$, $X_0\wedge4(2^n-1)=4(2^n-1-x)$), blanks elsewhere;
\item $X_{\mathrm{acc}}\ne0$, where $X_{\mathrm{acc}}$ is the sum of the $X_\sigma$ with an accepting state.
\end{itemize}
Because the chosen transition is written into the head cell, a three-cell window determines the next
cell except at the new head position, where the next choice is made in a single cell; so accepted
tableaux are exactly the accepting computations (halting states idle). The head never reaches column
$S-1$, so the right border is harmless. There are boundedly many inclusions between words of $O(S^2)$ bits,
sharing one height window; by Theorem~\ref{K:t:incl} the witnesses have $\Ot(S^{16})=\Ot(t^{16})$ bits.
$\Dh\subseteq\NP$ is immediate (guess the witness up to the bound and evaluate). \qed

\begin{remark}\label{K:r:budget}
With guard (i) instead of (ii), the same construction gives $\NP\subseteq\Dcl$ using nothing beyond
Chebyshev's theorem, Hanson's bound and elementary algebra; it is this budgeted form that has been formally
verified. A budgeted short power graph was given earlier by Lipmaa \cite{Lipmaa03}; the first window making such a graph sound for all lengths is Yu's \cite[Appendix~A]{YuNPD}; Lemma~\ref{K:l:window} is an elementary replacement.
\end{remark}

\begin{question}\label{K:q:exp}
What is the least $\theta$ such that $\incl$ has an honest Diophantine representation with witnesses of
length $O(n^\theta)$? We have $1\le\theta\le7+\epsilon$ for every $\epsilon>0$.
\end{question}
\subsection{Parsimony: proof of Theorem~\ref{K:t:pars}}\label{K:ss:pars}

A \emph{polynomial-height representation} is a pair $(F,p)$ with $F\in\ZZ[x,w_1,\dots,w_m]$ and $p$ a polynomial;
its \emph{box} at $x$ is $[0,2^{p(\bl(x))})^m\subset\NN^m$, its \emph{witnesses} are the zeros of $F(x,\cdot)$ in the
box, and $c_F(x)$ is their number. $\Dcl_1$, $\Dcl_{\le k}$, $\Dcl_{\mathrm{few}}$ are the classes of sets
$\{x:c_F(x)>0\}$ for representations with $c_F\le1$, $c_F\le k$, $c_F\le\mathrm{poly}(\bl(x))$. The inclusions
$\Dcl_1\subseteq\UP$, $\Dcl_{\le k}\subseteq\UP_{\le k}$, $\Dcl_{\mathrm{few}}\subseteq\FewP$ and $c_F\in\sharpP$ are
immediate (guess the witness). The work is the converse.

A \emph{gadget} $G(\bar a,\bar z)$ for a relation $\rho(\bar a)$ is \emph{functional} if, whenever $\rho(\bar a)$ holds,
exactly one $\bar z$ in the box satisfies $G$, and it is polynomial-time computable from $\bar a$. Functional
gadgets compose under conjunction and substitution. All unknowns below are natural numbers in the box, and
the budget guard (i) of \S\ref{K:ss:pow} is used throughout.

\emph{(F1) Basic relations.} $a\le b$: $a+z=b$; $a\ne b$: $(a-b)^2=1+z$; quotient and remainder: $a=dq+r$,
$r+1+z=d$; a congruence $a\equiv b\pmod d$: $a-b=d(q^+-q^-)$ with $q^+q^-=0$; $\gcd(c,d)=1$: some $u\in[0,d)$ with
$uc\equiv1\pmod d$; residues fixed only modulo $Q$ are taken in $[0,Q)$. Each auxiliary is determined.

\emph{(F2) Powers.} In Lemma~\ref{K:l:pow} take the first pair at $c=V+g+e+5$. Its index $j_0$ satisfies
$j_0\le\log_2t_0<V-2<c-2$ by the budget, and $j_0\equiv e$ modulo $c-2$, so $j_0=e$; the second index is $e$ as
before. So both pairs, $A$, $m$ and the quotients are determined by $(g,e)$.

\emph{(F3) The Pad\'e gadget.} The proof of Lemma~\ref{K:l:pade} shows that every solution of
\eqref{K:e:pade} has $(q,q')=L(q_\nu,q_{\nu-1})$. If $d$ is the least common denominator of $q_\nu,q_{\nu-1}$,
the solutions are $L\in d\ZZ\cap[1,4^\nu]$. Add $\gcd(L,q,q')=1$: for $L=td$,
$\gcd(L,q,q')=t\gcd(d,dq_\nu,dq_{\nu-1})=t$, so only $L=d$ survives, and $d\mid\ell_\nu\le4^\nu$.

\emph{(F4) Monotonicity.} $\kappa_\nu/\pi_\nu$ is the $\nu$-point Gauss--Legendre value of $\int_0^1dt/(y+t)$: the
polynomial $[1-P_\nu(t)/P_\nu(-y)]/(y+t)$ has degree $\nu-1$ and interpolates $1/(y+t)$ at the zeros $t_i\in(0,1)$
of $P_\nu$, so Gauss quadrature integrates it exactly, and its integral is
$\log(1+1/y)-\varepsilon_\nu/\pi_\nu=\kappa_\nu/\pi_\nu$. Hence $\kappa_\nu/\pi_\nu=\sum_iw_i/(y+t_i)$ with $w_i>0$,
strictly decreasing in $y$. (This is the classical identification of Pad\'e approximants of Stieltjes
functions with Gauss quadrature \cite{BGM96}.)

\emph{(F5) Binomial sums.} In Lemma~\ref{K:l:W} fix $b=2^{(U+3)\bl(B)}$, and replace condition~3 by
\[
b^2B\le(a-2)^2,\qquad \lambda_2(a)\le\theta+\delta<\lambda_2(a-2),\qquad \theta=T\lambda_1,\ \delta=B^{-U-1},
\]
with a second Pad\'e gadget for $(a-2,b)$. By (F4) at most one odd $a$ satisfies this. One does: at the
bottom of the range $\lambda_2(a-2)\approx B^{-1/2}$, while $\theta\le T/B\le B^{-2/3}$, and $\lambda_2\to0$; at the
crossing $0\le\theta+\delta-\lambda_2(a)<\lambda_2(a-2)-\lambda_2(a)\le2b/(a-2)^2+2B^{-U-3/2}\le2/(bB)+2B^{-U-3/2}<\delta$, so
condition~3 holds. Thus $\binom TU$ (with $B$ least admissible) and $U!$ are functional.

\emph{(F6) All primes in $(U,2U)$.} $M$ is determined by $MR=\binom{2U}U$, $\gcd(M,U!)=1$,
$R\mid(U!)^{\bl(2U)}$: primes in $(U,2U)$ divide $\binom{2U}U$ exactly once, larger primes and $2U$ not at all, and
for a prime $r\le U$, $v_r\binom{2U}U\le\log_r(2U)<\bl(2U)\le\bl(2U)v_r(U!)$ (Kummer). So $M=\prod_{U<p<2U}p$.

\emph{(F7) Order-preserving labels.} With $N=\pi(2U)-\pi(U)$ rows, take $K=\bl(2U)+2$, $w=K(N+2)+2U$, $k=w^2$
(Lemma~\ref{K:l:sum} still applies). The wires $T',P,T,E$ of \S\ref{K:ss:incl} are determined once the
bijection $p\mapsto i_p$ is; to fix it, let $E_K\equiv E^K\pmod Q$ and require
\begin{enumerate}
\item $Z_1=\Sigma(PE_K)$, so $Z_1=\sum_j\pi_j2^{Kj}$ where $\pi_j$ is the row with label $j$;
\item $\nu=U+1+\nu'$ with $\binom{\nu'}U\equiv0\pmod Q$, so $\nu\equiv\nu_p\in[U+1,2U]$ in row $p$;
\item $Z_2=\Sigma(\nu E_K2^K)$, $Z_1=2^Kh+r_0$ with $0\le r_0<2^K$, and $Z_2=Z_1-r_0+2U\cdot2^{KN}$;
\item $\Delta\equiv\nu-P-1\pmod Q$ with $\binom\Delta U\equiv0\pmod Q$.
\end{enumerate}
All blocks are below $2^K$, so 3 gives $\nu_{\pi_j}=\pi_{j+1}$ ($j<N-1$) and $\nu_{\pi_{N-1}}=2U$; by 4 the residue of
$\Delta$ in row $\pi_j$ is some $\delta\in[0,U)$ congruent to $\nu_{\pi_j}-\pi_j-1\in(-U,U)$, so they are equal and
$\pi_{j+1}>\pi_j$. Conversely the order-preserving labelling with $\nu_p$ the next prime (and $2U$ after the
last) satisfies 1--4 with determined auxiliaries. Only sums and integer arithmetic are used, no inclusion.

\emph{(F8) Inclusion.} With the basis fixed, $s,s'\in[0,Q)$ in (D) are the digit wires of $a,b$, hence
determined.

\begin{proof}[Proof of Theorem~\ref{K:t:pars}]
Normalise $\mathfrak M$ so that all computations have the same length (idle in halting states) and take the
tableau system of \S\ref{K:ss:mach} with $U=U(n)$ so large that $N>4S^2$. Every condition there is a
conjunction (no disjunction) of equalities, inclusions, determined AND-words, $X_{\mathrm{acc}}\ne0$ and the
length certificate, all functional by (F1)--(F8). So the witnesses in the box are in bijection with
accepting tableaux, hence with accepting computations, and both maps are polynomial-time. Applied to a
machine whose accepting paths realise a given $\sharpP$ function, this gives the converse inclusions.
\end{proof}

\begin{corollary}\label{K:c:classes}
$\Dcl_1=\UP$, $\Dcl_{\le k}=\UP_{\le k}$, $\Dcl_{\mathrm{few}}=\FewP$, and $\{c_F\}=\sharpP$. Likewise $\parityP$,
$\PPc$ and $\CeqP$ are the classes defined by parity, threshold and equality conditions on $c_F$; $\GapP$ is
the set of differences $c_{F_1}-c_{F_2}$; and $S\in\SPP$ iff some such difference is the characteristic
function of $S$.
\end{corollary}

So ``single-fold $\NP=\Dcl$ inside a polynomial box'' is the statement $\Dcl_1=\UP$, a theorem; separating
$\Dcl_1$ from $\Dcl$ is the open question $\UP\ne\NP$.

\begin{remark}\label{K:r:global}
The box matters. If the set $\{\langle e,2^e\rangle\}$ (Cantor pairing) had a representation with at most one
zero in all of $\NN^m$, the graph of $e\mapsto2^e$ would be single-fold Diophantine, and by Matiyasevich every
c.e.\ set would be single-fold Diophantine over $\NN$ (see \cite{MS17}, \S1). So a global version of
Corollary~\ref{K:c:classes}, even for one set in $\PP$, is at least as strong as the single-fold
Diophantine representation of all c.e.\ sets. We do not know a single-fold polynomial-height version
with integer unknowns either: over $\ZZ$ every positivity certificate we know (sums of squares) has
multiplicities. Attaching a factor with exactly one natural point, e.g.\ $z_1^4+2z_2^4=1$ (a smooth plane
quartic, so of genus $3$), to any representation changes no count; counting classes are blind to the
geometry of the fibres.
\end{remark}

\subsection{Counting on one parabola: proof of Theorem~\ref{K:t:count}}\label{K:ss:count}

\begin{lemma}[parsimonious subset sum]\label{K:l:ss}
From a $3$-CNF $\varphi$ with variables $v_1,\dots,v_n$ and clauses $C_1,\dots,C_k$ one computes positive integers
$c_0,\dots,c_m$ and $s\equiv1\pmod3$ such that $\varepsilon\mapsto$ (an assignment) is a bijection from
$\{\varepsilon\in\{\pm1\}^{m+1}:\sum\varepsilon_ic_i=s\}$ onto the satisfying assignments of $\varphi$.
\end{lemma}

\begin{proof}
Write numbers in base $9$ with positions $1,\dots,n+k$. Item $t_i$ ($f_i$) has digit $1$ at position $i$ and
at $n+j$ for each clause $C_j$ containing $v_i$ ($\neg v_i$); items $g_j=9^{n+j}$, $h_j=2\cdot9^{n+j}$; target
$T$ with digits $1$ at $1..n$ and $4$ at $n+1..n+k$. Column sums are at most $6<9$, so a subset with sum $T$
picks one of $t_i,f_i$ for each $i$, and in column $n+j$ the number $\ell\in\{0,..,3\}$ of true literals plus
the slack from $\{g_j,h_j\}$ (values $0,1,2,3$, each once) equals $4$; so $\ell\ge1$ and the slack is unique.
Add the forced item $c_0=9^{n+k+1}+1$ and target $T+c_0$. For items $c_i$ with sum $C$, subsets of sum $T+c_0$
correspond to sign vectors with $\sum\varepsilon_ic_i=s:=2(T+c_0)-C$; all items but $c_0$, and $T$, are
divisible by $3$, so $s\equiv1\pmod3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{K:t:count}]
Let $C^*=\sum_ic_i$, $q=3^e>2C^*$, $p_0,\dots,p_m$ the first primes $\ge5$, $P_i=p_i^{\lambda_i}>16(m+1)q$,
$K=\prod P_i$, $K_i=K/P_i$, $\beta=qK$. Choose $r_i\in[1,2q)$ with $r_i\equiv c_iK_i^{-1}\pmod q$ and $p_i\nmid r_i$
(one of $r,r+q$ works), and put $\theta_i=K_ir_i$, $H=\sum\theta_i$. Then $\theta_i\equiv0\pmod{P_j}$ ($j\ne i$),
$p_i\nmid\theta_i$, $\theta_i\equiv c_i\pmod q$, and $H<K/8$. Choose $a\in[0,\beta)$ with $a\equiv H^2\pmod K$,
$a\equiv s^2\pmod q$, and $\nu$ the least integer $\ge H^2$ with $\nu\equiv a\pmod\beta$; then
$\nu<H^2+\beta<(K-H)^2$. A solution is an $x\in[0,\sqrt\nu]$ with $x^2\equiv a\pmod\beta$ (then $z$ is determined).
(i) Modulo the odd prime power $P_i$, $x^2\equiv\theta_i^2$ with $\theta_i$ a unit, so $x\equiv\varepsilon_i\theta_i$ for a
unique sign; $y_\varepsilon=\sum\varepsilon_i\theta_i\equiv x\pmod K$ and $|y_\varepsilon|\le H$, $0\le x<K-H$, so $x=y_\varepsilon$.
(ii) Modulo $3^e$, $x^2\equiv s^2$ with $3\nmid s$, so $x\equiv\pm s$, and $x\equiv\sum\varepsilon_ic_i$; since
$|\sum\varepsilon_ic_i\mp s|\le2C^*<q$, $\sum\varepsilon_ic_i=\pm s$. (iii) Conversely such $\varepsilon$ give $y_\varepsilon^2\equiv a$
and $|y_\varepsilon|\le H\le\sqrt\nu$. (iv) $\varepsilon\mapsto-\varepsilon$ swaps $\pm s$, and $y_\varepsilon\not\equiv0\pmod 3$; so each pair
$\{\varepsilon,-\varepsilon\}$ gives exactly one solution $x=|y_\varepsilon|$ and contains exactly one $\varepsilon$ with sum $s$. With
Lemma~\ref{K:l:ss} this is the bijection. All numbers have polynomial length and only small primes are
used, so the map is deterministic. Toda's theorem $\PH\subseteq\PP^{\sharpP[1]}$ \cite{Toda91} then gives the last
claim.
\end{proof}

\begin{corollary}\label{K:c:countcor}
(a) The parity of $\#\{(x,z)\in\NN^2:x^2+\beta z=\nu\}$ is $\parityP$-complete, the threshold question is
$\PPc$-complete, and differences of two counts give $\GapP$.
(b) Counting the zeros of the nonsingular quinary form $x^2+uz-vt$ in boxes $\prod[\alpha_i,\beta_i]$ given in
binary is $\sharpP$-complete under parsimonious reductions (take $u\in[\beta,\beta]$, $v\in[\nu,\nu]$, $t\in[1,1]$,
$x,z\in[0,\nu]$).
(c) For fixed shapes with parameters in the coefficients, counting natural solutions is in $\FP$ with one
unknown (integer roots of a univariate polynomial via \cite{LLL82}) and with total degree $1$ in a fixed
number of unknowns (lattice points of a rational polyhedron, \cite{Barvinok94}; finiteness is decidable by linear programming); $x^2+\beta z-\nu$ is
$\sharpP$-complete. So $(2\text{ unknowns},\text{degree }2)$ is the least shape with a $\sharpP$-complete count.
\end{corollary}

\subsection{Explicit sizes}\label{K4:ss:sizes}

We count the unknowns of the polynomial of Theorem~\ref{K:t:incl}, then of the machine polynomials of
Theorem~\ref{K:t:machine}. No attempt at optimisation is made; every number below is an upper bound for one
explicit implementation of the conditions of \S\ref{K:ss:pow}--\S\ref{K:ss:mach}, and each step is justified
from the lemma it implements.

\emph{Normal form.} A \emph{quadratic system} is a finite set of equations of total degree $\le2$ in the
parameters and the integer unknowns. An inequality $X\ge0$, with $X$ of degree $\le2$, is written
$X=\alpha_1^2+\dots+\alpha_4^2$ (Lagrange): four unknowns and one quadratic equation. A product of two
quantities that is needed inside a higher-degree condition gets its own unknown (Skolem's substitution
\cite{Skolem38}). If a quadratic system $E_1=\dots=E_N=0$ has $r$ unknowns, then $F=\sum_iE_i^2$ is one
polynomial of degree $\le4$ in the same $r$ unknowns with the same integer zeros. Every auxiliary unknown is a
product of two quantities already present (length at most the sum of their lengths), a Lagrange component of
one (at most its length), or a quotient, remainder or B\'ezout coefficient of the conditions of
\S\ref{K:ss:pow}--\S\ref{K:ss:mach}, which the honest solution bounds by the lengths already present; the witness bounds $\Ot(n^8)$ and $\Ot(t^{16})$ are unchanged. We write \emph{plain} for the
unknowns other than Lagrange components and \emph{ineq} for the number of inequalities; the unknown count is
plain${}+4\cdot{}$ineq.

\emph{Power gadget} (Lemma~\ref{K:l:pow} with the window guard of \S\ref{K:ss:pow}(ii)), for $y=g^e$ with
$g,e,y$ already present: unknowns $s_0,t_0,k_1,A,m,s,t,k_2,k_3$ and $p_0=s_0t_0$, $p=st$ (11 plain), equations
$s_0^2-(g+e+5)p_0+t_0^2=1$, $s_0-e=(g+e+3)k_1$, $A=t_0+g^2+y+e+V+10$, $m=Ag-g^2-1$, $s^2-Ap+t^2=1$,
$s-e=(A-2)k_2$, $y-t-gs+As=mk_3$, and the inequalities $s_0\ge0$, $t_0>s_0$, $s\ge0$, $t>s$, $t\le W$, $y\ge0$
(6 ineq). The hypotheses $e\ge0$ and $g\ge2$ of Lemma~\ref{K:l:pow} are not repeated: every exponent below is
one of $U,U+2,U+3,2U,2U+1,k=4U^2,n$, and every base is $\ge2$ by a condition stated elsewhere, except $M$ and
$H$, which get $M\ge2$, $H\ge2$ (completeness: $M\ge3$, and $H$ may be taken in $[Q,2Q)$). Cost: $11+24=35$.

\emph{Window} (Lemma~\ref{K:l:window}): $V,s,d,t,s',d'$, four B\'ezout coefficients, $s^2,d^2,ds$, $X,Y,Z$ and
$X^2,Y^2,Z^2$ (19 plain), with $s\ge1$, $d,t,d'\ge0$, $Vs\le s'\le15Vs$, $V\ge256$ (7 ineq). Cost $47$.

\emph{Pad\'e gadget} (Lemma~\ref{K:l:pade} with the digit extraction of \S\ref{K:ss:log}) for $(a,b,\nu)$,
$\nu=U+1$. We use one base $R=Z^\nu+1$, $Z=(1+a)(1+a+b)$, for both $p_\nu$ and $p_{\nu-1}$: the coefficients of
$((1+as)(1+(a+b)s))^{\nu-1}$ are at most $Z^{\nu-1}<R$, so $p_{\nu-1}$ is the digit of $X^{\nu-1}$ at $R^{\nu-1}$,
$X=(R+a)(R+a+b)$. Unknowns: $Z,Z^{U},Z^\nu,X,X^U,X^\nu,R^U,R^\nu,R^{\nu+1}$ (three power gadgets with exponent
$U$, the rest products), the two quotients $h,h'$ and two remainders $l,l'$, and $L,q,q',p_\nu,p_{\nu-1}$,
$p_{\nu-1}q$, $p_\nu q'$, $Lp_\nu$: 21 plain. Inequalities: $0\le p_\nu,p_{\nu-1}<R$, $0\le l<R^\nu$,
$0\le l'<R^{\nu-1}$, $1\le L\le4^\nu$, $q\ge0$, $aq\le b\,Lp_\nu$: 12 ineq. The power $4^\nu=4\cdot2^w$ and
$b^{2\nu-1}$ are shared (below). The equation of \eqref{K:e:pade} is $(U+1)(p_{\nu-1}q-p_\nu q')=2Lb^{2\nu-1}$.

\emph{Binomial gadget} (Lemma~\ref{K:l:W}) for $W_{U,B}(T)$: $B$, $(2^{16}T)^{U+2}$ (one power), a Pad\'e
gadget for $(B,1)$, $a$ with $a=2a'+1$, $a\ge1$, $a^2\ge b^2B$, a Pad\'e gadget for $(a,b)$, $B^U$ (one power),
and for condition~3 the unknowns $B^{U+1}$, $q_2\cdot L_1p_\nu^{(1)}$, $Tq_1$, $Tq_1\cdot L_2p_\nu^{(2)}$, $B^{U+1}N$ and
$L_1p^{(1)}_\nu L_2p^{(2)}_\nu$ with two inequalities $|B^{U+1}N|\le L_1p_\nu^{(1)}L_2p_\nu^{(2)}$, where
$N=q_2L_1p_\nu^{(1)}-Tq_1L_2p_\nu^{(2)}$; condition~4 is $|2B^U(a+b)-2Wa|<a$, with unknowns $W$, $B^U(a+b)$, $Wa$
and two inequalities. The hypothesis $a\ge1$ of Lemma~\ref{K:l:pade} is not implied by $b^2B\le a^2$ and is
added. Totals: $2+21+2+21+1+6+3=56$ plain, $1+12+2+12+2+2=31$ ineq, $1+3+3+1=8$ powers.

\emph{The inclusion system} (\S\ref{K:ss:incl}). Three binomial gadgets, for $\binom{T'}U$ in (A), for $E$ and
$\binom TU=E\bmod B$ in (B), and for $\binom{T_0}U$, $T_0=U^{U+3}$, in $U!=\lfloor T_0^U/\binom{T_0}U\rfloor$
(proof of Theorem~\ref{K:t:binom}). All three use the same $b=b_5$, $b_0=2^{4096}$, $b_{i+1}=b_i^U$: the
completeness condition $b\ge B^{U+3}$ of Lemma~\ref{K:l:W} is the estimate $(U+3)\log_2B<4096U^5$ of
\S\ref{K:ss:incl}, and the $B$ for $T'$ and $T_0$ are no longer than the $B$ for $T$, since $T',T\le Q$ may be
assumed and $T_0$ is shorter. We take $Q=(M^k)^2$, one product instead of a power.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{l|l|r|r|r|r}
component & source & plain & ineq & pow.& bin.\\\hline
$U,n,M,k,M^k,Q,2^w,2^n$ & \S\ref{K:ss:incl} & 8 & 3 & 3 & \\
$b_1,\dots,b_5$, $b^2$, $b^{2U+1}$ & Lem.~\ref{K:l:W} & 7 & 0 & 6 & \\
(A) $T'$, $T'+U=Mk_A$, $\binom{T'}U\equiv0$ & (A) & 5 & 3 & 0 & 1\\
$U!$, $\gcd(M,U!)=1$ & Th.~\ref{K:t:binom} & 8 & 4 & 2 & 1\\
(B) $T$, $B\equiv1$, $\binom TU\equiv0\pmod Q$ & (B) & 5 & 3 & 0 & 1\\
(C) $P^w,H,P^k,H^w$; $\Sigma(1)$, $\Sigma(E)$ & (C) & $5+8$ & $1+8$ & 3 & \\
(D) $s,s'$, idempotents, $sE,s'E$; $\Sigma(sE)$, $\Sigma(s'E)$ & (D) & $7+8$ & $0+8$ & 0 & \\
window $\mathcal D(V,W)$ & Lem.~\ref{K:l:window} & 19 & 7 & 0 & \\\hline
subtotal & & 80 & 37 & 14 & 3\\
three binomial gadgets & Lem.~\ref{K:l:W} & 168 & 93 & 24 & \\
38 power gadgets & Lem.~\ref{K:l:pow} & 418 & 228 & & \\\hline
total & & 666 & 358 & &
\end{tabular}
\end{center}

Each instance of $\Sigma(G)=\tau$ costs 4 plain ($c,Y$ and two congruence quotients) and 4 ineq ($0\le Y<M^k$
and the two bounds on $2^wY$); $\Sigma(1)=n$, $\Sigma(E)=2^n-1$, $\Sigma(sE)=a$, $\Sigma(s'E)=b$ are four instances.
In the row (A), $W'=B'h'+z_1$ with $0\le z_1<B'$ and $z_1=Qk$; similarly in (B). The factorial row has $T_0$,
$T_0^U$ (two powers), $\binom{T_0}U$ with quotient, $U!$ with remainder $0\le r<\binom{T_0}U$, and two B\'ezout
coefficients. The modular conditions are one quotient each, the idempotents three.

Note that the system forces $a,b\ge0$: $\Sigma(G)=\tau$ gives $\tau M^k\ge2^wY\ge0$, so $\tau\ge0$. This is used in
the machine count, where inclusions are applied to integer unknowns.

\begin{theorem}\label{K4:t:size}
The polynomial $F$ of Theorem~\ref{K:t:incl} can be taken of total degree $4$ in $(a,b,w)$ with $r\le2098$
integer unknowns, and the honest representation is then a quadratic system with the same $2098$ unknowns.
Writing inequalities as $4X+1=\alpha_1^2+\alpha_2^2+\alpha_3^2$ instead, $r\le1740$. Over $\NN$ (as in
Definition~\ref{K:d:D}, without honesty) $1690$ natural unknowns and degree $4$ suffice. In every case the
witness bound $\Ot(n^8)$ of Theorem~\ref{K:t:incl} holds.
\end{theorem}

\begin{proof}
$666+4\cdot358=2098$ by the table. The equations listed are of degree $\le2$, so $\sum E_i^2$ has degree $\le4$. For
an integer $X$, $4X+1$ is a sum of three squares iff $X\ge0$, because $4X+1\equiv1\pmod4$ is never of the form
$4^\alpha(8\beta+7)$ (Gauss--Legendre); this gives $666+3\cdot358=1740$. Over $\NN$ write each of the $666$ plain
unknowns as $w^+-w^-$ and each inequality $X\ge0$ as $X=\sigma$ with one natural slack: $1332+358=1690$.
\end{proof}

The count is dominated by the $38$ power gadgets and by the Lagrange components; sharing $B$ and the Pad\'e
gadget for $(B,1)$ between the three binomials, and dropping inequalities implied by others, would lower it,
but we do not pursue this.

\subsection{Machines and a universal bounded set}\label{K4:ss:univ}

\emph{Several inclusions share one basis.} Rows, labels, $E$, $H$ and the window in \S\ref{K:ss:incl} do not
depend on $(a,b)$. For $J$ inclusions $a_i\incl b_i$ with all $a_i,b_i<2^n$, keep one copy of everything except
part (D), and repeat (D) for each $i$. Soundness holds for each $i$ separately, by the argument of (D), since
the labelling $p\mapsto i_p$ is common. Completeness: choose $n$ above all lengths. Each further inclusion costs
$7$ plain and two $\Sigma$-instances, i.e.\ $7+2\cdot(4+16)=47$ unknowns. So $J$ inclusions cost at most
$2098+47(J-1)$ unknowns, with the window counted once.

\emph{The tableau system} (\S\ref{K:ss:mach}). Let the machine have cell alphabet $\Gamma$ (including $\#$ and the
state-and-transition symbols), $\omega\le|\Gamma|^4$ forbidden windows, and time bound $t$ of degree $\delta$. The
glue: $n=\bl(x)$ and $2^n$ (one power, $n\ge0$, $2^n\le2x$, $x<2^n$), $S=t(n)+n+4$ with $n^2,\dots,n^\delta$,
$S^2$, $2^{S^2}$, $2^S$ (two powers), $2^{S-1}$, $X_\#$ with $X_\#(2^S-1)=2^{S^2}-1$, the product
$2^{S^2}2^S$ for the enlarged $I$, and $X_{\mathrm{acc}}\ge1$. This is $8+\delta$ plain, $3$ powers and $4$ ineq,
i.e.\ $129+\delta$ unknowns. Further: the words $X_\sigma$ and the shifts $2^SX_\sigma$, $2^{S-1}X_\sigma$ ($3|\Gamma|$;
$2^{S+1}X_\sigma$ is linear in $2^SX_\sigma$), and per window two AND-words. The inclusions: $\binom{|\Gamma|}2$
for disjointness, $7$ per window ($u\wedge v$ is three inclusions and one word, and the window needs two ANDs
and one disjointness), and at most $8$ for the first row (two ANDs with $4(2^n-1)$, the blanks, the start
cell). Hence:

\begin{proposition}\label{K4:p:machine}
The polynomial $F_L$ of Theorem~\ref{K:t:machine} for a machine with data $(\Gamma,\omega,\delta)$ as above can be
taken of degree $4$ (degree $5$ if $0\in L$, by the factor $x$) with at most
\[
r(\Gamma,\omega,\delta)=2556+\delta+3|\Gamma|+47\tbinom{|\Gamma|}2+331\,\omega
\]
integer unknowns. The unknown count depends on the machine, linearly in the number of windows; the degree
does not.
\end{proposition}

\begin{proof}
$2098+47\big(\binom{|\Gamma|}2+7\omega+8-1\big)+(129+\delta)+3|\Gamma|+2\omega$, collected.
\end{proof}

So the simulation of Theorem~\ref{K:t:machine} does not use a number of unknowns independent of the machine.
A fixed number is obtained by fixing the machine.

\begin{theorem}\label{K4:t:univ}
\begin{enumerate}
\item Let $\mathfrak U$ be a nondeterministic one-tape machine which accepts, in polynomial time $p_0$, the
set $K$ of codes $y$ of triples (machine $e$, input $x$, $1^t$) such that $e$ has an accepting computation on
$x$ of at most $t$ steps, and let $r_0=r(\Gamma_{\mathfrak U},\omega_{\mathfrak U},\deg p_0)$. Then
$\mathcal U=F_K$ is one polynomial with $r_0$ unknowns and degree $4$; $K=\{y:\exists w\ \mathcal U(y,w)=0\}$,
witnesses of length $\Ot(p_0(\bl(y))^{16})$ suffice, and $K$ is $\NP$-complete. Moreover every
$L\in\NP$, accepted in one-tape time $t_L$ of degree $\delta_L$, has an honest representation with at most
$r_0+88+\delta_L$ unknowns in degree $4$ (degree $5$ if $0\in L$), and with at most $r_0+88$ unknowns, a number
independent of $L$, in degree at most $2\delta_L+3$.
\item With reductions allowed, two unknowns suffice: the set
$\{(\beta,\nu)\in\NN^2:\exists x,z\in\NN\ x^2+\beta z=\nu\}$ is $\NP$-complete, by
Theorem~\ref{K:t:count} (through a parsimonious deterministic reduction from $3$-SAT; for $\alpha x^2+\beta y=\gamma$ this is due to Manders and Adleman \cite{MA78}). Every solution has
$x\le\sqrt\nu$, and $z\le\nu$ unless $\beta=0$, when $z=0$ may be taken; so witnesses of length $\le\bl(\nu)$
suffice ($c=1$). For one input $y\in\NN$, Cantor pairing gives
\[
\mathcal U_0(y;\beta,\nu,x,z)=\big(2y-(\beta+\nu)(\beta+\nu+1)-2\nu\big)^2+\big(x^2+\beta z-\nu\big)^2 ,
\]
with $4$ natural unknowns and degree $4$, all of length $\le\bl(y)+1$ in some zero; as an honest
representation over $\ZZ$ ($\beta,\nu,z\ge0$ by Lagrange), $16$ unknowns and degree $4$.
\item With one unknown the set is in $\PP$: for fixed $F(y,w)$ the integer roots of $F(y,\cdot)$ are found in
polynomial time \cite{LLL82}.
\end{enumerate}
\end{theorem}

\begin{proof}
1. The first claims are Proposition~\ref{K4:p:machine} for $\mathfrak U$ and the standard $\NP$-completeness of
bounded acceptance. For $L$, accepted by a machine with code $e_L$, use the code
$y=\mathrm{bin}\big(1^{t}0\,1^{n}0\,\mathrm{bin}(x)\,c_L\big)$, $n=\bl(x)$, $t=t_L(n)$, $c_L$ a fixed
self-delimiting code of $e_L$ of length $\lambda$. Then
$y=2^\lambda\big(4\cdot2^t(2^n)^2-2(2^n)^2-2\cdot2^n+x\big)+c_L$, and $x\in L$ iff $y\in K$. Put
$F_L(x,\cdot)=\mathcal U(y,\cdot)+{}$the conditions defining $y$: unknowns $n,2^n,t,n^2,\dots,n^{\delta_L},2^t,(2^n)^2,
2^t(2^n)^2,y$ ($6+\delta_L$ plain), two powers ($70$), and $n\ge0$, $2^n\le2x$, $x<2^n$ ($12$); total $88+\delta_L$.
Keeping $t_L(n)$ as a polynomial in the exponent of the power $2^t$ removes the $\delta_L$ unknowns
$t,n^2,\dots,n^{\delta_L}$ and raises the degree of that gadget's equations to $\delta_L+1$. The bit length of $y$ is
$t_L(n)+2n+2+\lambda$, polynomial in $n$.

2. Membership in $\NP$ and the bounds are clear; hardness is Theorem~\ref{K:t:count} with a zero
count $\ge1$ exactly for satisfiable formulas. Cantor pairing is a polynomial-time bijection $\NN^2\to\NN$.

3. A fixed $F$ with one unknown $w$ gives, for each $y$, a univariate polynomial of bounded degree with
coefficients of length $O(\bl(y))$; if it vanishes identically, $y$ is in the set, and otherwise its integer
roots are among the linear factors returned by \cite{LLL82}.
\end{proof}

\emph{Comparison.} For unrestricted Diophantine representations the records are of a different kind. Every
c.e.\ set is Diophantine over $\NN$ with $9$ unknowns (Matiyasevich; proof in \cite{JonesUniv82}), and Jones \cite{JonesUniv82} gives a
universal Diophantine equation with $58$ unknowns and degree $4$, as well as a list of pairs (number of unknowns,
degree) down to $9$ unknowns in very large degree. Over $\ZZ$, Sun \cite{SunHTP21} proves that
Hilbert's tenth problem is undecidable for equations in $11$ unknowns. There, a single universal equation
represents every c.e.\ set \emph{directly}: the set is the fibre over its index. The bounded analogue of that
statement is the last claim of Theorem~\ref{K4:t:univ}(1), every $\NP$ set represented with $r_0+88$ unknowns,
where $r_0=2556+\deg p_0+3|\Gamma|+47\binom{|\Gamma|}2+331\,\omega$ for a fixed universal machine with
alphabet $\Gamma$ and $\omega$ forbidden windows; no numeral is claimed, since no such machine is fixed here. If
polynomial-time reductions are allowed, Theorem~\ref{K4:t:univ}(2)--(3) settles the question for tuple inputs:
the least number of unknowns of a bounded Diophantine $\NP$-complete set is $2$ (assuming $\PP\ne\NP$ for the lower
bound), attained in degree $2$ by the parabola $x^2+\beta z=\nu$ of Theorem~\ref{K:t:count}, a special case of
the Manders--Adleman equation \cite{MA78}. In the bounded setting the cost lies in
representing a set directly, not in hardness.

\begin{question}\label{K4:q:unknowns}
What is the least $r$ such that every $L\in\NP$ has a representation $x\in L\iff\exists w\in\NN^r$ of
polynomial length with $F_L(x,w)=0$? One has $r\ge2$ unless $\PP=\NP$, and $r\le r_0+88$ for every fixed
universal machine. For one natural-number input, is the least number of unknowns of an $\NP$-complete set
of the form $\{y:\exists w\in\NN^r,\ \text{short},\ \mathcal U(y,w)=0\}$ equal to $2$, $3$ or $4$?
\end{question}
\providecommand{\Sone}{S^1_2}
\providecommand{\Tone}{T^1_2}
\providecommand{\Stwo}{S_2}
\providecommand{\LBA}{L_{\mathrm{BA}}}
\providecommand{\LA}{L_{\mathrm{A}}}
\providecommand{\IDO}{I\Delta_0}
\providecommand{\PV}{\mathrm{PV}}
\providecommand{\PLS}{\mathsf{PLS}}
\providecommand{\TFNP}{\mathsf{TFNP}}
\providecommand{\MRDP}{\mathrm{MRDP}}
\providecommand{\Sat}{\mathrm{Sat}}
\providecommand{\POW}{\mathrm{POW}}
\providecommand{\BIN}{\mathrm{BIN}}
\providecommand{\SUB}{\mathrm{SUB}}
\providecommand{\cen}{\mathrm{cen}}
\providecommand{\bl}{\ell}
\providecommand{\incl}{\sqsubseteq}
\providecommand{\FP}{\mathsf{FP}}

\section{Bounded arithmetic: which theories prove NP = D}\label{s:ba}

The proof of $\NP=\mathsf D$ in Section~\ref{s:npd} uses only elementary number theory of numbers whose
length is polynomial in the length of the witness. This section shows that it can be carried out in Buss's
theory $\Sone$, with \emph{unbounded} solutions, and draws the consequences for the old question whether
bounded induction proves the Matiyasevich--Robinson--Davis--Putnam theorem.

\emph{Prior work.} Gaifman and Dimitracopoulos proved that $\IDO+\mathrm{exp}$ proves $\MRDP$, and asked
whether $\IDO$ together with the totality of $x^{\log x}$, or of $x^{\log\log x}$, already proves it
\cite[p.~188]{GD82} (the page reference is taken from \cite{CMY22}). Wilkie observed that if $\IDO$ proves
$\MRDP$, then the linear time hierarchy collapses to nondeterministic linear time, and so $\NP=\coNP$
\cite{Wilkie80} (as reported in \cite{CMY22}). Kaye proved $\MRDP$ from induction for bounded existential
formulas together with the totality of a function of exponential growth \cite{Kaye90}. Pollett showed
that a weak fragment $I_5E_1$ of existential induction proves neither $\mathsf D=\NP$ nor $\MRDP$, and
that $I_1E_1$ proves that $\mathsf D$ contains all predicates $\forall i\le|b|\,P(i,x)=Q(i,x)$
\cite{Pollett03}.
Chen, M\"uller and Yokoyama proved that if $\IDO$ proves
$\MRDP$ for small numbers then $\mathsf{NE}\not\subseteq\mathsf{LINH}$ \cite{CMY22}. Our Theorem~\ref{L:t:red}(b)
is the argument of Wilkie in the setting of $\Stwo$; what is new is the converse direction (a), which
rests on Theorem~\ref{L:t:A}, and the consequences in Corollaries~\ref{L:c:S12}--\ref{L:c:truth}.

\subsection{Theories and formalised statements}\label{L:ss:defs}

$\LBA$ is the language $0,S,+,\cdot,\le,\lfloor x/2\rfloor,|x|,\#$ of Buss \cite{Buss86}, where
$|x|=\lceil\log_2(x+1)\rceil$ and $x\#y=2^{|x|\,|y|}$; $\LA=\{0,S,+,\cdot,\le\}$. A quantifier
$\forall z\le t$ or $\exists z\le t$ ($z$ not in $t$) is \emph{bounded}, and \emph{sharply bounded} if $t$ has
the form $|s|$. $\Sigma^b_0=\Pi^b_0$ are the formulas with only sharply bounded quantifiers;
$\Sigma^b_{i+1}$ ($\Pi^b_{i+1}$) is the closure of $\Pi^b_i$ ($\Sigma^b_i$) under $\wedge,\vee$, sharply bounded
quantifiers and bounded $\exists$ (bounded $\forall$). Every bounded formula lies in some $\Sigma^b_i$. The
sets defined in $\NN$ by $\Sigma^b_1$ formulas are exactly the $\NP$ sets, and by $\Pi^b_1$ formulas the
$\coNP$ sets \cite{Buss86}.

$\mathrm{BASIC}$ is Buss's finite set of open axioms for the symbols of $\LBA$. $\Sone$ is $\mathrm{BASIC}$
plus length induction
$\varphi(0)\wedge\forall x(\varphi(x)\to\varphi(x+1))\to\forall x\,\varphi(|x|)$ for $\varphi\in\Sigma^b_1$;
$\Tone$ is $\mathrm{BASIC}$ plus ordinary induction for $\Sigma^b_1$ formulas; $\Stwo=\bigcup_i S^i_2$.
$\IDO$ is Robinson's $Q$ plus induction for bounded formulas of $\LA$, and $\Omega_1$ is the axiom
$\forall x\exists y\ y=x^{|x|}$ (with the graph of $x^{|x|}$ expressed by a $\Delta_0$ formula). The symbols of
$\LBA$ are $\Delta_0$-definable in $\IDO+\Omega_1$, bounded $\LBA$ formulas translate into $\Delta_0$ formulas,
and $\Stwo$ is conservative over $\IDO+\Omega_1$ for $\LA$ formulas \cite{Buss86,HP93}. $\PV$ denotes the
polynomial-time functions; $\Sone(\PV)$, the extension of $\Sone$ by symbols and defining equations for
them, is conservative over $\Sone$, and polynomial-time predicates are $\Delta^b_1$ in $\Sone$ \cite{Buss86}.

All Diophantine formulas below have the form $\exists\bar y\ p(\bar x,\bar y)=q(\bar x,\bar y)$ with
$p,q\in\NN[\bar x,\bar y]$, unknowns ranging over the natural numbers, and no bound on $\bar y$. (Section~\ref{s:npd}
uses integer unknowns; $w=w^+-w^-$ converts.)

\begin{definition}\label{L:d:stmts}
Let $T$ be a theory in $\LBA$ (or in $\LA$).
\begin{enumerate}
\item $T$ \emph{proves $\MRDP$} if for every bounded formula $\varphi(\bar x)$ of its language there are
$p,q$ with $T\vdash\forall\bar x\,(\varphi(\bar x)\leftrightarrow\exists\bar y\ p=q)$.
\item $T$ \emph{proves $\NP=\mathsf D$} if the same holds for every $\Sigma^b_1$ formula $\varphi$.
\item $T$ \emph{proves $\NP=\coNP$} if for every $\Pi^b_1$ formula $\psi(\bar x)$ there is a $\Sigma^b_1$
formula $\sigma(\bar x)$ with $T\vdash\forall\bar x\,(\psi\leftrightarrow\sigma)$.
\item For $T\supseteq\Sone$: $T$ \emph{proves $\PP=\NP$} if there is $f\in\PV$ with
$T(\PV)\vdash\forall x\,(\exists y\le x\ \Sat(x,y)\leftrightarrow\Sat(x,f(x)))$, where $\Sat(x,y)$ is the
polynomial-time predicate ``$x$ codes a CNF formula and $y$ a satisfying assignment''.
\end{enumerate}
\end{definition}

In (1) and (2) only the left-hand side is bounded: a proof of $\MRDP$ in $T$ must handle Diophantine
solutions of any size in any model of $T$. For $\LA$-theories (1) is the usual formalisation with
$\Delta_0$ formulas \cite{GD82,CMY22}.

\subsection{Results}

\begin{theorem}[$\Sone$ proves $\NP=\mathsf D$]\label{L:t:A}
For every $\Sigma^b_1$ formula $\varphi(x)$ there are $p,q\in\NN[x,\bar y]$ and an $\LBA$-term $t(x)$ such that
\begin{gather*}
\Sone\vdash\forall x\,\big(\varphi(x)\leftrightarrow\exists\bar y\ p(x,\bar y)=q(x,\bar y)\big)
\quad\text{and}\\
\Sone\vdash\forall x\,\big(\varphi(x)\leftrightarrow\exists\bar y\le t(x)\ p(x,\bar y)=q(x,\bar y)\big).
\end{gather*}
\end{theorem}

The second (bounded) form has an elementary proof (\S\ref{L:ss:A}); the first needs in addition a
window lemma, Lemma~\ref{L:l:window}, proved in $\Sone$ in \S\ref{L:ss:window}. Tuples $\bar x$ are reduced to
one variable by pairing.

\begin{theorem}\label{L:t:red}
Let $T\supseteq\Sone$ be an $\LBA$-theory axiomatised by bounded formulas.
\begin{enumerate}
\item[(a)] If $T$ proves $\NP=\coNP$, then $T$ proves $\MRDP$.
\item[(b)] If $T$ proves $\MRDP$, then $T$ proves $\NP=\coNP$.
\item[(c)] If moreover $\NN\models T$ and $T$ proves $\MRDP$, then $\NP=\coNP$.
\end{enumerate}
In particular $\IDO+\Omega_1$ proves $\MRDP$ if and only if $\Stwo$ proves $\NP=\coNP$.
\end{theorem}

So the question of Gaifman and Dimitracopoulos for $x^{\log x}$ is equivalent to a question about
$\NP=\coNP$ in bounded arithmetic, and a negative answer follows from any proof that $\Stwo$ does not prove
$\NP=\coNP$; a positive answer would give $\NP=\coNP$.

\begin{corollary}\label{L:c:S12}
$\Sone$ proves $\MRDP$ iff $\Sone$ proves $\NP=\coNP$ iff $\Sone$ proves $\PP=\NP$. If this holds, then
$\PP=\NP$. Hence if $\PP\ne\NP$, then $\Sone$ does not prove $\MRDP$.
\end{corollary}

\begin{corollary}\label{L:c:T12}
If $\Tone$ proves $\MRDP$, then $\NP=\coNP$, and $\mathrm{SAT}$ is decided in polynomial time with one call to a
$\PLS$ problem: there are a $\PLS$ problem $R$ and $g,h\in\PV$ such that $x\in\mathrm{SAT}$ iff $h(x,y)=1$
for every solution $y$ of $R$ on $g(x)$. Consequently every $\TFNP$ search problem is solvable in polynomial
time with a $\PLS$ oracle.
\end{corollary}

\begin{corollary}\label{L:c:truth}
$\NP=\coNP$ holds iff some theory $T\supseteq\Sone$, axiomatised by bounded formulas and true in $\NN$,
proves $\MRDP$.
\end{corollary}

\subsection{Proofs of Theorem~\ref{L:t:red} and the corollaries}\label{L:ss:red}

\begin{lemma}[collapse]\label{L:l:collapse}
If $T\supseteq\Sone$ proves $\NP=\coNP$, then every bounded $\LBA$ formula is $T$-provably equivalent to a
$\Sigma^b_1$ formula.
\end{lemma}

\begin{proof}
Let $\mathcal C$ be the class of formulas $T$-provably equivalent (universally closed) to a $\Sigma^b_1$
formula. Provable equivalence is a congruence for the connectives and quantifiers. Atomic formulas are in
$\mathcal C$, and $\Sigma^b_1$ is closed under $\wedge$, $\vee$, bounded $\exists$ and sharply bounded
quantifiers by definition, so $\mathcal C$ is too. If $\sigma\in\Sigma^b_1$, then $\neg\sigma$ is logically
equivalent to a $\Pi^b_1$ formula, hence $T$-equivalent to a $\Sigma^b_1$ formula; so $\mathcal C$ is closed
under $\neg$. Finally $\forall z\le t\,\varphi\leftrightarrow\neg\exists z\le t\,\neg\varphi$, so $\mathcal C$ is
closed under bounded $\forall$. By induction on the formula, every bounded formula is in $\mathcal C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{L:t:red}]
(a) Let $\varphi$ be bounded. By Lemma~\ref{L:l:collapse}, $T\vdash\varphi\leftrightarrow\sigma$ with
$\sigma\in\Sigma^b_1$, and by Theorem~\ref{L:t:A}, $\Sone\vdash\sigma\leftrightarrow\exists\bar y\,p=q$.

(b) Let $\psi(x)\in\Pi^b_1$ and $T\vdash\psi\leftrightarrow\exists\bar y\,p=q$. Then
$T\vdash\forall x\,\exists\bar y\,(\neg\psi(x)\vee p=q)$, with a bounded matrix. By Parikh's theorem, in the
form for bounded-axiomatised extensions of $\mathrm{BASIC}$ \cite{Parikh71,Buss86}, there is a term $t$ with
$T\vdash\forall x\,\exists\bar y\le t(x)\,(\neg\psi(x)\vee p=q)$. Hence
$T\vdash\psi\leftrightarrow\exists\bar y\le t(x)\,p=q$, and the right side is $\Sigma^b_1$.

(c) Take $\psi(x)=\neg\exists y\le x\,\Sat(x,y)$. By (b), $\psi$ is equivalent in $\NN$ to a $\Sigma^b_1$
formula, so $\mathrm{coSAT}\in\NP$.

For $\IDO+\Omega_1$: by conservativity and the translation of \S\ref{L:ss:defs}, $\IDO+\Omega_1$ proves
$\MRDP$ iff $\Stwo$ does, and $\Stwo$ is axiomatised by bounded formulas.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{L:c:S12}]
Write $\sigma_0(x)=\exists y\le x\,\Sat(x,y)$. Formalised Cook--Levin: for every $\Sigma^b_1$ formula
$\varphi(x)$ there is $g\in\PV$ with $\Sone(\PV)\vdash\varphi(x)\leftrightarrow\sigma_0(g(x))$
\cite{Buss86,Krajicek95}.

If $\Sone$ proves $\PP=\NP$ via $f$, then $\Sone(\PV)\vdash\varphi(x)\leftrightarrow\Sat(g(x),f(g(x)))$,
a polynomial-time predicate, and polynomial-time predicates are $\Delta^b_1$ in $\Sone$; so every
$\Sigma^b_1$ formula, and hence every $\Pi^b_1$ formula, is $\Sone$-equivalent to a formula in
$\Sigma^b_1\cap\Pi^b_1$. Conversely let $\Sone\vdash\neg\sigma_0(x)\leftrightarrow\tau(x)$ with
$\tau=\exists z\le s\,\tau_0$, $\tau_0$ polynomial time. Then $\Sone\vdash\forall x\exists u\le r(x)\,
(\Sat(x,(u)_0)\vee\tau_0(x,(u)_1))$, a $\forall\Sigma^b_1$ sentence. By Buss's witnessing theorem
\cite{Buss86} there is $f'\in\PV$ with $\Sone(\PV)\vdash\Sat(x,(f'x)_0)\vee\tau_0(x,(f'x)_1)$; as
$\tau_0(x,z)\to\neg\sigma_0(x)$, $f=(f')_0$ shows that $\Sone$ proves $\PP=\NP$. Together with
Theorem~\ref{L:t:red}(a),(b) this gives the three equivalences. As $\NN\models\Sone(\PV)$, $f$ decides
$\mathrm{SAT}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{L:c:T12}]
By Theorem~\ref{L:t:red}(b),(c), $\NP=\coNP$, and as above
$\Tone\vdash\forall x\exists u\le r(x)\,(\Sat(x,(u)_0)\vee\tau_0(x,(u)_1))$ with $\tau_0(x,z)\to\neg\sigma_0(x)$
provable and true. By the witnessing theorem of Buss and Kraj\'i\v{c}ek \cite{BK94}, the search problem of this
$\forall\Sigma^b_1$ sentence is polynomial-time reducible to a $\PLS$ problem; let $h(x,y)=1$ iff
$\Sat(x,(y')_0)$ for the $u=y'$ returned. Exactly one of the two disjuncts can be satisfiable in $\NN$, so
$h$ decides $\mathrm{SAT}$. A $\TFNP$ problem $\exists y\le t(x)\,P(x,y)$ is then solved by fixing the bits of
$y$ one at a time, each step a $\mathrm{SAT}$ query answered with one $\PLS$ call.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{L:c:truth}]
``If'' is Theorem~\ref{L:t:red}(c). Conversely, if $\NP=\coNP$, some $\Sigma^b_1$ formula $\tau$ defines
$\mathrm{coSAT}$, and $T=\Sone+\forall x\,(\neg\sigma_0(x)\leftrightarrow\tau(x))$ is true and axiomatised by
bounded formulas (a universally quantified bounded formula). By formalised Cook--Levin, as in the proof of
Corollary~\ref{L:c:S12}, $T$ proves $\NP=\coNP$, and by Theorem~\ref{L:t:red}(a) it proves $\MRDP$.
\end{proof}
\subsection{Proof of Theorem~\ref{L:t:A}}\label{L:ss:A}

The construction is that of Section~\ref{s:npd}: powers by Pell pairs, binomial coefficients of long
numbers, the row-and-label inclusion test of Theorem~\ref{K:t:incl}, and the tableau encoding of
Theorem~\ref{K:t:machine}. Three steps are changed so that every argument is an induction of polynomial
length on a polynomial-time predicate. (1) The binomial gadget uses an identity of truncated power series
instead of the real-analytic estimate of the Pad\'e remainder. (2) Prime divisors of long numbers are
replaced by greatest common divisors. (3) The window of Lemma~\ref{K:l:window} is proved again inside $\Sone$, as
Lemma~\ref{L:l:window}; its proof uses only gcds, an explicit addition law and length inductions.

\emph{What is used from $\Sone$} \cite{Buss86}. (F1) $\PV$ functions and their recursion equations;
polynomial-time predicates are $\Delta^b_1$. (F2) Length induction and the least number principle up to
$|v|^{O(1)}$ for polynomial-time predicates. (F3) $\Sigma^b_1$ replacement (used only in
Remark~\ref{L:r:packing}). A number $m$ is \emph{small} if $m\le|a|^k$ for some $a$ and standard $k$; then
$2^m$ exists, sums and products of polynomial-time sequences of length $m$ exist and obey the usual laws
(by length induction), and the elementary arithmetic of small numbers (factorisation, counting, the
pigeonhole principle for small sets) is available. The extended Euclidean algorithm is a $\PV$ function, so
$\Sone$ proves B\'ezout's identity for numbers of any size and its consequences: $c\mid ab$,
$\gcd(c,a)=1\Rightarrow c\mid b$; pairwise coprime divisors of $c$ (a small family) have product dividing $c$;
$a\mid\prod_{i<m}x_i\Rightarrow a\mid\prod_{i<m}\gcd(a,x_i)$ for small $m$. Congruences, inequalities and
coprimality are written as polynomial equations in the usual way, with auxiliary unknowns of linear length
(Section~\ref{s:npd}, ``Compilation''); over $\NN$ inequalities are slack equations.

\begin{lemma}[Pell descent]\label{L:l:pell}
$\Sone$ proves: if $C\ge4$, $s<t$ and $s^2+t^2=Cst+1$, then $(s,t)=(u_j,u_{j+1})$ for some $j<|t|$, where
$u_0=0$, $u_1=1$, $u_{i+2}=Cu_{i+1}-u_i$. Moreover $(C-1)^j\le u_{j+1}\le C^j$, $u_j\equiv j\pmod{C-2}$, and
$u_{j+1}+(g-C)u_j\equiv g^j\pmod{Cg-g^2-1}$ for $g\ge1$.
\end{lemma}

\begin{proof}
The three properties of $u_j$ for small $j$ are proved by length induction, as in \eqref{K:e:pell} and the
proof of Lemma~\ref{K:l:pow}. If $s>0$ put $s'=Cs-t$; then $ts'=s^2-1$, so $0\le s'<s$, the pair $(s',s)$
again satisfies the equation, and $t=Cs-s'>2s$. The sequence $(s_i,t_i)$ obtained by iterating while
$s_i>0$ is polynomial time, with $|t_i|\le|t|-i$ by length induction, so it stops at some $j<|t|$ with
$s_j=0$, $t_j=1$. Induction on $r\le j$ (backwards) gives $(s_{j-r},t_{j-r})=(u_r,u_{r+1})$.
\end{proof}

\emph{Gadget $\POW(g,e,y)$ with guard $(V,W)$:} the conditions (1), (2) of Lemma~\ref{K:l:pow} with
$A=t_0+g^2+y+e+V+10$, and $t\le W$. If it holds and $|W|<V$, then $e$ is small and $y=g^e$: by
Lemma~\ref{L:l:pell} the first pair has a small index $i\equiv e\pmod{c-2}$ with $e<c-2$, so $e\le i$ is
small; the second has index $j<|t|\le|W|<V<A-2$ and $j\equiv e\pmod{A-2}$, so $j=e$; then the proof of
Lemma~\ref{K:l:pow} applies verbatim. Conversely, for small $e$ the honest solution has length
$\le\lambda(|g|,e)(|V|+1)$ for a fixed polynomial $\lambda$, and it satisfies $t\le W$ once
$|W|>\lambda(|g|,e)(|V|+1)$. \emph{$V$ and $W$ occur nowhere else.} Every later gadget is a finite system of
$\POW$ conditions sharing one guard, and of conditions free of $V,W$; all exponents in it are small because
$\POW$ forces them to be.

\emph{Central coefficients.} For small $n$ let $\cen(a,c,n)$ be the coefficient of $X^n$ in
$((X+a)(X+c))^n$. With $y=((1+a)(1+c))^n$, $R=y+1$, the condition
$((R+a)(R+c))^n=(hR+p)R^n+l$, $p<R$, $l<R^n$ says $p=\cen(a,c,n)$, since all coefficients are below $R$
(as in \S\ref{K:ss:log}).

\emph{Pad\'e sequences.} For integers $e,\beta$ let $P_0=1$, $P_1=e$, $S_0=0$, $S_1=2\beta$, both satisfying
\begin{equation}\label{L:e:rec}
x_{n+2}=(2n+3)e\,x_{n+1}-(n+1)^2\beta^2x_n ,
\end{equation}
and write $P_n(a,b),S_n(a,b)$ for $e=2a+b$, $\beta=b$. By length induction on $n$:
$n!\,\cen(a,a+b,n)=P_n(a,b)$ (compare coefficients in $(h^{n+1})'=(n+1)h'h^n$, $h=(X+a)(X+a+b)$);
$P_nS_{n+1}-P_{n+1}S_n=2(n!)^2\beta^{2n+1}$; and for $a,b\ge1$, $P_n>0$, $S_n\ge0$, $aS_n\le bP_n$. These
are the integer forms of the facts used in Lemma~\ref{K:l:pade}.

\begin{lemma}[pinning]\label{L:l:pin}
$\Sone$ proves: let $N\ge1$ be small, $a,b\ge1$, $p=\cen(a,a+b,N)$, $p'=\cen(a,a+b,N-1)$, and
$Np'q=Npq'+2Lb^{2N-1}$, $aq\le bLp$, $L\le\ell$, $N!\le\ell$, $2\ell^3b^{2N}<a$. Then $N!\,q=L\,S_N(a,b)$.
\end{lemma}

\begin{proof}
Put $F=N!$, $x=Fq-LS_N$, $x'=Fq'-LNS_{N-1}$. The determinant identity at $n=N-1$, multiplied by $N/(N-1)!$,
reads $N(p'S_N-pNS_{N-1})=2Fb^{2N-1}$; subtracting $L$ times it from $F$ times the hypothesis gives
$p'x=px'$, and then $2Fb^{2N-1}x=Np(x'S_N-NS_{N-1}x)$, so $p\mid2Fb^{2N-1}x$. From $0\le aFq\le FLbp$ and
$0\le aLS_N\le LbP_N=FLbp$ we get $a|x|\le FLbp$, hence $|2Fb^{2N-1}x|\le2F^2Lb^{2N}p/a<p$, so $x=0$.
\end{proof}

\emph{Binomial coefficients of long numbers.} For small $K$ let $A_K=\ZZ[X]/(X^K)$, coded by coefficient
lists. For $T$ of any size define $f_T\in A_K$ by $f_0=1$, $f_{2T}=f_T^2$, $f_{2T+1}=(1+X)f_T^2$. By
length induction on $|T|$ the coefficients $c_j$ of $f_T$ satisfy $0\le c_j\le T^j$ (so the recursion is
polynomial time) and $(1+X)f_T'=Tf_T$ in $A_{K-1}$; comparing coefficients, $j!\,c_j=T(T-1)\cdots(T-j+1)$. We
\emph{define} $\binom Tj=c_j$; this gives $\Sone$ the integrality of binomial coefficients of long numbers
with no induction on $T$.

\begin{lemma}\label{L:l:series}
$\Sone$ proves: let $N\ge1$ be small, $P=P_N(1,X)$, $S=S_N(1,X)$, $o_N=\prod_{i<N}2(2i+1)$. Then
\begin{enumerate}
\item $(1+X)(S'P-SP')=P^2-(N!)^2X^{2N}$, $P(0)=o_N$, $S'(0)=o_N$;
\item with $Z=f_T-1\in A_{2N+1}$: $S(Z)P=T\,S\,P(Z)$ in $A_{2N+1}$;
\item if $\gcd(o_N,B)=1$, $B\mid b$ and $1\le k\le2N+1$, then
$S(b)P(B)\equiv T\,S(B)P(b)\pmod{B^k}$ iff $1+b\equiv f_T(B)\pmod{B^k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Simultaneous length induction on $n$ for the four identities
$2(1+X)P'_{n+1}=(n+1)P_{n+1}+(n+1)^2XP_n$, $2(1+X)XP'_n=nXP_n+(2n+1)(2+X)P_n-P_{n+1}$ and the same two for
$S$ with the extra terms $+2P_{n+1}$ and $+2XP_n$ on the right; each step is an identity between
polynomials obtained by differentiating \eqref{L:e:rec} and comparing the coefficients of $P_{n+1}$ and
$P_n$. Then (1) follows from the determinant identity. The constant terms follow from \eqref{L:e:rec}.

(2) Let $\Phi=S(Z)P-TS\,P(Z)$, $\Gamma=P\,P(Z)$; $X\mid Z$, $\Phi(0)=0$, $\Gamma(0)=o_N^2\ne0$. By
$(1+X)Z'=T(1+Z)$, the chain rule and (1) applied at $X$ and at $Z$,
$(1+X)(\Phi'\Gamma-\Phi\Gamma')=T(N!)^2\big(X^{2N}P(Z)^2-Z^{2N}P^2\big)=0$ in $A_{2N}$. If $\Phi\ne0$ and $j\ge1$ is
least with $\Phi_j\ne0$, the coefficient of $X^{j-1}$ in $\Phi'\Gamma-\Phi\Gamma'$ is $j\Phi_j\Gamma(0)\ne0$.

(3) Evaluation at $X=B$ is a ring homomorphism $A_k\to\ZZ/B^k$. With $z=f_T(B)-1$, (2) gives
$S(z)P(B)\equiv TS(B)P(z)$. ($\Leftarrow$) is immediate. ($\Rightarrow$): then $P(B)[S(b)P(z)-S(z)P(b)]\equiv0$ and
$P(B)\equiv o_N$ is a unit modulo $B^k$; and $S(Y)P(Y')-S(Y')P(Y)=(Y-Y')E(Y,Y')$ with $E(0,0)=o_N^2$, so
$E(b,z)$ is a unit and $b\equiv z$.
\end{proof}

\emph{Gadget $\BIN(T,U,Q;x,\varepsilon)$} (meaning: $U$ small, $x=\binom TU$,
$\varepsilon\equiv\sum_{j\le U}\binom Tj\pmod Q$). Take $N=2^\tau\ge U$, $g=2Q(T+N)$, $B=g^N+1$, $D=B^{U+1}$,
$\ell=N^N$, $a=D^{2N+4}+1$; unknowns $L\le\ell$ coprime to $B$, $b$ with $B\mid b$, $1+b<D$, and
$q,q',r,r'$ with the hypotheses of Lemma~\ref{L:l:pin} for $(a,B)$ and for $(a,b)$; finally
$rp\equiv Tq\varpi\pmod D$ (with $p,\varpi$ the central coefficients for $(a,B)$, $(a,b)$), $1+b=xB^U+\lambda$,
$\lambda<B^U$, $\varepsilon\equiv1+b\pmod Q$. \emph{Soundness:} $g$ even and $N$ a power of two give
$\gcd(r,B)=1$ for $1\le r\le2N$ (a least prime divisor $q\le2N$ of $B$ would give $g$ order exactly $2N$ modulo
$q$, so $2N<q$); so $o_N$ and $L$ are units modulo $D$. Lemma~\ref{L:l:pin} turns $rp\equiv Tq\varpi$ into
$S_N(a,b)P_N(a,B)\equiv TS_N(a,B)P_N(a,b)\pmod D$, and $a\equiv1\pmod D$, so Lemma~\ref{L:l:series}(3)
gives $1+b\equiv f_T(B)\pmod{B^{U+1}}$. As $\binom Tj\le T^U<B$ for $j\le U$, $1+b=\sum_{j\le U}\binom TjB^j$.
\emph{Completeness:} $b=\sum_{1\le j\le U}\binom TjB^j$, $L=N!$, $q=S_N(a,B)$, $q'=NS_{N-1}(a,B)$, similarly
$r,r'$; all bases and exponents have length polynomial in $U,|T|,|Q|$. The factorial gadget is as in the
proof of Theorem~\ref{K:t:binom}, $U!=\lfloor T_0^U/\binom{T_0}U\rfloor$, which holds for every $T_0>U!\,U^2$; we take
$T_0=(U^U+1)U^2+1$ in place of $U^{U+3}$, so that $U!\le U^U$ gives the inequality directly.

\emph{Inclusion.} The gadget $\SUB(\alpha,\beta)$ is the system (A)--(D) of \S\ref{K:ss:incl}, with $\BIN$ in
place of the binomial conditions and $\gcd(M,U!)=1$ written with the factorial gadget.

\begin{lemma}\label{L:l:sub}
$\Sone$ proves that $\SUB(\alpha,\beta)$ (with all its $\POW$ conditions guarded by $(V,W)$ and $|W|<V$)
implies $\alpha\incl\beta$; and that if $\alpha\incl\beta$, it has a solution whose bases and exponents have
length polynomial in $|\beta|$, independent of $V,W$.
\end{lemma}

\begin{proof}
\emph{Structure of $M$.} $U$ is small. $M\mid\binom{T'}U$ and $U!\binom{T'}U=\prod_{i<U}(T'-i)$; with
$m_i=\gcd(M,T'-i)$ we get $M\mid\prod m_i$; for $i\ne j$, $\gcd(m_i,m_j)$ divides $i-j$, hence $U!$, and $M$, so
it is $1$; hence $M=\prod_{i<U}m_i$. Each $m_i$ divides $i+U$, so it is small; a divisor $d$ of $M$ with
$1<d\le U$ would divide $U!$; so $m_i>1$ forces $m_i=i+U$ and $m_i$ prime. Thus $M$ is a product of a small set
$\mathcal P$ of distinct primes in $(U,2U)$, and the argument of \S\ref{K:ss:incl}(A),(B) goes through with
$p\in\mathcal P$; numbers that agree modulo $p^e$ for all $p\in\mathcal P$ agree modulo $M^e$.

\emph{Rows and sums.} For $p\in\mathcal P$ and $Q\mid\binom TU$, $T\equiv i\pmod{p^{2k}}$ for exactly one $i<U$,
and $j!\binom Tj\equiv j!\binom ij$ with $j!$ a unit, so $E\equiv2^{i_p}$. Lemma~\ref{K:l:sum} is an
argument about the small family $\mathcal P$, the Chinese remainder theorem for it (from B\'ezout) and
Bernoulli's inequality for small exponents; each step is a length induction.

\emph{Counting.} From $\sum_{p\in\mathcal P}2^{i_p}=2^n-1$ with $|\mathcal P|=n$: let
$c_j=\#\{p:i_p=j\}$, $d_0=c_0$, $d_{j+1}=c_{j+1}+\lfloor d_j/2\rfloor$. By induction on $j$, $d_j$ is odd for
$j<n$, and $n=\sum_jc_j\ge d_{n-1}+\sum_{j<n-1}(d_j+1)/2\ge n$; so $c_j=1$ for $j<n$ and $c_j=0$ otherwise.
The idempotents are then the bits, as in \S\ref{K:ss:incl}(D).

\emph{Completeness.} Chebyshev's bound needed in \S\ref{K:ss:incl} is proved in $\Sone$ for small numbers:
with $m=2^J$, $J=2|n|+8$, the inequalities $4^m\le2m\binom{2m}m$ and ``the $p$-part of $\binom{2m}m$ is at most
$2m$'' (Legendre's formula, by induction on $m$) show that some $U=2^j\le m$ has $n$ primes in $(U,2U)$. The
rest is the Chinese remainder theorem for $n$ small moduli.
\end{proof}

\emph{Machines.} Let $\varphi(x)\in\Sigma^b_1$. By formalised Cook--Levin \cite{Buss86,Krajicek95} there are a
one-tape nondeterministic machine $\mathfrak N$ and a polynomial $\varsigma$ such that, with
$S=\varsigma(|x|)$, $\Sone(\PV)$ proves that $\varphi(x)$ holds iff there are words $X_\sigma<2^{S^2}$
satisfying the finitely many inclusion and disjointness conditions of \S\ref{K:ss:mach}. These are
conditions on words of $O(S^2)$ bits, and the constants $2^S$, $2^{S^2}$, $(2^{S^2}-1)/(2^S-1)$ and $|x|$ are
given by $\POW$ conditions ($z=|x|$ iff $x=z=0$ or $\POW(2,z,u)\wedge u\le2x<2u$). The Diophantine system
$G(x,V,W,\bar w)=0$ is the conjunction of these $\POW$ and $\SUB$ conditions, all with one guard $(V,W)$.
By Lemma~\ref{L:l:sub} and the soundness of $\POW$:
\begin{enumerate}
\item[(S)] $\Sone\vdash G(x,V,W,\bar w)=0\wedge|W|<V\to\varphi(x)$, for unknowns $\bar w$ of any size;
\item[(E)] there is a polynomial $\Lambda$ with $\Sone\vdash\varphi(x)\wedge|W|\ge\Lambda(|x|)(|V|+1)\to
\exists\bar w\ G=0$, the $\bar w$ of length polynomial in $|x|,|V|$.
\end{enumerate}

\begin{proof}[Proof of the bounded form]
Add the equation $V=x+\kappa$; $W$ stays an unconstrained unknown. If $\varphi(x)$, take
$W=2^{\Lambda(|x|)(|V|+1)}$; then (E) gives a solution all of whose unknowns have length $\le\pi(|x|)$ for a polynomial $\pi$ that
does not depend on $\kappa$ (the honest lengths depend on $\kappa$ only through $|\kappa|$, which we absorb
by taking $\kappa=2^{k}$ and bounding $|x+\kappa|\le|x|+k+1$). Choose a term $\tau$ with
$\pi(|y|)<|\tau(y)|\le\pi'(|y|)$, then $\kappa$ so large that $\Sone\vdash y\ge\kappa\to\pi'(|y|)<y$, and set
$t(x)=\tau(x+\kappa)$. Soundness: if all unknowns are $\le t(x)$, then $|W|\le|t(x)|\le\pi'(|x+\kappa|)<x+\kappa=V$,
and (S) applies.
\end{proof}
\subsection{A window without long solutions, in \texorpdfstring{$\Sone$}{S12}}\label{L:ss:window}

For the unbounded form of Theorem~\ref{L:t:A} the guard $|W|<V$ must follow from equations. Yu's height
window \cite[Lemma~A.2]{YuNPD} rests on canonical heights on $37a1$, which are not available in $\Sone$. We
use instead the window of Lemma~\ref{K:l:window} on the curve $t^2=s^4-2d^4$ and prove it in $\Sone$. Let $\mathcal D(V,W,\bar r)$ be the system, in natural unknowns,
\begin{align*}
&s^4=t^2+2d^4,\qquad \alpha s=\beta d+1,\qquad \alpha's'=\beta'd'+1,\qquad Vs\le s'\le15Vs,\\
&\mathcal X^4+\mathcal Y^4+\mathcal Z^4=2(\mathcal X^2\mathcal Y^2+\mathcal Y^2\mathcal Z^2+\mathcal Z^2\mathcal X^2),\\
&\mathcal X=7dss',\ \mathcal Y=6ts',\ \mathcal Z=d'(9s^2+8d^2),
\end{align*}
with $W=s$.

\begin{lemma}[window]\label{L:l:window}
$\Sone$ proves: for every $V\ge1$ there are $W,\bar r$ with $\mathcal D(V,W,\bar r)$, and every solution, of
any size, satisfies $|V|^2/32\le|W|\le(|V|+2)^2$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{K:l:window} step by step ($G=(2/3,7/9)$ is the point used there, unrelated to the system $G$ of \S\ref{L:ss:A}) and say, for each step, what it uses in $\Sone$. Only two
principles are used besides $\mathrm{BASIC}$ and the facts (F1), (F2) listed in \S\ref{L:ss:A}:

\emph{(I) Identities.} A polynomial identity in $\ZZ[\bar x]$, possibly modulo finitely many polynomial equations
$h_1=\dots=h_r=0$, is used only in the form $f=\sum_ic_ih_i$ with explicit $c_i\in\ZZ[\bar x]$; integers are pairs of natural
numbers, and such an identity is proved in $\mathrm{BASIC}$ by expanding both sides, a fixed finite computation.

\emph{(II) Length induction.} Every induction below has the form $\psi(0)\wedge\forall i<n\,(\psi(i)\to\psi(i+1))\to\psi(n)$ with
$\psi$ a polynomial-time predicate (so $\Delta^b_1$ in $\Sone(\PV)$, which is conservative over $\Sone$) and $n\le|\tau|$ for an
$\LBA$-term $\tau$ in the parameters. This is $\Sigma^b_1$-$\mathrm{LIND}$, an axiom scheme of $\Sone$ (apply it with $x=\tau$).
In each case $n$ is a \emph{length}: the number of descent steps is $||s||$, the number of multiples of $G$ is at most
$4|s|$ or $|V|$, and the exponents are at most $2^{||s||}\le2|s|$. No induction runs up to a value such as $s$ itself; this is
why $\Sone$, not $\Tone$, suffices.

\emph{The group law.} Let $\bar a$ be the six coordinates of three points of $J$ and $h_1,h_2,h_3$ their curve equations
$w_i^2-1+2z_i^4$. Closure (the sum lies on $J$), commutativity, the formulas for $-S$ and $S+T$, and associativity become, after
multiplying by powers of the denominators $\Delta\ge1$, polynomial identities $f=0$ that hold on $J^3(\RR)$. The ideal
$(h_1,h_2,h_3)\subseteq\QQ[\bar a]$ is prime, because $J$ is geometrically integral, so the ideal is that of the
irreducible variety $J^3$, on which $J^3(\RR)$ is Zariski dense; so $f=\sum c_ih_i$ with $c_i\in\QQ[\bar a]$, and multiplying
by a common denominator gives an identity of type (I). These finitely many identities are proved once in $\Sone$. For a
point with rational coordinates in a model, the representation $(d/s,t/s^2)$ with $\gcd(s,d)=1$ exists by the
extended Euclidean algorithm (F1): a rational number whose square is an integer is an integer, by B\'ezout. The parity and
coprimality facts (modulo $16$) are finite case distinctions. So the arithmetic of rational points of $J$ is available, with
numerators and denominators of any size, and $\approx$ is defined as in \S\ref{s:npd}.

\emph{Step 1} is an argument about the fixed point $G$ and one triple $S$: the formula for $z(S\pm G)$ and $n_+n_-=-F(4s^2-9d^2)$
are identities of type (I); $F\mid g_+g_-$, $\gcd(g_+,g_-)\mid\gcd(7d,3t)\mid21$ and $\operatorname{lcm}(g_+,g_-)\mid F$
use only B\'ezout; $7\nmid F$ is a case distinction on $(s,d)\bmod7$. No induction is used.

\emph{Step 2.} The map $N\mapsto NG$ ($N\le n$, $n$ small) is a $\PV$ function: $NG$ is computed by $N$ additions, with each coordinate truncated at $4N^2+4$ bits; by the
bounds being proved no truncation occurs, since $s_N<2^{2N^2}$, $|d_N|<s_N$, $|t_N|<s_N^2$. The statement ``$NG$ is a triple, $(N+1)G=NG+G$,
$(N-1)G=NG-G$, $3^{N+1}\le s_{N+1}/s_N\le3\cdot15^N$ and $3^{N(N+1)/2}\le s_N\le3^N15^{N(N-1)/2}$'' is polynomial time in $N$
and is proved by (II) on $N\le n$, using Step~1 and associativity. Likewise $(2N)G=2(NG)$ and $(2N+1)G=2(NG)+G$ by (II) on
$N$.

\emph{Step 3.} One descent step $S\mapsto(X',\delta)$ is a $\PV$ function: $e=d/2$; the halves of $s^2\mp t$; the fourth roots
$m=\gcd(\alpha,e)$, $n=\gcd(\beta,e)$ of the odd half $\alpha$ and of $\beta=(\text{even half})/8$; then $u,v$ similarly; the sign
$\varepsilon$; and $X'$ as in the two cases, reduced by the Euclidean algorithm. Its correctness uses: (i) \emph{if
$\alpha\beta=c^2$ with $\gcd(\alpha,\beta)=1$, then $\alpha=\gcd(\alpha,c)^2$}, which follows from B\'ezout as
$\gcd(\alpha,c)^2=\gcd(\alpha^2,c^2)=\gcd(\alpha^2,\alpha\beta)=\alpha\gcd(\alpha,\beta)=\alpha$ (here $\gcd(x,y)^2=\gcd(x^2,y^2)$ is
proved by writing $x=gx_1$, $y=gy_1$ and cubing a B\'ezout relation $\lambda x_1+\mu y_1=1$); applied twice it gives the
statement for fourth powers, with roots computed as gcds; (ii) the identities of the case $\varepsilon=-1$ displayed in the
proof of Lemma~\ref{K:l:window}, which are of type (I) in $\ZZ[u,v,m]$ modulo $m^2-2v^4+u^4$ (substitute $a=u^2$, $b=v^2$,
$p=uv$; then $p^2=ab$ holds identically); (iii) the doubling formula and the identity $3s-(a+2b)^2=2(u^2-v^2)^2$.

\emph{Iteration.} Let $k=||s||$ and $S_0=S$, $S_{i+1}=S_i^\circ$ (stopping at a triple $\approx O$). The sequence $(S_i)_{i\le k}$ is
a $\PV$ function of $S$, since $s(S_{i+1})\le s(S_i)$ and $d,t$ are bounded by $s,s^2$. By (II) on $i\le k$,
$s(S_i)^{2^i}\le3^{2^i-1}s$; here $2^i\le2^k\le2|s|$, so these powers exist. At $i=k$ this gives $s(S_k)\le5$, and the triples with
$s\le5$ are found by a finite check. Going back, put $N_k\in\{0,1\}$ and $N_i=|2\epsilon_iN_{i+1}+\delta_i|$, where $S_{i+1}=\epsilon_iN_{i+1}G+\tau_i$ ($\epsilon_i=\pm1$, $\tau_i\in\{O,T\}$), so $N_i<2^{k-i+1}\le4|s|$; the
statement ``$S_{k-r}\approx N_{k-r}G$'' is polynomial time and is proved by (II) on $r\le k$, using Step~2 and the compatibility
of $\approx$ with doubling and with adding $G$ (identities of type (I)). So every triple is $\approx NG$ with $N<4|s|$.

\emph{Step 4 and the bounds.} The Heron factorisation is an identity of type (I). Given a solution, Step~3 gives $N<4|s|$ with
$S\approx NG$, Step~2 gives $s_N$, $s_{N\pm1}$ and their bounds, and the comparison $s'=s_{N+1}$, $V\le r_N\le15V$ is as in
\S\ref{s:npd}. The inequalities between $N$, $|V|$ and $|W|$ are statements about small numbers ($N$, $|V|$, $|W|$ and powers
$2^{O(N^2)}$, $3^{O(N^2)}$, $15^{O(N)}$, all of polynomial length): $3^{N+1}\le15V$ and $V<2^{|V|}$ give
$N\le(|V|+2)/\sqrt2$, hence $|W|\le2N^2\le(|V|+2)^2$; $V\le3\cdot15^N<2^{4N+2}$ gives $|V|\le4N+2$, and
$W^4\ge3^{2N(N+1)}\ge2^{3N(N+1)}$ gives $|W|\ge\frac34N(N+1)\ge|V|^2/32$ (for $N=0$: $|V|\le2$, $|W|=1$).

\emph{Existence.} For $V\ge1$, the least $N$ with $s_{N+1}\ge Vs_N$ satisfies $N<|V|$, since $r_{|V|-1}\ge3^{|V|}>V$; it is found by
a bounded search over $N<|V|$ (a $\PV$ function, and its minimality is the least number principle for a polynomial-time
predicate on a small domain, from (II)). Then $(s_N,|d_N|,|t_N|,s_{N+1},|d_{N+1}|)$ with the B\'ezout coefficients solves
$\mathcal D(V,s_N,\bar r)$, by Step~1 and minimality as in \S\ref{s:npd}.
\end{proof}

Read in $\NN$, the proof is that of Lemma~\ref{K:l:window}; the point of the present lemma is that a model of $\Sone$
cannot contain a nonstandard solution of $\mathcal D(V,W,\bar r)$ with $|W|$ larger than $(|V|+2)^2$, because the descent
from such a solution to $O$ or $G$ has only $||W||$ steps.

\begin{proof}[Proof of the unbounded form of Theorem~\ref{L:t:A}]
Add $\mathcal D(V,W,\bar r)$ and $V\ge256$ to the system $G$ of \S\ref{L:ss:A}, with $V$ and $W$ unknown.
Soundness: by Lemma~\ref{L:l:window}, $|W|\le(|V|+2)^2<V-2$ for $V\ge256$ (a length induction), so the Pell
indices satisfy $j<|t|\le|W|<V$ and (S) applies. Existence: if $\varphi(x)$, choose $V\ge256$ with
$|V|\ge64(\Lambda(|x|)+1)$; Lemma~\ref{L:l:window} gives $W$ with
$|W|\ge|V|^2/32\ge2(\Lambda+1)|V|>\Lambda(|V|+1)$, and (E) gives $\bar w$.
\end{proof}

\begin{remark}[direct elimination]\label{L:r:packing}
Instead of formalised Cook--Levin one can represent $\Sigma^b_1$ formulas by induction on their structure;
a sharply bounded $\forall i\le|t|$ is eliminated by packing the $|t|+1$ instances as base-$2^\kappa$ digits of
words and checking sums digitwise and products on the diagonal of a product of two words written in bases
$X$ and $X^{m+1}$; existence uses $\Sigma^b_1$ replacement (F3). Each nesting level then needs its own guard
pair $(V_l,W_l)$, since with one guard the honest lengths would grow faster than $|V|^2$. This version avoids
the citation of Cook--Levin at the price of length.
\end{remark}

\subsection{Further remarks}\label{L:ss:further}

\begin{remark}[which inductions are used]\label{L:r:ind}
In the proof of Theorem~\ref{L:t:A} every induction is a length induction on a polynomial-time predicate:
Pell sequences and the descent (length $|t|$), the recursion for $f_T$ (length $|T|$), the Pad\'e
recurrences and the identities of Lemma~\ref{L:l:series} (length $N$), products, gcds and the Chinese remainder
theorem over small families, and Legendre's formula. No weak pigeonhole principle and nothing from $\Tone$ is
used. By the $\forall\Sigma^b_1$-conservativity of $\Sone$ over $\PV$ \cite{Buss86}, the soundness half (S),
a $\forall\Sigma^b_1$ statement, is already provable in $\PV$.
\end{remark}

\begin{remark}[lower theories]\label{L:r:lower}
Theories below $\Sone$, where multiplication need not be total, and true universal theories of function classes are treated in Subsection~\ref{L4:ss:weak}. Whether $IE_1+\Omega_1$ (induction for bounded existential formulas of $\LA$, plus $\Omega_1$) proves $\MRDP$ is open; Kaye's theorem \cite{Kaye90} answers it with exponential growth in place of $\Omega_1$.
\end{remark}

\begin{remark}[literature]\label{L:r:lit}
We could not read the full text of \cite{Pollett03}; what we attribute to it is taken from its published
abstract. Nor could we read \cite{Kol11} or \cite{Kaye90}; statements about Kaye's paper are
second-hand (\cite{CMY22}). To our knowledge Theorem~\ref{L:t:A}, the converse direction
Theorem~\ref{L:t:red}(a) and Corollaries~\ref{L:c:S12}--\ref{L:c:truth} are new; any such statement needed
$\NP=\mathsf D$, which was open before \cite{YuNPD}.
\end{remark}

\begin{question}\label{L:q:main}
Does $\Stwo$ (equivalently $\IDO+\Omega_1$) prove $\NP=\coNP$? A negative answer settles the question of
Gaifman and Dimitracopoulos for $x^{\log x}$ negatively. Does $\IDO+\forall x\exists y\,y=x^{\log\log x}$ prove
$\MRDP$?
\end{question}
\providecommand{\PH}{\mathsf{PH}}
\providecommand{\TCz}{\mathsf{TC}^0}
\providecommand{\ACz}{\mathsf{AC}^0}
\providecommand{\FAC}{\mathrm{FAC}^0}
\providecommand{\FTC}{\mathrm{FTC}^0}
\providecommand{\FP}{\mathsf{FP}}
\providecommand{\LinH}{\mathsf{LinH}}
\providecommand{\NTISP}{\mathsf{NTISP}}
\providecommand{\NTIME}{\mathsf{NTIME}}
\providecommand{\MRDP}{\mathrm{MRDP}}
\providecommand{\Sone}{S^1_2}
\providecommand{\Tone}{T^1_2}
\providecommand{\LA}{L_{\mathrm{A}}}
\providecommand{\LBA}{L_{\mathrm{BA}}}
\providecommand{\Stwo}{S_2}
\providecommand{\PV}{\mathrm{PV}}
\providecommand{\IDO}{I\Delta_0}
\providecommand{\Th}{\mathrm{Th}}
\providecommand{\Dlin}{\mathsf D_{\mathrm{lin}}}
\providecommand{\Par}{\mathrm{Par}}
\providecommand{\VTC}{V\!TC^0}

\subsection{The weak end: universal theories, open induction, small growth}\label{L4:ss:weak}

This subsection treats the theories announced in Remark~\ref{L:r:lower}, with proofs or with
sketches labelled as such. Throughout, for a theory $T$ whose language contains $\LA$, ``$T$ proves $\MRDP$''
means Definition~\ref{L:d:stmts}(1) for the $\Delta_0$ formulas of $\LA$ only; $n$ is the total binary length of
the inputs, and $\Th_\forall(\cdot)$ denotes the set of universal sentences true in $\NN$.

\subsubsection{A dictionary for universal theories}

Let $C$ be a set of functions $\NN^k\to\NN$ ($k\ge0$) containing the projections, $0,1,+,\cdot,\dot-$ and closed
under composition; $L_C$ has a symbol for each $f\in C$ and $\le$; $T_C:=\Th_\forall(\NN;L_C)$; $C_{\mathrm{dec}}$ is
the set of relations whose characteristic function lies in $C$. We use Herbrand's theorem for universal
theories \cite{HP93}: if $T$ is universal and $T\vdash\forall\bar x\exists\bar y\,\theta$ with $\theta$ open, then
$T\vdash\forall\bar x\bigvee_{j\le r}\theta(\bar x,\bar t_j(\bar x))$ for some terms $\bar t_j$. With
$\mathrm{eq}(a,b)=1\dot-((a\dot-b)+(b\dot-a))$, the function $\sum_j\bar t_j c_j\prod_{i<j}(1\dot-c_i)$ selects the
first $\bar t_j$ with $c_j=1$; it lies in $C$ when the $c_j$ do.

\begin{theorem}[dictionary]\label{L4:t:dict}
$T_C$ proves $\MRDP$ if and only if
(a) for every $\Delta_0$ formula $\varphi(\bar x)$ there are $p,q$ and $\bar g\in C$ with, in $\NN$,
$\varphi\leftrightarrow\exists\bar y\,p=q$ and $\varphi(\bar x)\to p(\bar x,\bar g(\bar x))=q(\bar x,\bar g(\bar x))$; and
(b) for every $\Delta_0$ formula $\theta(\bar x,v)$ and $\LA$-term $s$ there is $m\in C$ with, in $\NN$,
$\exists v\le s\,\theta\to m(\bar x)\le s\wedge\theta(\bar x,m(\bar x))$.
\end{theorem}

\begin{proof}
$\Rightarrow$(a): $T_C\vdash\varphi\leftrightarrow\exists\bar y\,p=q$ and $\neg\varphi\leftrightarrow\exists\bar y'\,p'=q'$,
so $T_C\vdash\forall\bar x\exists\bar y\bar y'(p=q\vee p'=q')$. Let $(\bar y_j,\bar y'_j)$ be Herbrand terms and
$\bar g$ select the first $\bar y_j$ with $\mathrm{eq}(p(\bar x,\bar y_j),q(\bar x,\bar y_j))=1$. As $\NN\models T_C$,
if $\varphi(\bar x)$ then no $\bar y'$ solves $p'=q'$, so some $\bar y_j$ solves $p=q$, and so does $\bar g$.
$\Rightarrow$(b): apply the same argument to $T_C\vdash\forall\bar x\exists v\bar y\bar z\,[p''(\bar x,\bar z)=q''
\vee(v\le s\wedge p_\theta(\bar x,v,\bar y)=q_\theta)]$, where $p''=q''$ defines $\neg\exists v\le s\,\theta$.

$\Leftarrow$: fix triples $(p_\psi,q_\psi,\bar g_\psi)$ by (a) and put $D_\psi=\exists\bar y\,p_\psi=q_\psi$. We show
$T_C\vdash\psi\leftrightarrow D_\psi$ by induction on $\psi$; each sentence quoted is universal and true, hence
in $T_C$. Atomic $\psi$: ``$\psi\to p_\psi(\bar x,\bar g_\psi)=q_\psi(\bar x,\bar g_\psi)$'' and
``$p_\psi(\bar x,\bar y)=q_\psi(\bar x,\bar y)\to\psi$''. $\psi=\neg\chi$: ``not both $p_\chi(\bar x,\bar y)=q_\chi$ and
$p_\psi(\bar x,\bar y')=q_\psi$'' and ``$p_\chi(\bar x,\bar g_\chi)=q_\chi\vee p_\psi(\bar x,\bar g_\psi)=q_\psi$'',
so $D_\psi\leftrightarrow\neg D_\chi\leftrightarrow\neg\chi$. $\psi=\chi\wedge\chi'$: ``$p_\psi(\bar x,\bar y)=q_\psi\to$ both
$p_\chi(\bar x,\bar g_\chi)=q_\chi$ and $p_{\chi'}(\bar x,\bar g_{\chi'})=q_{\chi'}$'' and the converse with $\bar y,\bar y'$
free and $\bar g_\psi$ on the right. $\psi=\exists v\le s\,\theta$: ``$p_\psi(\bar x,\bar y)=q_\psi\to m\le s\wedge
p_\theta(\bar x,m,\bar g_\theta(\bar x,m))=q_\theta$'' and ``$v\le s\wedge p_\theta(\bar x,v,\bar y)=q_\theta\to
p_\psi(\bar x,\bar g_\psi)=q_\psi$'', with the induction hypothesis for $\theta$.
\end{proof}

Call $C$ \emph{bit-closed with polynomial growth} if $|f(\bar x)|\le n^{O(1)}$ for $f\in C$ and every function of
polynomial growth whose bit relation lies in $C_{\mathrm{dec}}$ belongs to $C$. $\FP$, $\mathrm{FL}$, uniform
$\FTC$ and non-uniform $\FTC$ (written $\FTC/\mathrm{poly}$) are of this kind.

\begin{theorem}\label{L4:t:bit}
Let $C$ be bit-closed with polynomial growth and contain $x\#y$. Then $T_C$ proves $\MRDP$ iff
$\PH\subseteq C_{\mathrm{dec}}$ and $\NP=\coNP$. If $C\subseteq\FP$, this holds iff $\NP\subseteq C_{\mathrm{dec}}$; in
particular $T_{\FP}$ proves $\MRDP$ iff $\PP=\NP$.
\end{theorem}

\begin{proof}
$\Rightarrow$. By Theorem~\ref{L4:t:dict}(a) for $\varphi$ and $\neg\varphi$, $\chi_\varphi=\mathrm{eq}(p(\bar x,\bar g),
q(\bar x,\bar g))\in C$, and $\varphi$, $\neg\varphi$ have Diophantine definitions with witnesses of polynomial
length; so the $\Delta_0$ sets, i.e.\ the sets in the linear time hierarchy $\LinH$ \cite{Bennett62,Wrathall78},
lie in $C_{\mathrm{dec}}\cap\NP\cap\coNP$. For $X\in\Sigma^p_k$ decided in time $n^c$, iterating $\#$ gives
$E(x)=2^{N(x)}\in C$ with $N(x)\ge n^c$ a polynomial in $n$; the set $X'$ of numbers $2^{N(x)}(2x+1)$ with
$x\in X$ is in $\Sigma_k\mathrm{TIME}(O(n))\subseteq\LinH$, and $x\in X\iff E(x)(2x+1)\in X'$. Hence $\PH\subseteq
C_{\mathrm{dec}}$ and $\PH\subseteq\NP$.
$\Leftarrow$. Then $\FP\subseteq C$, and every function of polynomial growth with bit relation in $\PH$ lies in $C$.
(b) of Theorem~\ref{L4:t:dict}: the least witness $v\le s$ (or $0$) has polynomial growth and bit relation in
$\PH$. (a): as $\PH=\NP$, $\varphi$ is defined in $\NN$ by some $\exists w\,\chi(\bar x,w)$ with
$\chi(\bar x,w):=w\le t(\bar x)\wedge R(\bar x,w)$, where $t$ is an $\LBA$-term and $R$ is a polynomial-time
predicate written as a $\Delta^b_1$ formula of $\Sone(\PV)$. Theorem~\ref{L:t:A} (both forms, with $(\bar x,w)$
paired into one variable) gives $p',q'$ and a term $t'$ with $\Sone\vdash\chi\leftrightarrow\exists\bar y\,p'=q'$ and
$\Sone\vdash\chi\to\exists\bar y\le t'\,p'=q'$; so $\varphi\leftrightarrow\exists w\,\bar y\,p'(\bar x,w,\bar y)=
q'(\bar x,w,\bar y)$ in $\NN$, and Buss's witnessing theorem \cite{Buss86} gives $h\in\PV$ with
$\chi\to p'(\bar x,w,h(\bar x,w))=q'(\bar x,w,h(\bar x,w))$ in $\NN$. With $W(\bar x)$ the least $w$ with
$\chi(\bar x,w)$ (or $0$), the witness $(W,h(\bar x,W))$ has polynomial growth and bit relation in $\PH$, hence lies
in $C$. If $C\subseteq\FP$, $\NP\subseteq C_{\mathrm{dec}}$ forces $\PP=\NP=\PH$ and conversely.
\end{proof}

So $T_{\mathrm{FL}}$ proves $\MRDP$ iff $\NP\subseteq\mathsf L$, and $T_{\FTC}$ iff $\NP\subseteq\TCz$ (uniform).

\subsubsection{Open induction with \texorpdfstring{$\#$}{\#}}

Let $L$ consist of $\le$, symbols for the (DLOGTIME-uniform) $\FAC$ functions, which include $\#$, $|x|$,
$\lfloor x/2^y\rfloor$ and bit extraction, and $\cdot$. Let $T_L=\mathrm{IOpen}(L)+\Th_\forall(\NN;L)$.

\begin{lemma}[breakpoint search]\label{L4:l:break}
For every $f\in\FP$ there are an open $L$-formula $\mathrm{Tab}_f(\bar x,u)$ and an $L$-term $\mathrm{Out}_f$ such that in
$\NN$, $\mathrm{Tab}_f(\bar x,u)\leftrightarrow u=\tau_f(\bar x)$ and $\mathrm{Out}_f(\bar x,\tau_f(\bar x))=f(\bar x)$, and
$T_L\vdash\forall\bar x\exists u\,\mathrm{Tab}_f(\bar x,u)$.
\end{lemma}

\begin{proof}
Let $\tau=\tau_f(\bar x)$ be the computation tableau of a fixed machine for $f$, a string of $N=N(\bar x)$ bits
(a polynomial in $n$), row by row, read as a number with position $0$ the most significant bit. The
$\ACz$ predicate $\mathrm{Loc}(\bar x,u,j)$ says that position $j$ of $u$ is the value prescribed by the
transition rule from $\bar x$ and the previous row of $u$; it depends only on positions $\le j$. Let
$e(\bar x,u)$ be the least $j<N$ with $\neg\mathrm{Loc}$, or $N$; $e\in\FAC$. Put $\theta(\bar x,u):\iff u<2^N\wedge
(e=N\vee\text{position }e\text{ of }u\text{ is }0)$. Then $\theta(\bar x,u)\leftrightarrow u\le\tau$ in $\NN$: if
$u<2^N$, $u\ne\tau$, and $j_0$ is the first position where they differ, then $\mathrm{Loc}$ holds below $j_0$
and fails at $j_0$ (the previous row agrees with $\tau$), so $e=j_0$, and $u<\tau$ iff $u$ has $0$ there.
$\theta(\bar x,0)$ and $\neg\theta(\bar x,2^N)$ are true universal sentences, and open induction gives $u$ with
$\theta(u)\wedge\neg\theta(u+1)$; put $\mathrm{Tab}_f:=\theta(u)\wedge\neg\theta(u+1)$.
\end{proof}

\begin{proposition}\label{L4:p:iopen}
$T_L$ and $T_{\FP}$ prove the same $L$-sentences. Hence $\mathrm{IOpen}(L)+\Th_\forall(\NN;L)$ proves $\MRDP$ iff
$\PP=\NP$.
\end{proposition}

\begin{proof}
$T_L\subseteq T_{\FP}$: an instance of open induction follows from the true universal sentence
$\theta(0)\wedge\neg\theta(a)\to b<a\wedge\theta(b)\wedge\neg\theta(b+1)$, with $b(\bar x,a)$ found by binary search.
Conversely, define $f(\bar x)=y:\iff\exists u(\mathrm{Tab}_f\wedge\mathrm{Out}_f=y)$; existence holds by
Lemma~\ref{L4:l:break} and uniqueness is a true universal sentence. For a true universal $L_{\FP}$-sentence
$\forall\bar x\,\psi$, let $H\in\FP$ list the values of all subterms of $\psi$. The true universal $L$-sentences
``$\mathrm{Tab}_H(\bar x,u)\to\psi^*$'', with each maximal term replaced by its extraction from $u$, and, for each
subterm $t=f(t_1,\dots,t_k)$, ``$\mathrm{Tab}_H(\bar x,u)\wedge\mathrm{Tab}_f(\mathrm{Out}_{H,t_1}(\bar x,u),\dots,v)\to
\mathrm{Out}_f(\ldots,v)=\mathrm{Out}_{H,t}(\bar x,u)$'' give $\psi$ in the definitional extension of $T_L$, which is
conservative. Now apply Theorem~\ref{L4:t:bit} to $C=\FP$.
\end{proof}

So the condition is not $\NP\subseteq\TCz$: open induction on one $\ACz$ predicate already yields every
polynomial-time function. ($\VTC$ proves $\mathrm{IOpen}$ for $\{+,\cdot,\le\}$, for binary numbers coded as strings:
$\VTC+\mathrm{IMUL}$ does \cite{Jerabek15}, and $\VTC$ proves $\mathrm{IMUL}$ \cite{Jerabek22};
Lemma~\ref{L4:l:break} uses bit extraction, which that language lacks.)

\subsubsection{Multiplication as a relation: an unconditional theorem}

Let $\FAC$ now be the non-uniform class: functions of polynomial growth whose bits are computed by
polynomial-size constant-depth circuits. It contains $0,1,+,\dot-,\#,|x|,\lfloor x/2^y\rfloor$, and $x\cdot y$ for
$|y|\le(\log n)^{O(1)}$ (iterated addition of polylogarithmically many numbers is in $\ACz$ \cite{Vollmer99}).
Let $L_M$ consist of $\le$, symbols for $\FAC$, and a ternary relation $M$ interpreted by $xy=z$; let
$T_M=\Th_\forall(\NN;L_M)$. Polynomial equations are read as existential $L_M$ formulas (each product an
$M$-atom with a new variable), and a $\Delta_0$ formula of $\LA$ is read as an $L_M$ formula in the same way; for
$T\supseteq T_M$, ``$T$ proves $\MRDP$'' means that for each such formula $\varphi$ there are $p,q$ with
$T\vdash\varphi\leftrightarrow\exists\bar y\,p=q$, both sides so read. $T_M$ contains every true universal fact about the graph of multiplication
and every $\forall\exists$ sentence with an $\FAC$ Skolem function, but not the totality of $\cdot$.

\begin{lemma}\label{L4:l:F}
If $f:\{0,1\}^m\to\QQ$ is nonzero and vanishes on all points of odd weight (or of even weight), then its
multilinear degree is at least $m/2$.
\end{lemma}

\begin{proof}
In the basis $\chi_S(y)=\prod_{i\in S}(1-2y_i)$, the degree is $\max\{|S|:\hat f(S)\ne0\}$. With
$\chi=\chi_{[m]}=(-1)^{|y|}$ we have $f\chi=\pm f$ on the cube and $\chi_S\chi=\chi_{[m]\setminus S}$, so
$\hat f([m]\setminus S)=\pm\hat f(S)$; both $|S|$ and $m-|S|$ occur in the support.
\end{proof}

\begin{lemma}\label{L4:l:P}
Let $E_1,\dots,E_r\in\QQ[y_1,\dots,y_m]$ have degree $\le d$, and suppose that the parity of $|y|$ on $\{0,1\}^m$ is
a function of $Z(y)=\{i:E_i(y)=0\}$. Then $rd\ge m/2$.
\end{lemma}

\begin{proof}
Let $A$ be inclusion-minimal among the sets $Z(y)$, and $P_A=\prod_{i\notin A}E_i$. If $P_A(y)\ne0$ then
$Z(y)\subseteq A$, so $Z(y)=A$; and $P_A\ne0$ on $\{y:Z(y)=A\}\ne\emptyset$. So $P_A$ is nonzero on the cube and
vanishes on all points of one parity; by Lemma~\ref{L4:l:F}, $m/2\le\deg P_A\le rd$.
\end{proof}

\begin{theorem}\label{L4:t:ac0}
Let $\Par(x)$ be any $L_M$ formula defining in $\NN$ the numbers with an odd number of $1$-bits. There are no open
$L_M$ formulas $\psi,\psi'$ with $T_M\vdash\Par(x)\leftrightarrow\exists\bar w\,\psi$ and
$T_M\vdash\neg\Par(x)\leftrightarrow\exists\bar w\,\psi'$. In particular $T_M$ does not prove $\MRDP$.
\end{theorem}

\begin{proof}
Otherwise $T_M\vdash\forall x\exists\bar w(\psi\vee\psi')$, and Herbrand gives $\FAC$ terms $\bar t_j$. As
$\NN\models T_M$, $\Par(x)$ holds iff $\bigvee_j\psi(x,\bar t_j(x))$. This is a fixed Boolean combination of $r_0$
atoms $s\le s'$, $s=s'$ ($\ACz$ predicates of $x$) and $r$ atoms $M(s_1,s_2,s_3)$, i.e.\ $E_i(x):=s_1s_2-s_3=0$,
with $s_l\in\FAC$. Restrict to $x=2^\ell+\sum_{i<\ell}z_i2^i$, $z\in\{0,1\}^\ell$. All output bits of the functions
involved are computed by at most $n^{c}$ circuits of size $n^c$ and depth $d_0$. By the switching lemma
\cite{Ajtai83,FSS84,Hastad86} there are $k$ and $\beta>0$ such that, for large $n$, a restriction leaves
$m\ge n^\beta$ variables free and makes each of these circuits a decision tree of depth $\le k$. Then each
$s_l=\sum_a2^a\,\mathrm{bit}_a(s_l)$ is an integer polynomial of degree $\le k$, and $\deg E_i\le2k$. Fixing the
$\le k$ variables on one path of the tree of each $\ACz$ atom makes it constant and leaves
$m'\ge n^\beta-r_0k$ variables. On the remaining cube the parity of $z$ is a function of the zero pattern of
$E_1,\dots,E_r$, and Lemma~\ref{L4:l:P} gives $2kr\ge m'/2$, false for large $n$. Since $\MRDP$ would give
Diophantine definitions of $\Par$ and $\neg\Par$, i.e.\ formulas of this form, $T_M\nvdash\MRDP$.
\end{proof}

The proof allows up to $n^{\beta'}$ unnested product checks. For $r=0$ it is the statement $\mathrm{parity}\notin
\ACz$; we claim no novelty for the circuit part beyond Lemma~\ref{L4:l:P}.

\begin{proposition}[the boundary]\label{L4:p:wall}
For a function $\ell$ let $\mathrm{Tot}_\ell$ be $\forall x,y,z\,(|y|\le\ell(|z|)\to\exists w\,M(x,y,w))$.
\begin{enumerate}
\item If $\ell(m)=(\log m)^{O(1)}$, then $T_M\vdash\mathrm{Tot}_\ell$, so Theorem~\ref{L4:t:ac0} applies to
$T_M+\mathrm{Tot}_\ell$.
\item If $\ell(m)=\lfloor m^{1/k}\rfloor$ for some $k\ge1$, then $T_M+\mathrm{Tot}_\ell$ proves the totality of
$\cdot$, and it proves $\MRDP$ iff $\NP=\coNP$ and $\NP\subseteq\TCz/\mathrm{poly}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The Skolem function ($x\cdot y$ if $|y|\le\ell(|z|)$, else $0$) is in $\FAC$.
(2) Take $z=y\#\cdots\#y$ ($k$ times); then $|z|\ge|y|^k$, a true universal fact, and $\mathrm{Tot}_\ell$ gives the
product. Let $C^*$ be the closure of $\FAC\cup\{\cdot\}$ under composition. With $\cdot$ total and $M$
functional, the definitional extension of $T_M+\mathrm{Tot}_\ell$ proves every true universal
$L_{C^*}$-sentence (name each product subterm by a variable with an $M$-hypothesis), so the two theories
prove the same $L_M$-sentences. $C^*=\FTC/\mathrm{poly}$: $\subseteq$ as multiplication is in $\TCz$
\cite{HAB02}; $\supseteq$ because a layer of majority gates is one product: for gates $g$ with inputs
$b_{g,0},\dots,b_{g,N-1}$ and $L=|N|+1$, the product of $\sum_g\sum_{i<N}b_{g,i}2^{(2gN+i)L}$ with
$\sum_{j<N}2^{jL}$ has $\sum_ib_{g,i}$ in block $2gN+N-1$ (blocks of other gates cannot reach it, and no block
exceeds $N<2^L$), and thresholds and wiring are $\ACz$. Theorem~\ref{L4:t:bit} for $C^*$ finishes, since
$\PH\subseteq\TCz/\mathrm{poly}$ together with $\NP=\coNP$ is the same as $\NP\subseteq\TCz/\mathrm{poly}$ together
with $\NP=\coNP$.
\end{proof}

\begin{remark}[sketches]\label{L4:r:mid}
(i) For $\ell=n^{o(1)}$ we expect $T_M+\mathrm{Tot}_\ell\nvdash\MRDP$ (H\aa stad's lemma for circuits of size
$2^{n^{o(1)}}$); not written out. (ii) With uniform $\FAC$, (2) should read ``iff $\NP\subseteq\TCz$''; the
uniformity of the closure is not checked here. (iii) The two-sorted analogue ($V^0$, a relation for
multiplication, comprehension for $M$-free $\Sigma^B_0$ formulas, all true universal sentences) should fall
under Theorem~\ref{L4:t:ac0} via $\overline{V^0}$ and its $\FAC$ witnessing \cite{CN10}; $\VTC$ proves
multiplication total, matching (2). (iv) Open: polynomially many product checks, and $\ACz[p]$.
\end{remark}

\subsubsection{Without \texorpdfstring{$\#$}{\#}: growth up to \texorpdfstring{$x^{\log\log x}$}{x\^{}(log log x)}}

Call $\lambda:\NN\to\NN$ \emph{admissible} if it is nondecreasing, $\lambda\ge2$, $\lambda(n)=n^{o(1)}$, and for each
$k$ there is $k'$ with $\lambda(n\lambda(n)^k)\le\lambda(n)^{k'}$ for large $n$ (e.g.\ $(\log n)^a$). Let $F_\lambda$ be
the functions with $|f(\bar x)|\le n\lambda(n)^{O(1)}$ whose bit relation is in $\NTISP(n^{O(1)},n^{1-\epsilon})$ for
some $\epsilon>0$ (nondeterministic multitape machines, read-only input, polynomial time, work space
$n^{1-\epsilon}$).

\begin{lemma}\label{L4:l:Flam}
$F_\lambda$ is closed under composition and contains $+,\dot-,\cdot,\lfloor x/y\rfloor$ and all logspace functions of
linear growth; for $\lambda=\log n$ it contains $x\mapsto x^{\lfloor\log_2\log_2x\rfloor}$. For $\bar g_j\in F_\lambda$
and polynomials $p,q$, the set of $\bar x$ with $\bigvee_jp(\bar x,\bar g_j(\bar x))=q(\bar x,\bar g_j(\bar x))$ and its
complement are in $\NTISP(n^{O(1)},n^{1-\epsilon})$ for some $\epsilon>0$.
\end{lemma}

\begin{proof}
For $f(\bar g(\bar x))$, run the verifier of $f$ on the input $\bar g(\bar x)$, of length $N\le n\lambda^k$, answering
each query ``bit $i$ of $g$'' by guessing $b$ and running the verifier of $g$ on $(\bar x,i,b)$ (only the correct $b$
has an accepting run). The space is $N^{1-\epsilon_f}+n^{1-\epsilon_g}+O(\log n)\le n^{1-\epsilon'}$, as
$N=n^{1+o(1)}$; growth follows from admissibility. Division and iterated multiplication are in logspace
\cite{HAB02}, which gives the members listed (the power has length $\le n\log n$). The second claim: compare
$p$ and $q$ bit by bit in logspace with the same bit queries.
\end{proof}

\begin{theorem}\label{L4:t:quasi}
Let $T$ be a theory in a language containing $\LA$, true in $\NN$, and suppose that whenever $T\vdash\forall\bar x\exists\bar y\,\theta$ with
$\theta$ open in $\LA$, there are $\bar g_1,\dots,\bar g_r\in F_\lambda$ with $\NN\models\forall\bar x\bigvee_j
\theta(\bar x,\bar g_j(\bar x))$. Then $T$ does not prove $\MRDP$. In particular $\Th_\forall(\NN;L_{F_\lambda})$ does
not prove $\MRDP$; for $\lambda=\log n$ this theory has a symbol for $x\mapsto x^{\lfloor\log_2\log_2x\rfloor}$
(read as $1$ for $x<2$) and all true universal sentences about it.
\end{theorem}

\begin{proof}
Suppose $T\vdash\MRDP$. \emph{Step 1.} For a $\Delta_0$ set $X$, as in Theorem~\ref{L4:t:dict}$\Rightarrow$(a),
$\bar x\in X$ iff $\bigvee_jp(\bar x,\bar g_j)=q(\bar x,\bar g_j)$ with $\bar g_j\in F_\lambda$. By
Lemma~\ref{L4:l:Flam}, $X\in\NTISP(n^{O(1)},n^{1-\epsilon_X})$; and $X\in\NTIME(n^{1+o(1)})$ by guessing a witness of
length $n\lambda^{O(1)}$ and checking it with fast multiplication \cite{SS71}.
\emph{Step 2.} $A=\{\langle\mathcal M,x,1^s\rangle:$ the two-tape nondeterministic machine $\mathcal M$ accepts $x$
within $\lfloor s/|\mathcal M|^2\rfloor$ steps$\}$ is in $\NTIME(O(n))\subseteq\LinH$, so it is $\Delta_0$
\cite{Bennett62,Wrathall78}, and by Step 1, $A\in\NTISP(n^a,n^{1-\epsilon})$ for fixed $a,\epsilon$.
\emph{Step 3.} Fix rational $0<\delta<\epsilon$ and $L\in\NTIME(n^{1+\delta})\setminus\NTIME(n^{1+\delta/2})$
\cite{Zak83}, accepted in time $cn^{1+\delta}$ by a two-tape machine \cite{BGW70}. Then $x\in L$ iff a padded
instance of length $O(n^{1+\delta})$, logspace computable from $x$, lies in $A$, so
$L\in\NTISP(n^{O(1)},n^{(1+\delta)(1-\epsilon)+o(1)})$ with $(1+\delta)(1-\epsilon)<1$.
\emph{Step 4.} By Nepomnja\v{s}\v{c}ij's theorem \cite{Nepom70}, $L\in\LinH$, so $L$ is $\Delta_0$, and Step 1 gives
$L\in\NTIME(n^{1+o(1)})\subseteq\NTIME(n^{1+\delta/2})$, a contradiction.
\end{proof}

This covers the growth in the second question of Gaifman and Dimitracopoulos (Question~\ref{L:q:main}),
not its induction. For $\IDO$ the exact condition is the following.

\begin{proposition}\label{L4:p:IDO}
Let $C_{\Delta_0}$ be the functions with $f(\bar x)\le(\max\bar x)^{O(1)}+O(1)$ and $\Delta_0$ bit relation, and let
$\Dlin$ be the class of sets $\{\bar x:\exists\bar y\le(\max\bar x)^c+c\ p=q\}$. Then
$\IDO+\Th_\forall(\NN;L_{C_{\Delta_0}})$ proves $\MRDP$ iff every $\Delta_0$ set is in $\Dlin$.
\end{proposition}

\begin{proof}
$C_{\Delta_0}$ is closed under composition (the graph of $g$ is $\Delta_0$ with a polynomial bound). Every
$\Delta_0$ formula is $T_{C_{\Delta_0}}$-equivalent to $\chi=1$ for its characteristic function (as in the proof of
Theorem~\ref{L4:t:dict}$\Leftarrow$, with least-witness functions), and the instance of $\Delta_0$ induction for
$\theta$ follows from the true universal sentence $\theta(0)\wedge\neg\theta(a)\to b<a\wedge\theta(b)\wedge
\neg\theta(b+1)$, $b$ the least breakpoint; so $\IDO\subseteq T_{C_{\Delta_0}}$ (with predecessor for $Q$).
$\Rightarrow$: Theorem~\ref{L4:t:dict}(a) gives witnesses of polynomial size. $\Leftarrow$: the least witness
$\bar y\le(\max\bar x)^c+c$ and the least $v$ in (b) lie in $C_{\Delta_0}$.
\end{proof}

\subsubsection{Bounded existential induction and \texorpdfstring{$\VTC$}{VTC0}}

$E_1$ formulas are $\exists\bar y\le\bar t\,\theta$ with $\theta$ open in $\LA$ (parameters allowed); $IE_1$ is
induction for them.

\begin{proposition}\label{L4:p:IE1}
(1) $\Sone+IE_1=\Tone$. (2) If $IE_1+\Omega_1$ proves $\MRDP$, then $\Stwo$ proves $\NP=\coNP$, and $\NP=\coNP$.
\end{proposition}

\begin{proof}
(1) $\supseteq$: $E_1$ formulas are $\Sigma^b_1$. $\subseteq$: let $\chi(u,\bar a)$ be $\Sigma^b_1$. By both forms
of Theorem~\ref{L:t:A}, applied with the polynomial pairing $J(u,v)=(u+v)^2+u$, there are $p,q$ and a term
$t$ with $\Sone\vdash\chi\leftrightarrow\exists\bar y\,p(u,\bar a,\bar y)=q(u,\bar a,\bar y)$ and
$\Sone\vdash\chi\to\exists\bar y\le t(u,\bar a)\,p=q$. $\LBA$-terms are monotone, so for $u\le a$,
$\Sone\vdash\chi\leftrightarrow\exists\bar y\le z\,p=q$ with the parameter $z=t(a,\bar a)$. Apply $IE_1$ to
$\exists\bar y\le z\,(u>a\vee p=q)$: it holds at $0$ if $\chi(0)$, and passes from $u$ to $u+1$ for $u<a$ by the
equivalence and trivially for $u\ge a$; at $u=a$ it gives $\chi(a)$. So $\Sigma^b_1$ induction holds.
(2) $IE_1+\Omega_1\subseteq\IDO+\Omega_1$; apply Theorem~\ref{L:t:red}, last clause and (c) with $T=\Stwo$.
\end{proof}

Whether $IE_1+\Omega_1$ contains $\Sone$ (and so equals $\Tone$ by (1)) is open to our knowledge; compare
Pollett's independence results for weak fragments of $E_1$ induction \cite{Pollett03}.

\begin{remark}[the bounded form in $\VTC$; sketch]\label{L4:r:vtc0}
$\VTC$ ($V^0$ plus counting \cite{CN10}) proves that iterated products exist with their
recursive definition, hence integer division \cite{Jerabek22}, and open induction for $\{+,\cdot,\le\}$
\cite{Jerabek15,Jerabek22}. We sketch why $\VTC$ proves the bounded form of Theorem~\ref{L:t:A}, hence the
budgeted equivalence of Section~\ref{s:npd} (Theorem~\ref{K:t:incl}) read with a bound. Two steps need
polynomial time in \S\ref{L:ss:A} and are replaced: the Pell descent becomes an index-by-size argument (the
largest $j\le|t|+1$ with $u_j\le s$ is found by $\Sigma^B_0$ maximisation, and a quadratic-form identity forces
$(s,t)=(u_j,u_{j+1})$), and Euclid's algorithm is replaced by B\'ezout witnesses supplied as unknowns, together with
inverses of small numbers, Hensel lifting $b\sum_{i<k}(Bz)^i$ and the Chinese remainder theorem for small
families. \emph{Iterated multiplication is used} (i) for the closed form $u_j=\sum_i(-1)^i\binom{j-1-i}{i}C^{j-1-2i}$
of the Pell sequence, (ii) for binomials $\binom T j=\prod_{i<j}(T-i)/j!$ of long $T$, whose integrality is proved
by counting multiples of prime powers, (iii) for products of units in the Chinese remainder theorem and the
products $\prod_{i<U}(U+i)$ used to identify the modulus as a product of primes in $(U,2U)$, and (iv) for the
common denominator $\prod_mP_m$ of the telescoped Pad\'e sums and the Kronecker powers in the power-series
gadget. The rest is length induction on $\TCz$ predicates. Checked against an earlier version of the proof
only, not against \S\ref{L:ss:A}; so no
theorem is stated. If the sketch is right, then $\VTC+IE_1=\Tone$ by the proof of Proposition~\ref{L4:p:IE1}(1).
\end{remark}
\providecommand{\Dcl}{\mathsf{D}}
\providecommand{\bl}{\ell}
\providecommand{\TCz}{\mathsf{TC}^0}
\providecommand{\NTIME}{\mathsf{NTIME}}
\providecommand{\BEX}{\mathrm{BEX}}
\providecommand{\BD}{\mathrm{BD}}
\providecommand{\Ot}{\widetilde O}
\providecommand{\SAT}{\mathrm{SAT}}
\providecommand{\leTp}{\le^{\mathrm p}_{\mathrm T}}
\providecommand{\lemp}{\le^{\mathrm p}_{\mathrm m}}
\providecommand{\eqmp}{\equiv^{\mathrm p}_{\mathrm m}}

\section{No dichotomy, witness exponents, and arithmetic with boundedly many operations}\label{s:dich}

This section collects three consequences of the point of view of Section~\ref{s:npd}, in which a Diophantine
problem is an $\NP$ problem whose certificate is a short integer zero. First, bounded existential problems do
not admit a dichotomy theorem of the Feder--Vardi type unless $\PP=\NP$
(\S\ref{M:ss:dich}). Second, the length of witnesses is an invariant with a gap at exponent~$1$ and an
unbounded range above it (\S\ref{M:ss:exp}). Third, the functions computed by a bounded number of integer
operations on polynomially long integers are exactly the (non-uniform) $\TCz$ functions
(\S\ref{M:ss:tc0}). Throughout, $\bl(x)$ is the bit length of an integer, $\lemp$ and $\leTp$ are
polynomial-time many-one and Turing reducibility, and $\eqmp$ is many-one equivalence.

\subsection{Bounded existential problems have no dichotomy}\label{M:ss:dich}

For a finite structure $\Gamma$ the constraint satisfaction problem $\mathrm{CSP}(\Gamma)$ is in $\PP$ or
$\NP$-complete, and the line is algebraic: tractability holds exactly when $\Gamma$ (taken to be a core)
has a Taylor polymorphism. This is the dichotomy theorem of Bulatov \cite{Bulatov17} and Zhuk
\cite{Zhuk20}, conjectured by Feder and Vardi \cite{FV98}. For infinite templates no such theorem holds:
Bodirsky and Grohe \cite{BG08} showed that every computational problem is polynomial-time equivalent to the
CSP of some infinite structure, so in particular there are infinite-template CSPs that are
$\NP$-intermediate if $\PP\ne\NP$. Their CSPs are in general not in $\NP$. The problems that arise below the
undecidability frontier (bilinear systems in a box, product systems, bounded equations in groups; Section
\ref{s:complexity}) are instead \emph{bounded} existential problems over infinite structures, always in
$\NP$, and in every case studied they turned out to be in $\PP$ or $\NP$-complete. We show that this is
not a theorem waiting to be proved.

\begin{definition}\label{M:d:bex}
A \emph{structure} $M$ is a countable structure in a finite relational language, with elements coded by
binary strings. A \emph{device} for $M$ is an increasing sequence $D=(M_N)_{N\ge1}$ of finite subsets with
union $M$ which is \emph{polynomially coded}: for a polynomial $q$, codes of elements of $M_N$ have length
at most $q(N)$, and membership in $M_N$ (given $N$ in unary) and all atomic relations of $M$ are decidable in
polynomial time, possibly relative to an oracle named in the statement. The \emph{bounded existential problem}
$\BEX(M,D)$ is: given a finite conjunction $\varphi$ of atomic formulas (equalities allowed) in variables
$v_1,\dots,v_n$ and $N$ in unary, is there an assignment $v_i\mapsto a_i\in M_N$ satisfying $\varphi$?
\end{definition}

If the relations of $M$ are in $\NP$ (in particular if they are in $\PP$) and membership in $M_N$ is in $\PP$,
then $\BEX(M,D)\in\NP$: the certificate is the assignment together with certificates for the finitely many
atoms of $\varphi$, which are all positive.

\begin{definition}\label{M:d:dich}
\emph{The bounded dichotomy} is the statement: for every structure $M$ whose relations are in $\NP$ and every
polynomially coded device $D$ with membership in $M_N$ decidable in polynomial time, $\BEX(M,D)$ is in $\PP$ or
$\NP$-complete under $\lemp$.
\end{definition}

\paragraph{The universal structure.}
Let $A\subseteq\{0,1\}^*$ with $A\ne\{0,1\}^*$, and let $A^\wedge$ be the set of finite tuples
$\seq{w_1,\dots,w_k}$ ($k\ge0$, suitably coded) with every $w_i\in A$. Let $M_A$ have universe
$W=\{0,1\}^*$ and relations
\[
S_0=\{(x,x0)\},\quad S_1=\{(x,x1)\},\quad E=\{\varepsilon\},\quad U=1W\cup 0A ,
\]
so $U$ consists of the words beginning with $1$ and the words $0w$ with $w\in A$. The \emph{length device}
is $M_N=\{w:|w|\le N\}$. The relations $S_0,S_1,E$ are in $\PP$, and $U$ is decidable with one query to $A$.

\begin{lemma}[unification]\label{M:l:unif}
There is a polynomial-time algorithm which, given a conjunction $\varphi$ of atoms over $S_0,S_1,E,U,=$,
either reports that $\varphi$ has no solution in $W$, or returns a partition of the variables into
components $C$ and words $u_v$ ($v\in C$) such that the solutions in $W$ are exactly the assignments
$v\mapsto r_C u_v$ with $r_C\in W$ arbitrary for each component, subject to: \textup{(a)} $r_C=\varepsilon$
if some variable of $C$ carries an $E$-atom; \textup{(b)} $r_Cu_v\in U$ for every atom $U(v)$.
Moreover, for each component some variable $v$ has $u_v=\varepsilon$.
\end{lemma}

\begin{proof}
Merge variables joined by equality atoms (union--find). Let $G$ be the graph with an edge $x\to y$ labelled
$a$ for each atom $S_a(x,y)$, and fix a connected component $C$ of $G$ with a base vertex $v_0$. In a
solution $\sigma$, an edge $x\to y$ forces $|\sigma(y)|=|\sigma(x)|+1$; propagate offsets $d(v)$ along
edges ($+1$ forward, $-1$ backward). If two paths give different offsets there is no solution. The values
$\sigma(v)$, $v\in C$, are joined by parent--child edges of the binary prefix tree, so they form a connected
subtree, which has a unique node of minimal length; hence all variables of minimal offset take the same value
in every solution, and we merge them into a root class $\rho$. Now propagate words relative to the root by
breadth-first search: an edge $S_a(x,y)$ says that the word of $y$ is the word of $x$ followed by $a$;
traversed backwards it says that the word of $y$ ends in $a$ and the word of $x$ is obtained by deleting
that letter. Either this assigns to every $v\in C$ a word $u_v$ of length $d(v)-\min d$, with $u_\rho=\varepsilon$,
or it meets a conflict (two letters demanded at one position, or deletion of an absent letter), and then
there is no solution. If it succeeds, $v\mapsto ru_v$ satisfies all $S$-atoms of $C$ for every $r\in W$, and
every solution has this form with $r=\sigma(\rho)$. An atom $E(v)$ forces $ru_v=\varepsilon$, i.e.\
$r=\varepsilon$ and $u_v=\varepsilon$; if $u_v\ne\varepsilon$ we report unsolvability. Atoms $U(v)$ give
(b). Distinct components share no atoms and are independent. Each step is polynomial.
\end{proof}

\begin{theorem}[universality]\label{M:t:univ}
For every $A\subsetneq\{0,1\}^*$, $\BEX(M_A,\text{length device})\eqmp A^\wedge$. In particular
$\BEX(M_A)\eqmp A$ whenever $A^\wedge\lemp A$, for example for $A=\SAT$.
\end{theorem}

\begin{proof}
Fix $w_0\notin A$.

\emph{$\BEX\lemp A^\wedge$.} Run Lemma~\ref{M:l:unif}; if $\varphi$ is unsolvable in $W$, output
$\seq{w_0}$. Otherwise let $h_C=\max_{v\in C}|u_v|$ for each component, and treat components separately.
If $C$ carries an $E$-atom, then $r_C=\varepsilon$; it is admissible iff $h_C\le N$, and its remaining
conditions are $u_v\in U$ for its $U$-atoms. If $C$ is free and $h_C<N$, put $r_C=1$: every $1u_v$ has
length $\le N$ and begins with $1$, so lies in $U$, and $C$ is satisfied unconditionally. If $C$ is free and
$h_C=N$, the only root with all lengths $\le N$ is $\varepsilon$, and the conditions are $u_v\in U$. If
$h_C>N$ there is no solution. If any component is unsolvable, output $\seq{w_0}$. What remains is a finite
list of conditions $w\in U$ on explicit words: true if $w$ starts with $1$; false if $w=\varepsilon$ (output
$\seq{w_0}$); equivalent to $w'\in A$ if $w=0w'$. Output the tuple of these $w'$.

\emph{$A^\wedge\lemp\BEX$.} Given $\seq{w_1,\dots,w_k}$, for each $i$ introduce a chain
$x_{i,0},x_{i,1},\dots,x_{i,m_i+1}$ with $E(x_{i,0})$, $S_0(x_{i,0},x_{i,1})$, the letters of $w_i$ appended
one at a time by $S_0$- and $S_1$-atoms, and $U(x_{i,m_i+1})$, where $m_i=|w_i|$; let $N=1+\max_i|w_i|$.
The chains are pinned, $x_{i,m_i+1}=0w_i$, and the instance is solvable iff all $0w_i\in U$, iff all
$w_i\in A$.

For $\SAT$, a tuple of formulas is satisfiable coordinatewise iff the conjunction of copies with disjoint
variables is satisfiable, so $\SAT^\wedge\lemp\SAT$.
\end{proof}

The direction of the next statement is the expected one: a dichotomy holds trivially if $\PP=\NP$, and the
content is that it fails otherwise, already for structures of the special shape $M_A$. Given
Theorem~\ref{M:t:univ}, it is Ladner's theorem \cite{Ladner75} transported, and we state it as a corollary.

\begin{corollary}[Ladner; no bounded dichotomy unless $\PP=\NP$]\label{M:t:nodich}
The bounded dichotomy \textup{(Definition~\ref{M:d:dich})} holds if and only if $\PP=\NP$. More precisely, if
$\PP\ne\NP$ there is $A\in\NP$ such that $\BEX(M_A,\text{length device})$ is in $\NP$, not in $\PP$, and not
$\NP$-complete under $\lemp$ (indeed not even under $\leTp$).
\end{corollary}

\begin{proof}
If $\PP=\NP$, every $\BEX(M,D)$ with relations in $\PP$ lies in $\NP=\PP$. Suppose $\PP\ne\NP$. Ladner's
theorem \cite{Ladner75}, which holds for polynomial-time Turing reducibility, gives $A\in\NP\setminus\PP$
with $\SAT\not\leTp A$; in particular $A\ne\{0,1\}^*$. First argue with $M_A$, whose relation $U$ is decidable with one query to $A$: by Theorem~\ref{M:t:univ},
$\BEX(M_A)\lemp A^\wedge\in\NP$; $A\lemp\BEX(M_A)$ (take $k=1$), so $\BEX(M_A)\notin\PP$; and if
$\SAT\leTp\BEX(M_A)$ then, composing with the reduction to $A^\wedge$ and querying the coordinates of the
tuple one by one, $\SAT\leTp A$, a contradiction. Since $A\in\NP$, the relation $U$ of $M_A$ is in $\NP$ and
the length device is decidable in polynomial time, so $M_A$ is admissible in Definition~\ref{M:d:dich}.
\end{proof}

\begin{remark}\label{M:r:fixes}
We do not know whether the bounded dichotomy already fails, assuming $\PP\ne\NP$, for structures whose relations
are in $\PP$. The obvious device, replacing $U$ by a binary relation $U'(y,z)$ saying ``$y$ begins with $1$, or
$y=0w$ and $z$ is a certificate for $w$'', does not work: a formula may use one variable $z$ as a certificate
for several words at once, and the problem of finding a common certificate can be $\NP$-complete even when $A$
is not. The device is what carries the complexity: for a fixed finite structure with the constant
device $M_N=M$, $\BEX$ is the CSP of $M$ with all constants, and the Bulatov--Zhuk theorem applies. For finite
algebras (relations the graphs of operations) this is the problem $\mathrm{SysPol}$ studied by Larose and
Z\'adori \cite{LZ06}, who characterise its tractability by the existence of a compatible Taylor operation
(modulo the CSP dichotomy, which was then a conjecture). Thus the bounded dichotomy holds for finite devices
and fails, unless $\PP=\NP$, once devices grow.
\end{remark}

\begin{corollary}[a graph-isomorphism-complete bounded problem]\label{M:c:gi}
There is a structure $M$ in a finite language with $\BEX(M,\text{length device})\eqmp\mathrm{GI}$, the
graph isomorphism problem.
\end{corollary}

\begin{proof}
By Theorem~\ref{M:t:univ} it suffices that $\mathrm{GI}^\wedge\lemp\mathrm{GI}$, i.e.\ that graph
isomorphism has polynomial-time and-functions; this is standard \cite{KST93}. For completeness: given pairs
$(G_i,H_i)$, $i\le k$, output a fixed non-isomorphic pair if some $G_i,H_i$ differ in vertex count.
Otherwise $G_i,H_i$ both have $n_i$ vertices, $1\le n_i\le n$. Let $c_i=(n+1)i+n$ and let $G_i'$ be
$G_i$ together with $c_i$ new pairwise non-adjacent vertices, each adjacent to every vertex of $G_i$;
define $H_i'$ likewise. Then $G_i'$ is connected, its new vertices have degree $n_i$, and its old vertices
have degree $\ge c_i>n_i$. The component sizes $n_i+c_i$ are pairwise distinct, because
$c_j-c_i\ge n+1>|n_i-n_j|$ for $j>i$. An isomorphism $\bigsqcup_iG_i'\to\bigsqcup_iH_i'$ maps components to
components of the same size, hence $G_i'$ onto $H_i'$, and preserves degrees, hence maps $G_i$ onto
$H_i$. Conversely isomorphisms
$G_i\cong H_i$ extend. So the pair $(\bigsqcup G_i',\bigsqcup H_i')$ is in $\mathrm{GI}$ iff all pairs are.
\end{proof}

\paragraph{The Diophantine form.}
For $F\in\ZZ[x,w_1,\dots,w_m]$ and a polynomial $p$ let
\[
\BD(F,p)=\{x\in\NN:\ \exists w\in[0,2^{p(\bl(x))})^m\ F(x,w)=0\},
\]
the \emph{bounded Diophantine problem} of $(F,p)$. Each $\BD(F,p)$ lies in $\NP$, and by
Theorem~\ref{K:t:pars} every $\NP$ set is some $\BD(F,p)$, with the number of witnesses equal to the number
of accepting computations of a given machine.

\begin{corollary}[Ladner, through Theorem~\ref{K:t:pars}]\label{M:c:dioph}
The following are equivalent: \textup{(i)} $\PP=\NP$; \textup{(ii)} every bounded Diophantine problem
$\BD(F,p)$ is in $\PP$ or $\NP$-complete. If $\PP\ne\NP$, there are $F$ and $p$ such that $\BD(F,p)$ is
neither in $\PP$ nor $\NP$-complete under $\leTp$; one may take $F$ with $\BD(F,p)$ polynomial-time
equivalent to $\BEX(M_A)$ for the set $A$ of Corollary~\ref{M:t:nodich}. If graph isomorphism is neither in
$\PP$ nor $\NP$-complete, there is a fixed $F$ with $\BD(F,p)\eqmp\mathrm{GI}$.
\end{corollary}

\begin{proof}
(i)$\Rightarrow$(ii) because $\BD(F,p)\in\NP$. (ii)$\Rightarrow$(i): apply Theorem~\ref{K:t:pars} to a
machine for Ladner's set $A$ (or for $\BEX(M_A)$, which is in $\NP$); then $\BD(F,p)=A$ is intermediate if
$\PP\ne\NP$. The last sentence is the same argument for $\mathrm{GI}\in\NP$.
\end{proof}

The content of Corollary~\ref{M:c:dioph} beyond Ladner's theorem is only Theorem~\ref{K:t:pars}: the family
of bounded Diophantine problems is all of $\NP$, degree by degree. The content of
Theorem~\ref{M:t:univ} is that the same richness is already present for a single structure in a finite
language in which the formula varies and the structure is fixed, which is the situation of Manin-type
families. Any dichotomy theorem for bounded problems must therefore restrict the class of structures, as the
finite-template theorem restricts to finite structures. Two natural questions remain open: whether
universality holds for algebras (a purely functional language), and whether, assuming only $\PP\ne\NP$,
there is a structure with $|M_N|\le N^{O(1)}$ and $\BEX$ $\NP$-intermediate.
\subsection{Witness exponents}\label{M:ss:exp}

Section~\ref{s:npd} bounds the length of witnesses by a polynomial in the input length. Here we ask which
polynomial degrees are forced. A \emph{Diophantine definition} of $S\subseteq\NN$ is
$F\in\ZZ[x,w_1,\dots,w_r]$ with $x\in S\iff\exists w\in\ZZ^r\,F(x,w)=0$. It has \emph{witness exponent}
$a$ if there is $C$ such that every $x\in S$ has a zero $w$ of $F(x,\cdot)$ of total bit length at most
$C(1+\bl(x))^a$. Put
\[
e(S)=\inf\{a\ge0:\ \text{some definition of }S\text{ has witness exponent }a\}\in[0,\infty],
\]
with $\inf\emptyset=\infty$.

\begin{theorem}[gap at $1$]\label{M:t:gap}
For every Diophantine $S\subseteq\NN$, $e(S)\in\{0\}\cup[1,\infty]$, and $e(S)=0$ exactly when $S$ is
finite or $S=\NN$.
\end{theorem}

\begin{proof}
If $S$ is finite, $F=\prod_{s\in S}(x-s)$ (with $r=0$, or $F=1$ for $S=\emptyset$) has witness exponent
$0$; for $S=\NN$ take $F=0$. Conversely let $S$ be infinite with $S\ne\NN$, fix $x_0\notin S$, and let $F$
be a definition with witness exponent $a$. Write $F(x,w)=\sum_{i\le d}F_i(w)x^i$ with $F_i\in\ZZ[w]$. Let
$x\in S$ and $F(x,w)=0$. If all $F_i(w)$ vanished, then $F(x_0,w)=0$ and $x_0\in S$; so some $F_i(w)\ne0$.
Let $j$ be the largest such index; $x$ is a root of $\sum_{i\le j}F_i(w)X^i$, a nonzero integer polynomial
with leading coefficient of absolute value $\ge1$, and Cauchy's bound gives
$x\le1+\max_i|F_i(w)|$. Since the $F_i$ are fixed polynomials, $\bl(F_i(w))\le c_F(1+L)$ where $L$ is the
total length of $w$. Hence $\bl(x)\le c'_F(1+L)$, i.e.\ every witness has length
$L\ge\bl(x)/c'_F-1$. As $S$ is infinite, $\bl(x)$ is unbounded on $S$, which is incompatible with
$L\le C(1+\bl(x))^a$ for $a<1$. So $e(S)\ge1$.
\end{proof}

The gap is the trivial fact that a witness must be at least as long as the input it pins down; it is
recorded because the next statement shows that nothing else is trivial.

\begin{theorem}[unbounded finite exponents]\label{M:t:unbounded}
For every $k\ge1$ there is $S\subseteq\NN$ with $k\le e(S)<\infty$.
\end{theorem}

\begin{proof}
Identify $\NN$ with $\{0,1\}^*$ by $x\mapsto$ (binary expansion of $x+1$ without its leading $1$), so that
input lengths agree up to $1$. If $F$ is a definition of $S$ with witness exponent $a\ge1$, a
nondeterministic multitape machine decides $S$ by guessing $w$ of length $\le C(1+\bl(x))^a$ and evaluating
$F(x,w)$ by schoolbook arithmetic; as $F$ is fixed this takes time $O(n^{2a})$ on inputs of length $n$.
So $S\in\NTIME(n^{2a})$. By the nondeterministic time hierarchy theorem \cite{Cook73,Zak83} there is a set
$S\in\NTIME(n^{2k+1})\setminus\NTIME(n^{2k})$. If $e(S)<k$, some definition would have witness exponent
$a<k$, and $S\in\NTIME(n^{2a})\subseteq\NTIME(n^{2k})$, a contradiction; so $e(S)\ge k$. On the other hand a
multitape machine running in time $n^{2k+1}$ is simulated by a one-tape machine in time $O(n^{4k+2})$, and
Theorem~\ref{K:t:machine} gives a polynomial $F$ such that $x\in S$ iff $F(x,\cdot)$ has an integer zero,
iff it has one of length $\Ot(\bl(x)^{16(4k+2)})$. This is a Diophantine definition in the unbounded sense
above, so $e(S)\le 64k+32<\infty$.
\end{proof}

So for every $k$ some set has $k\le e(S)\le64k+32$; in particular the witness exponents of Diophantine
sets, which are all finite or infinite according as $S\in\NP$ or not (Theorem~\ref{K:t:machine} and the
evaluation argument above), are unbounded on $\NP$.

\begin{remark}\label{M:r:density}
Theorem~\ref{M:t:unbounded} uses $\NP=\Dcl$ only for the upper bound $e(S)<\infty$. Without it, the
argument shows that every Diophantine set in $\NTIME(n^{2k+1})\setminus\NTIME(n^{2k})$ has $e(S)\ge k$.
Whether \emph{every} real $b\ge1$ is a witness exponent, and whether the exponents are dense in
$[1,\infty)$, we leave open; a natural approach rescales lengths by a Diophantine ``length arithmetic''
on the rational points of a rank-one elliptic curve, as in the power construction of \cite{YuNPD}, but we
have not checked the necessary uniform height bounds for all integral solutions of the auxiliary systems. We
also do not know whether $1<e(S)<\infty$ holds for a natural set such as the powers of $2$ or the primes;
Theorem~\ref{M:t:gap} gives $e(S)\ge1$ for both, and Section~\ref{s:npd} gives finite upper bounds.
\end{remark}

\begin{remark}[over $\QQ$]\label{M:r:Q}
By Bhargava--Burungale \cite{BB}, $\ZZ$ is Diophantine in $\QQ$, so every Diophantine set over $\ZZ$ is
Diophantine over $\QQ$, and with Theorem~\ref{K:t:yu} every $\NP$ set has a Diophantine definition over
$\QQ$. Nothing in this paper bounds the height of the rational witnesses that this composite definition
requires: the integer witnesses are short, but the rational witnesses certifying that a rational number is
an integer come from the arithmetic of the families of curves in \cite{BB} and their heights are not
controlled by any statement we can cite. So we do \emph{not} claim $\NP=\Dcl$ over $\QQ$ with
polynomial-height witnesses; see Remark~\ref{N:r:Q} and Question~\ref{N:q:Q}. Theorem~\ref{M:t:gap} holds
over $\QQ$ verbatim with height in place of bit length (the Cauchy bound applies to the numerator of $x$
after clearing the denominators of the $F_i(w)$), so the exponent of any definition over $\QQ$ of an
infinite proper subset of $\NN$ is at least $1$; that is all we prove there.
\end{remark}

\subsection{A bounded number of integer operations}\label{M:ss:tc0}

Unit-cost random access machines with multiplication or division can simulate much more when the operands may
grow without bound: Schönhage \cite{Schonhage79}, Simon \cite{Simon81} and Bertoni, Mauri and Sabadini
\cite{BMS85} showed that polynomially many such steps capture $\mathsf{PSPACE}$-type computations, because
intermediate results of exponential length pack many bits into one number. We consider the opposite regime:
a \emph{bounded} number of operations, with all intermediate results of \emph{polynomial} length. The
answer is threshold depth.

A \emph{straight-line program} of length $k$ over $\{+,-,\times,\lfloor\cdot/\cdot\rfloor\}$ with input $x$
is a sequence $t_0=x$, $t_1,\dots,t_k$ in which each $t_i$ is a constant or $t_j\circ t_{j'}$ with
$j,j'<i$; we put $\lfloor u/0\rfloor=0$ and $u\bmod v=u-v\lfloor u/v\rfloor$. A family of functions
$f_n:\{0,\dots,2^n-1\}\to\NN$ with values of $n^{O(1)}$ bits is \emph{computed with $k$ operations and
polynomial size} if for every $n$ some program of length $k$, with constants depending on $n$, outputs
$f_n(x)$, and all constants and intermediate values have $n^{O(1)}$ bits for all inputs $x<2^n$.

\begin{theorem}\label{M:t:tc0}
A family $(f_n)$ as above is in non-uniform $\TCz$ \textup{(}each output bit computed by polynomial-size,
constant-depth threshold circuits\textup{)} if and only if it is computed with $k$ operations and polynomial
size, for some constant $k$. A threshold circuit of depth $d$ costs $O(d)$ operations, at most $14$ per
layer.
\end{theorem}

The ``if'' direction is classical: addition, subtraction and multiplication of $n^{O(1)}$-bit integers are
in $\TCz$, and so is integer division: Beame, Cook and Hoover \cite{BCH86} gave $\mathsf P$-uniform
circuits of logarithmic depth by Chinese remaindering, Reif and Tate \cite{RT92} placed division in
$\mathsf P$-uniform $\TCz$, and Hesse, Allender and Barrington \cite{HAB02} in $\mathsf{DLOGTIME}$-uniform
$\TCz$; a bounded composition of $\TCz$ functions is in $\TCz$. (Only non-uniform $\TCz$ is used here.) The
``only if'' direction rests on two identities. The first is a weighted readout from a Chinese remainder code;
it is the mechanism of \cite[Lemma~2.1]{YuNPD} in a weighted form. Let $d_1,\dots,d_K$ be pairwise coprime,
$D=\prod d_k$, and say that $N\in\NN$ \emph{codes} $c\in\{0,\dots,C\}^K$ if $N\equiv c_k\pmod{d_k}$ for all
$k$.

\begin{lemma}[weighted readout]\label{M:l:readout}
Let $a_k\in\NN$, $m>C\sum_ka_k$ and $d_k>mCK$ for all $k$, and put
$J=\sum_k\lfloor a_kd_k/m\rfloor\,D/d_k$. If $N$ codes $c$, then
$\sum_ka_kc_k=\lceil m\,(NJ\bmod D)/D\rceil$.
\end{lemma}

\begin{proof}
Since $N\cdot D/d_k\equiv c_k D/d_k\pmod D$, we have $NJ\equiv R:=\sum_kc_k\lfloor a_kd_k/m\rfloor D/d_k$
$\pmod D$, and $0\le R\le D\sum_ka_kc_k/m<D$, so $R=NJ\bmod D$. Writing
$\lfloor a_kd_k/m\rfloor=a_kd_k/m-\theta_k$ with $0\le\theta_k<1$,
$mR/D=\sum_ka_kc_k-\sum_kc_km\theta_k/d_k$, and the last sum lies in $[0,1)$ because $d_k>mCK$.
\end{proof}

\begin{lemma}[evaluation by one division]\label{M:l:eval}
Let $\Gamma(X)=\sum_{i\le\Delta}\gamma_iX^i$ with $0\le\gamma_i<g$, let $B\ge1$ and
$Y>(\Delta+1)gB^\Delta+2B^{\Delta+1}+B$, and put $G=\sum_i\gamma_iY^i$. For $0\le X\le B$,
\[
\Gamma(X)=\Big\lfloor G\,\big\lfloor Y^{\Delta+1}/(Y-X)\big\rfloor\big/Y^\Delta\Big\rfloor\bmod Y .
\]
\end{lemma}

\begin{proof}
$Y^{\Delta+1}=(Y-X)\sum_{j\le\Delta}X^jY^{\Delta-j}+X^{\Delta+1}$ with $0\le X^{\Delta+1}<Y-X$, so the inner
quotient is $Q=\sum_jX^jY^{\Delta-j}$. Then $GQ=\sum_{t}Y^t\sum_{i-j=t-\Delta}\gamma_iX^j$, and each inner sum
is at most $(\Delta+1)gB^\Delta<Y$, so these are the base-$Y$ digits of $GQ$. The digit at $Y^\Delta$ is
$\sum_i\gamma_iX^i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{M:t:tc0}, ``only if'']
\emph{Normal form.} Keeping with each gate its negation (again a threshold gate) and a constant-one gate, we
may assume that every gate of layer $\lambda+1$ has the form $c'_l=[\sum_kA_{lk}c_k\ge\theta]$ with
$A_{lk}\in\NN$, one threshold $\theta$ for all gates, and $\sum_kA_{lk}\le C$ with $C=n^{O(1)}$: replace a
term $-wc$ by $w(1-c)-w$ and absorb the constants into an extra weight on the constant-one gate.

\emph{One layer.} Suppose $N$ codes the values $c\in\{0,1\}^K$ of layer $\lambda$ with respect to primes
$d_k$, and let the primes $d'_1,\dots,d'_{K'}$ of layer $\lambda+1$ all exceed $C$, with product $D'$. Let
$\varepsilon_l\in[0,D')$ with $\varepsilon_l\equiv1\pmod{d'_l}$ and $\equiv0$ modulo the other $d'$, and
$a_k=\sum_lA_{lk}\varepsilon_l$. If the $d_k$ are chosen large enough for Lemma~\ref{M:l:readout} with these
$a_k$ (the moduli are chosen from the last layer backwards), the lemma computes
$N'=\sum_ka_kc_k=\sum_l\varepsilon_ls_l$ with $s_l=\sum_kA_{lk}c_k\le C<d'_l$, so $N'$ codes $(s_l)$.
Let $\Gamma_0(X)=\sum_{\theta\le r\le C}\prod_{0\le s\le C,\,s\ne r}(X-s)/(r-s)$, which takes the value
$[r\ge\theta]$ at every $r\in\{0,\dots,C\}$; its denominators are products of numbers $\le C$ and are
invertible modulo $D'$. Let $\Gamma$ have coefficients in $[0,D')$ congruent to those of $\Gamma_0$ modulo
$D'$. Then $\Gamma(N')\equiv\Gamma_0(s_l)=c'_l\pmod{d'_l}$, so $\Gamma(N')$ codes layer $\lambda+1$, and
Lemma~\ref{M:l:eval} computes it exactly with $B=K'D'C$, $g=D'$, $\Delta=C$. In operations:
$u=NJ\bmod D$ (four), $N'=\lfloor(mu+D-1)/D\rfloor$ (three), and the formula of Lemma~\ref{M:l:eval}
followed by $\bmod\,Y$ (seven); fourteen in all.

\emph{Sizes.} Lemma~\ref{M:l:readout} needs $\log d_k\ge\log m+O(\log n)$ and $\log m\approx\log D'+O(\log n)$,
so $\log D\le n^{O(1)}(\log D'+1)$ layer by layer; for constant depth all moduli have $n^{O(1)}$ bits, and
$Y$ has $O(C\log(K'D'C)+\log D')=n^{O(1)}$ bits.

\emph{Input.} Let $Q$ be a set of primes $q\le n^{O(1)}$ with $\prod_{q\in Q}q>2^n$. The bits of $x$ are
non-uniform $\TCz$ functions of the indicators $[x\equiv r\bmod q]$, $q\in Q$, $r<q$ (Chinese remaindering
is in $\TCz$ \cite{BCH86,RT92,HAB02}), so we may take these indicators and the constant $1$ as layer $0$. With
the corresponding idempotents $\varepsilon_{q,r},\varepsilon_*$ for the layer-$0$ moduli we need
$N=\varepsilon_*+\sum_{q}\varepsilon_{q,\,x\bmod q}$. Choose $m>\sum_{q,r}\varepsilon_{q,r}$ and $f$ with
$q^f>m|Q|$ for all $q\in Q$, and put $E=\prod_qq^f$. For every integer $y$,
$(1-y^{(q-1)f})^f\equiv[q\mid y]\pmod{q^f}$: if $q\mid y$ the inner power is divisible by $q^f$; if not,
$y^{q-1}\equiv1\pmod q$ and the base is divisible by $q$. Let $\Psi$ have coefficients in $[0,E)$ and be
congruent modulo $E$ to $\sum_q(E/q^f)\sum_{r<q}\lfloor q^f\varepsilon_{q,r}/m\rfloor(1-(X-r)^{(q-1)f})^f$.
Then $\Psi(x)\bmod E=\sum_q(E/q^f)\lfloor q^f\varepsilon_{q,x\bmod q}/m\rfloor$, and as in
Lemma~\ref{M:l:readout}, $N=\varepsilon_*+\lceil m(\Psi(x)\bmod E)/E\rceil$. By Lemma~\ref{M:l:eval}
(with $B=2^n$ and $\Delta=n^{O(1)}$) this is a bounded number of operations on $n^{O(1)}$-bit numbers.

\emph{Output.} If the last layer holds the output bits $b_j$, then $f_n(x)=\sum_j2^jb_j$ is read out by
Lemma~\ref{M:l:readout} with $a_j=2^j$.
\end{proof}

\begin{remark}\label{M:r:tc0}
We have not found Theorem~\ref{M:t:tc0} stated in the literature; its ``if'' half is the classical
placement of integer arithmetic in $\TCz$, and its ``only if'' half is a Chinese-remainder simulation in the
style of \cite{YuNPD}. The closest known statement is due to Reif and Tate \cite{RT92}, who showed that
threshold circuits of depth $d$ and size $S$ are simulated by circuits of depth $O(d)$ of unbounded fan-in
sums and products modulo a prime $P(n)$, and conversely; the theorem above replaces each such layer by a
bounded number of operations on a single integer that encodes the whole layer. It sits between the unbounded regime of \cite{Schonhage79,Simon81,BMS85} and lower
bounds for computation trees with the same operations, such as that of Mansour, Schieber and Tiwari
\cite{MST91} for the greatest common divisor, which count operations without bounding operand length. The
theorem is non-uniform: the constants are advice. A uniform version, with the constants replaced by a fixed
basis of functions, would require producing the moduli, idempotents and the evaluation constants $G,Y$ by
the program itself; we do not claim it. One consequence is that a function without polynomial-size
constant-depth threshold circuits, such as the permanent of $0/1$ matrices (not in uniform $\TCz$ by
Allender \cite{Allender99}; non-uniformly this is open), cannot be computed with $O(1)$ operations and
polynomial-size intermediates; the uniform statement of this kind would need the uniform version.
\end{remark}
\providecommand{\UP}{\mathsf{UP}}
\providecommand{\SPP}{\mathsf{SPP}}
\providecommand{\ZPP}{\mathsf{ZPP}}
\providecommand{\RP}{\mathsf{RP}}
\providecommand{\sharpP}{\#\mathsf{P}}
\providecommand{\QBLIN}{\mathrm{Q\text{-}BLIN}}
\providecommand{\BQ}{\mathrm{BQBLIN}}
\providecommand{\BLIN}{\mathrm{BLIN}}
\providecommand{\PELLRES}{\mathrm{PELLRES}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\inv}{\operatorname{inv}}
\providecommand{\DGRH}{\hyp{DGRH}}
\providecommand{\SchH}{\hyp{Schinzel-H}}
\providecommand{\UBLC}{\hyp{UBL-Count}}

\section{Complexity below the frontier: bilinear and product systems, two unknowns, quadrics, conic bundles}\label{s:complexity}

By Section~\ref{s:npd}, every set in $\NP$ is the projection of the zero set of a polynomial with witnesses of
polynomial length. This section goes the other way: it takes natural families of Diophantine problems that are
decidable, or become decidable once the unknowns are bounded, and determines their exact complexity. Conventions on
input encoding and reductions are those of Section~\ref{s:hyp}: integers in binary, polynomials dense, and every
hardness statement names its reduction (deterministic many-one, or Las Vegas: always correct, expected polynomial
time). The unconditional results come first (Subsections~\ref{I:ss:manin}--\ref{I:ss:bm}); results that rest on
the announced statements of \cite{Alpoge} are collected in Subsection~\ref{I:ss:cond}, each with its hypotheses
named in the statement.

\subsection*{The problems}
\begin{itemize}
\item \emph{$B$-systems} (Definition in Subsection~\ref{I:ss:manin}): for a fixed nonzero bilinear map
$B\colon\ZZ^m\times\ZZ^n\to\ZZ^p$, systems of rows $\sum a_{ij}B(u_i,v_j)=c$ in vector unknowns $u_i,v_j$. Solvability
over $\ZZ$ is $\QBLIN(B)$; solvability in the box $[-N,N]$ is $\BQ_N(B)$.
\item \emph{$H_n$} (product systems, \cite[\S4]{Ganz6}): a linear system over $\ZZ$ together with $n$ constraints
$\ell_i\ell'_i=\ell''_i$, where $\ell_i,\ell'_i,\ell''_i$ are integral affine forms in the unknowns.
\item \emph{$\BLIN_r$} (\cite[\S4]{Ganz6}): given integral matrices $A_1,\dots,A_r$ of the same shape and a vector $c$, is
$(\sum_ix_iA_i)y=c$ solvable with $x\in\ZZ^r$, $y\in\ZZ^N$? These are the $B$-systems with $r$ scalar left unknowns.
\item \emph{$\PELLRES$}: given an indefinite irreducible integral binary quadratic form $P$, $d\ne0$, $Q\ge1$ and
$(a_0,b_0)$, is there a primitive $(a,b)\equiv(a_0,b_0)\pmod Q$ with $P(a,b)=d$?
\item \emph{$D_2(R)$}: the set of $G\in\ZZ[x,y]$, given densely, with a zero in $R^2$, for $R=\ZZ$ or $\NN$.
\item \emph{Quadric families}: $q_1(a)y_1^2+\dots+q_r(a)y_r^2=n(a)$ over the integers of a number field, with parameters
$a$; binary quadrics ($r=2$) such as $x^2+by^2=a$, $x^2-by^2=a$, $(bv+2)w=a$.
\item \emph{Conic bundles} $y^2-az^2=f(t)$ over $\mathbb P^1$, with the Brauer--Manin set $X(\mathbb A_\QQ)^{\Br}$.
\end{itemize}
Quadratic systems in few unknowns ($\QS$, \cite[\S3]{Ganz6}) are not treated here. We write PARTITION for: given positive
integers $w_1,\dots,w_n$, are there signs $\epsilon_i$ with $\sum\epsilon_iw_i=0$; and SUBSET SUM for: given
$w_1,\dots,w_n,T$, is $\sum_{i\in I}w_i=T$ for some $I$. Both are $\NP$-complete \cite{Karp72}.

\subsection*{Results}
Unconditional:
\begin{enumerate}
\item For every nonzero bilinear $B$, $B$-systems in a large box are $\NP$-complete under deterministic reductions, on
instances where box and integral solvability coincide (Theorem~\ref{I:t:feasible}).
\item $H_1,H_2\in\NP$, and both are $\NP$-complete under Las Vegas reductions (Theorem~\ref{I:t:H2}).
\item $\BLIN_2$ is $\NP$-hard under deterministic reductions; $\PELLRES\in\NP$ (Theorem~\ref{I:t:blin2}).
\item $D_2(\ZZ)$ is $\NP$-hard under Las Vegas reductions, and Pell equations in two unknowns can have only exponentially
long solutions (Proposition~\ref{I:p:longpell}).
\item Deciding $n=x^2+9^ky^2$ is $\NP$-complete under Las Vegas reductions, even when the factorisation of $n$ is part of
the input (Theorem~\ref{I:t:binrep}); every real type of binary quadric carries a family that is $\NP$-hard under Las Vegas reductions
(Theorem~\ref{I:t:conictypes}; for the Pell type the expected polynomial running time uses \ERH); diagonal quadrics of rank $\ge4$ are in $\NP\cap\coNP$ when isotropic at an archimedean
place, while totally definite diagonal families of every rank $\ge5$ can be $\NP$-complete (Theorem~\ref{I:t:quadric}).
\item Non-emptiness of the Brauer--Manin set of conic bundles $y^2-az^2=f(t)$ is $\NP$-complete under Las Vegas reductions
(Theorem~\ref{I:t:bm}; expected polynomial running time under \DGRH).
\end{enumerate}
Conditional (Subsection~\ref{I:ss:cond}): Thue equations have polynomial-size solutions under \EMS\ (cubic case under
\ABCQ); under \UBLC, problems whose fibres are curves of genus $\ge2$ are not $\NP$-hard unless $\NP\subseteq\SPP$.

\begin{remark}[Prior art]\label{I:r:prior}
Manders and Adleman \cite{MA78} proved that $\{(\alpha,\beta,\gamma):\exists x,y\in\NN,\ \alpha x^2+\beta y=\gamma\}$
and bounded square roots modulo $b$ are $\NP$-complete; Adleman and Manders \cite{AM77} introduced randomized
reductions for number-theoretic problems of the divisor type used in Proposition~\ref{I:p:split}. Lagarias proved that
binary quadratic Diophantine equations have succinct certificates, so lie in $\NP$ although their solutions may be
exponentially long \cite{Lagarias06}. Adleman and Manders list the solvability of $ax^2+by^2=c$ as an open problem
\cite[item~(j)]{AMTR78}, and prove there that the split form $x^2-a^2y^2=c$ with $a=3^k$ is hard under randomized reductions
\cite[Theorem~2.3.1]{AMTR78}. Adleman and McCurley \cite{AMcC94} pose, for the problem C33 of deciding whether
$ax^2+bxy+cy^2+dx+ey+f=0$ has an integral solution when $b^2-4ac$ is not a square: ``O33a Is C33 NP-hard? O33b Is C33
NP-hard with respect to R?'', R denoting randomized reductions. Theorem~\ref{I:t:binrep} answers O33b, unconditionally and
already for the definite forms $x^2+9^ky^2$ with the factorisation of $n$ given; it is the definite twin of
\cite[Theorem~2.3.1]{AMTR78}. O33a, deterministic hardness, remains open. The closest archimedean analogue is due to
Parzanchevski and Sarnak \cite[Theorem~2.2]{ParzSarnak18}: deciding whether $n=x^2+y^2$ has a solution with $y/x$ in a
given interval is $\NP$-complete under randomized reductions. Their reduction multiplies Gaussian primes of
prescribed argument; Theorem~\ref{I:t:binrep} replaces the argument by a $3$-adic angle, which turns the side
condition into the congruence $3^k\mid y$ and the problem into a plain binary quadric. Statements that are essentially due to others
are marked as such below.
\end{remark}
\subsection{Bilinear systems in a box (feasible Manin)}\label{I:ss:manin}

Fix a nonzero bilinear map $B\colon\ZZ^m\times\ZZ^n\to\ZZ^p$. A \emph{$B$-system} is a list of rows
$\sum_{i,j}a^{(q)}_{ij}B(u_i,v_j)=c_q$ $(1\le q\le s)$ in left unknowns $u_1,\dots,u_r\in\ZZ^m$ and right
unknowns $v_1,\dots,v_r\in\ZZ^n$, with $a^{(q)}_{ij}\in\ZZ$ and $c_q\in\ZZ^p$ in binary; this is the input
language of the bilinear conjecture of F.~Manin \cite{Manin23} as formulated in \cite{Ganz2}, and $\QBLIN(B)$, the set of solvable $B$-systems, is
$\Sig01$-complete for every nonzero $B$ \cite{Ganz2}. Let $\BQ_N(B)$ be the set of $B$-systems with a solution
all of whose coordinates lie in $[-N,N]$.

We use from \cite{Ganz2} the following notions and two results. Let $\bar U,\bar V$ be the quotients of
$\ZZ^m,\ZZ^n$ by the left and right radicals of $B$ and $\beta\colon\bar U\times\bar V\to\ZZ^p$ the induced
map; $\bar U,\bar V$ are free of positive rank. Fix bases $e=(e_i)$ of $\bar U$, $f=(f_j)$ of $\bar V$ and
integral lifts of them. A \emph{frame} is a pair of tuples $(a,b)$ with $\beta(a_i,b_j)=\beta(e_i,f_j)$ for all
$i,j$. Let $\cA$ be the adjoint ring $\{(P,Q):\beta(Pu,v)=\beta(u,Qv)\}$, with product
$(P,Q)(P',Q')=(PP',Q'Q)$, and $C=Z(\cA)$ its centre, a commutative ring which is free of finite rank over
$\ZZ$; $\mathrm{Aut}(\beta)$ is the group of pairs $(A,D)\in GL(\bar U)\times GL(\bar V)$ preserving $\beta$.
\begin{itemize}
\item[(FR)] \emph{Frame rigidity} \cite{Ganz2}: for every frame $(a,b)$ there is a unique
$(A,D)\in\mathrm{Aut}(\beta)$ with $Ae_i=a_i$, $Df_j=b_j$.
\item[(CC)] \emph{Compiling central arithmetic with constants} \cite{Ganz2}: there is a polynomial-time map
sending a finite system $\Gamma$ of gates $X_c=X_aX_b$, $X_c=X_a+X_b$, $X_a=\gamma$ ($\gamma\in C$ fixed) in
variables $X_1,\dots,X_N$ to a $B$-system $\Gamma^\natural$ with unknowns a frame $(a,b)$ and, for each
variable, columns $l^k\in\bar U^{\,\mathrm{rk}\bar U}$, $\rho^k\in\bar V^{\,\mathrm{rk}\bar V}$, such that the
solutions of $\Gamma^\natural$ with frame $(e,f)$ are exactly the tuples $l^k_i=P_{X_k}e_i$,
$\rho^k_j=Q_{X_k}f_j$ for the solutions $(X_k)\in C^N$ of $\Gamma$. The number of rows and unknowns is
linear in the number of gates, with coefficients and right-hand sides from a finite set depending only on
$B$ and the constants used.
\end{itemize}
Every row of a $B$-system is a combination of values $\beta(u,v)$, so applying $(A^{-1},D^{-1})$ to all
left and right unknowns maps solutions to solutions; with (FR) this normalises every solution of
$\Gamma^\natural$ to one with frame $(e,f)$, uniquely.

\begin{lemma}\label{I:l:idem}
$C$ has an idempotent $\epsilon\ne0$ such that every idempotent $X\in C$ with $X\epsilon=X$ is $0$ or $\epsilon$.
\end{lemma}

\begin{proof}
$C\otimes\QQ$ is a finite-dimensional commutative $\QQ$-algebra, a finite product of local rings, so it has
finitely many idempotents; $1\ne0$ in $C$ since $\bar U\ne0$. Take a nonzero idempotent $\epsilon$ minimal for
$X\le Y\iff XY=X$. An idempotent $X$ with $X\epsilon=X$ satisfies $X\le\epsilon$, hence $X\in\{0,\epsilon\}$.
\end{proof}

\begin{definition}\label{I:d:Sphi}
Let $\varphi$ be a 3-CNF formula in variables $z_1,\dots,z_n$ with clauses $\kappa_1,\dots,\kappa_k$. Let
$\Gamma_\varphi$ be the gate system in the variables $E,O$ (gates $E=\epsilon$, $O=0$), $Z_t,\bar Z_t$ for each
variable (gates $Z_tZ_t=Z_t$, $Z_tE=Z_t$, $Z_t+\bar Z_t=E$) and $P_\kappa,\bar P_\kappa,Q_\kappa$ for each clause
$\kappa=(\ell_1\vee\ell_2\vee\ell_3)$ (gates $P_\kappa=\bar\lambda_1\bar\lambda_2$, $P_\kappa+\bar P_\kappa=E$,
$Q_\kappa=P_\kappa\bar\lambda_3$, $Q_\kappa=O$), where $\bar\lambda$ is $\bar Z_t$ for the literal $z_t$ and
$Z_t$ for $\neg z_t$. Put $S_\varphi=\Gamma_\varphi^\natural$; if the numbers of left and right unknowns differ,
add dummy unknowns $d$ with rows $B(d,b_j)=0$ (or $B(a_i,d)=0$), which force $d=0$ in $\bar U$ (or $\bar V$)
because $\beta$ has zero radicals.
\end{definition}

\begin{proposition}\label{I:p:allsol}
The solutions of $S_\varphi$ in $\ZZ$ correspond bijectively to triples $(g,\sigma,\lambda)$ with
$g\in\mathrm{Aut}(\beta)$, $\sigma$ a satisfying assignment of $\varphi$, and $\lambda$ a choice of integral lift
of each class of $g\cdot s_\sigma$, where $s_\sigma$ is the normalised solution attached to $\sigma$. In
$s_\sigma$ every pair $(Z_t,\bar Z_t)$ and $(P_\kappa,\bar P_\kappa)$ carries one $0$ and one $\epsilon$, and
$E=\epsilon$, $O=Q_\kappa=0$.
\end{proposition}

\begin{proof}
By (FR), (CC) and the normalisation above, solutions with frame $(e,f)$ are the solutions of $\Gamma_\varphi$
in $C$, and every solution is $g$ applied to a unique one of these, followed by a choice of lifts. In a
solution of $\Gamma_\varphi$, $Z_t$ is idempotent with $Z_t\epsilon=Z_t$, so $Z_t\in\{0,\epsilon\}$ by
Lemma~\ref{I:l:idem}, and $\bar Z_t=\epsilon-Z_t$. Read $Z_t=\epsilon$ as ``$z_t$ true''; then $\bar\lambda=\epsilon$
exactly when the literal is false, $P_\kappa=\epsilon$ iff $\ell_1,\ell_2$ are false, $Q_\kappa=\epsilon$ iff
$\kappa$ is false, and $Q_\kappa=0$ is the clause. Conversely each satisfying assignment determines all values.
\end{proof}

Let $N_B$ be the largest absolute value of a coordinate of the chosen lifts of the finitely many classes
occurring in normalised solutions: $e_i$, $f_j$, $P_\epsilon e_i$, $Q_\epsilon f_j$ and $0$. It is computable from $B$:
$C$ is found by linear algebra over $\ZZ$, the primitive idempotents of $C\otimes\QQ$ by factoring polynomials over
number fields, and the idempotents of $C$ are the sums of these that lie in $C$.

\begin{theorem}[Feasible Manin]\label{I:t:feasible}
Let $B\ne0$ and $N\ge N_B$.
\begin{enumerate}
\item $\varphi$ is satisfiable $\iff$ $S_\varphi$ has a solution in $\ZZ$ $\iff$ $S_\varphi$ has a solution in
$[-N_B,N_B]$.
\item $\BQ_N(B)$ is $\NP$-complete under deterministic reductions; so is the problem with $N$ part of the
input, in unary or in binary.
\item There is $\kappa_{B,N}(n,k)\ge1$, computable in time polynomial in $n+k$, with
$\#\{\text{solutions of }S_\varphi\text{ in }[-N,N]\}=\kappa_{B,N}(n,k)\cdot\#\mathrm{SAT}(\varphi)$.
\item For every $B$-system $S$ and every $N$, the number of solutions of $S$ in $[-N,N]$ is $\equiv1$ or $0$
modulo $2$ according as all $c_q$ vanish or not. Hence a polynomial-time $f$ with
$\#\{\text{solutions of }f(\varphi)\text{ in }[-N,N]\}=\#\mathrm{SAT}(\varphi)$ for all $\varphi$ would give
$\NP\subseteq\RP$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $\varphi$ is satisfiable, $s_\sigma$ with the chosen lifts lies in $[-N_B,N_B]$. A solution of any size
gives a satisfying assignment by Proposition~\ref{I:p:allsol}. (2) Membership: guess and check (the box has
polynomially many bits even for binary $N$). Hardness: $\varphi\mapsto S_\varphi$, computable in polynomial
time by (CC). (3) By Proposition~\ref{I:p:allsol} the box solutions are the triples with all lifts in the
box. The multiset of classes carried by the unknowns of $g\cdot s_\sigma$ does not depend on $\sigma$, because
every variable and clause pair carries one $0$ and one $\epsilon$ and the remaining variables are constant.
So the number of admissible lifts is a product $\Pi_g$ of numbers $\lambda_N(g\cdot w)$ (the count of lifts
in the box of a class $w$) raised to exponents linear in $n+k$, and the count is
$\kappa\cdot\#\mathrm{SAT}(\varphi)$ with $\kappa=\sum_g\Pi_g$. Only the finitely many $g$ whose frame lifts
lie in the box contribute, a set depending on $B,N$ only; $\kappa\ge\Pi_{\mathrm{id}}\ge1$. (4) The
involution $(u_i,v_j)\mapsto(-u_i,-v_j)$ preserves every term $B(u_i,v_j)$ and the box, and its only fixed
point is $0$, a solution iff all $c_q=0$. With $f$ as stated, the parity of $\#\mathrm{SAT}(\varphi)$ is read
off $f(\varphi)$; by Valiant--Vazirani \cite{Valiant86} this puts $\NP$ in $\RP$.
\end{proof}

Theorem~\ref{I:t:feasible}(1) says more than $\NP$-hardness of a bounded problem: the instances
$S_\varphi$ are unrestricted Manin systems on which solvability is $\NP$-complete and every solvable
instance has a solution of constant size. The undecidability of \cite{Ganz2} therefore lives entirely in
instances whose least solutions grow faster than every computable function of the input length.

Finally, $\BQ_N(B)$ is paddable, hence polynomial-time isomorphic to $\mathrm{SAT}$ by Berman and Hartmanis
\cite{Berman77}; this is proved in Section~\ref{s:further} (Theorem~\ref{N:t:piso}).
\subsection{Product systems and few left unknowns}\label{I:ss:products}

An instance of $H_n$ (\cite[\S4]{Ganz6}) is a linear system over $\ZZ$ together with $n$ constraints
$\ell_i\ell'_i=\ell''_i$, where $\ell_i,\ell'_i,\ell''_i$ are integral affine forms in the unknowns; all data in
binary. $H_0\in\PP$ by Hermite normal form \cite{Kannan79}.

The unconditional running times below rest on one sampling lemma. The point is that a modulus $3^k$ admits no
exceptional character that moves with $k$.

\begin{lemma}[prime sampling to the modulus $3^k$]\label{I:l:sample}
There are absolute constants $C_0,c>0$ such that for all $k\ge1$ and $X\ge3^{C_0k}$:
\begin{enumerate}
\item for $a$ prime to $3$, at least a proportion $c/\log X$ of the integers $\equiv a\pmod{3^k}$ in $[1,X]$ are prime;
\item for $\rho\in\ZZ[i]$ prime to $3$, at least a proportion $c/\log X$ of the $\pi\equiv\rho\pmod{3^k}$ with
$|\pi|^2\le X$ have prime norm.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cite[Theorem~1.4]{ThornerZaman19} to an abelian extension $L/F$ with $H=G$, so $K=F$: in (1),
$F=\QQ$, $L=\QQ(\zeta_{3^k})$; in (2), $F=\QQ(i)$ and $L$ the ray class field modulo $f=3^k$. Then $|C|=1$,
$D_KQn_K^{n_K}\le16\cdot9^k$ with $Q$ the largest conductor norm, and for $x\ge(D_KQn_K^{n_K})^{c_2}$ the number of
primes of $F$ of norm $\le x$ in a given class is $|G|^{-1}(\mathrm{Li}(x)-\chi_1\mathrm{Li}(x^{\beta_1}))(1+E)$, where the
relative error $E$ is $\le\frac12$ once $x\ge(D_KQn_K^{n_K})^{C_0}$ for a suitable absolute $C_0\ge c_2$, and where
$\beta_1$, if it exists, is a real zero $>1-1/(80\log(D_KQn_K^{n_K}))$ of $L(s,\psi_1)$ for a real character $\psi_1$
of $G$ (the definitions preceding \cite[Theorem~1.4]{ThornerZaman19}). The real characters are the trivial one and one
of conductor $(3)$: $(\ZZ/3^k)^\times$ is cyclic, and the ray class group $\mathrm{Cl}_f\cong(\ZZ[i]/f)^\times/\mu_4\cong
\ZZ/2\times(\ZZ/3^{k-1})^2$ (as $(\ZZ[i]/f)^\times\cong\FF_9^\times\times(\ZZ/3^{k-1})^2$) has $2$-part $\FF_9^\times/\mu_4$.
Their $L$-functions are finitely many fixed functions, nonvanishing on some fixed interval $(1-\delta,1)$; so for $k$
above an absolute $k_0$ there is no $\beta_1$, and the count is $\ge\mathrm{Li}(x)/(2|G|)$. For $k<k_0$ the fields
are finitely many and the classical Chebotarev theorem gives the same after enlarging $C_0$. In (1) the class contains
$X/3^k+O(1)$ integers below $X$ and, with $|G|=\varphi(3^k)$, at least $\mathrm{Li}(X)/(2\varphi(3^k))$ primes. In (2)
a prime ideal of degree one in the ray class of $(\rho)$ has exactly one generator $\equiv\rho\pmod f$, because the units
$\pm1,\pm i$ are distinct modulo $3$; the disc $|\pi|^2\le X$ contains $\pi X/9^k+O(\sqrt X/3^k+1)$ elements
$\equiv\rho$, of which at least $\mathrm{Li}(X)/(4\cdot9^{k-1})-\sqrt X$ have prime norm ($|G|=2\cdot9^{k-1}$; primes of
degree two have norm $p^2$ and number $\le\sqrt X$).
\end{proof}

\begin{proposition}[split conics; after Adleman--Manders]\label{I:p:split}
The family $(bv+2)w=a$, with parameters $a,b$, is $\NP$-hard under Las Vegas reductions, with expected polynomial
running time unconditionally (Lemma~\ref{I:l:sample}(1)). Consequently $H_1$ (unknowns $u,v,w$; $u-bv=2$,
$uw=a$) is $\NP$-hard under Las Vegas reductions.
\end{proposition}

\begin{proof}
Given SUBSET SUM $(w_1,\dots,w_n;T)$, replace it by $w'_0=1$, $w'_i=6w_i$, $T'=6T+1$; a subset sums to $T'$
iff it contains $w'_0$ and the rest sums to $6T$, and $T'$ is prime to $6$. Let $W'=\sum w'_i$, choose $k$ with
$3^{k-1}>W'+T'$, put $M=2\cdot3^{k-1}$ and $m\equiv T'^{-1}\pmod M$. Sample distinct primes
$p_i\equiv2^{mw'_i}\pmod{3^k}$ below $X=3^{C_0k}$ (pick random members of the progression and test primality
\cite{Agrawal04}; by Lemma~\ref{I:l:sample}(1) a proportion $\gg1/k$ is prime, and repeats are rare). Output $a=\prod p_i$,
$b=3^k$. Integral points of $(bv+2)w=a$ are divisors $u\equiv2\pmod{3^k}$ of $a$. As $2$ is a primitive root
modulo $3^k$, a positive divisor $\prod_{i\in I}p_i\equiv2^{m\sum_Iw'_i}$ is $\equiv2$ iff
$m\sum_Iw'_i\equiv1\pmod M$ iff $\sum_Iw'_i=T'$, both sides lying in $[0,M/2)$. A negative divisor
$-\prod_Ip_i\equiv2^{M/2+m\sum_Iw'_i}$ would need $\sum_Iw'_i\equiv T'+M/2\pmod M$ ($T'$ odd), impossible since
$\sum_Iw'_i<M/2\le T'+M/2<M$. The output is always correct; only the running time is random.
\end{proof}

\begin{lemma}[exact-rank normal form, with complexity]\label{I:l:nf}
There is a nondeterministic polynomial-time procedure which, on an $H_n$ instance, produces (on each branch)
an instance of the form
\begin{equation}\label{I:eq:nf}
y\in\ZZ^s,\qquad \Phi\bigl(a_1(y)b_1(y),\dots,a_n(y)b_n(y)\bigr)=\psi(y),
\end{equation}
with $y\mapsto(a_1,b_1,\dots,a_n,b_n)\in\QQ^{2n}$ affine and injective, $\Phi\colon\QQ^n\to\QQ^e$ a rational linear
surjection and $\psi$ rational affine, all of polynomial size, such that the input is solvable iff the output of
some branch is. The number $e\le n$ is the \emph{exact rank}.
\end{lemma}

\begin{proof}
Parametrise the solutions of the linear system as $z=z_0+Mt$, $t\in\ZZ^r$ \cite{Kannan79}. A unimodular change
$t=U(y,\kappa)$ makes $(\ell_i,\ell'_i)_i$ an injective affine function of $y\in\ZZ^s$ and independent of
$\kappa\in\ZZ^{r-s}$; then $\ell''_i=\lambda_i(y)+\mu_i(\kappa)$ with $\mu$ integral linear. Let
$J=\mu(\ZZ^{r-s})\subseteq\ZZ^n$, $V=J\otimes\QQ$, $J^{\mathrm{sat}}=V\cap\ZZ^n$, $D_0=[J^{\mathrm{sat}}:J]$, and let
$\Phi$ be integral with kernel $V$, $e=n-\dim V$. Put $w(y)=(\ell_i\ell'_i)(y)-\lambda(y)$, an integral polynomial
map. The instance is solvable iff some $y$ has $w(y)\in J$. If $\Phi(w(y))=0$, then
$w(y)\in J\iff w(y)\in J+D_0\ZZ^n$ (if $w=j+D_0x$ then $x\in J^{\mathrm{sat}}$ and $D_0x\in J$), and
$w(y)\bmod D_0$ depends only on $y\bmod D_0$. So the procedure guesses $c\in(\ZZ/D_0)^s$, checks
$w(c)\in J+D_0\ZZ^n$ (Hermite normal form), and outputs \eqref{I:eq:nf} in $y'$ with $y=c+D_0y'$ and
$\psi=\Phi\circ\lambda$.
\end{proof}

\begin{theorem}\label{I:t:H2}
$H_1\in\NP$ and $H_2\in\NP$; both are $\NP$-complete under Las Vegas reductions. Moreover, if an $H_2$
instance is solvable and no branch of Lemma~\ref{I:l:nf} leads to a binary quadratic equation of Pell type,
then it has a solution of polynomial bit length.
\end{theorem}

\begin{proof}
Hardness is Proposition~\ref{I:p:split} ($H_1\subseteq H_2$ by adding the product $0\cdot0=0$). For membership,
apply Lemma~\ref{I:l:nf}. Two tools: (shift) a constraint $ab=\alpha a+\beta b+\lambda(X)+c$ becomes
$AB=\lambda(X)+c+\alpha\beta$ with $A=a-\beta$, $B=b-\alpha$; all shifted coordinates lie in cosets of
$\frac1{D'}\ZZ$ for some $D'$ of polynomial size, so nonzero ones have absolute value $\ge\varepsilon:=1/D'$.
(bound) For a quadratic polynomial $F=Q+L+c$ in $\le4$ integer unknowns, solvability is in $\NP$:
if $e\ne0$ is an integral vector in the radical of $Q$ then $F(y+je)=F(y)+jL(e)$; if $L(e)\ne0$ a zero exists
iff $L(e)\mid F(y)$ for some $y\in[0,|L(e)|)^s$ (the witness), and if $L(e)=0$ one unknown can be removed by a
unimodular change. After at most four steps $Q$ is nonsingular in $s'$ unknowns: for $s'\ge3$ a zero, if any,
has polynomial height by Dietmann's theorem \cite{Dietmann03}; for $s'=2$ Lagarias's certificates
\cite[Theorems~1.1, 1.2]{Lagarias06} apply to each of the four sign patterns; for $s'\le1$ use root finding.

\emph{$n=1$.} $e=0$ is linear; $e=1$ is a quadratic in $s\le2$ unknowns of the special form $a(y)b(y)=\psi(y)$:
if $\psi-\alpha a-\beta b$ is a nonzero constant $\gamma$ after the shift, $|A|\le|\gamma|/\varepsilon$; if it is $0$
the solutions lie on two lines; otherwise $(a,b)$ are dependent and the equation is univariate. In every case
there is a polynomial witness, which proves $H_1\in\NP$.

\emph{$n=2$, $e=0$ or $1$.} Linear, or one quadratic in $\le4$ unknowns: (bound).

\emph{$n=2$, $e=2$, $s=4$.} After shifting, $A_1B_1=\lambda_1(A_2,B_2)+c_1$ and $A_2B_2=\lambda_2(A_1,B_1)+c_2$.
If a coordinate vanishes, one constraint becomes linear and an $H_1$ instance remains. Otherwise take $i$ with
$M_i=\max(|A_i|,|B_i|)$ maximal; then $\min(|A_i|,|B_i|)\le2c+c_0/\varepsilon$, $c,c_0$ bounding the
coefficients and constants. Guess $i$, the small coordinate and its value: constraint $i$ becomes linear, and an
$H_1$ instance of polynomial size remains.

\emph{$n=2$, $e=2$, $s\le2$.} Compute $G=\gcd(a_1b_1-l_1,a_2b_2-l_2)$ in $\QQ[y_1,y_2]$; integral zeros of $G$ are
those of a line or a binary quadratic (Lagarias), and the common zeros of the cofactors are at most four, found
from a resultant of degree $\le4$.

\emph{$n=2$, $e=2$, $s=3$.} The four arguments satisfy one affine relation
$\rho_1a_1+\rho_2b_1+\rho_3a_2+\rho_4b_2=\kappa$. (i) If it involves one pair only, say $b_1=\rho a_1+\kappa'$
with $\rho\ne0$ (if $a_1$ or $b_1$ is constant, an $H_1$ instance remains), the constraints read
$A_2B_2=\gamma_2a_1+c_2$ and $\alpha A_2+\beta B_2=q(a_1)$ with $q$ quadratic of leading coefficient $\rho$. For
$A_2B_2\ne0$, $\min(|A_2|,|B_2|)\le(|\alpha|+|\beta|)(|\gamma_2a_1|+|c_2|)/|q(a_1)|$, which is $<\varepsilon$ once
$|a_1|$ exceeds a bound of polynomial bit length; so $a_1$ is a polynomial witness, after which at most two
values (or a divisor of a known number) remain. (ii) If it involves both pairs, choose $X$ in pair~2 and $Y$ in
pair~1 so that $(a_1,b_1,X)$ and $(a_2,b_2,Y)$ are coordinates; shifting gives $A_1B_1=\gamma_1\tilde X+c_1$,
$A_2B_2=\gamma_2\tilde Y+c_2$. If no coordinate vanishes, multiplying,
$|A_1B_1A_2B_2|\le C^2(1+1/\varepsilon)^2|\tilde X||\tilde Y|$; cancelling $\tilde X$ and $\tilde Y$ leaves one
coordinate from each pair with product $\le C^2(1+1/\varepsilon)^2$, so one of them is a polynomial witness and
an $H_1$ instance remains.

Witnesses are written out explicitly in every case except (bound) with $s'=2$ and an indefinite irreducible
quadratic part, which is the last statement.
\end{proof}

\begin{remark}\label{I:r:Hthresholds}
Thresholds for $H_n$: $\PP$ at $n=0$; decidable for $n\le2$ \cite[\S4]{Ganz6}; $\NP$-hard under Las Vegas reductions from $n=1$; in $\NP$ for $n\le2$;
undecidable for large $n$ \cite[\S4]{Ganz6}. With unknowns restricted to a box given in binary, $H_1$
is $\NP$-complete under deterministic reductions when each unknown has its own bound: Manders--Adleman's bounded square root problem
\cite{MA78}, $\exists|x|\le c$ with $x^2\equiv A\pmod b$, is $u=x\cdot x$, $u-bz=A$ with $|x|\le c$. Deterministic
$\NP$-hardness of the unbounded $H_1$, $H_2$, $H_3$ is open; $H_4$ is $\NP$-hard deterministically, by
Manders--Adleman and Gauss's three-triangular-number theorem applied to $2\alpha x^2+\beta\sum_{i\le3}(w_i^2+w_i)=2\gamma$.
\end{remark}

\subsubsection*{Two left unknowns}
$\BLIN_r$ asks, for integral matrices $A_1,\dots,A_r$ and a vector $c$, whether $(\sum x_iA_i)y=c$ has a solution
$x\in\ZZ^r$, $y\in\ZZ^N$ (\cite[\S4]{Ganz6}). $\BLIN_1\in\PP$, since $xA_1y=c$ iff $c\in A_1\ZZ^N$; $\BLIN_2$ is decidable \cite[\S4]{Ganz6}, by \cite{Ganz2}.
An $H_n$ instance embeds in $\BLIN_{n+1}$: left unknowns $x_0,\dots,x_n$, right unknowns $w$ and the old unknowns
$z$, rows $x_0w=1$, $x_0\ell^\natural=0$ for the linear equations, $x_tw-x_0\ell_t^\natural=0$ and
$x_t\ell'^\natural_t-x_0\ell''^\natural_t=0$, where $\ell^\natural$ replaces the constant term $\ell^0$ by $\ell^0w$; the
first row forces $x_0=w=\pm1$, and the sign symmetry pairs the solutions.

\begin{theorem}\label{I:t:blin2}
\begin{enumerate}
\item $\BLIN_2$ is $\NP$-hard under deterministic reductions, already on instances with left unknowns $(Y,U)$ and
rows $Up-Yq=0$, $Yp-3Uq=1$ and rows of the form $(T_aU-U_aY)s+MYt-3MUt'=D$; this fragment is $\NP$-complete.
\item $\PELLRES$ --- given an indefinite irreducible integral binary quadratic form $P$, $d\ne0$, $Q\ge1$ and
$(a_0,b_0)$, is there a primitive $(a,b)\equiv(a_0,b_0)\pmod Q$ with $P(a,b)=d$ --- is in $\NP$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is a Stockmeyer--Meyer reduction from simultaneous incongruences \cite[problem AN2]{Garey79}, carried
by a Pell orbit. Let $\varepsilon=2+\sqrt3$, $\varepsilon^n=T_n+U_n\sqrt3$. \emph{Pin.} If $G=Y^2-3U^2=0$ then
$Y=U=0$ and the second row fails; otherwise Cramer's rule gives $(p,q)=(Y,U)/G$, so $G\mid g=\gcd(Y,U)$ while
$g^2\mid G$; hence $g=1$, $G=\pm1$, and $G=1$ since $-1$ is not a square modulo $3$. So $Y+U\sqrt3=\pm\varepsilon^k$,
$k\in\ZZ$. \emph{One row, one gcd.} As $\gcd(Y,3U)=1$, $MYt-3MUt'$ ranges over $M\ZZ$, and $T_aU-U_aY=\pm U_{k-a}$ is
the $\sqrt3$-coordinate of $\pm\varepsilon^{k-a}$; so the row holds iff $\gcd(U_{k-a},M)\mid D$. The Lucas sequence
$U_n$ ($U_{n+1}=4U_n-U_{n-1}$) has $\gcd(U_m,U_n)=|U_{\gcd(m,n)}|$ and, for $n>30$, a primitive prime divisor
\cite{Bilu01}. \emph{Variables.} Give $z_j$ the $j$-th prime $q_j\ge5$ and add, for $2\le r<q_j$, the row with
$a=r$, $M=U_{q_j}$, $D=1$; it holds iff $q_j\nmid k-r$. So $k\bmod q_j\in\{0,1\}$ encodes $z_j$. \emph{Clauses.}
For a clause on $z_a,z_b,z_c$ with falsifying assignment $e$, let $b_C=q_aq_bq_c$ ($>30$), $F_C$ the residue
of $e$ by the Chinese remainder theorem, and add the row with $a=F_C$, $M=U_{b_C}$,
$D=\mathrm{lcm}(U_{b_C/q_a},U_{b_C/q_b},U_{b_C/q_c})$. With $g=\gcd(k-F_C,b_C)$: if $g\ne b_C$ then $U_g\mid D$;
if $g=b_C$ a primitive divisor of $U_{b_C}$ does not divide $D$. So the row holds iff $k\not\equiv F_C\pmod{b_C}$,
i.e.\ iff the clause is satisfied. All constants have $O(q_n^3)$ bits. Membership of the fragment: $k$ may be
taken modulo the product of the periods of $\varepsilon$ modulo the $M$'s, each $<M^2$, and each row is checked by
computing $U_{k-a}\bmod M$ by fast exponentiation.

(2) $\gcd(a,b)^2\mid d$, so primitivity depends only on $(a,b)\bmod d$. The certificate is a class
$(a_1,b_1)$ modulo $Q|d|$ refining $(a_0,b_0)$ with $\gcd(a_1,b_1,d)=1$, a sign pattern, and Lagarias's
certificate for $P(\pm x,\pm y)=d$ with $x,y\ge0$ in the corresponding classes \cite[Theorem~1.1]{Lagarias06}.

\end{proof}
\subsection{Equations in two unknowns and binary quadrics}\label{I:ss:two}

Recall that $D_2(R)$ is the set of $G\in\ZZ[x,y]$, given densely, with a zero in $R^2$. $D_2(\NN)$ is $\NP$-hard under
deterministic reductions by Manders--Adleman \cite{MA78}, since $\alpha x^2+\beta y=\gamma$ has two unknowns. The first
fact over $\ZZ$ is that the plain witness does not suffice for membership.

\begin{proposition}\label{I:p:longpell}
For infinitely many primes $p$ there is $r$ such that $x^2-2(pz+r)^2=1$ has an integral solution and every
integral solution has $|x|\ge\exp(c\sqrt p/\log p)$, $c>0$ absolute. The input has $O(\log p)$ bits.
\end{proposition}

\begin{proof}
Let $\varepsilon=3+2\sqrt2$ and $\varepsilon^k=x_k+y_k\sqrt2$; the solutions of $x^2-2y^2=1$ are $\pm\varepsilon^k$, and
$y_{-k}=-y_k$. For an odd prime $p$ let $N_p$ be the order of $\varepsilon$ in $(\ZZ[\sqrt2]/p)^\times$. Since
$\varepsilon^k-\varepsilon^{-k}=2\sqrt2\,y_k$ and $u^2-tu-1=0$ has at most two roots in each of the at most two factor
fields of $\ZZ[\sqrt2]/p$, each residue of $y_k\bmod p$ is taken by at most four $k\in[0,N_p)$; so these $y_k$ give
$\ge N_p/4$ residues. If $N_p\le M$ then $p$ divides $N(\varepsilon^k-1)=2-\varepsilon^k-\varepsilon^{-k}\ne0$ for some
$k\le M$, and the product of these norms has at most $2M^2$ prime factors; with $M=\lfloor\sqrt X/(2\log X)\rfloor$
some prime $p\le X$ has $N_p>\sqrt p/(2\log p)$. For such $p$ let $T=\lfloor N_p/9\rfloor$. The set
$\{\pm y_k\bmod p:0\le k<T\}$ has $\le2T<N_p/4$ elements, so some residue $r$ of a $y_k$ avoids it. Then
$x^2-2y^2=1$, $y\equiv r$ is solvable, and every solution has $y=\pm y_k$ with $k\ge T$, so
$|x|\ge|y|\ge\varepsilon^T/(2\sqrt2)-1$.
\end{proof}

\begin{corollary}\label{I:p:D2hard}
$D_2(\ZZ)$ is $\NP$-hard under Las Vegas reductions, unconditionally: the family $(bv+2)w=a$ of
Proposition~\ref{I:p:split} consists of equations in two unknowns.
\end{corollary}

\subsubsection*{Binary quadrics}
A conic family $U(a;x,y)$ has smooth affine conics as fibres with two points at infinity, which are rational
(split), conjugate imaginary (compact real locus) or conjugate real (Pell type). All such families are in $\NP$ by
Lagarias \cite{Lagarias06}, and the compact ones trivially. The compact case is settled unconditionally by the
following family.

\begin{theorem}\label{I:t:binrep}
Let $\mathrm{BINREP}_9$ be the set of pairs $(k,n)$, $k,n\ge1$, such that $n=x^2+9^ky^2$ for some $x,y\in\ZZ$.
$\mathrm{BINREP}_9\in\NP$, and it is $\NP$-hard under Las Vegas reductions, unconditionally. The reduction outputs $n$
squarefree, prime to $6$, together with its factorisation; so the problem stays $\NP$-complete when the factorisation
of $n$ is part of the input.
\end{theorem}

\begin{proof}
Membership: $|x|,|y|\le\sqrt n$. Let $K=\QQ(i)$, $\OO_K=\ZZ[i]$, $f=3^k$ ($k\ge2$).

\emph{Step 1 (criterion).} For $n$ prime to $3$: $n=x^2+f^2y^2$ is solvable iff there is $\alpha\in\ZZ[i]$ with
$N(\alpha)=n$ and $\alpha/\bar\alpha\equiv\pm1\pmod{f\OO_K}$. Indeed $\alpha=x+fyi$ gives $\alpha\equiv\bar\alpha$. Conversely
$\alpha$ is prime to $3$; if $\alpha\equiv\bar\alpha$ then $f\mid2\,\mathrm{Im}\,\alpha$, so $\alpha=x+fyi$; if
$\alpha\equiv-\bar\alpha$ then $f\mid\mathrm{Re}\,\alpha$ and $i\alpha$ has this form.

\emph{Step 2 (the torus).} As $3$ is inert, $\ZZ_3[i]$ is unramified over $\ZZ_3$ and $\log\colon1+3\ZZ_3[i]\to3\ZZ_3[i]$
is an isomorphism commuting with conjugation, which maps $1+3^j\ZZ_3[i]$ onto $3^j\ZZ_3[i]$. Hence the group $T^1_k$ of
classes $\tau\in(\ZZ[i]/f)^\times$ with $\tau\bar\tau=1$ and $\tau\equiv1\pmod3$ is isomorphic, via $\log$, to
$3\ZZ_3i/3^k\ZZ_3i\cong\ZZ/3^{k-1}$. The element $g=(1+3i)/(1-3i)$ lies in $T^1_k$ and $\log g=2(3i+(3i)^3/3+\dots)=-12i+O(3^5)$
has valuation $1$, so $g$ generates $T^1_k$. Also $-1\notin T^1_k$.

\emph{Step 3 (reduction).} Given PARTITION $(w_1,\dots,w_r)$ with $W=\sum w_i$, choose $k\ge2$ with $3^{k-1}>2W$. Put
$\rho_i=(1+3i)^{w_i}\bmod f$, so $\rho_i/\bar\rho_i\equiv g^{w_i}$ and $\rho_i\equiv1\pmod3$. For each $i$ sample
$\pi_i\equiv\rho_i\pmod f$ uniformly among such elements with $|\pi_i|^2\le X$ ($X$ as in Step~4) until $p_i=N(\pi_i)$ is a prime, distinct from
$p_1,\dots,p_{i-1}$ (primality by \cite{Agrawal04}); output $k$, $n=\prod p_i$ and the $p_i$. Each $p_i$ is $\equiv1\pmod4$
and prime to $3$. An element of norm $n$ is $\alpha=u\prod\pi_i^{(\sigma_i)}$ with $u\in\{\pm1,\pm i\}$,
$\pi^{(1)}=\pi$, $\pi^{(0)}=\bar\pi$, and then $\alpha/\bar\alpha\equiv u^2g^{\sum\epsilon_iw_i}$ with $\epsilon_i=\pm1$
according to $\sigma_i$. Since $u^2=\pm1$ and $T^1_k\cap\{\pm1\}=\{1\}$, Step~1 shows that $(k,n)\in\mathrm{BINREP}_9$ iff
$\sum\epsilon_iw_i\equiv0\pmod{3^{k-1}}$ for some signs, iff $\sum\epsilon_iw_i=0$, as $|\sum\epsilon_iw_i|\le W<3^{k-1}/2$.
Every output is checked, so the reduction is always correct.

\emph{Step 4 (running time).} Take $X=9^{C_0k}$; the sampled $\pi_i$ range over the elements $\equiv\rho_i\pmod f$ in a disc
of radius $\sqrt X$, so by Lemma~\ref{I:l:sample}(2) each sample succeeds with probability $\gg1/\log X=\Omega(1/k)$
(repeated primes are rare). Primality is tested by \cite{Agrawal04}.
\end{proof}

Earlier treatments of compact binary quadrics needed \ERH\ for the prime sampling; the point of the modulus $3^k$ is that
the ray class groups have a bounded $2$-part, so no exceptional character can move with the instance. The same structure
gives the count: in the output instances exactly two of the four generators $u\alpha$ lie in $\ZZ[3^ki]$, so
$\#\{(x,y):x^2+9^ky^2=n\}=2\cdot\#\{\epsilon:\sum\epsilon_iw_i=0\}$.

\begin{theorem}\label{I:t:conictypes}
Each real type contains a family that is $\NP$-hard under Las Vegas reductions: split, $(bv+2)w=a$
(Proposition~\ref{I:p:split}); compact, $x^2+9^ky^2=n$ (Theorem~\ref{I:t:binrep}); Pell type, $x^2-by^2=a$. The
reductions are always correct; their expected running time is polynomial unconditionally for the split and compact types
and conditional on \ERH\ for the Pell type.
\end{theorem}

\begin{proof}[Proof for the Pell type]
Fix $k\ge2$, $f=3^k$, $D=9^k+2$, $\OO=\ZZ[\sqrt D]$. The continued fraction of $\sqrt D$ is $[f;\overline{f,2f}]$, of
even period, so $\OO^\times=\pm\varepsilon^{\ZZ}$ with $\varepsilon=9^k+1+3^k\sqrt D\equiv1\pmod{f\OO}$. As $D\equiv2\pmod3$,
$3$ is inert and $\OO_3=\ZZ_3[\sqrt D]$. For $\beta\in\OO$ with $\beta\equiv\pm1\pmod3$ write $\beta=\pm\beta_1$, $\beta_1\equiv1$,
and let $\mathrm{pr}(\beta)\in3\ZZ_3/3^k\ZZ_3\cong\ZZ/3^{k-1}$ be the $\sqrt D$-coefficient of the $3$-adic logarithm of
$\beta_1$. Since $\log$ is an isomorphism $1+3\OO_3\to3\OO_3$ carrying $1+3\ZZ_3$ onto $3\ZZ_3$: $\mathrm{pr}$ is a
homomorphism, $\mathrm{pr}(\bar\beta)=-\mathrm{pr}(\beta)$, and $\beta$ is congruent to a rational integer modulo $f\OO$ iff
$\mathrm{pr}(\beta)=0$. For $g=1+3\sqrt D$, $\mathrm{pr}(g)=3(1+3D)+O(3^4)$ has valuation $1$ and generates.

Given PARTITION $(w_i)$ with $W=\sum w_i<3^{k-1}/2$, sample $\pi_i\in\OO$ with $\pi_i\equiv\pm g^{w_i}\pmod{f\OO}$ and
$N(\pi_i)=p_i$ distinct primes not dividing $6D$, and output $a=\prod p_i$, $b=f^2D$. A solution of $x^2-by^2=a$ is
$\alpha=x+yf\sqrt D\in\ZZ+f\OO$ of norm $a$; unique factorisation of the invertible ideal $\alpha\OO$ gives
$\alpha=u\prod\pi_i^{(\sigma_i)}$ with $u$ a unit ($\equiv\pm1\bmod f\OO$) and $\pi^{(1)}=\pi$, $\pi^{(0)}=\bar\pi$. So
$\alpha\in\ZZ+f\OO$ iff $\sum_i\epsilon_iw_i\cdot\mathrm{pr}(g)=0$, $\epsilon_i=\pm1$ according to $\sigma_i$, iff
$\sum\epsilon_iw_i=0$. Conversely signs with $\sum\epsilon_iw_i=0$ give such an $\alpha$.

\emph{Sampling.} Let $H$ be the quotient of the ideals of $\OO_K$ prime to $3\,\mathrm{cond}(\OO)$ by the principal ideals
with a generator in $1+f\OO$; it is a quotient of a ray class group, of order $h'\le h(\OO)\cdot4\cdot9^{k-1}$, and the targets are
the degree-one primes in one class. By \ERH\ for the class field $L$ and the effective Chebotarev theorem of
Lagarias--Odlyzko \cite{Lagarias77}, for $X=3^{Ck}$ these primes number $\ge X/(2h'\log X)$. Each has a unique generator
with both embeddings positive and $1\le\pi/\bar\pi<\varepsilon^2$; sampling uniform lattice points of the cosets
$\pm g^w+f\OO$ in $O(\log\varepsilon)=O(k)$ boxes covering this sector succeeds with probability
$\gg f^2\sqrt D/(h'\log\varepsilon\log X)\gg1/(k^2\log k\log X)$, using $h(\OO)\log\varepsilon\ll\sqrt D\log D\log\log D$
(class number formula).
\end{proof}

The split case is the divisor reduction of Adleman and Manders with Lemma~\ref{I:l:sample} replacing \ERH; Adleman and
Manders \cite[Theorem~2.3.1]{AMTR78} treat the split form $x^2-a^2y^2=c$ with $a=3^k$, of which Theorem~\ref{I:t:binrep}
is the definite twin. The Pell type needs a field that moves with the instance, since for a fixed real quadratic field the
fundamental unit absorbs every $3$-adic congruence; an unconditional running time for it would need a Chebotarev bound
without exceptional zeros for the ray class fields of $\QQ(\sqrt{9^k+2})$, which we do not have.

\subsubsection*{Rank at least four: the real places decide}
Fix a number field $K$ with integers $\OO_K$ and an integral basis. A diagonal quadric family of rank $r$ over $\OO_K$
is $q_1(a)y_1^2+\dots+q_r(a)y_r^2=n(a)$, $y\in\OO_K^r$, with $q_i,n$ polynomials in parameters $a\in\OO_K^k$; consider
parameters with $n\prod q_i\ne0$. It is \emph{isotropic at an archimedean place} $v$ if the form has a nontrivial zero
over $K_v$, and \emph{totally definite} if $K$ is totally real and the $q_i(a)$ have one sign at every real place.

\begin{theorem}[quadric dichotomy]\label{I:t:quadric}
Let $r\ge4$.
\begin{enumerate}
\item On parameters at which the form is isotropic at some archimedean place, the family is in $\NP\cap\coNP$, and in
deterministic polynomial time given the factorisation of $N_{K/\QQ}(2n\prod q_i)$. So if $K$ has a complex place no
such family is $\NP$-hard unless $\NP=\coNP$.
\item If $K$ is totally real and its inert primes have positive density (e.g.\ $K=\QQ$, $K/\QQ$ cyclic, or $[K:\QQ]$
prime), for $r\ge5$ some totally definite diagonal family of rank $r$ is $\NP$-complete under deterministic reductions, and so is a family of totally definite quadrics with linear terms in four unknowns; for $r=5$ one can
take $x^2+b(z_1^2+z_2^2+z_3^2+z_4^2)=A$ with $b,A\in\ZZ$.
\end{enumerate}
In particular $x^2+b(z_1^2+\dots+z_4^2)=A$, with $b,A$ positive integers, is $\NP$-complete over $\ZZ$ and over $\ZZ[\sqrt2]$ and in $\NP\cap\coNP$ over
$\ZZ[i]$. For $K=\QQ$, part~(2) is essentially the theorem of Manders--Adleman with Lagrange's four squares.
\end{theorem}

\begin{proof}
(1) For $r\ge4$ and a form isotropic at an archimedean place, the integral Hasse principle holds for representations
$Q(y)=n$ on $\OO_K^r$: this follows from strong approximation for the spin group, together with the vanishing of the
relevant Brauer--Manin obstruction \cite{ColliotXu09} (over $\ZZ$, classical, \cite{Cassels78}). At primes
$\mathfrak p\nmid2n\prod q_i$ local solvability is automatic (a nondegenerate form in $\ge2$ variables over a finite field represents every
nonzero element; then Hensel). At $\mathfrak p\mid2n\prod q_i$ it is decided in
polynomial time by a valuation descent: after dividing by the least power of $\pi$, test for a solution with some
unit-coefficient variable a unit (Euler's criterion in the residue field if $\mathfrak p$ is odd, a constant-size search
modulo $\mathfrak p^{2e+1}$ if $\mathfrak p\mid2$, then Hensel), otherwise substitute $y_i=\pi y'_i$ in those variables, which
lowers $v_{\mathfrak p}(n)$; the depth is $\le v_{\mathfrak p}(n)+1$. Real places are a sign test. The factorisation of
$N(2n\prod q_i)$ and of the primes above it (checked by \cite{Agrawal04} and irreducibility tests) is a certificate
for both answers.

(2) \emph{Bounded square roots with prescribed primes.} Let $P$ be a polynomially listable infinite set of odd primes.
Given PARTITION with $n\ge3$ weights (smaller instances are decided directly) and $W=1+\sum w_i$, take the $n$ least
$p_i\in P$, $L=\max(6nW,64,p_n^2)$, $m_i=p_i^{k_i}$ the least power of $p_i$ exceeding $L$ (so $L<m_i\le p_nL$), $b=\prod m_i$,
integers $\kappa_i$ prime to $p_i$ with $|\kappa_i/m_i-w_i/W|\le3/(2m_i)$, $\theta_i=\kappa_ib/m_i$,
$A\equiv\sum\theta_i^2\pmod b$, $\eta=\sum3/(2m_i)<1/(4W)$, $c=\lfloor b\eta\rfloor$. Modulo $m_i$, $x^2\equiv\theta_i^2$ iff
$x\equiv\pm\theta_i$ ($p_i$ odd, $\theta_i$ a unit), so the solutions are $x\equiv\sum\epsilon_i\theta_i\pmod b$, and the least
$|x|$ in that class is $b\cdot\mathrm{dist}(S/W+\delta,\ZZ)$ with $S=\sum\epsilon_iw_i$, $|\delta|\le\eta$: at most $c$ if $S=0$,
and $>b\eta\ge c$ if $S\ne0$. So $\exists|x|\le c$, $x^2\equiv A\pmod b$ iff the instance is solvable \cite{MA78}.
\emph{The family.} Take $P$ the primes inert in $K$ (found by testing irreducibility modulo $p$; by the density
assumption $p_n$ is polynomial in $n$), choose $A$ in its class with $c^2-b<A\le c^2$, and output $x^2+b\sum_{j\le4}z_j^2=A$. Here $A>0$: $c\ge b\eta-1\ge b/\max m_i$ since $b/\max m_i\ge L^2$, so $c^2\ge b\cdot L^n/(p_n^2L^2)\ge b$. A good $x$ gives $(A-x^2)/b\in\NN$, a sum of four squares.
Conversely, for a solution in $\OO_K$, $|\sigma(x)|\le\sqrt A\le c$ at every real $\sigma$; modulo each inert $p_i^{k_i}$,
$\OO_K/p_i^{k_i}$ is local of odd residue characteristic and $x\equiv\pm\theta_i$, so $x\equiv s\pmod{b\OO_K}$ with
$s=\sum\epsilon_i\theta_i\in\ZZ$. Then $\xi=(x-s)/b\in\OO_K$ has all conjugates within $2c/b<1/2$ of each other, so $\xi\in\ZZ$
(the integer $m$ nearest $\sigma_1(\xi)$ has $|N(\xi-m)|<1$). Thus $x\in\ZZ$, $|x|\le c$, $x^2\equiv A\pmod b$. Membership:
total definiteness bounds all conjugates of a solution by $\sqrt A$. For four unknowns use the non-diagonal $2x^2+b\sum_{i\le3}(w_i^2+w_i)=2A$
and Gauss's three triangular numbers (now $\sigma(x)^2\le A+3b/8$, and the spread bound survives because
$c^2+b<b^2/16$; moreover $|x|\le(c^2+3b/8)^{1/2}<3b\eta$ because $b\eta^2\ge c^2/b\ge1$, and $3b\eta$ is below the least $|x|$ of every class with $S\ne0$); for $r\ge6$ add $(A+1)(z_5^2+\dots)$, which forces the extra variables to vanish.
\end{proof}

For rank $2$ the theorem fails in both directions (Theorem~\ref{I:t:conictypes}); rank $3$ involves spinor
exceptions and is not treated here.
\subsection{The Brauer--Manin obstruction on conic bundles}\label{I:ss:bm}
For a non-square $a\in\QQ^\times$ and a separable $f\in\QQ[t]$ of even degree, let $X=X_{a,f}$ be the smooth proper conic
bundle over $\mathbb P^1$ with affine model $y^2-az^2=f(t)$ \cite[\S6]{Berg23}. Write $f=C\prod_{i=1}^mf_i$ with $f_i$ irreducible.
If every $\deg f_i$ is even and $a$ is not a square in any $\QQ[t]/(f_i)$, then $\Br X/\Br\QQ$ is generated by the classes
$A_i=(a,f_i)$, whose only relation is that their sum is constant \cite[Theorem~6.5(e)]{Berg23}. For a place $v$ and
$P\in X(\QQ_v)$ put $x_v(P)=(\inv_vA_i(P))_i\in\FF_2^m$ and $T_v=x_v(X(\QQ_v))$; local images may be computed on the
dense affine part with $f(t)\ne0$. By \cite[Lemma~3.1(a)]{Berg23}, $X(\mathbb A_\QQ)^{\Br}\ne\emptyset$ iff there are
$x_v\in T_v$, almost all $0$, with $\sum_vx_v=0$.

\begin{theorem}\label{I:t:bm}
Deciding $X_{a,f}(\mathbb A_\QQ)^{\Br}\ne\emptyset$, given $a$ and $f$, is $\NP$-complete under Las Vegas reductions, whose
expected running time is polynomial conditional on \DGRH; hardness holds even when the factorisations of $a$ and of the
leading coefficient of $f$ are part of the input. Conditional on Schinzel's hypothesis \SchH, deciding $X_{a,f}(\QQ)\ne\emptyset$
is $\NP$-complete under the same reductions.
\end{theorem}

\begin{lemma}\label{I:l:parity}
\emph{PARITY-CHOICE}: given lists $S_1,\dots,S_r\subseteq\FF_2^m$, each of the form $\{0,w\}$ with $w$ of even weight or
$\{e_i:i\in I\}$ with $|I|=3$, decide whether $0\in S_1+\dots+S_r$. It is $\NP$-complete, also with an even number of lists
of the second kind and with the vectors $w$ of disjoint supports.
\end{lemma}

\begin{proof}
From monotone 1-in-3 SAT \cite{Schaefer78}: duplicate every clause (now every variable occurs an even number of times
and there are $K$ clauses, $K$ even); take coordinates $(\kappa,\mathrm{pos})$, $m=3K$; a variable gives $\{0,w_j\}$
with $w_j$ the sum of its occurrences, a clause gives $\{e_{(\kappa,1)},e_{(\kappa,2)},e_{(\kappa,3)}\}$. At each coordinate the
sum is [the literal there is true] $+$ [the clause picks that position], which vanishes everywhere iff every clause picks
its unique true literal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:t:bm}]
\emph{Construction.} Start from Lemma~\ref{I:l:parity} with clause lists $I_1,\dots,I_K$ and variable vectors
$w_1,\dots,w_J$. Let $M_2=4\prod_{\text{odd }\ell\le2m}\ell$, $d_i=M_2^2i^2$ ($1\le i\le m$), so all prime factors of
$d_i-d_{i'}$ are $\le2m$. Let $B=m^{10}$, $N_0=(m!)^2\prod_{\ell\le B}\ell$, and for each gadget $g$ (clause or variable)
draw $u_g$ at random, put $N_g=N_0u_g$ and $V_{g,i}=1+N_g/i^2$; then $N_g+i^2=i^2V_{g,i}$, every $V_{g,i}$ is odd with all
prime factors $>B$, the $V_{g,i}$ of one block are pairwise coprime (a common prime divides $i^2-i'^2<B$), and we resample
until none is a square. Sample distinct primes $>B$: $q_k\equiv1\pmod8$ with Jacobi symbols $(q_k/V_{k,i})=-1$ for $i\in I_k$ and $+1$
otherwise; $p_j\equiv1\pmod8$ with $(p_j/V_{j,i})=(-1)^{w_{j,i}}$, $(p_1/q_k)=-1$ and $(p_j/q_k)=1$ for $j\ge2$. Put
$a=\prod p_j$, $C=\prod q_k$, choose $\gamma$ by the Chinese remainder theorem with $\gamma\equiv2\pmod4$,
$\gamma\equiv M_2^2N_k\pmod{q_k}$, $\gamma\equiv M_2^2N_j\pmod{p_j}$, and, for odd $\ell\le2m$ with $(a/\ell)=-1$,
$\gamma\equiv r_\ell$ with $-r_\ell/a$ a non-residue mod $\ell$ (else $\gamma\equiv1$). Output $f=C\prod_if_i$, $f_i=at^2+\gamma+d_i$.

\emph{Brauer group.} $a\equiv1\pmod8$, $a>0$. Each $f_i$ is Eisenstein at $2$, so irreducible with $\QQ[t]/(f_i)$ ramified at
$2$, while $\QQ(\sqrt a)$ is split at $2$; so $a$ is not a square there and $\Br X/\Br\QQ\cong\FF_2^m/\langle(1,\dots,1)\rangle$.
By quadratic reciprocity $(a/q_k)=\prod_j(p_j/q_k)=-1$ and $(C/p_j)=\prod_k(p_j/q_k)=(-1)^{K[j=1]}=1$.

\emph{Local images.} At $\infty$ and $2$, $a$ is a square: $T_v=\{0\}$. At odd $\ell\le2m$ with $(a/\ell)=1$ likewise. At odd
$\ell\le2m$ with $(a/\ell)=-1$: $\ell^2\mid d_i$, so $f_i(c)\equiv ac^2+\gamma$ has no root mod $\ell$, all $f_i(c)$ are units for
$c\in\ZZ_\ell$, and on the pole disc $(a,f_i(c))_\ell=(a,a)_\ell=(a,-1)_\ell=0$: $T_\ell=\{0\}$. At odd $\ell\nmid aCM_2$ (so
$\ell>2m$, including the bad primes of the $f_i$): at most one $f_i(c)$ is a non-unit, and if $\ell$ is inert the fibre
condition forces its valuation to be even: $T_\ell=\{0\}$. At $q_k$ (inert in $\QQ(\sqrt a)$, $q_k\parallel C$): the fibre
condition needs $1+\sum_iv(f_i(c))$ even, which excludes the pole disc and points with all $f_i(c)$ units, so exactly one
$f_i(c)$ has odd valuation and $x=e_i$; and $\gamma+d_i\equiv M_2^2i^2V_{k,i}$, so $f_i$ has a (simple) root mod $q_k$ iff
$(-(\gamma+d_i)/a\,/\,q_k)=1$ iff $(V_{k,i}/q_k)=(q_k/V_{k,i})=-1$ iff $i\in I_k$: $T_{q_k}=\{e_i:i\in I_k\}$. At $p_j$
($p_j\parallel a$): for $c\in\ZZ_{p_j}$, $f_i(c)\equiv M_2^2i^2V_{j,i}$ is a unit with symbol $w_{j,i}$, and the fibre condition
$(C/p_j)(-1)^{|w_j|}=1$ holds; on the pole disc the symbols are $(a,-1)_{p_j}=0$: $T_{p_j}=\{0,w_j\}$. Every $T_v$ is
nonempty, and $X(\mathbb A)^{\Br}\ne\emptyset$ iff the PARITY-CHOICE instance is solvable.

\emph{Size and randomness.} $N_0$ has $O(B\log B)$ bits and $\deg f=2m$. Residue classes with prescribed Jacobi symbols are
found by sampling ($V_{g,i}$ is not a square, so its Jacobi symbol is a nontrivial character); primes in a class modulo $Q$
are found among the class members below $Q^3$, where under \DGRH\ a proportion $\gg1/\log Q$ is prime. All symbols and
primality are checked, so the output is always correct.

\emph{Membership.} Odd degree is reduced to even degree by $t=c_0+1/s$. Outside $S=\{\infty,2\}\cup\{p\mid a\,\mathrm{lc}(f)
\mathrm{disc}(f)\}$ every place contributes only $0$ (at most one $f_i(c)$ is a non-unit, and every class has even total degree
on the pole disc). The certificate is the factorisation of $a\,\mathrm{lc}(f)\mathrm{disc}(f)$ and one point $c_v$ for each
$v\in S$. Such points can be chosen of polynomial size: the square classes of the $f_i(c)$ are constant on
$c+v^{\rho_v+v(8)+1}\ZZ_v$ when $v(c-\theta)\le\rho_v:=\max_{\theta\ne\theta'}v(\theta-\theta')+v(8)+1$ for all roots $\theta$ of $f$,
and near a root $\theta$ they depend only on the square class of $c-\theta$, all of which occur with
$v(c-\theta)\in\{\rho_v+1,\rho_v+2\}$; $\rho_v$ is bounded by $v(\mathrm{disc}f)$ plus a multiple of $v(\mathrm{lc}f)$. The verifier
computes $\Br X/\Br\QQ$ from the factorisation of $f$ \cite{LLL82} and squareness tests in the fields $\QQ[t]/(f_i)$
\cite[Theorem~6.5]{Berg23}, the symbols by reciprocity, and checks $\sum_vx_v(c_v)=0$ on it.

\emph{Rational points.} For $y^2-az^2=f(t)$, Colliot-Th\'el\`ene and Sansuc \cite{ColliotSansuc82} proved, assuming \SchH,
that the Brauer--Manin obstruction is the only obstruction to the Hasse principle; so $X(\QQ)\ne\emptyset$ iff
$X(\mathbb A)^{\Br}\ne\emptyset$.
\end{proof}

\begin{remark}\label{I:r:bm}
Every local problem above is easy; the hardness sits in the global reciprocity sum over polynomially many places and
an unbounded elementary abelian Brauer group. With the degree of $f$ bounded, $\Br X$ is bounded and the problem is
decided by finitely many local computations after factoring the bad primes. \cite{Berg23} show that obstructions may
need arbitrarily many Brauer classes; Theorem~\ref{I:t:bm} is the algorithmic counterpart. Unlike
Lemma~\ref{I:l:sample}, the moduli here are products of the large random numbers $V_{g,i}$, and we cannot exclude an
exceptional character for them; whether the running time can be made polynomial unconditionally, for instance with
Gallagher's prime number theorem with an exceptional zero \cite{Gallagher70}, is left open.
\end{remark}
\subsection{Under effective Mordell and uniform Bombieri--Lang}\label{I:ss:cond}

This subsection uses the announced statements \EMS, \ABCQ\ and \UBLC\ of \cite{Alpoge}, in the form fixed in
Section~\ref{s:hyp}. Each result names the hypotheses it uses; nothing in the earlier subsections depends on them.

\begin{proposition}[conditional on \EMS; cubic case conditional on \ABCQ]\label{I:p:thue}
Conditional on \EMS, the binary form equation $F(x,y)=m$, with $F\in\ZZ[x,y]$ a squarefree form of degree $r\ge3$ and
$m\ne0$ in the input, has a solution of polynomial bit length if it has one; so its solvability is in $\NP$. For cubic $F$
the same holds conditional on \ABCQ\ alone.
\end{proposition}

\begin{proof}
The projective closure $F(x,y)=mz^r$ is smooth (Euler's identity at affine points; at infinity a singular
point would be a multiple root of $F$), so the affine curve is geometrically irreducible of genus
$(r-1)(r-2)/2\ge1$ with $r\ge3$ places at infinity, $2g+n>2$, and \EMS\ bounds the height of its integral points
polynomially in $r$ and the coefficient size. For cubic $F$ use instead the covariants $H$, $G$ and the syzygy
$4H^3=G^2+27\,\mathrm{disc}(F)F^2$ \cite{Mordell69}: $(X,Y)=(4H(x,y),4G(x,y))$ is an integral point on
$Y^2=X^3-432\,\mathrm{disc}(F)m^2$, so $\log|X|$ is linear in the input length by Lemma~\ref{I:l:hall}. If $F$ is
irreducible, $F-m$ and $H-X/4$ have no common component, and $x$ is a root of their resultant in $y$, a nonzero
polynomial of degree $\le6$ with coefficients of polynomial size; an integral root divides the lowest nonzero
coefficient. Likewise for $y$. If $F=L\cdot P$ with $L$ linear, $L(x,y)$ is a divisor $e$ of $m$, named in the
certificate, and $L=e$, $P=m/e$ is zero-dimensional.
\end{proof}

\begin{lemma}[Hall's bound from \ABCQ]\label{I:l:hall}
Conditional on \ABCQ, there is an absolute constant $c_0$ such that every solution of $ax^p+by^q=c$ in integers,
with $abc\ne0$, $p,q\ge2$, $1/p+1/q<1$ and $|x|,|y|\ge2$, satisfies $\log\max(|ax^p|,|by^q|)\le21(c_0+3\log|abc|)$.
In particular, for $y^2=x^3+k$, $\log|x|=O(1+\log|k|)$.
\end{lemma}

\begin{proof}
Let $g=\gcd(ax^p,by^q)$; it divides $c$. Rearranged with signs, the coprime triple $ax^p/g$, $by^q/g$, $-c/g$ sums to
zero, and its radical is at most $|abc|\,|x|\,|y|$. Apply \ABCQ\ with $n=6$, $\eta=1/7$, $c_0=\log\mathrm{tower}(3,162)$:
with $X=\max(|ax^p|,|by^q|)$, using $|x|\le X^{1/p}$, $|y|\le X^{1/q}$ and $g\le|c|$,
$X\le e^{c_0}|abc|^{2+\eta}X^{(1/p+1/q)(1+\eta)}$. Since $1/p+1/q\le5/6$, the exponent is $\le40/42$, which gives the bound.
\end{proof}

By Lemma~\ref{I:l:hall}, conditional on \ABCQ, the set of $(a,b,c,p,q)$ with $1/p+1/q<1$ for which $ax^p+by^q=c$
has an integral solution is in $\NP$ with the solution as witness ($p,q\le\log_2X$ when $|x|,|y|\ge2$; the cases
$|x|\le1$ or $|y|\le1$ are binomial equations). This covers Mordell curves, perfect-power differences and the
hyperbolic three-term families; unconditionally, Baker's method gives only exponential bounds.

\subsubsection*{The constant-ambiguity barrier}
$\UP_{\le c}$ is the class of languages with a polynomial-time verifier that accepts at most $c$ witnesses of
polynomial length for every input. $\UP_{\le c}\subseteq\SPP$: with $f(x)$ the number of accepted witnesses,
$g=\sum_{j=1}^{c}(-1)^{j+1}\binom fj$ is a $\mathsf{GapP}$ function (guess $j$ increasing witnesses) and
equals $[f\ge1]$ because $0\le f\le c$. So an $\NP$-hard language in $\UP_{\le c}$ gives $\NP\subseteq\SPP$, which
implies $\mathsf{PP}^{\NP}=\mathsf{PP}$, since $\SPP$ is low for $\mathsf{PP}$ \cite{Fenner94}. A variety is
\emph{hereditarily of general type} if every positive-dimensional closed subvariety of it is of general type;
for curves this means that every geometric component has geometric genus $\ge2$. We use \UBLC\ (Section~\ref{s:hyp})
in the form: for $X\subseteq\Qbar^N$ cut out in degree $\le\sigma$, $N\le\sigma$, hereditarily of general type, and a
number field $K$ of degree $\le\sigma$, $\#X(K)\le B_\sigma:=\mathrm{ack}(23,\sigma+1)$. (The announced statement is
formulated with a predicate on function fields; we read it as ``of general type''.)

\begin{theorem}[conditional on \UBLC]\label{I:t:ambiguity}
\begin{enumerate}
\item Let $F\in\ZZ[x,w_1,\dots,w_k]$ be such that the fibre $V_x=\{F(x,\cdot)=0\}$ is hereditarily of general type for
all but finitely many $x$, and let $p$ be a polynomial. Then
$L_{F,p}=\{x:\exists w\in\ZZ^k,\ |w_i|<2^{p(|x|)},\ F(x,w)=0\}$ lies in $\UP_{\le B}$, $B=B_\sigma$,
$\sigma=\max(k,\deg F)$; it is not $\NP$-hard unless $\NP\subseteq\SPP$.
\item Fix $r\ge4$. Conditional also on \EMS, $\{(F,m):\exists(u,v)\in\ZZ^2,\ F(u,v)=m\}$, with $F$ a binary form of
degree $r$ and nonzero discriminant and $m\ne0$, lies in $\NP\cap\UP_{\le B_r}$ and is not $\NP$-hard unless
$\NP\subseteq\SPP$.
\end{enumerate}
The genus bound is sharp, unconditionally: genus-$0$ fibres carry the $\NP$-complete set of Manders--Adleman with an
unbounded number of witnesses, and the integral points of the genus-$1$ curves $y^2=u^3+2t^6$ are unbounded in number.
\end{theorem}

\begin{proof}
(1) For $x$ outside the finite exceptional set, accepted witnesses are distinct points of $V_x(\QQ)$, at most $B$ by
\UBLC\ with $K=\QQ$; the exceptional $x$ are handled by a table with at most one witness. (2) $F(u,v)=mz^r$ is a
smooth plane curve (Proposition~\ref{I:p:thue}), of genus $\ge3$, so its integral points number at most $B_r$, and
\EMS\ gives polynomial length. Sharpness: the parabolas $\alpha y_1^2+\beta y_2=\gamma$ have as many witnesses as
there are $y_1\le\sqrt{\gamma/\alpha}$ in prescribed residue classes. Since $y^2=u^3+2$ has positive rank, for any
points $(a_j/e_j^2,b_j/e_j^3)$ on it and $t=\mathrm{lcm}(e_j)$ the points $(t^2a_j/e_j^2,t^3b_j/e_j^3)$ are integral on
$y^2=u^3+2t^6$.
\end{proof}

\begin{remark}[conditional on \UBLC]\label{I:r:witnessloc}
Assume \UBLC. By Theorem~\ref{I:t:ambiguity}(1), every Diophantine representation $(F,p)$ of an $\NP$-complete language has, unless
$\NP\subseteq\SPP$, infinitely many fibres containing a positive-dimensional subvariety not of general type.
For families $F(x;w_1,w_2)$ with one parameter it follows that an $\NP$-complete one has, unless
$\NP\subseteq\SPP$, infinitely many fibres that are the whole plane or have a geometric component of genus $\le1$; the Manders--Adleman family
$\alpha y_1^2+\beta y_2=\gamma$ has parabolas as fibres.
\end{remark}
\providecommand{\Dh}{\mathsf{D}^{\mathrm{h}}}
\providecommand{\FPSPACE}{\mathsf{FPSPACE}}
\providecommand{\PSPACE}{\mathsf{PSPACE}}
\providecommand{\AM}{\mathsf{AM}}
\providecommand{\HN}{\mathrm{HN}}
\providecommand{\HALT}{\mathrm{HALT}}
\providecommand{\SAT}{\mathrm{SAT}}
\providecommand{\sharpP}{\#\mathsf{P}}
\providecommand{\ER}{\exists\mathbb{R}}
\providecommand{\QBLIN}{\mathrm{Q\text{-}BLIN}}
\providecommand{\BQ}{\mathrm{BQBLIN}}
\providecommand{\CP}{\mathbb{C}P}

\section{Further exact complexities}\label{s:further}

This section collects exact complexity results for problems of the same kind as in
Sections~\ref{s:npd} and~\ref{s:complexity}: existence and number of solutions of polynomial equations, read
either directly or through a geometric avatar. There are five groups. In~\S\ref{N:ss:maps} the equations are
the values of the cup form, and the question is which degrees maps to $\CP^2$ and $\CP^3$ can
have. In~\S\ref{N:ss:rings} the base ring $\ZZ$ is replaced by a function ring; for every nonzero commutative
$\CC$-algebra the Diophantine problem with integer constants is Hilbert's Nullstellensatz problem, and Manin's
bilinear systems are complete for it; over $\FF_q[t]$ the analogue of $\NP=\Dh$ holds without Yu's theorem. In~\S\ref{N:ss:piso} the bounded bilinear problem of
Section~\ref{s:complexity} is classified up to polynomial-time isomorphism. In~\S\ref{N:ss:avg} an
$\NP$-hard family of Section~\ref{s:complexity} is shown to be generically easy. In~\S\ref{N:ss:ti} integral
$2\times2\times2$ tensor isomorphism is shown to need exponentially long witnesses and yet to lie in $\NP$.

Throughout, $\HN$ is the problem: given polynomials $f_1,\dots,f_s\in\ZZ[x_1,\dots,x_n]$ (lists of monomials with
binary coefficients and exponents), decide whether they have a common zero in $\CC^n$. It is $\NP$-hard
and lies in $\PSPACE$; Koiran proved $\HN\in\AM$ under \ERH\ \cite{Koiran96}. $\ER$ is the class of problems
polynomial-time reducible to the existential theory of the reals. $A\cong_pB$ means that there is a
polynomial-time bijection $h$ of $\{0,1\}^*$ with polynomial-time inverse and $x\in A\iff h(x)\in B$.

\subsection*{Main results}
\begin{enumerate}
\item Degrees of maps from a closed oriented $4$-manifold $M$ to $\CP^2$ are the values of the intersection form.
Deciding whether $n$ is such a degree is in $\PP$ for indefinite $M$ and for smooth definite $M$ except
$b_2=2$, where it is the two-squares problem; it is in $\NP$ for topological definite $M$
(Theorem~\ref{N:t:cp2}).
\item With one additional linear functional on $H^2$, existence of a map $\#k\CP^2\to\CP^2$ of given degree
and given weight is $\NP$-complete and counting their homotopy classes is $\sharpP$-complete under
parsimonious reductions (Theorem~\ref{N:t:weight}). On smooth spin $6$-manifolds, existence of a degree-$12$ map to
$\CP^3$ is $\NP$-hard and counting is $\sharpP$-hard (Theorem~\ref{N:t:cp3}).
\item For every nonzero commutative $\CC$-algebra $R$ (for example $\CC[z]$, entire functions, $C(\CC,\CC)$),
solvability of polynomial systems with integer coefficients over $R$ is $\HN$; Manin's bilinear systems for
$B=d\,uv$ are $\HN$-complete over $R$ and $\ER$-complete over $\RR$ (Theorem~\ref{N:t:alg}). Bounded-degree
counting over $\FF_q[z]$ is $\sharpP$-complete (parsimonious) and connected-component counting over $\CC[z]$ is
$\FPSPACE$-complete under polynomial-time Turing reductions (Proposition~\ref{N:p:deg}). For odd $q$, every $\NP$ subset of $\FF_q[t]$ is honestly
Diophantine with witnesses of polynomial degree (Theorem~\ref{N:t:fq}).
\item For every nonzero $B$ and $N\ge N_B$, the bounded bilinear problem $\BQ_N(B)$ is $p$-isomorphic to
$\SAT$, and Hilbert's tenth problem is $p$-isomorphic to the halting set (Theorem~\ref{N:t:piso}).
\item The Pell-type family $x^2-by^2=a$, which is $\NP$-hard under Las Vegas reductions, is generically decidable
in polynomial time: a certified ``no'' exists for all but a proportion $O((\log\log M)^{-1/2})$ of the pairs in
$[1,M]^2$ (Theorem~\ref{N:t:pell}).
\item Isomorphism of integral $2\times2\times2$ tensors has instances whose least witness has exponential bit
length, and is nevertheless in $\NP$ via compact certificates (Theorems~\ref{N:t:tiexp} and~\ref{N:t:tinp}).
\end{enumerate}
All results are unconditional except the $\AM$ upper bounds, which use \ERH\ through Koiran's theorem, the
expected running time of the Las Vegas reduction quoted in item~5 (\ERH, Section~\ref{s:complexity}), and the
use of Prestel's bound \cite{Prestel87} (cited, a theorem) in Theorem~\ref{N:t:fq}.

\subsection{Maps between manifolds}\label{N:ss:maps}

For a closed oriented manifold $M$ and a closed oriented manifold $Y$ of the same dimension let
$D(M,Y)\subseteq\ZZ$ be the set of degrees of continuous maps $M\to Y$. Let $h\in H^2(\CP^m;\ZZ)$ be the
positive generator. For a closed oriented $4$-manifold $M$ let $Q_M$ be its intersection form on
$L_M=H^2(M;\ZZ)/\mathrm{torsion}$; by Poincar\'e duality it is unimodular.

\begin{lemma}\label{N:l:hom}
Let $M$ be a closed oriented manifold of dimension $2m$. Then $f\mapsto f^*h$ is a bijection
$[M,\CP^m]\to H^2(M;\ZZ)$, and $\deg f=\langle (f^*h)^m,[M]\rangle$. In particular
$D(M,\CP^2)=\{Q_M(x,x):x\in L_M\}$ for $\dim M=4$.
\end{lemma}

\begin{proof}
$M$ has the homotopy type of a CW complex (a closed topological manifold is an ANR), and
$H^j(M;G)=0$ for $j>2m$ and every abelian group $G$. The map $\CP^m\to\CP^\infty$ has homotopy fibre
$S^{2m+1}$, which is simply connected, so by obstruction theory the obstructions to lifting a map
$M\to\CP^\infty$ to $\CP^m$ lie in $H^{j+1}(M;\pi_j(S^{2m+1}))$ and those to uniqueness of the lift up to
homotopy in $H^{j}(M;\pi_j(S^{2m+1}))$, with $j\ge2m+1$; all vanish. Hence $[M,\CP^m]\to[M,\CP^\infty]$ is a
bijection. As
$\CP^\infty=K(\ZZ,2)$, $[M,\CP^\infty]=H^2(M;\ZZ)$ via $f\mapsto f^*h$. Since $h^m$ is the fundamental class of
$\CP^m$, $\deg f=\langle f^*(h^m),[M]\rangle=\langle(f^*h)^m,[M]\rangle$. For $m=2$ the pairing only depends on
$x$ modulo torsion and equals $Q_M(x,x)$.
\end{proof}

The lemma is classical; we record it because it turns the degree question into the representation problem for
the form $Q_M$. We take $M$ to be given by a Gram matrix of $Q_M$ (integers in binary); this is the only
information the problem depends on. By Freedman every unimodular form is the intersection form of a closed
simply connected topological $4$-manifold \cite{Freedman82}; by Donaldson a definite form of a closed smooth
oriented $4$-manifold is diagonal over $\ZZ$ \cite{Donaldson87}.

\begin{theorem}\label{N:t:cp2}
Let $M$ be a closed oriented $4$-manifold and $n\in\ZZ$.
\begin{enumerate}
\item If $Q_M$ is indefinite, $D(M,\CP^2)$ is $\ZZ$, or $\ZZ\setminus(4\ZZ+2)$, or $2\ZZ$; it is $\ZZ\setminus(4\ZZ+2)$ iff
$Q_M\cong\langle1\rangle\oplus\langle-1\rangle$, and $2\ZZ$ iff $Q_M$ is even. Membership $n\in D(M,\CP^2)$ is
decidable in polynomial time.
\item If $M$ is smooth and $Q_M$ is positive definite of rank $b$, then $D(M,\CP^2)$ is the set of sums of $b$
squares. Membership is in $\PP$ for $b\ne2$, and for $b=2$ it is the two-squares problem, which lies in
$\NP\cap\coNP$. (Negative definite forms give the negatives of these sets.)
\item For arbitrary definite $Q_M$, membership is in $\NP$.
\end{enumerate}
\end{theorem}

\begin{proof}
Compute rank, signature and type (whether all diagonal entries are even) of the Gram matrix in polynomial
time, by Gaussian elimination over $\QQ$ with Bareiss' fraction-free bounds.

(1) By the classification of indefinite unimodular forms (Hasse--Minkowski, Serre \cite[Ch.~V]{Serre73}) an
odd indefinite form is $a\langle1\rangle\oplus b\langle-1\rangle$ with $a,b\ge1$, and an even indefinite one is
$c E_8\oplus d H$ with $d\ge1$ ($c\in\ZZ$, $-E_8$ for $c<0$). Even forms take only even values, and $H$, with
$H(x,y)=2xy$, takes every even value; so the value set is $2\ZZ$. For $\langle1\rangle\oplus\langle-1\rangle$ the
values are $x^2-y^2=(x-y)(x+y)$, a product of two integers of equal parity: exactly the integers
$\not\equiv2\pmod4$. If $a+b\ge3$ the form contains $\langle1,1,-1\rangle$ or $\langle1,-1,-1\rangle$, and it is
enough to see that $x^2+y^2-z^2$ represents every integer (then so does its negative): odd and $4\ZZ$-values
come from $y=0$, and $n\equiv2\pmod4$ is $1+(n-1)$ with $n-1=x'^2-z^2$ odd.

(2) By Donaldson's theorem $Q_M\cong b\langle1\rangle$. For $b=1$ test whether $n$ is a square; for $b=3$ use
Legendre's theorem ($n\ge0$ is a sum of three squares iff it is not $4^a(8c+7)$); for $b\ge4$ every $n\ge0$ is a
value (Lagrange). For $b=2$ a ``yes'' certificate is $(x,y)$, and a ``no'' certificate is the prime
factorisation of $n$, with primality checked in polynomial time \cite{Agrawal04}, exhibiting a prime
$p\equiv3\pmod4$ to an odd power (Fermat--Euler).

(3) Let $Q$ be positive definite (else replace by $-Q$, $n$ by $-n$) with Gram matrix $G$. If $x^{\mathsf T}Gx=n$,
Cauchy--Schwarz for the inner product $G$ gives $x_i^2=(e_i^{\mathsf T}G^{-1}Gx)^2\le(G^{-1})_{ii}\,n$. Since $G$
is unimodular, $G^{-1}=\pm\operatorname{adj}G$ has integer entries of polynomial bit length (Hadamard), so some
witness has polynomially many bits, and it is checked in polynomial time.
\end{proof}

\begin{remark}\label{N:r:cp2open}
(a) For topological definite $M$ we do not know whether the problem is $\NP$-hard. Representing a
given integer by a positive definite lattice is the exact-norm problem; the unimodularity forced by Poincar\'e
duality is what blocks the usual reductions, which need lattices of large determinant. For every fixed form of
rank $\ge5$ the problem is in $\PP$, since a sufficiently large integer is represented as soon as it is
represented locally (Tartakowsky; see \cite[Ch.~11]{Cassels78}). (b) Whether $M$ is smoothable is not
decided by $Q_M$ alone, but for simply connected definite $M$ Donaldson's theorem makes diagonality necessary, and
deciding whether a definite unimodular form is diagonal is in $\NP$: a certificate is an orthonormal basis,
whose entries are polynomially bounded by (3). (c) Lemma~\ref{N:l:hom} with $m=3$ gives
$D(\#k\CP^3,\CP^3)=\{x_1^3+\dots+x_k^3\}$, because the products $h_ih_j$ of distinct summand generators vanish.
For $k=3$ this is the set of sums of three integer cubes, for which even decidability is open; on spin
$6$-manifolds the degree problem is $\NP$-hard (Theorem~\ref{N:t:cp3}).
\end{remark}

The definite case becomes $\NP$-complete as soon as one linear condition is added. Let $M_k=\#k\CP^2$ with the
standard basis $h_1,\dots,h_k$ of $H^2$ (so $Q_M=I_k$). For $\omega=\sum\omega_ih_i\in H^2(M_k)$ call
$\langle f^*h\cup\omega,[M_k]\rangle=\sum\omega_ix_i$ (where $f^*h=\sum x_ih_i$) the \emph{$\omega$-weight} of $f$.

\begin{theorem}\label{N:t:weight}
The problem: given $k$, $\omega\in\ZZ^k$ and integers $n,s$ (in binary), decide whether there is a map
$f\colon M_k\to\CP^2$ of degree $n$ and $\omega$-weight $s$, is $\NP$-complete under deterministic reductions;
counting the homotopy classes of such maps is $\sharpP$-complete under parsimonious reductions. Hardness holds
already with $n\le k$ and all $\omega_i>0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{N:l:hom} homotopy classes correspond to $x\in\ZZ^k$ with $\sum x_i^2=n$ and $\sum\omega_ix_i=s$.
Such $x$ satisfy $|x_i|\le\sqrt n$, so the decision problem is in $\NP$ and the count is in $\sharpP$.

Hardness. Start from Lemma~\ref{K:l:ss}: from a $3$-CNF $\varphi$ one computes positive $c_0,\dots,c_m$ and $s_0$
with a polynomial-time bijection between $\{\varepsilon\in\{\pm1\}^{m+1}:\sum\varepsilon_ic_i=s_0\}$ and the
satisfying assignments of $\varphi$. Put $C=\sum c_i$ and $\ell=m+1$. Writing $\varepsilon_i=2y_i-1$, these $\varepsilon$
correspond to $y\in\{0,1\}^\ell$ with $\sum c_iy_i=T_0:=(s_0+C)/2$ (if $s_0+C$ is odd or $|s_0|>C$ there are no
solutions and we output a fixed unsolvable instance). Choose $W=C+1$ and take $2\ell$ items
\[
a_i=c_i+W4^i,\qquad a'_i=W4^i\qquad(0\le i<\ell),\qquad T^*=W\textstyle\sum_{i<\ell}4^i+T_0 .
\]
For $y,y'\in\{0,1\}^\ell$, $\sum_i(a_iy_i+a'_iy'_i)=W\sum_i4^i(y_i+y'_i)+\sum_ic_iy_i$ with
$0\le\sum c_iy_i\le C<W$; so it equals $T^*$ iff $\sum c_iy_i=T_0$ and $\sum4^i(y_i+y'_i)=\sum4^i$, and since
$y_i+y'_i\in\{0,1,2\}$ are base-$4$ digits the latter means $y'_i=1-y_i$ for all $i$. Hence the $0/1$ vectors
$z=(y,y')$ with $\sum z_j=\ell$ and $\sum a_jz_j=T^*$ correspond bijectively to the $y$ above; in fact every
$0/1$ solution of $\sum a_jz_j=T^*$ has exactly $\ell$ ones.

Now let $k=2\ell$, $A=\max_ja_j$, $L=T^*+\ell A+1$, $\omega_j=L+a_j>0$, $n=\ell$, $s=L\ell+T^*$. Let $x\in\ZZ^k$ with
$\sum x_j^2=\ell$ and $\sum\omega_jx_j=s$. Then $\sum|x_j|\le\sum x_j^2=\ell$, so $|\sum a_jx_j|\le A\ell$, and
$L(\sum x_j-\ell)=T^*-\sum a_jx_j$ has absolute value $<L$; hence $\sum x_j=\ell=\sum x_j^2$. As
$x_j^2-x_j\ge0$ for integers, with equality iff $x_j\in\{0,1\}$, every $x_j\in\{0,1\}$, exactly $\ell$ of them are
$1$, and $\sum a_jx_j=T^*$. Conversely every such $0/1$ vector is a solution. The composite of the bijections is
computable in polynomial time in both directions, so the reduction is parsimonious; all numbers have
polynomially many bits, and $n=\ell=k/2$.
\end{proof}

\begin{remark}\label{N:r:weight}
The degree condition alone is in $\PP$ on $M_k$ (Theorem~\ref{N:t:cp2}(2)), and the weight condition alone is a
single linear equation, also in $\PP$. The hardness comes from their conjunction, which is the
cardinality-constrained subset sum problem in disguise; the reduction is the standard one and we claim no novelty
for it beyond its topological reading. Theorem~\ref{N:t:weight} also shows that the gap between (2) and (3) of
Theorem~\ref{N:t:cp2} is not a smooth-versus-topological phenomenon once one linear condition is imposed: on the
smooth manifolds $M_k$ the refined problem is already $\NP$-complete.
\end{remark}

\subsubsection*{Maps to $\CP^3$}
In dimension $6$ the form of Lemma~\ref{N:l:hom} is the cubic cup form $x\mapsto x^3[M]$ on $H^2(M)$; so the degrees
of maps $M\to\CP^3$ are its values and homotopy classes of degree $d$ are its representations of $d$. Here the
problem is hard on smooth simply connected manifolds, unlike the definite case in dimension~$4$.

\begin{theorem}\label{N:t:cp3}
On closed smooth simply connected spin $6$-manifolds with torsion-free homology, presented by Wall's
invariants: deciding whether there is a map $M\to\CP^3$ of degree $12$ is $\NP$-hard, and counting homotopy
classes of such maps is $\sharpP$-hard under parsimonious reductions.
\end{theorem}

\begin{proof}
By Wall \cite[Theorem~5]{Wall66}, diffeomorphism classes of closed smooth simply connected $6$-manifolds
with torsion-free homology and $w_2=0$ correspond bijectively to systems $(H,G,\mu,p_1)$: free abelian groups
$H,G$, a symmetric trilinear $\mu$ on $H$ and $p_1\colon H\to\ZZ$ with $\mu(x,x,y)\equiv\mu(x,y,y)\pmod2$ and
$p_1(x)\equiv4\mu(x,x,x)\pmod{24}$; here $H=H^2(M)$ and $\mu$ is the cup form. For an integral cubic form $F$ in
$b$ variables let $\mu$ be the polarisation of $12F$: $\mu_{iii}=12f_{iii}$, $\mu_{iij}=4f_{iij}$, $\mu_{ijk}=2f_{ijk}$,
all even; take $p_1=0$ (as $48F\equiv0\pmod{24}$) and $G=0$. By Lemma~\ref{N:l:hom} the resulting $M_F$ has degree
set $12F(\ZZ^b)$, and degree-$12$ classes correspond to $\{x:F(x)=1\}$. Let $c_1,\dots,c_m$ be the items of the proof of
Lemma~\ref{K:l:ss}, renumbered and including the forced item $c_0$ there, and let $T$ be the target (denoted $T+c_0$ in that proof), so that
subsets of sum $T$ correspond bijectively to satisfying assignments; let
$\tilde Q(x,\tau)=(\sum c_ix_i-T\tau)^2+\sum_i(x_i^2-x_i\tau)+\tau^2$ and $F=\tau\tilde Q$. If $F=1$ then $\tau=\pm1$; for
$\tau=1$, $\tilde Q=(\sum c_ix_i-T)^2+\sum x_i(x_i-1)+1\ge1$ with equality iff $x\in\{0,1\}^m$ has sum $T$; for
$\tau=-1$, $F=-\tilde Q(-x,1)\le-1$. So degree-$12$ classes correspond bijectively to satisfying assignments, and
the invariants have polynomial size.
\end{proof}

Membership in $\NP$, and even decidability, of the degree problem on such manifolds is open: by
Remark~\ref{N:r:cp2open}(c) it contains the representation of integers by sums of three cubes.
\subsection{Function rings and other base rings}\label{N:ss:rings}

For a commutative ring $R$ and a nonzero bilinear map $B\colon\ZZ^m\times\ZZ^n\to\ZZ^p$, a $B$-system over $R$ is a
system of rows $\sum_{i,j}a^{(q)}_{ij}B(u_i,v_j)=c_q$ as in Section~\ref{s:complexity}, now with unknowns
$u_i\in R^m$, $v_j\in R^n$ and the same integer data; let $\mathrm{BL}_R(B)$ be the set of $B$-systems solvable over
$R$. Let $\mathrm{H10}_\ZZ(R)$ be the set of finite systems of polynomials with integer coefficients that have a
common zero in $R$. Over $\ZZ$ these problems are undecidable (\cite{Ganz2} and Matiyasevich). The point of the
following theorem is that for function rings over $\CC$ \emph{with integer constants} they collapse to the
Nullstellensatz problem, whatever the analytic nature of the functions.

\begin{lemma}\label{N:l:nss}
Let $R$ be a nonzero commutative $\CC$-algebra. A finite system $F$ of polynomials with coefficients in $\CC$ has a
zero in $R$ iff it has a zero in $\CC$.
\end{lemma}

\begin{proof}
$\CC\subseteq R$ gives one direction. Conversely, if $F$ has no zero in $\CC$, the weak Nullstellensatz gives
$g_q\in\CC[x]$ with $\sum_qg_qf_q=1$. Substituting a zero of $F$ in $R$ gives $0=1$ in $R$, which is impossible
as $R\ne0$.
\end{proof}

\begin{theorem}\label{N:t:alg}
Let $R$ be a nonzero commutative $\CC$-algebra, for example $\CC[z]$, the ring $\mathcal O(\CC)$ of entire
functions, $C^\infty(\RR^d,\CC)$ or $C(\CC,\CC)$.
\begin{enumerate}
\item $\mathrm{H10}_\ZZ(R)=\HN$ and $\mathrm{BL}_R(B)=\mathrm{BL}_\CC(B)\lem \HN$ for every nonzero $B$. Hence all
these problems are in $\PSPACE$, and in $\AM$ under \ERH.
\item If $B(u,v)=d\,uv$ on $\ZZ\times\ZZ$ with $d\neq0$, then $\HN\lem \mathrm{BL}_\CC(B)$; so $\mathrm{BL}_R(B)$ is
$\HN$-complete, in particular $\NP$-hard.
\item For the same $B$, $\mathrm{BL}_\RR(B)$ is $\ER$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The first equality and $\mathrm{BL}_R(B)=\mathrm{BL}_\CC(B)$ are Lemma~\ref{N:l:nss}, since a $B$-system is a
system of quadratic polynomials with integer coefficients in the coordinates of the unknowns. Writing it out
coordinatewise is a polynomial-time reduction to $\HN$. $\HN\in\PSPACE$ by effective Nullstellensatz bounds, and
$\HN\in\AM$ under \ERH\ by \cite{Koiran96}.

(2) First, $\HN$ reduces to its restriction to systems of degree $\le2$: introduce, for each monomial
occurring, new unknowns for the partial products along a repeated-squaring evaluation; this is polynomial in the
bit length of the exponents and preserves zeros over every field. So let $g_1,\dots,g_s$ have degree
$\le2$ in $x_1,\dots,x_n$, $g_q=\sum_{k\le l}\gamma^{(q)}_{kl}x_kx_l+\sum_k\gamma^{(q)}_kx_k+\gamma^{(q)}$. Take left
unknowns $u_0,\dots,u_n$ and right unknowns $v_0,\dots,v_n$ and the rows
\begin{gather*}
d\,u_0v_0=d,\qquad d\,u_kv_0-d\,u_0v_k=0\ (1\le k\le n),\\
\sum_{k\le l}\gamma^{(q)}_{kl}\,d\,u_kv_l+\sum_k\gamma^{(q)}_k\,d\,u_kv_0=-d\gamma^{(q)}\ (1\le q\le s).
\end{gather*}
If $x$ is a zero of the $g_q$, then $u=v=(1,x)$ is a solution. Conversely, let $(u,v)$ be a solution over a
field. Then $u_0v_0=1$; put $x_k=u_kv_0=u_0v_k$. Then $x_kx_l=u_kv_0\,u_0v_l=u_kv_l$ and $x_k=u_kv_0$, so the
last rows say $d\,g_q(x)=0$. The map is computable in polynomial time.

(3) Membership: a $B$-system is an existential sentence over $\RR$. Hardness: the existential theory of the reals
reduces in polynomial time to solvability over $\RR$ of a single system of quadratic equations with integer
coefficients (standard: replace $p>0$ by $p\,y^2=1$, $p\ge0$ by $p=y^2$, $p\ne0$ by $p\,y=1$, a conjunction by a
sum of squares and a disjunction by a product, introducing a new unknown for each subterm so that all equations
are quadratic). The reduction in (2) works verbatim over $\RR$, as it was proved over an arbitrary field.
\end{proof}

\begin{remark}\label{N:r:alg}
(a) The theorem concerns integer constants. With the variable $z$ as a constant the picture changes: over
$\CC[z]$ Hilbert's tenth problem with coefficients in $\ZZ[z]$ is undecidable by Denef \cite{Denef78}, and over
$\mathcal O(\CC)$ its decidability is open. (b) For general nonzero $B$ the gate devices of
Section~\ref{s:complexity} use integrality, and we claim parts (2) and (3) only for $B=d\,uv$; whether
$\HN\lem \mathrm{BL}_\CC(B)$ for every nonzero $B$ is left open here.
(c) Over $\RR$, for an $\RR$-algebra $R$ in place of a $\CC$-algebra, Lemma~\ref{N:l:nss} fails ($x^2+1=0$ is
solvable in $\CC$), so (3) does not transfer to real function rings.
\end{remark}

Bounding degrees gives problems over $\FF_q[z]$ and $\CC[z]$ whose counting versions are of exactly known
complexity. Fix $q$ and consider systems $F$ of polynomials in $x_1,\dots,x_n$ with coefficients in $\FF_q[z]$
(respectively $\ZZ[z]$), together with $D$ in unary; the \emph{degree-$\le D$ solution set} is the set of
$x\in(\FF_q[z]_{\le D})^n$ (respectively $(\CC[z]_{\le D})^n$) with $F(x)=0$. Over $\CC$ it is a complex affine
variety in the $n(D+1)$ coefficients.

\begin{proposition}\label{N:p:deg}
\begin{enumerate}
\item For every fixed prime power $q$ and every fixed $D\ge0$, counting the degree-$\le D$ solutions over
$\FF_q[z]$ is $\sharpP$-complete under parsimonious reductions, and deciding their existence is $\NP$-complete.
\item Over $\CC[z]$, existence of a degree-$\le D$ solution is $\HN$-complete. Counting the connected components
of the degree-$\le D$ solution variety is $\FPSPACE$-complete under polynomial-time Turing reductions, and counting its irreducible components lies in
$\FPSPACE$ and is $\sharpP$-hard.
\end{enumerate}
\end{proposition}

\begin{proof}
Writing $x_i=\sum_{t\le D}x_{it}z^t$ and expanding $F(x)$ in powers of $z$ gives, in polynomial time (degrees of
$F$ in unary or the number of monomials of $F$ polynomially bounded together with $D$; we assume dense
encoding of the $x$-degrees), an equivalent system over the base field in the coefficients $x_{it}$, with a
bijection of solutions. Hence the upper bounds: (1) a solution has $n(D+1)$ coordinates in $\FF_q$ and is checked
in polynomial time; (2) the coefficient system has integer coefficients, so it is an instance of $\HN$,
and the component counts are those of the coefficient variety, for which connected components are counted in
$\FPSPACE$ and irreducible components in $\FPSPACE$ by Bürgisser and Scheiblechner \cite{BurgisserScheiblechner09} (their algorithms run in parallel polynomial time, which over $\QQ$ in the bit model is $\FPSPACE$).

Lower bounds. (1) Given a $3$-CNF $\varphi$, take the equations $x_i^2-x_i=0$ and, for each clause
$\ell_1\vee\ell_2\vee\ell_3$, $(1-\lambda_1)(1-\lambda_2)(1-\lambda_3)=0$ with $\lambda=x_i$ for the literal $x_i$ and
$\lambda=1-x_i$ for $\neg x_i$. Since $\FF_q[z]$ is a domain, $x_i^2=x_i$ forces $x_i\in\{0,1\}$, whatever $D$ is, and
the clause equations then say exactly that the clause is satisfied; so the solutions are the satisfying
assignments. (2) Taking $D=0$ and constant coefficients, the degree-$\le0$ solution variety is the variety of the
given system over $\CC$; $\HN$-hardness is immediate. Scheiblechner \cite{Scheiblechner07} proved that deciding whether a complex affine variety given by integer polynomials is connected is $\PSPACE$-hard; since $\FPSPACE\subseteq\mathsf{FP}^{\PSPACE}$ and connectedness is the question ``is the count $1$?'', counting connected components is $\FPSPACE$-hard under polynomial-time Turing reductions. For irreducible components, apply the reduction of (1) over $\CC$: the variety of $x_i^2=x_i$ and the clause equations is the finite set of satisfying assignments, so both component counts equal $\#\SAT(\varphi)$, which gives parsimonious $\sharpP$-hardness.

\end{proof}

The parsimonious lower bound in (1) is elementary; it is recorded because the unbounded problem over $\FF_q[z]$
behaves quite differently (Theorem~\ref{N:t:fq} below): there $\NP=\Dh$ holds with degree as length, whereas here the
degree is fixed and the problem is a finite-field problem in disguise. We include (2) because it identifies the
exact complexity of the natural counting problem over $\CC[z]$; the content is in the cited theorems.

\subsubsection*{Unbounded degree: $\NP=\Dh$ over $\FF_q[t]$}
Let $q=p^e$ be odd, $A=\FF_q[t]$, $K=\FF_q(t)$, $\epsilon$ a non-square and $\zeta$ a generator of $\FF_q^\times$. Length is
degree, and ``honestly Diophantine'' is Definition~\ref{K:d:D} with this length: a set $L\subseteq A$ is honestly
Diophantine if there is a polynomial $F$ over $A$ such that $f\in L$ iff $F(f,w)=0$ for some $w$ of degree polynomial
in $\deg f$, and $F(f,\cdot)$ has no zero at all when $f\notin L$.

\begin{theorem}\label{N:t:fq}
Let $q$ be odd. Every $\NP$ subset of $\FF_q[t]$ (input by its coefficient list) is honestly Diophantine over
$\FF_q[t]$, with witnesses of degree polynomial in the degree of the input.
\end{theorem}

Unlike Section~\ref{s:npd}, this does not use Yu's theorem. Conjunction is $f^2-\epsilon g^2=0$, disjunction a
product, and $z\ne0$ iff $za=(tb-1)((t-1)c-1)$ is solvable. That every c.e.\ subset of $A$ is Diophantine is due to
Demeyer \cite{Demeyer07}; what is new is the length of the witnesses.

\begin{lemma}[degree comparison]\label{N:l:LT}
Let $g\in A$ be nonconstant. Then $\deg r<\deg g$ iff for $h=g$ or $h=g+1$ there are $X,Y,U,Z\in A$, $Z\ne0$, with
$Z^2(h^2-\epsilon tr^2)=X^2-\epsilon Y^2-tU^2$; the witnesses can be taken of degree $O(\deg g)$.
\end{lemma}

\begin{proof}
Rewrite as $Z^2h^2=(X^2-\epsilon Y^2)-t(U^2-\epsilon(Zr)^2)$. Since $u^2-\epsilon v^2$ is anisotropic over $\FF_q$, the two
brackets have even and odd degree (or vanish), so nothing cancels and $2\deg(Zh)\ge1+2\deg(Zr)$. Conversely,
pick $h\in\{g,g+1\}$ with $h(0)\ne0$ and put $c=h^2-\epsilon tr^2$. At $t=0$ and at $\infty$ (where
$\deg c=2\deg h$ with square leading coefficient) $c$ is a nonzero local square, so $\langle1,-\epsilon,-t,-c\rangle$
contains a hyperbolic plane; at all other places $\langle1,-\epsilon,-t\rangle$ is a unimodular ternary form,
isotropic. By Hasse--Minkowski the form is isotropic over $K$, and a zero has $Z\ne0$ because
$\langle1,-\epsilon,-t\rangle$ is anisotropic at $\infty$. Prestel's bound for zeros of quadratic forms over $\FF_q(t)$
\cite{Prestel87} gives a zero of degree $O(\deg g)$.
\end{proof}

\begin{lemma}[$p$-powers]\label{N:l:Frob}
Let $k$ be a finite field of characteristic $p$, and $z\in k[s]$ with $z'$ a nonzero constant. Then $y=z^{p^r}$
for some $r\ge0$ iff $y-z=u^p-u$ for some $u\in k[s]$ and, for each $c\in\FF_p$, $y+c\ne0$ and
$1/(y+c)-1/(z+c)=v^p-v$ for some $v\in k(s)$; the witnesses then have degree $O(\deg y)$.
\end{lemma}

\begin{proof}
If $y=z^{p^r}$ take $u=\sum_{i<r}z^{p^i}$, $v=\sum_{i<r}(z+c)^{-p^i}$. Conversely, poles of $v^p-v$ have order
divisible by $p$, and $z+c$ has only simple zeros. So at each zero of $z+c$ also $y+c$ vanishes; since $p$ is
odd, each simple zero of $y+c$ is \emph{matched} (a zero of $z+c$ where the difference is regular), and every
other zero of $y+c$ has order divisible by $p$. If $y'=0$, $y=y_1^p$ and the conditions hold for $y_1$ (with
$u-y_1$, $v-1/(y_1+c)$); induct on the degree. If $y'\ne0$, let $d=\deg y$, $d_0=\deg z$, and $s$ the number of
matched points. A zero of $y+c$ of order divisible by $p$ is a zero of $y'$ of at least that order, so the
unmatched zeros have total order $\le d-1$; counting all zeros of all $y+c$ gives $s\ge(p-1)d+1$, and counting
the $pd_0$ zeros of all $z+c$ gives $s\ge pd_0-(d-1)/p$. At a matched point $y-z$ vanishes doubly. If $y\ne z$,
then $2s\le\max(d,d_0)$, contradicting the first bound if $d\ge d_0$ and the second if $d<d_0$.
\end{proof}

\begin{lemma}[scales and composition]\label{N:l:comp}
(a) The relation ``$T=t^P$ and $y=f^P$ for some power $P$ of $q$'' is honestly Diophantine over $A$, with
witness degrees $O(P(1+\deg f))$. (b) The graph $\{(c,b,c\circ b)\}$ of composition is honestly Diophantine
over $A$.
\end{lemma}

\begin{proof}
(a) Impose the condition of Lemma~\ref{N:l:Frob} for $(t,T)$, $(f^p+t,w)$, $(f^p+2t,w')$, and $w'=w+T$,
$y^p=w-T$. Then $T=t^{P_1}$, $w=(f^p+t)^{P_2}$, $w'=(f^p+2t)^{P_3}$; let $P$ be the least $P_i$, take $P$-th roots
of $w'=w+T$ and differentiate: $2[P_3=P]=[P_2=P]+[P_1=P]$ in $\FF_p$, and as $p$ is odd all brackets are $1$. So
$y^p=f^{pP}$. Repeating with $(f,y)=(\zeta,\zeta)$ and the same $T$ forces $\zeta^P=\zeta$, i.e.\ $P$ a power of $q$.
For such $T$ we have $f(T)=f^P$. (b) $y=c\circ b$ iff there are $T_1=t^{P_1}$, $T=t^P$ as in (a) with $\deg b<\deg T_1$,
$\deg T_1<\deg T$, $\deg c(T_1)<\deg T$, $\deg y<\deg T$ (Lemma~\ref{N:l:LT}) and $T-b\mid y-c(T)$: since
$T-b\mid c(T)-c(b)$ and both $y$ and $c(b)$ have degree $<P=\deg(T-b)$, $y=c\circ b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{N:t:fq}]
\emph{Sparse scale.} The $\FF_q$-linear polynomials $\sum g_it^{q^i}$ form, under $+$ and $\circ$, a ring
$\cong\FF_q[\phi]$, $\phi=t^q$; $G$ is in it iff $G\circ(\zeta t)=\zeta G$ and $G\circ(t+X)=G+G\circ X$ for a scale $X$ of
degree above $\deg G$ (comparing coefficients of $(t+X)^k$ in base $\deg X$ forces $p$-power exponents).
Lemma~\ref{N:l:Frob} applied inside this ring (with $\circ$ as product and $\phi$ as variable) defines
$T=t^N$ with $N=q^m$, $m=p^r$, with witnesses of degree polynomial in $N$.

\emph{The field of rows.} Given the input $f$, take such $T$ with $\deg f<N$, put $D=t^{N^p}-t$ (a $p$-fold
composite of $T$, minus $t$) and let $\mathbb F=\FF_{N^p}$ be its set of roots. A root $\rho$ of a nonconstant
divisor $B$ of $T-t-1$ satisfies $\rho^N=\rho+1$, so its degree over $\FF_q$ divides $pm$ but not $m$; as $m$ is
a power of $p$, $\FF_q(\rho)=\mathbb F$. Unknown polynomials $X_1,\dots,X_k,\sigma$ are \emph{fields}; the \emph{row}
$\alpha\in\mathbb F$ carries $X_i(\alpha),\sigma(\alpha)$. An $\FF_q$-polynomial identity in $t,X_i,X_i\circ\sigma,X_i\circ X_j,f\circ X_i$
holds at all rows iff it holds modulo $D$, which by Lemma~\ref{N:l:comp}(b) is honestly Diophantine. So a row
can read its address, its successor row $\sigma(\alpha)$, any row whose address it stores, and $f$ at any stored
element.

\emph{Programs.} A program has finitely many states, registers in $\mathbb F$ and stacks (linked lists of rows,
a field \emph{top} holding an address). Impose modulo $D$: each row is accepting or is related to its successor
by a legal step; impose modulo $B$: the row is in the start state with its registers and tops equal to its
own address. If every computation of the program halts, any solution yields an accepting computation:
follow $r_0=\rho$, $r_{i+1}=\sigma(r_i)$; while the $r_i$ are distinct, tops point to earlier rows, so the rows
unfold to legal configurations; a first repetition would give a non-halting computation; and $\mathbb F$ is
finite.

\emph{The program for $L$.} (1) Iterate $y\mapsto y^q$ from $\rho$ until $\rho+1$; this takes exactly $m$ steps and
yields $N$. (2) Guess $w_0,\dots,w_{N-1}\in\FF_q$. (3) Guess $g\in\mathbb F$, check $g^i\ne1$ for $1\le i<N$ and
$f(g^i)=\sum_jw_jg^{ij}$ for $i<N$; then $f=\sum_jw_jt^j$ (degree $<N$, $N$ agreements). (4) Run the machine for $L$
on $w$. Every computation halts, so solutions force $f\in L$, with no bound on the witnesses.
\emph{Completeness.} Take $N=q^{p^r}\ge\deg(f)^a+2$, polynomial in $\deg f$. An accepting run has $\tau=O(N^2m^2)$
steps. Elements of $\mathbb F\setminus\FF_N$ have degree $pm$ and form $(N^p-N)/(pm)>\tau+1$ Frobenius orbits. Put the
configurations in rows from distinct orbits, starting at a root $r_0$ of $T-t-1$, extend by $X(r^q)=X(r)^q$,
put $0$ (accept) elsewhere, and take $B$ the minimal polynomial of $r_0$. Frobenius-equivariant maps
$\mathbb F\to\mathbb F$ are polynomials over $\FF_q$ of degree $<N^p$, polynomial in $\deg f$.
\end{proof}

\begin{remark}\label{N:r:Q}
Over $\QQ$, given Theorem~\ref{K:t:yu}, $\NP=\Dh$ for sets of rationals holds iff $\ZZ$ is honestly Diophantine
in $\QQ$ (one direction: $\ZZ$ is in $\PP$; the other: apply $\NP=\Dh$ to $\{(m,n):m/n\in L\}$ and impose
integrality). By \cite{BB}, $\ZZ$ is Diophantine in $\QQ$; whether it has an honest definition, with
witnesses of length polynomial in the input, is open (Question~\ref{N:q:Q}).
\end{remark}

\begin{question}\label{N:q:Q}
Is $\ZZ$ honestly Diophantine in $\QQ$, i.e.\ is $\NP=\Dh$ over $\QQ$? What about $\FF_q[t]$ with $q$ even,
$\FF_q(t)$, and rings of integers of number fields?
\end{question}
\subsection{The bilinear problem up to polynomial-time isomorphism}\label{N:ss:piso}

Berman and Hartmanis \cite{Berman77} call a set $A$ \emph{paddable} if there is a polynomial-time function
$\mathrm{pad}(x,w)$, with a polynomial-time inverse recovering $(x,w)$ from $\mathrm{pad}(x,w)$, such that
$\mathrm{pad}(x,w)\in A\iff x\in A$ for all $x,w$. Their theorem says that two paddable sets that are
polynomial-time many-one reducible to each other are $p$-isomorphic \cite{Berman77}; $\SAT$ is paddable.

\begin{theorem}\label{N:t:piso}
\begin{enumerate}
\item For every nonzero bilinear $B$ and every $N\ge N_B$ (the constant of Theorem~\ref{I:t:feasible}),
$\BQ_N(B)\cong_p\SAT$.
\item $\mathrm{H10}(\ZZ)$, the set of finite systems of integer polynomials with a common zero in $\ZZ$, is
$p$-isomorphic to the halting set $\HALT=\{(e,x):\text{the $e$-th machine halts on $x$}\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Theorem~\ref{I:t:feasible}, $\SAT\lem \BQ_N(B)$ and $\BQ_N(B)\in\NP$, so $\BQ_N(B)\lem \SAT$ by Cook's theorem.
Padding: for a $B$-system $S$ with $r$ left and $r$ right unknowns and $w=w_1\cdots w_t\in\{0,1\}^*$, let
$\mathrm{pad}(S,w)$ have the unknowns of $S$, numbered first, followed by $u'_0,\dots,u'_t$ and $v'_0,\dots,v'_t$, the rows of
$S$, then the row $3B(u'_0,v'_0)=0$ and the rows $(1+w_i)B(u'_i,v'_i)=0$ for $1\le i\le t$. All new rows are
satisfied by $u'_i=0$, which lies in every box, and impose no condition on the old unknowns; so
$\mathrm{pad}(S,w)\in\BQ_N(B)\iff S\in\BQ_N(B)$. To invert, find the last row that has a single term with
coefficient~$3$ and right side~$0$; the rows after it have coefficients $1$ or $2$ and spell $w$, the rows before
it are those of $S$, and the number of unknowns of $S$ is the total minus $t+1$. This is polynomial time, so
$\BQ_N(B)$ is paddable and the Berman--Hartmanis theorem applies.

(2) $\HALT$ is computably enumerable, so by the theorem of Davis, Putnam, Robinson and Matiyasevich there is a
fixed polynomial $U(e,x,y_1,\dots,y_\mu)$ with integer coefficients such that $(e,x)\in\HALT$ iff
$\exists y\in\NN^\mu\ U(e,x,y)=0$; replacing each $y_j$ by a sum of four squares of integer unknowns we may take
$y\in\ZZ^{4\mu}$. Substituting the binary numbers $e,x$ into the fixed polynomial $U$ is polynomial time, so
$\HALT\lem \mathrm{H10}(\ZZ)$. Conversely, a system $F$ is mapped to the pair $(e_F,0)$ where $e_F$ is a machine,
written out in time polynomial in $|F|$, that searches through $\ZZ^n$ for a zero of $F$; so
$\mathrm{H10}(\ZZ)\lem \HALT$. Padding $\HALT$: $(e,x)\mapsto(e',x)$, where $e'$ is $e$ followed by an unreachable block of
states encoding $w$ in a fixed recognisable format. Padding $\mathrm{H10}(\ZZ)$: append a delimiter equation
$y_0=3$ and the equations $y_i=w_i$ in fresh unknowns; inverting as in (1). Both are polynomial-time invertible.
\end{proof}

\begin{remark}\label{N:r:piso}
(a) In (1) only paddability needed checking; the substance is Theorem~\ref{I:t:feasible}. The theorem shows that
all the bounded Manin problems $\BQ_N(B)$, for all nonzero $B$ simultaneously, are polynomially isomorphic to
each other and to $\SAT$, so the Berman--Hartmanis conjecture cannot be refuted by a bounded bilinear problem.
(b) Combining (2) with Section~\ref{s:npd}: $\NP=\mathsf D$ says that every $\NP$ set is the projection of the solution set
of an integer polynomial along a polynomially long coordinate, and (2) is the analogue for c.e.\ sets with
unbounded coordinates, at the level of $p$-isomorphism; part (2) is a direct consequence of the MRDP theorem and
\cite{Berman77}, and we claim no novelty for it. (c) The unbounded problem $\QBLIN(B)$ is $\Sig01$-complete
\cite{Ganz2}. It is $p$-isomorphic to $\HALT$ as soon as the reduction of \cite{Ganz2} from $\mathrm{H10}(\ZZ)$ is
polynomial-time computable, since the padding of (1) works without a box. We have not re-checked the running time
of that reduction and do not claim the isomorphism here.
\end{remark}

\subsection{Average case: an $\NP$-hard family that is generically easy}\label{N:ss:avg}

Following Kapovich, Myasnikov, Schupp and Shpilrain \cite{KMSS03}, a problem on a family of instances
$\mathcal I=\bigcup_M\mathcal I_M$ ($\mathcal I_M$ finite) is \emph{generically decidable in polynomial time} if
there is a polynomial-time algorithm that answers ``yes'', ``no'' or ``don't know'', is always correct when it answers,
and answers on a proportion of $\mathcal I_M$ tending to $1$.

\begin{theorem}\label{N:t:pell}
Let $P(M)$ be the proportion of pairs $(a,b)\in[1,M]^2$ for which $x^2-by^2=a$ has a solution in $\ZZ^2$. Then
$P(M)\ll(\log\log M)^{-1/2}$. More precisely there is a polynomial-time algorithm which, for all but
$O((\log\log M)^{-1/2})$ of the pairs, outputs a prime $p$ certifying that there is no solution, and which never
outputs a false certificate. In particular the Pell-type family of Theorem~\ref{I:t:conictypes}, which is
$\NP$-hard under Las Vegas reductions (with expected polynomial running time under \ERH), is generically decidable in polynomial time; the generic algorithm itself is unconditional.
\end{theorem}

\begin{proof}
\emph{Certificate.} Let $p$ be an odd prime with $p\,\|\,a$, $p\nmid b$ and $\left(\frac bp\right)=-1$. If
$x^2-by^2=a$, then $x^2\equiv by^2\pmod p$; if $p\nmid y$ then $b\equiv(x/y)^2$ is a square mod $p$, which is false;
so $p\mid y$, hence $p\mid x$ and $p^2\mid a$, a contradiction. The conditions are checked in polynomial time
(Legendre symbol by quadratic reciprocity).

\emph{Algorithm.} With $n=\lfloor\log_2M\rfloor+1$, test all odd primes $p\le z:=\tfrac14\log M$; there are $O(n)$
of them, found by trial division. Output the first certifying prime, else ``don't know''.

\emph{Density.} Let $Q=\prod_{3\le p\le z}p^2$. By the Rosser--Schoenfeld bound $\theta(z)<1.02\,z$ \cite{Rosser62},
$Q=e^{2\theta(z)}\le M^{0.51}$. Whether $p$ certifies depends only on $a\bmod p^2$ and $b\bmod p$, hence on
$(a,b)\bmod Q$, and by the Chinese remainder theorem the residue pairs $(a,b)\bmod Q$ for which no
$p\le z$ certifies form a set $S$ with $|S|/Q^2=\prod_{3\le p\le z}(1-\delta_p)$, where
\[
\delta_p=\Pr[p\,\|\,a]\cdot\Pr\bigl[\bigl(\tfrac bp\bigr)=-1\bigr]=\frac{p-1}{p^2}\cdot\frac{p-1}{2p}\ \ge\ \frac1{2p}-\frac1{p^2}.
\]
Each residue pair has between $(M/Q-1)^2$ and $(M/Q+1)^2$ representatives in $[1,M]^2$, so the number of
uncertified pairs is $|S|M^2/Q^2+O(|S|M/Q)$, i.e.\ a proportion $\prod(1-\delta_p)+O(Q/M)$. By Mertens' theorem
$\sum_{3\le p\le z}1/p=\log\log z+O(1)$, so
$\prod(1-\delta_p)\le\exp(-\sum\delta_p)\ll(\log z)^{-1/2}\ll(\log\log M)^{-1/2}$, and $Q/M\le M^{-0.49}$. Every
solvable pair is uncertified, which gives the bound on $P(M)$.
\end{proof}

\begin{remark}\label{N:r:pell}
(a) The theorem does not conflict with $\NP$-hardness: the instances produced by the reduction in
Theorem~\ref{I:t:conictypes} form a set of density zero, and generic easiness says nothing about them. The same
phenomenon is familiar from group theory \cite{KMSS03}; here it occurs in a natural Diophantine family whose
worst case is $\NP$-hard. (b) The certificate uses only primes up to $\frac14\log M$ and no factorisation. A
Levin-type average-case statement (polynomial time on average over all of $[1,M]^2$, including the
solvable pairs) would require deciding the solvable pairs, which needs principal-ideal testing in
$\QQ(\sqrt b)$; we do not know whether it holds. (c) As a density statement the bound on $P(M)$ is weak and not new:
an integral solution gives a rational point on the conic $x^2-by^2=az^2$, and by Serre \cite{Serre90} the
proportion of pairs $(a,b)$ for which such a conic has a rational point is $O(1/\log M)$. What the theorem adds is
the certificate: one prime $p\le\frac14\log M$, found and checked in polynomial time, without factoring $a$ or
$b$. The rate $(\log\log M)^{-1/2}$ is the price of using only small primes.
\end{remark}
\subsection{Isomorphism of integral \texorpdfstring{$2\times2\times2$}{2x2x2} tensors}\label{N:ss:ti}

Tensor isomorphism is a bilinear problem in the sense of Section~\ref{s:complexity}: a cube is a bilinear map,
and an isomorphism is a solution of a polynomial system in the entries of three invertible matrices. It is the
smallest case where witness length and certificate length come apart. A cube $T\in\ZZ^{2\times2\times2}$ is a
bilinear map $t\colon\ZZ^2\times\ZZ^2\to\ZZ^2$; cubes $t,t'$ are isomorphic over $\ZZ$ if
$\gamma(t(x,y))=t'(\alpha x,\beta y)$ for some $(\alpha,\beta,\gamma)\in\mathrm{GL}_2(\ZZ)^3$, a \emph{witness}.
Isomorphism over $\ZZ$ is decidable in every format \cite{GS80}.

\begin{lemma}[lattice model]\label{N:l:lattice}
Let $K$ be a commutative $2$-dimensional $\QQ$-algebra and $L_1,L_2,L_3\subset K$ full lattices with
$L_1L_2\subseteq L_3$, and $t_L\colon L_1\times L_2\to L_3$ multiplication. The isomorphisms $t_L\to t_{L'}$ are exactly
$(\lambda_1\varphi,\lambda_2\varphi,\lambda_1\lambda_2\varphi)$ with $\varphi$ an algebra isomorphism and
$\lambda_1\varphi L_1=L'_1$, $\lambda_2\varphi L_2=L'_2$, $\lambda_1\lambda_2\varphi L_3=L'_3$.
\end{lemma}

\begin{proof}
Extend an isomorphism $(a,b,c)$ $\QQ$-linearly, so $c(xy)=a(x)b(y)$. With $u=a(1)$, $c=ub$ and $u$ is a unit;
$\varphi=u^{-1}a$ satisfies $b(xy)=\varphi(x)b(y)$, hence $\varphi(xx')=\varphi(x)\varphi(x')$ and $\varphi(1)=1$; and
$b(y)=\varphi(y)b(1)$. Put $\lambda_1=u$, $\lambda_2=b(1)$.
\end{proof}

\begin{theorem}[exponential witnesses]\label{N:t:tiexp}
There are $c>0$ and, for infinitely many primes $p$, isomorphic cubes of height $\le6p^2$ every witness of
which has an entry of absolute value $\ge\exp(c\sqrt{p/\log p})$. So the least witness can have bit length
$2^{\Omega(s)}$ in the input size $s$. Over $\QQ$ the same pairs have witnesses of height $\le p$.
\end{theorem}

\begin{proof}
Let $\varepsilon=1+\sqrt2$, $p\equiv\pm3\pmod 8$ (inert in $\QQ(\sqrt2)$), $\mathcal O=\ZZ[p\sqrt2]$, and $k$ the least
$j\ge1$ with $\varepsilon^j\in\mathcal O$, so $\mathcal O^\times=\pm\varepsilon^{k\ZZ}$. Every lattice $\Lambda$ of index $p$ in
$\ZZ[\sqrt2]$ is an $\mathcal O$-module with multiplier ring exactly $\mathcal O$ (otherwise $\Lambda/p\ZZ[\sqrt2]$ would be an
$\FF_{p^2}$-line of $\FF_p$-dimension one), and has a basis with coordinates $\le p$ (Hermite form). Let
$t_\Lambda\colon\mathcal O\times\Lambda\to\Lambda$ be multiplication; its height is $\le6p^2$. As in
Lemma~\ref{N:l:lattice} (with $\alpha(1)$ in the multiplier ring of the target), every isomorphism
$t_{\mathcal O}\to t_{\varepsilon^{m}\mathcal O}$, $m=\lfloor k/2\rfloor$, has $\beta=\lambda\varphi$ with $\lambda\mathcal O=\varepsilon^m\mathcal O$, so
$\lambda=\pm\varepsilon^j$ with $j\in m+k\ZZ$, $|j|\ge m$. Then $\beta(1)=\lambda=a+b\sqrt2$ with
$|a|\ge(\varepsilon^m-1)/2$, and some entry of $\beta$ is $\ge(\varepsilon^m-1)/(4p)$. Finally $k(p)\le y$ forces
$p\mid\prod_{j\le y}b_j$ (where $\varepsilon^j=a_j+b_j\sqrt2$), which has at most $y^2\log_2\varepsilon$ bits; by the
prime number theorem in progressions some $p\in(x,2x]$, $p\equiv\pm3\pmod8$, has $k(p)\gg\sqrt{x/\log x}$. Over
$\QQ$ every $\lambda\in\QQ(\sqrt2)^\times$ is allowed, and $\lambda=1$ gives height $\le p$.
\end{proof}

\begin{theorem}[compact certificates]\label{N:t:tinp}
Isomorphism of $2\times2\times2$ cubes over $\ZZ$ is in $\NP$. The certificates are witnesses of polynomial length
unless the discriminant $D$ is a positive non-square, and otherwise products of binary-exponent powers of
polynomially many small rational matrices. Some witness always has entries $\le\exp(CD\log D)$, so the
worst-case least witness has bit length $2^{\Theta(s)}$.
\end{theorem}

\begin{proof}
If the mode-$1$ slice form $Q_1(x)=\det M(x)$ vanishes or the slice pencil is scalar, the cube reduces to a
$2\times2$ integer matrix up to left--right equivalence (Kronecker's classification of singular pencils;
Smith form), with polynomial witnesses. Otherwise choose $x_0$ primitive with $Q_1(x_0)\ne0$, complete to a
basis $(x_0,x_1)$ and put $T=M(x_0)^{-1}M(x_1)$; with $K=\QQ[T]$, a cyclic vector $v_0$ and
$\Phi_1(a+b\theta)=ax_0+bx_1$, $\Phi_2(\xi)=\xi(T)v_0$, $\Phi_3(\xi)=M(x_0)\xi(T)v_0$, the cube becomes $t_L$ for
$L_i=\Phi_i^{-1}(\ZZ^2)$, computed in polynomial time. The certificate is $(\varphi,\lambda_1,\lambda_2)$ of
Lemma~\ref{N:l:lattice}. The moves $\lambda_i\mapsto\lambda_iw$ with $w$ a unit of the multiplier rings of $L'_i$ and
$L'_3$ preserve the conditions; these rings contain an order of discriminant $\le D_{\max}^2$,
$D_{\max}=O(H^4)$, whose fundamental unit $\eta$ has $\log\eta=O(D_{\max}\log D_{\max})$ by the class number
formula for orders. Reducing $\log|\lambda_i|-\log|\bar\lambda_i|$ modulo $2\log\eta$ gives the plain bound. For $D<0$,
$D$ a square, or $D=0$, the same reduction gives polynomial size. For $D>0$ a non-square, write $\lambda$
compactly: with $\lambda_j\in\ZZ[(D+\sqrt D)/2]$ Minkowski-small at the scales $2^{j-k}(\log|\lambda|-\log|\bar\lambda|)$,
$\lambda=\lambda_0^{2^k}\prod_j\rho_j^{-2^{k-j}}\rho_{k+1}^{-1}$ with $\rho_j=\lambda_{j-1}^2/\lambda_j$, $\rho_{k+1}=\lambda_k/\lambda$, all of
polynomial size and $k=O(\log D)$ \cite{BTW95,Thiel95}. Every full lattice $L$ in a quadratic field is an invertible ideal of its multiplier ring
$\mathcal O(L)$, so $\lambda\varphi L=L'$ holds iff $\mathcal O(\varphi L)=\mathcal O(L')=:\mathcal O$ and
$\lambda\mathcal O=L'(\varphi L)^{-1}$; the right side is computed in polynomial time. The verifier checks the
principal $\mathcal O$-ideals $I_0=\lambda_0\mathcal O$, $I_j=\rho_j^{-1}I_{j-1}^2=\lambda_j\mathcal O$
$(1\le j\le k)$ and $\rho_{k+1}^{-1}I_k=\lambda\mathcal O$ in Hermite form (all of polynomial size on honest data,
rejected otherwise); squaring is legitimate here because $\mathcal O\cdot\mathcal O=\mathcal O$, which would fail
for lattices that are not $\mathcal O$-ideals. The third, coupled condition is checked in the same way in the
multiplier ring $\mathcal O_3$ of $L'_3$: compute $\lambda_1\mathcal O_3$ and $\lambda_2\mathcal O_3$ by the
recursion and compare their product with $L'_3(\varphi L_3)^{-1}$.
\end{proof}

The two theorems are the tensor counterpart of the certificate law of Section~\ref{s:complexity}, route (S):
witness length is not the right invariant, succinct certificates are.

\begin{remark}[on a published reduction]\label{N:r:gqss}
The coupled third condition of Lemma~\ref{N:l:lattice} cannot be dropped. Let $S$ be the cube of
multiplication on $\ZZ[3\sqrt2]$ in the basis $(1,3\sqrt2)$, $T=3S$, and $T'$ the cube with
$t'(e_1,e_1)=(9,-2)$, $t'(e_1,e_2)=t'(e_2,e_1)=(-36,9)$, $t'(e_2,e_2)=(162,-36)$. The slice forms in the three
directions are the same for $T$ and $T'$, namely $9x^2-162y^2$, $9x^2-162y^2$, $162x^2-9y^2$ (discriminant
$5832=2^3\cdot3^6$, not fundamental), but $T\not\cong T'$: the gcd of the entries is $3$ for $T$ and $1$ for $T'$.
Grochow, Qiao, Stange and Sun \cite[Theorem~1.7]{GQSS26} state that this problem is polynomial-time
equivalent to principality testing in real quadratic orders. Their proof applies their Theorem~4.4, which is
stated for fundamental discriminants, to all non-square discriminants and accepts when the three ideal
classes attached to the slice forms match; on $(T,T')$ it accepts a non-isomorphic pair. So the proof needs
repair outside fundamental discriminants; we do not claim the statement fails. Their reduction from
principality to cube isomorphism is unaffected, and for projective cubes (all slice forms primitive) the
coupling is automatic, since then $L_1L_2=L_3$.
\end{remark}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\sharpP}{\#\mathsf{P}}

\subsection{Permutation groups, value sets and one-cell extensions}\label{N5:ss}

This subsection records three further exact complexities of the same kind: a problem from the list of Kantor and
Luks, membership in the value set of a fixed polynomial, and the extension of a map into $S^2$ over a single
four-cell. In each case the hard instances are equations, and the proofs are reductions to or from
Diophantine problems with small solutions.

\subsubsection*{Extendibility of homomorphisms}

At the end of \cite{N5KL90} (Section~13) Kantor and Luks list open questions. As we read it, their second
question, \emph{extendibility of homomorphism}, is the following. The input is a subset $M$ of a group
$G\le\Sym(n)$ given by generators, and a map $\pi:M\to H$, where $H$ is a group in which products and inverses
of the given elements can be computed in polynomial time (they list as typical cases a Cayley table, a symmetric
group on a listed set, and black-box groups). The question is whether $\pi$ extends to a homomorphism
$G\to H$. They observe that the problem is in $\NP$, by guessing the images of the generators in a
polynomial-size presentation of $G$. Wuu \cite{N5Wuu18} studied the version $\mathrm{HomExtPerm}$ in which $G$
and $H$ are permutation groups given by generators and the partial map is listed on its domain, noted that it is in
$\NP$, and asked whether it is $\NP$-complete (her Open Problem~1.6). We show that it is, in two strong forms: with
source $C_4$, and with a fixed target group $D_8$.

The source of the first form is a square-root problem. For a permutation group $H\le\Sym(\Delta)$ given by
generators and $h\in H$, let $\mathrm{ROOT}_2$ ask whether $x^2=h$ for some $x\in H$.

\begin{theorem}\label{N5:t:root}
\begin{enumerate}
\item[(a)] $\mathrm{ROOT}_2$ is in $\NP$, and it is $\NP$-complete under deterministic polynomial-time reductions
already when every orbit of $H$ has size at most $4$, $H$ is a $2$-group of class at most two and exponent
dividing $4$, and $h$ is central of order $2$.
\item[(b)] If every orbit of $H$ has size at most $3$, then $\mathrm{ROOT}_2$ is in $\PP$.
\end{enumerate}
\end{theorem}

\begin{proof}
Membership in $\NP$: guess a permutation $x$ of $\Delta$, test $x\in H$ by the Schreier--Sims algorithm
\cite{N5Seress03}, and compare $x^2$ with $h$.

(b) If all orbits have size at most $3$, every cycle of every element has length $1,2$ or $3$, so every element
has order dividing $6$ and every square has order dividing $3$. Hence $h$ has a square root only if its order is
odd; conversely, if $h$ has odd order $o$ then $x=h^{(o+1)/2}\in H$ satisfies $x^2=h$. The order of $h$ is read
off from its cycle lengths.

(a) Write $D_8$ in coordinates $(a,b,c)\in\FF_2^3$ with product
\[
(a,b,c)(a',b',c')=(a+a',\,b+b',\,c+c'+ab').
\]
This is a group (the cocycle $ab'$ is bilinear), it is nonabelian of order $8$ with centre $\{(0,0,c)\}$ and
two noncommuting involutions $(1,0,0),(0,1,0)$, so it is dihedral; its action on the four left cosets
of the non-central subgroup $\langle(1,0,0)\rangle$ is faithful (the core of that subgroup is trivial because
the subgroup misses the centre). The projection $(a,b,c)\mapsto(a,b)$ is a homomorphism onto $\FF_2^2$ and
\begin{equation}\label{N5:eq:sq}
(a,b,c)^2=(0,0,ab).
\end{equation}

Let $\Gamma$ be a graph with vertex set $V$ and edge set $E$. Take assignment variables $s$ and $a_v,b_v$
($v\in V$) over $\FF_2$, and one copy of $D_8$ for each vertex, each edge and one further index $\ast$. Define a
linear map $\Lambda$ from the assignment space $\FF_2^{1+2|V|}$ to $(\FF_2^2)^{V\sqcup E\sqcup\{\ast\}}$ by
\[
\Lambda_v=(s+a_v,\,s+b_v),\qquad \Lambda_{uv}=(s+a_u+a_v,\,s+b_u+b_v),\qquad \Lambda_\ast=(s,s).
\]
For each basis vector $e_j$ of the assignment space let $\ell_j\in D_8^{V\sqcup E\sqcup\{\ast\}}$ have
coordinates $(\Lambda(e_j),0)$ in every factor, let $h$ be $(0,0,1)$ in the factor $\ast$ and the identity
elsewhere, and let $H=\langle \ell_j,h\rangle$, acting on $4(|V|+|E|+1)$ points through the four-point action
of each factor. $H$ has class at most two and exponent dividing $4$ by \eqref{N5:eq:sq}, $h$ is central of order
$2$, and all orbits have size at most $4$. Since $h$ projects to $0$, the projection of $H$ to
$(\FF_2^2)^{V\sqcup E\sqcup\{\ast\}}$ is exactly $\Lambda(\FF_2^{1+2|V|})$.

By \eqref{N5:eq:sq}, $x^2$ depends only on the projection $\Lambda(\alpha)$ of $x$, and $x^2=h$ holds if and
only if: in the factor $\ast$, $s\cdot s=1$, so $s=1$; in the factor $v$, $(1+a_v)(1+b_v)=0$, that is
$(a_v,b_v)\ne(0,0)$; in the factor $uv$, $(1+a_u+a_v)(1+b_u+b_v)=0$, that is $(a_u,b_u)\ne(a_v,b_v)$. With the
three nonzero vectors of $\FF_2^2$ as colours, these are exactly the proper $3$-colourings of $\Gamma$.
Conversely, a proper $3$-colouring gives an assignment $\alpha$ with these properties, and
$x=\prod_j\ell_j^{\alpha_j}\in H$ projects to $\Lambda(\alpha)$, so $x^2=h$. Graph $3$-colourability is
$\NP$-complete \cite{Garey79}, and the construction is polynomial.
\end{proof}

\begin{corollary}\label{N5:c:kl2}
The extendibility problem of Kantor and Luks, and Wuu's $\mathrm{HomExtPerm}$, are $\NP$-complete, already for
$G=C_4=\langle g\rangle$ acting regularly on $4$ points, $M=\langle g^2\rangle\cong C_2$, and $H$ a
permutation group with orbits of size at most $4$.
\end{corollary}

\begin{proof}
Send $g^2$ to the element $h$ of the proof of Theorem~\ref{N5:t:root}(a); this is a homomorphism on $M$ since
$h^2=1$. An extension is determined by $x=\varphi(g)\in H$, and it exists if and only if $x^2=h$ and $x^4=1$;
the second condition holds in $H$ automatically. Membership in $\NP$ is \cite[\S13]{N5KL90}.
\end{proof}

In the second form the target is a fixed group given by its Cayley table, and the source varies.

\begin{theorem}\label{N5:t:d8}
Extendibility of homomorphisms is $\NP$-complete with the fixed target $H=D_8$, for sources $G$ that are
$2$-groups of class at most two and exponent dividing $4$, given by permutations with orbits of size at most
$4$, and with $\pi$ a homomorphism on the subgroup $\langle M\rangle$.
\end{theorem}

\begin{proof}
Let $F_k$ be the set $\FF_2^k\times\FF_2^k\times\FF_2^{\binom k2}$ of triples $(u,s,c)$ with product
\[
(u,s,c)(u',s',c')=\bigl(u+u',\ (s_i+s'_i+u_iu'_i)_i,\ (c_{ij}+c'_{ij}+u_iu'_j)_{i<j}\bigr).
\]
The cocycle is bilinear, so $F_k$ is a group of order $2^{2k+\binom k2}$. One computes $(u,s,c)^2=(0,u,(u_iu_j))$,
so $F_k$ has exponent dividing $4$ and class at most two, and it is generated by the elements $e_i=(\delta_i,0,0)$
($e_i^2$ gives the coordinate $s_i$, $[e_i,e_j]$ the coordinate $c_{ij}$). In a group of class at most two
$(xy)^4=x^4y^4[y,x]^6$ and $[y,x]^4=[y^4,x]$, so in the variety of groups of class at most two and exponent dividing $4$ commutators
have order dividing $2$; collection then shows that the free group of this variety on $k$ generators has order at
most $4^k2^{\binom k2}$. As $F_k$ lies in the variety, is $k$-generated and has exactly this order, it is the free
group of the variety on $e_1,\dots,e_k$. Consequently every assignment $e_i\mapsto d_i\in D_8$ extends to a
homomorphism $F_k\to D_8$.

$F_k$ embeds in $C_4^k\times D_8^{\binom k2}$ by the homomorphisms $(u,s,c)\mapsto u_i+2s_i\in\ZZ/4$ and
$(u,s,c)\mapsto(u_i,u_j,c_{ij})\in D_8$ (both respect the product by inspection; jointly they read every
coordinate). Using the regular action of $C_4$ and the four-point action of $D_8$, $F_k$ is given by $k$
permutations of degree $4(k+\binom k2)$ with orbits of size at most $4$.

Given a graph $\Gamma=(V,E)$, put $k=|V|+2$, name the generators $A,B$ and $x_v$ ($v\in V$), and let
\[
M=\{A,\ B\}\cup\{r_v=(x_vAB)^2: v\in V\}\cup\{r_{vw}=(x_vx_wAB)^2: vw\in E\},
\]
with $\pi(A)=(1,0,0)$, $\pi(B)=(0,1,0)$ and $\pi(r)=1$ for all $r_v,r_{vw}$. The elements $r$ are central squares.
In coordinates, $r_{vw}$ is the only listed element with a nonzero coordinate $c_{vw}$, and $r_v$ is the only one
of the remaining elements $r$ with a nonzero coordinate $s_v$; hence the subgroup $R$ generated by the $r$ meets
$\langle A,B\rangle$ (whose central part involves only $s_A,s_B,c_{AB}$) trivially, and
$\langle M\rangle=\langle A,B\rangle\times R$. The pair map $(u,s,c)\mapsto(u_A,u_B,c_{AB})$ restricts to a
homomorphism on $\langle A,B\rangle$ with the prescribed values, so $\pi$ is a homomorphism on $\langle M\rangle$.

By freeness, extensions $\varphi:F_k\to D_8$ of $\pi$ correspond to choices of $\varphi(x_v)$ with
$\varphi(r_v)=\varphi(r_{vw})=1$. Since $\varphi(AB)$ has first coordinates $(1,1)$, \eqref{N5:eq:sq} gives
$\varphi(r_v)=1$ if and only if the first coordinates $(a_v,b_v)$ of $\varphi(x_v)$ satisfy
$(1+a_v)(1+b_v)=0$, and $\varphi(r_{vw})=1$ if and only if $(a_v,b_v)\ne(a_w,b_w)$, exactly as before.
So $\pi$ extends if and only if $\Gamma$ is $3$-colourable.
\end{proof}

\begin{remark}[prior art and scope]\label{N5:r:groups}
Goldmann and Russell \cite{N5GR02} proved that solving systems of equations over any fixed nonabelian group is
$\NP$-complete; Theorem~\ref{N5:t:d8} is a version of that phenomenon in which the equations are carried by the
relations of a source group given by permutations. Wuu \cite{N5Wuu18} gives a polynomial-time algorithm for
sources $G$ of bounded order when the target is a full symmetric group $\Sym(m)$; Corollary~\ref{N5:c:kl2} shows that the
restriction to full symmetric targets cannot be relaxed to permutation-group targets given by generators, unless
$\PP=\NP$; this answers her Open Problem~1.8 negatively under $\PP\ne\NP$. We did not find Theorem~\ref{N5:t:root} or
Corollary~\ref{N5:c:kl2} in the literature. The first problem of Kantor and Luks (the least degree of a faithful
permutation representation of a quotient $G/N$) is not treated here.
\end{remark}

\subsubsection*{Value sets of polynomials}

For an integer-valued polynomial $f\in\QQ[t_1,\dots,t_m]$ with $f(\NN^m)\subseteq\NN$, the \emph{value set}
$f(\NN^m)$ is a set of natural numbers given in binary. By $\NP=\mathsf D$ (Section~\ref{s:npd}) and Putnam's
observation \cite{N5Putnam60} that every Diophantine set of positive integers is the set of positive values of a
polynomial, the positive values of some polynomial form an $\NP$-complete set; the point here is the number of variables. Let
\[
\sigma(u,v)=\tfrac12\bigl((u+v)^2+u+3v\bigr)
\]
be Cantor's pairing, a bijection $\NN^2\to\NN$ of degree $2$, inverted in polynomial time: $u+v$ is the largest
$t$ with $t(t+1)/2\le\sigma$, found by an integer square root.

\begin{theorem}\label{N5:t:vs}
\begin{enumerate}
\item[(a)] The value set of $f_4(a,b,x,y)=\sigma\bigl(a,\sigma(b,\,ax^2+by)\bigr)$, a polynomial of degree $12$
in four variables, is $\NP$-complete under deterministic polynomial-time reductions.
\item[(b)] The value set of $f_3(b,v,w)=\sigma\bigl(b,(bv+2)w\bigr)$, a polynomial of degree $6$ in three
variables, is in $\NP$ and $\NP$-hard under Las Vegas reductions; the expected running time of the reduction is
polynomial unconditionally.
\item[(c)] For every integer-valued $f\in\QQ[t]$ in one variable, $f(\NN)$ is in $\PP$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By injectivity of $\sigma$, $X\in f_4(\NN^4)$ if and only if $X=\sigma(\alpha,\sigma(\beta,\gamma))$ with
$\alpha x^2+\beta y=\gamma$ for some $x,y\in\NN$. Manders and Adleman \cite{MA78} proved that deciding, for
$\alpha,\beta,\gamma\in\NN$, whether $\alpha x^2+\beta y=\gamma$ has a solution in $\NN$ is $\NP$-complete;
$(\alpha,\beta,\gamma)\mapsto\sigma(\alpha,\sigma(\beta,\gamma))$ is a reduction. For membership, decode
$(\alpha,\beta,\gamma)$; if $\alpha,\beta\ge1$ any solution has $x,y\le\gamma$, and if $\alpha=0$ or $\beta=0$
the question is a divisibility or a perfect-square test. The degree is $2\cdot2\cdot3=12$.

(b) $X\in f_3(\NN^3)$ if and only if $X=\sigma(\beta,\alpha)$ and $\alpha=(\beta v+2)w$ for some $v,w\in\NN$. This
is in $\NP$: decode, accept if $\alpha=0$ (take $w=0$), and otherwise $1\le w\le\alpha$ and $v\le\alpha$ when
$\beta\ge1$, while $\beta=0$ asks whether $\alpha$ is even. For hardness use the Las Vegas reduction of
Proposition~\ref{I:p:split}, which outputs $a=\prod p_i>0$ and $b=3^k$, $k\ge1$, such that the instance is a
yes-instance if and only if $a$ has a divisor $u\equiv2\pmod{3^k}$ (its proof shows that such a divisor is
positive). A positive divisor $u\equiv2\pmod{3^k}$ has $u\ge2$, so $v=(u-2)/3^k$ and $w=a/u$ lie in $\NN$;
conversely a solution in $\NN$ gives the divisor $u=bv+2$. Compose with $(a,b)\mapsto\sigma(b,a)$.

(c) Given $X$, the integer roots of the fixed polynomial $f(t)-X$ have absolute value at most $1+X\cdot C_f$ for a
constant $C_f$ (Cauchy's bound), and $f$ is monotone on each of the finitely many intervals between consecutive
real roots of $f'$; binary search on each of these intervals decides whether $f(t)=X$ for some $t\in\NN$, with
$O(\log X)$ evaluations.
\end{proof}

\begin{question}\label{N5:q:two}
Is there an integer-valued polynomial $f(t_1,t_2)$ in two variables whose value set $f(\NN^2)$ is $\NP$-hard?
\end{question}

The question is open to us. The three-variable family in (b)
has fibres $f_3=X$ that are surfaces, fibred over the decoding curve $\sigma(b,c)=X$ by the curves $(bv+2)w=c$.

\subsubsection*{Extension over one four-cell into $S^2$}

Let $\mathrm{EXT}(S^2)$ be the problem: given a finite simplicial complex $X$, a subcomplex $A$ and a simplicial
map $f:A\to S^2$ (with $S^2$ triangulated as the boundary of a tetrahedron), does $f$ extend to a continuous map
$X\to S^2$? \v{C}adek, Krčál, Matoušek, Vokřínek and Wagner proved that $\mathrm{EXT}(S^2)$ is undecidable for
four-dimensional $X$ \cite{N5CKMVW14}, and the relation of map extension to Manin's bilinear systems is the subject
of \cite{Ganz2}. Their undecidable instances have many four-cells. With a single relative four-cell the
obstruction is one quadratic equation, and the following shows that the problem is nevertheless hard.

\begin{theorem}\label{N5:t:ext}
$\mathrm{EXT}(S^2)$ is $\NP$-hard under deterministic polynomial-time reductions, already on instances with
$A=S^2$, $f$ a simplicial isomorphism, and $X$ homotopy equivalent rel $A$ to a CW complex with one $0$-cell,
$2$-cells and a single $4$-cell (so $H^3(X,A;\ZZ)=0$ and $H^4(X,A;\ZZ)\cong\ZZ$). Counting the classes
$g^*(\iota)\in H^2(X;\ZZ)$ realised by extensions $g$ of $f$, on instances where this number is finite, is
$\sharpP$-hard under parsimonious reductions.
\end{theorem}

The theorem follows from Lemma~\ref{N5:l:quad} and the quadratic polynomial attached to exact cover by
$3$-sets. We use the following classical facts \cite{N5Wh78}: $\pi_3(S^2)\cong\ZZ$, detected by the Hopf
invariant, with generator $\eta$; for a map $k:S^2\to S^2$ of degree $k$, $k\circ\alpha=k^2\alpha$ for
$\alpha\in\pi_3(S^2)$ (the Hopf invariant is multiplied by $k^2$); the Whitehead product $[\iota,\iota]$ of the
identity of $S^2$ with itself equals $2\varepsilon\eta$ for a sign $\varepsilon=\pm1$ depending only on
conventions; and Whitehead products are natural and bilinear, $g\circ[\alpha,\beta]=[g\circ\alpha,g\circ\beta]$.

\begin{lemma}\label{N5:l:quad}
There is a polynomial-time map sending $Q\in\ZZ[y_1,\dots,y_r]$ of degree at most $2$, with coefficients written
in unary, to an instance $(X,A=S^2,f)$ as in Theorem~\ref{N5:t:ext}, together with a bijection
$y\mapsto u=g^*(\iota)$ from the integer zeros of $Q$ to the classes realised by extensions $g$.
\end{lemma}

\begin{proof}
Homogenise: $F(y_0,\dots,y_r)=y_0^2Q(y/y_0)=\sum_{i\le j}f_{ij}y_iy_j$. Let $L=S^2_0\vee\dots\vee S^2_r$ with
inclusions $\iota_i$, and put
\begin{gather*}
\psi=\sum_i 2f_{ii}\,(\iota_i\circ\eta)+\sum_{i<j}\varepsilon f_{ij}\,[\iota_i,\iota_j]\in\pi_3(L),\\
X=L\cup_\psi e^4,\qquad A=S^2_0,\qquad f=\id.
\end{gather*}
A map $g:L\to S^2$ with $g|_{S^2_0}=\id$ is homotopic rel $S^2_0$ to one of degree $y_i$ on $S^2_i$, $y_0=1$, and
every $y\in\ZZ^r$ occurs. Because $(X,L)$ has the homotopy extension property, $f$ extends to $X$ if and only if
for some such $g$ the composite $g\circ\psi$ is null-homotopic. By the facts above,
\[
g_*\psi=\sum_i2f_{ii}y_i^2\eta+\sum_{i<j}\varepsilon f_{ij}y_iy_j\cdot2\varepsilon\eta=2F(1,y)\eta=2Q(y)\eta,
\]
so $f$ extends if and only if $Q$ has an integer zero. The class $g^*(\iota)\in H^2(X)\cong H^2(L)\cong\ZZ^{r+1}$ is
$(1,y)$, which gives the bijection. The cells of $X$ rel $A$ are as stated.

Simplicial realisation: fix once and for all simplicial maps from a triangulated $S^3$ to $\partial\Delta^3$ and
to $\partial\Delta^3\vee\partial\Delta^3$ representing $\pm\eta$ and $\pm[\iota_0,\iota_1]$ (simplicial
approximation). With $N=\sum_i2|f_{ii}|+\sum_{i<j}|f_{ij}|$, a triangulation of $S^3$ with $O(N+1)$ simplices
contains $N$ disjoint copies of a fixed triangulated $3$-ball; collapsing the complement to the base point and
mapping each ball by the appropriate fixed model gives a simplicial representative of $\psi$ of size $O(N+r+1)$.
$X$ is its simplicial mapping cone, of size polynomial in $r+N$, which is polynomial in the unary input.
On the instances in the image of this map, $\mathrm{EXT}(S^2)$ is therefore the integer solvability of one
quadratic equation, which is decidable by Siegel \cite{N5Siegel72}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{N5:t:ext}]
Given an instance $S_1,\dots,S_k$ of exact cover by $3$-sets on $U$, put
\[
Q(x)=\sum_{e\in U}\Bigl(\sum_{j:\,e\in S_j}x_j-1\Bigr)^2+\sum_{j}x_j(x_j-1).
\]
Each summand is nonnegative on $\ZZ^k$, so $Q(x)=0$ if and only if $x\in\{0,1\}^k$ is the indicator of an exact
cover. The coefficients are bounded by $O(k+|U|)$, so Lemma~\ref{N5:l:quad} applies. Exact cover by $3$-sets is
$\NP$-complete \cite{Garey79}, and there is a parsimonious reduction from $3$SAT to it
\cite[Theorem~3.8]{N5HMRS98}, so its counting version is $\sharpP$-complete under parsimonious reductions. The
number of realised classes equals the number of exact covers, by Lemma~\ref{N5:l:quad}.
\end{proof}

\begin{remark}\label{N5:r:ext}
Two questions remain. First, whether Theorem~\ref{N5:t:ext} has a matching upper bound: for a general pair
$(X,A)$ with $H^4(X,A;\ZZ)$ cyclic the primary obstruction is a quadratic function of the lift of $f^*(\iota)$,
which reduces the problem to one quadratic equation with binary coefficients; we have not written out the
polynomial-time computation of that obstruction and do not claim the reduction. Second, whether one quadratic
equation in many unknowns with binary coefficients is in $\NP$; Lagarias's succinct certificates settle two
unknowns \cite{Lagarias06}, and Section~\ref{s:complexity} treats the definite and isotropic cases. If both have positive answers,
extension over one four-cell into $S^2$ is $\NP$-complete.
\end{remark}
\section{Open problems}\label{s:open}

We collect the questions left open, with the place in the paper where each arises.

\subsection*{Witness length and soundness}
\begin{enumerate}
\item \emph{The exponent of inclusion} (Question~\ref{K:q:exp}). The least $\theta$ such that bitwise inclusion of
$n$-bit numbers has an honest Diophantine representation with witnesses of length $O(n^\theta)$ satisfies
$1\le\theta\le7+\varepsilon$. Is $\theta=1$? A quasi-linear inclusion test would give quasi-linear overhead for
random-access machines in place of the exponent $16$ of Theorem~\ref{K:t:machine}.
\item \emph{Degree and number of unknowns.} The polynomials of Section~\ref{s:npd} are explicit but we have not
optimised their degree or number of unknowns. For which pairs (unknowns, degree) is there an
$\NP$-complete bounded Diophantine set? The parabola of Theorem~\ref{K:t:count} shows that $(2,2)$ suffices when
the coefficients are part of the input; for a \emph{fixed} polynomial $F(x,w)$ with one parameter the least
shape is unknown. Relatedly (Question~\ref{N5:q:two}), is there an integer-valued polynomial in two variables
whose value set on $\NN^2$ is $\NP$-hard? Four variables suffice (Theorem~\ref{N5:t:vs}).
\item \emph{Single-fold representations} (Remark~\ref{K:r:global}). Theorem~\ref{K:t:pars} is parsimonious inside
a box and over $\NN$. Does every set in $\UP$ have a representation $x\in L\iff\exists! w\in\NN^m\,F(x,w)=0$
with no bound on $w$? This is a polynomial-time form of the single-fold problem of \cite{DMR76}.
\item \emph{Other rings} (Question~\ref{N:q:Q}). Is $\NP=\Dh$ over $\QQ$, that is, does the set of integers have
an honest Diophantine definition in $\QQ$ with witnesses of polynomial height? The definition of Bhargava and
Burungale \cite{BB} shows that $\ZZ$ is Diophantine in $\QQ$; we do not know the height of its witnesses. The
same question is open for $\FF_q[t]$ with $q$ even, for $\FF_q(t)$, and for rings of integers.
\end{enumerate}

\subsection*{Bounded arithmetic}
\begin{enumerate}\setcounter{enumi}{4}
\item (Question~\ref{L:q:main}.) Does $\Stwo$ prove $\NP=\coNP$? By Theorem~\ref{L:t:red} this is equivalent to
the question of Gaifman and Dimitracopoulos whether $\IDO+\Omega_1$ proves the MRDP theorem.
\item Does $\IDO+\forall x\exists y\,y=x^{\lfloor\log\log x\rfloor}$ prove the MRDP theorem? Theorem~\ref{L4:t:quasi}
shows that the totality of this function together with all true universal sentences about functions of the
same growth and small bit complexity does not; it does not cover $\Delta_0$ induction, whose witnessing
functions are not known to have bit relations in nondeterministic polynomial time and space $n^{1-\varepsilon}$.
\item Which weak theories prove Theorem~\ref{L:t:A}? We have sketched, without stating a theorem, that $\VTC$
proves its bounded form (Remark~\ref{L4:r:vtc0}); whether $\VTC$, or any theory without $\Sigma^b_1$ length
induction, proves the unbounded form is open.
\item Between the two boundary cases of Proposition~\ref{L4:p:wall}: does the true universal theory of the
non-uniform $\mathsf{AC}^0$ functions, with multiplication as a relation and totality of products with
$n^{o(1)}$-bit factors, prove MRDP (Remark~\ref{L4:r:mid})?
\end{enumerate}

\subsection*{Structure}
\begin{enumerate}\setcounter{enumi}{8}
\item \emph{Exponent spectrum} (Remark~\ref{M:r:density}). Is the set of witness exponents $e(S)$ dense in
$[1,\infty)$? Is every computable real $\ge1$ an exponent?
\item \emph{Uniform constant-operation arithmetic.} Theorem~\ref{M:t:tc0} is non-uniform. Is uniform $\TCz$
characterised by constant-length programs over a fixed finite set of integer operations and constants?
\item \emph{Dichotomy for structures with relations in $\PP$.} Corollary~\ref{M:t:nodich} uses structures whose
relations are in $\NP$. If $\PP\ne\NP$, is there a structure in a finite language with relations in $\PP$ (or with
polynomially bounded universes) whose bounded existential problem is $\NP$-intermediate? Does universality hold
for algebras, that is, for purely functional languages?
\item \emph{Natural intermediate problems.} Corollary~\ref{M:c:dioph} produces bounded Diophantine problems of
intermediate complexity by diagonalisation, if $\PP\ne\NP$. Is there a natural family, for instance bounded
solvability of a fixed equation of genus one, that is neither in $\PP$ nor $\NP$-complete under a standard
hypothesis?
\end{enumerate}

\subsection*{Equations below the frontier}
\begin{enumerate}\setcounter{enumi}{12}
\item \emph{Deterministic hardness of binary forms.} Is representation by $x^2+9^ky^2$, or by any family of
positive definite binary forms, $\NP$-hard under deterministic reductions (problem O33a of \cite{AMcC94})? The
Las Vegas reductions of Section~\ref{s:complexity} need primes in prescribed residue classes.
\item \emph{Few products.} $H_1$ and $H_2$ are in $\NP$ and $\NP$-hard under Las Vegas reductions
(Theorem~\ref{I:t:H2}). Are they $\NP$-hard under deterministic reductions (Remark~\ref{I:r:Hthresholds})? Is
$H_3$ decidable, and if so in $\NP$? By \cite[\S4]{Ganz6} its decidability reduces to that of an explicit
residual class.
\item \emph{Quadrics of rank $4$ and diagonal forms.} Theorem~\ref{I:t:quadric} gives $\NP$-completeness for
diagonal totally definite families of rank $\ge5$ and for one family of totally definite quadrics with linear
terms in four unknowns. Is some diagonal totally definite quaternary family $\NP$-complete? What happens over
totally real fields whose inert primes do not have positive density?
\item \emph{Two unknowns.} Is the solvability in $\ZZ$ of $F(x,y)=0$, $F\in\ZZ[x,y]$ given in dense encoding, in
$\NP$ unconditionally? Under the hypotheses of Subsection~\ref{I:ss:cond} the curves of genus $\ge1$ contribute
only short solutions and the Pell components are certified by Lagarias' theorem.
\item \emph{The ambiguity barrier without hypotheses.} Theorem~\ref{I:t:ambiguity} is conditional on \UBLC. Can
one prove unconditionally that some explicit family of curves of genus $\ge2$ is not $\NP$-hard unless the
polynomial hierarchy collapses?
\end{enumerate}

\subsection*{Geometry and other rings}
\begin{enumerate}\setcounter{enumi}{17}
\item \emph{Definite topological $4$-manifolds.} Membership of $n$ in the set of degrees of maps $M\to\CP^2$ is
in $\NP$ for definite intersection forms (Theorem~\ref{N:t:cp2}). Is it $\NP$-hard when the form is part of the
input (Remark~\ref{N:r:cp2open})? This is the problem of representing an integer by a given positive definite
unimodular lattice.
\item \emph{Maps to $\CP^3$.} Is the degree problem for maps of $6$-manifolds to $\CP^3$ in $\NP$, or even
decidable? It contains the representation of integers by sums of three cubes (Remark~\ref{N:r:cp2open}), and it is $\NP$-hard on spin manifolds (Theorem~\ref{N:t:cp3}).
\item \emph{Extension over one $4$-cell.} Is the extension problem of Theorem~\ref{N5:t:ext} in $\NP$? By
Remark~\ref{N5:r:ext} this would follow from a polynomial-time computation of the primary obstruction and from
membership in $\NP$ of one quadratic equation in many unknowns with binary coefficients.
\item \emph{General bilinear maps over algebras.} By Theorem~\ref{N:t:alg}, $B$-systems over a nonzero
commutative $\CC$-algebra reduce to the Nullstellensatz problem for every nonzero $B$, and are complete for it
when $B=d\cdot uv$. Are they complete for every nonzero $B$?
\item \emph{Isomorphism type of the bilinear problems} (Remark~\ref{N:r:piso}). Is the unbounded problem of
\cite{Ganz2}, for each nonzero $B$, polynomial-time isomorphic to the halting problem? This needs the reduction
of \cite{Ganz2} to run in polynomial time.
\item \emph{Typical Pell instances} (Remark~\ref{N:r:pell}). Is $x^2-by^2=a$ decidable in polynomial time on
average over $(a,b)\in[1,M]^2$, the solvable pairs included?
\item \emph{Integral tensors.} Isomorphism of $n\times n\times n$ integer tensors is decidable by the orbit
algorithm of Grunewald and Segal \cite{GS80}. Is it in $\NP$ for $n\ge3$? For $2\times2\times2$ it is in $\NP$
although witnesses can be exponentially long (Theorems~\ref{N:t:tiexp} and~\ref{N:t:tinp}).
\end{enumerate}

\end{document}